\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,pdfstartview=Fit,
  pdftitle={Quantitative homogenization of a diffusion in a small isotropic drift in dimensions larger than two},
  pdfauthor={Scott Armstrong, Ahmed Bou-Rabee, Benjamin Fehrman, Tuomo Kuusi, Amélie Loher}}
\usepackage{enumitem}
\usepackage{tikz}
\setlist[itemize]{leftmargin=2em,itemsep=0.25em,topsep=0.35em}
\setlist[enumerate]{leftmargin=2.25em,itemsep=0.25em,topsep=0.35em}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\date{}
\usepackage{mathtools}
\usepackage{nicefrac}
\usepackage{dsfont}
\usepackage{upgreek}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Rd}{\mathbb{R}^d}
\newcommand{\Zd}{\mathbb{Z}^d}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\renewcommand{\O}{\mathcal{O}}
\newcommand{\indc}{\mathds{1}}

\renewcommand{\a}{\mathbf{a}}   
\renewcommand{\b}{\mathbf{b}}   
\newcommand{\s}{\mathbf{s}}     
\renewcommand{\k}{\mathbf{k}}   
\newcommand{\h}{\mathbf{h}}     
\newcommand{\jj}{\mathbf{j}}    
\newcommand{\ee}{\mathbf{e}}    
\newcommand{\bfA}{\mathbf{A}}   
\newcommand{\ahom}{\bar{\mathbf{a}}}
\newcommand{\uhom}{u_{\mathrm{hom}}}
\newcommand{\Id}{\mathrm{I}_d}

\newcommand{\cu}{\square}
\renewcommand{\L}{\underline{L}}
\newcommand{\W}{\underline{W}}

\def\Xint#1{\mathchoice
	{\XXint\displaystyle\textstyle{#1}}%
	{\XXint\textstyle\scriptstyle{#1}}%
	{\XXint\scriptstyle\scriptscriptstyle{#1}}%
	{\XXint\scriptscriptstyle\scriptscriptstyle{#1}}%
	\!\int}
\def\XXint#1#2#3{{\setbox0=\hbox{$#1{#2#3}{\int}$}\vcenter{\hbox{$#2#3$}}\kern-.5\wd0}}
\def\fint{\Xint-}

\newcommand{\X}{\mathcal{X}}
\newcommand{\Xbd}{\mathcal{X}_{\partial}}
\newcommand{\cG}{\mathcal{G}}   
\newcommand{\cB}{\mathcal{B}}   
\newcommand{\cH}{\mathcal{H}}   
\newcommand{\cP}{\mathcal{P}}   
\newcommand{\cT}{\mathcal{T}}   
\newcommand{\cU}{\mathcal{U}}   
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cS}{\mathcal{S}}   
\newcommand{\nsub}{n_{\mathrm{sub}}}
\newcommand{\ceff}{c_{\mathrm{eff}}}
\newcommand{\ext}{\mathrm{ext}}

\newcommand{\eps}{\varepsilon}
\newcommand{\nf}{\nicefrac}
\newcommand{\qand}{\quad \mbox{and} \quad}
\newcommand{\qqand}{\qquad \mbox{and} \qquad}
\DeclareMathOperator{\cov}{cov}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator*{\osc}{osc}
\newcommand*{\supp}{\ensuremath{\mathrm{supp\,}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{theoremA}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Quantitative homogenization of a diffusion in a small isotropic drift in dimensions larger than two}
\author{S. Armstrong \and A. Bou-Rabee \and B. Fehrman \and T. Kuusi \and A. Loher}

\begin{document}
\maketitle
\begin{abstract}
We study a diffusion in~$\Rd$, $d\geq3$, with generator~$\nabla\cdot\a\nabla-\b\cdot\nabla$, where~$\a$ is a stationary random coefficient field close to a multiple of the identity and~$\b$ is a small stationary random drift, isotropic in law, whose scale decomposition allows long-range dependence. The drift need be neither divergence free nor a gradient, so the invariant measure of the diffusion is not known in advance. We prove quantitative homogenization of the Dirichlet problem. Above a random minimal scale with explicit tails, the solution of~$-\nabla\cdot\a\nabla u+\b\cdot\nabla u=f$ in a cube of side~$R$, with boundary data and a source, is close to that of a Laplace equation with a deterministic diffusivity, with an error of relative size~$R^{-\gamma}$. The proof is variational. It multiplies the equation by a density built one scale at a time, which puts it in divergence form up to a remaining drift, and controls the resulting coefficient field through its coarse-grained matrices. Rare regions where the drift traps the diffusion are repaired by exact local solutions of the adjoint equation and become holes. A second theorem describes the equation in divergence form at each large scale, and shows that the densities converge to an invariant density, a positive solution of the adjoint equation.
\end{abstract}
\tableofcontents

\part{The theorem and the strategy}

\section{Introduction}
\label{s.intro}

\subsection{Diffusion in a random drift}
\label{ss.intro.problem}

We study the large-scale behavior of a particle in~$\Rd$, in dimension~$d\geq3$, which diffuses in a random, time-independent force field. In the simplest case the position~$X_t$ of the particle solves the stochastic differential equation
\begin{equation*}
dX_t=-\b(X_t)\,dt+\sqrt2\,dW_t\,,
\end{equation*}
where~$W_t$ is standard Brownian motion and~$\b$ is a small stationary drift, isotropic in law under the symmetries of the hypercube. The drift may have long-range dependence, as described below, and may have both nonzero divergence and nonzero curl. More generally, we consider the generator
\begin{equation}
\label{e.generator}
\nabla\cdot\a\nabla-\b\cdot\nabla\,,
\end{equation}
where~$\a$ is a stationary random coefficient field close to a multiple of the identity.

We give a quantitative diffusive limit in terms of the Dirichlet problem for
\begin{equation}
\label{e.equation}
-\nabla\cdot\a\nabla u+\b\cdot\nabla u=f
\end{equation}
in a large domain~$U$, whose solution with boundary values~$g$ on~$\partial U$ is
\begin{equation*}
u(x)=\E^{x}\biggl[g(X_{\tau_U})+\int_0^{\tau_U}f(X_t)\,dt\biggr]\,,
\end{equation*}
where~$\tau_U$ is the first exit time from~$U$ and~$\E^x$ is the expectation over the trajectories started at~$x$, in a fixed environment. With~$f=0$ this is an average of~$g$ against the exit distribution of the process, and with~$g=0$ and~$f=1$ it is the expected exit time. The solution of~$-\ahom\Delta\uhom=f$ with the same boundary values is the corresponding expectation for Brownian motion with diffusivity~$\ahom$. Theorem~\ref{t.main} compares these expectations in large cubes, in the volume-normalized~$L^2$ norm over starting points.

\smallskip

If~$\b$ is divergence free, then Lebesgue measure is invariant for the diffusion; if~$\b=-\a^t\nabla\Phi$ for a stationary function~$\Phi$, then the measure~$e^{\Phi}dx$ is. In both cases the equation~\eqref{e.equation}, multiplied by the density of the invariant measure, can be written in divergence form, and with suitable bounds on the resulting coefficients one can use classical stochastic homogenization~\cite{PV81,Kozlov79,Osada83}. For a drift with no such structure, the invariant density~$\rho$ solves the adjoint equation
\begin{equation*}
\nabla\cdot\bigl(\a^t\nabla\rho+\rho\b\bigr)=0\,,
\end{equation*}
which is a problem of the same kind as~\eqref{e.equation}, and nothing useful is known about it in advance. This is the main difficulty. Where the drift is strong and points inward, the particle is trapped and the density is very large; such traps can occur, with small probability, at every scale; and even for a gradient drift made of independent bumps, the density has infinite moments of large order (Remark~\ref{r.moments}).

\smallskip

Diffusion in a random force field was studied in the physics literature of the 1980s as a basic model of transport in disordered media. Early weak-disorder calculations for nonsymmetric random hopping identified two as the upper critical dimension~\cite{DerridaLuck83}. For short-range random forces, renormalization group calculations predict ordinary diffusion above dimension two and logarithmic corrections at dimension two~\cite{Luck83,Fisher84}. For forces with long-range correlations
\[
\bigl|\cov[\b(x),\b(y)]\bigr|\asymp|x-y|^{-2\alpha}\qquad(|x-y|\gg1),
\]
the corresponding threshold in~$d>2$ is~$\alpha=1$~\cite{BCGLD87,HK88,BG90}. On the strongly correlated side, the predictions depend on the balance of the gradient and incompressible components of the force. We study the regime in which the scale contributions to the drift decay fast enough for diffusion.

\smallskip

Bricmont and Kupiainen~\cite{BK91} proved a quenched invariance principle by renormalization for random walks on~$\Zd$, $d\geq3$, in small, isotropic perturbations of the simple random walk environment. For small, isotropic perturbations in i.i.d. environments, Bolthausen and Zeitouni~\cite{BZ88} proved convergence of smoothed exit distributions from balls and transience. Baur and Bolthausen~\cite{BB} extended the exit-law analysis to laws invariant under coordinate reflections, and Baur~\cite{Baur16} proved a quenched invariance principle when the walk is also balanced in one coordinate direction. In higher dimensions, Bolthausen, Sznitman and Zeitouni~\cite{BSZ03} constructed diffusive examples beyond small perturbations of simple random walk.

Sznitman and Zeitouni~\cite{SZ06} proved a quenched invariance principle, transience and parabolic homogenization for bounded, uniformly Lipschitz perturbations of Brownian motion in~$d\geq3$, with isotropy and finite range of dependence. In that setting Fehrman constructed an invariant measure for the environment seen from the particle~\cite{Fehrman}, proved a Liouville property~\cite{FehrmanLiouville}, and obtained rates for Dirichlet homogenization in large domains, for boundary data in~\cite{FehrmanEJP} and for sources in~\cite{FehrmanAIHP}.

\smallskip

We treat measurable divergence-form coefficients and a possibly unbounded drift. Theorem~\ref{t.main} gives an algebraic rate in large cubes, with explicit tails for the minimal scales. Our proof renormalizes the generator, as in~\cite{ABK.SD,ABK}, where critical and slightly more slowly decaying correlations, respectively, produce superdiffusion for incompressible drifts, and in~\cite{ABK.log}, where the drift is the gradient of a log-correlated potential. Here we construct a density that puts~\eqref{e.equation} in divergence form up to a small remaining drift. Theorem~\ref{t.structure} describes the resulting operator and gives an invariant density.

\paragraph{The scale decomposition.} We do not assume that the drift is Gaussian, or bounded. As in~\cite{ABK}, the hypotheses are formulated in terms of a \emph{scale decomposition} of the drift into pieces indexed by the triadic scales,
\begin{equation}
\label{e.decomposition}
\b=\sum_{m=0}^\infty\bigl(\b_m-\b_{m-1}\bigr)\,,
\qquad
\b_{-1}\coloneqq0\,,
\end{equation}
in which the piece~$\b_m-\b_{m-1}$ has range of dependence~$3^m$ and typical size~$\eta\lambda\,3^{-\alpha m}$, where~$\lambda$ is the lower ellipticity bound, $\eta$ is small and~$\alpha>1$. For example, independent centered Gaussian pieces of these ranges, with pointwise standard deviations bounded by~$\eta\lambda\,3^{-\alpha m}$, satisfy the size bound with~$C(d)\eta$ in place of~$\eta$. For such pieces, only scales~$3^m\geq|x-y|_\infty$ contribute to the covariance, so
\[
\bigl|\cov[\b(x),\b(y)]\bigr|\lesssim(\eta\lambda)^2|x-y|^{-2\alpha}\qquad(|x-y|\geq1).
\]
In the covariance notation of~\cite{ABK}, the exponent~$2\alpha$ corresponds to the parameter~$1-\alpha<0$. The scale decomposition also allows dependent and non-Gaussian pieces. If the pair~$(\a,\b)$ has unit range of dependence, the drift can be taken entirely in the first piece.

\subsection{Assumptions}
\label{ss.assumptions}

We denote triadic cubes and volume-normalized norms by
\begin{equation*}
\cu_m\coloneqq\Bigl(-\frac12 3^m,\frac123^m\Bigr)^{\!d}\,,\quad m\in\Z\,,
\qqand
\|v\|_{\L^p(U)}\coloneqq\Bigl(\fint_U|v|^p\Bigr)^{\!\nf1p}\,,
\end{equation*}
and, for a random variable~$X$ and~$A\in[0,\infty)$, we write
\begin{equation*}
X\leq\O_{\Gamma_1}(A)
\quad\iff\quad
\P\bigl[X>tA\bigr]\leq\exp(-t)\quad\forall t\in[1,\infty)\,.
\end{equation*}
The parameters of the paper are
\begin{equation}
\label{e.parameters}
d\geq3\,,
\qquad
\alpha\in\bigl(1,\tfrac d2\bigr]\,,
\qquad
0<\lambda\leq\Lambda<\infty\,,
\qquad
\eta\in(0,\eta_0]\,.
\end{equation}
Here~$\alpha$ is the exponent of the scale decomposition, $\lambda$ and~$\Lambda$ are the ellipticity constants, and~$\eta$ bounds both the ellipticity contrast and the size of the drift. It is the only small parameter: $\eta_0(d,\alpha)\in(0,1]$ is a constant which depends only on~$d$ and~$\alpha$. The environment consists of random measurable fields
\begin{equation*}
\a:\Rd\to\R^{d\times d}
\qand
\b_m:\Rd\to\Rd\,,\quad m\in\N_0\,,
\end{equation*}
on a probability space with law~$\P$ and expectation~$\E$, and the drift~$\b$ is the limit of the~$\b_m$, as in~\eqref{e.decomposition}. We assume the following.
\begin{enumerate}[label=(\textbf{A\arabic*})]
\item \label{a.stationary}
\emph{Stationarity.} The joint law of~$(\a,\b_0,\b_1,\ldots)$ is invariant under the translations~$x\mapsto x+z$, $z\in\Zd$.

\item \label{a.elliptic}
\emph{Uniform ellipticity.} Almost surely, for almost every~$x\in\Rd$ and every~$\xi\in\Rd$,
\begin{equation}
\label{e.ellipticity}
\xi\cdot\a(x)\xi\geq\lambda|\xi|^2
\qand
\xi\cdot\a^{-1}(x)\xi\geq\Lambda^{-1}|\xi|^2\,,
\qquad\mbox{where}\quad
\Lambda\leq(1+\eta)\lambda\,.
\end{equation}

\item \label{a.scale}
\emph{Scale decomposition.} For every~$m\in\N_0$, the restrictions of~$(\a,\b_0,\ldots,\b_m)$ to two sets at~$\ell^\infty$ distance greater than~$3^m$ are independent and, for every~$z\in\Zd$, with~$\b_{-1}\coloneqq0$,
\begin{equation}
\label{e.increments}
\|\b_m-\b_{m-1}\|_{\L^{2d}(z+\cu_m)}\leq\O_{\Gamma_1}\bigl(\eta\lambda\,3^{-\alpha m}\bigr)\,.
\end{equation}

\item \label{a.symmetry}
\emph{Symmetry.} For every matrix~$O$ with exactly one entry~$\pm1$ in each row and column and~$0$s elsewhere, the sequence~$(O^t\a(O\,\cdot)O,\,O^t\b_0(O\,\cdot),\,O^t\b_1(O\,\cdot),\ldots)$ has the same law as~$(\a,\b_0,\b_1,\ldots)$.
\end{enumerate}
The series~\eqref{e.decomposition} converges almost surely in~$L^{2d}_{\mathrm{loc}}(\Rd)$. By~\eqref{e.increments} and the ratio of the cube volumes,
\[
\E\bigl[\|\b_m-\b_{m-1}\|_{L^{2d}(z+\cu_0)}\bigr]
\leq C\eta\lambda\,3^{(\nf12-\alpha)m}.
\]
The expectations are summable, so the sum of the norms is finite almost surely. Measured at its own scale and relative to the diffusion, the~$m$th piece of the drift has the size
\begin{equation*}
\lambda^{-1}3^m\,\|\b_m-\b_{m-1}\|_{\L^{2d}(z+\cu_m)}\leq\O_{\Gamma_1}\bigl(\eta\,3^{(1-\alpha)m}\bigr)\,.
\end{equation*}
This decays because~$\alpha>1$: the drift is \emph{subcritical}, weaker at large scales than the diffusion. At~$\alpha=1$ it would be invariant under scaling. The bound~$\alpha\leq\nf d2$ is only a normalization, since~\eqref{e.increments} for some~$\alpha$ implies it for every smaller~$\alpha$. If~$\b_m=\b$ for every~$m$, then the assumptions say that~$(\a,\b)$ has range of dependence~$1$ and that~$\b$ is small in~$L^{2d}$ of the unit cubes, with exponential tails, as it is if~$|\b|\leq\eta\lambda$; the reader may keep this finite-range case in mind throughout. The constant~$\eta_0$ is fixed in the course of the proof (Definition~\ref{d.parameters}).

\subsection{The main result}
\label{ss.main}

Our main theorem says that the diffusion with generator~\eqref{e.generator} has a diffusive limit, and it gives an explicit rate. We state it as homogenization of the Dirichlet problem: above a random minimal scale, the solution of the Dirichlet problem for~\eqref{e.equation} in a cube of side~$3^m$ is close to that of the Dirichlet problem for~$-\ahom\Delta$ with the same data, with a relative error which is a negative power of~$3^m$. There are two minimal scales. The first, $\Xbd$, suffices for boundary data without a source, and the probability that it exceeds~$R$ is smaller than every negative power of~$R$. The second, $\X$, is needed in the presence of a source, and we bound its tail only by a large negative power of~$R$.

\begin{theoremA}[Quantitative homogenization of the Dirichlet problem]
\label{t.main}
Assume~\ref{a.stationary}--\ref{a.symmetry}. There exist a constant~$\ahom\in[\nf14\lambda,4\Lambda]$, constants~$c(d,\alpha)>0$ and~$C_0(d,\alpha)<\infty$, and random variables~$1\leq\Xbd\leq\X$ such that, for every~$R\in[1,\infty)$,
\begin{equation}
\label{e.minimal.scales}
\P\bigl[\Xbd>R\bigr]\leq C_0\exp\bigl(-c(\log R)^2\bigr)
\qand
\P\bigl[\X>R\bigr]\leq C_0R^{-10^4d}\,,
\end{equation}
and, for every~$p\in(d,\infty)$ and~$s\in(0,1]$, there exist constants~$\gamma(d,\alpha,p,s)>0$ and~$C(d,\alpha,p,s)<\infty$ such that, almost surely, for every~$m\in\N$, $g\in W^{1,p}(\cu_m)$ and~$f\in C^{0,s}(\overline{\cu}_m)$, the unique solutions~$u,\uhom\in g+H^1_0(\cu_m)$ of
\begin{equation}
\label{e.main.BVPs}
\left\{
\begin{aligned}
& -\nabla\cdot\a\nabla u+\b\cdot\nabla u=f & \mbox{in} & \ \cu_m\,, \\
& u=g & \mbox{on} & \ \partial\cu_m\,,
\end{aligned}
\right.
\qquad\mbox{and}\qquad
\left\{
\begin{aligned}
& -\ahom\Delta\uhom=f & \mbox{in} & \ \cu_m\,, \\
& \uhom=g & \mbox{on} & \ \partial\cu_m\,,
\end{aligned}
\right.
\end{equation}
satisfy the following estimates.
\begin{enumerate}[label=(\roman*)]
\item \emph{Boundary data.} If~$3^m\geq\Xbd$ and~$f=0$, then
\begin{equation*}
3^{-m}\|u-\uhom\|_{\L^2(\cu_m)}
\leq
C3^{-\gamma m}\|\nabla g\|_{\L^p(\cu_m)}\,.
\end{equation*}
\item \emph{Boundary data and a source.} If~$3^m\geq\X$, then
\begin{equation*}
3^{-m}\|u-\uhom\|_{\L^2(\cu_m)}
\leq
C3^{-\gamma m}\Bigl(\|\nabla g\|_{\L^p(\cu_m)}+\lambda^{-1}3^m\|f\|_{\L^2(\cu_m)}+\lambda^{-1}3^{(1+s)m}[f]_{C^{0,s}(\cu_m)}\Bigr)\,.
\end{equation*}
\end{enumerate}
\end{theoremA}

The proof gives the explicit exponent
\begin{equation}
\label{e.main.rate}
\gamma=\min\Bigl\{\frac{s\tau^2}{8},\ \frac{\tau(1-\nf dp)}{128d}\Bigr\}\,,
\end{equation}
with~$s=1$ in~(i), where~$\tau(d,\alpha)>0$ is the exponent defined in~\eqref{e.ind.exponents}. Neither this exponent nor the power~$10^4d$ in~\eqref{e.minimal.scales} is optimized. The estimate of~(ii) also holds, with~$s=1$, for~$f\in H^1(\cu_m)$ and with~$\|\nabla f\|_{\L^2(\cu_m)}$ in place of the seminorm~$[f]_{C^{0,1}(\cu_m)}$.

\subsection{Method}
\label{ss.context}

Without an explicit invariant measure, the works~\cite{BK91,SZ06,BZ88,BB,Baur16} analyze the process across scales, through its transition probabilities, exit distributions and exit times. We renormalize the operator. Two features of our induction on scales are already in that of Sznitman and Zeitouni~\cite{SZ06}: the scales grow faster than geometrically, and a region where the estimates fail is treated a fixed number of scales later, when it is small compared with the current scale (Subsection~\ref{ss.ideas.pending}). Equations in nondivergence form present the same difficulty, since their invariant measure also solves an adjoint equation, and their quantitative homogenization is developed in~\cite{AS14,AL17}, with estimates for the invariant measure in~\cite{AFL}. The quantitative theory for divergence-form equations includes both discrete~\cite{GO11} and continuum results~\cite{AKM}. We use its variational form~\cite{AS,AKM}, with the coarse-grained matrices of nonsymmetric coefficients~\cite[Chapter~10]{AKM} and the related coarse-graining of generators in~\cite{AK25,ABK}.

The hypotheses enter as follows. We need~$d\geq3$ because each step of the construction leaves, up to small errors, a sum of centered local contributions, independent over separated blocks, which an increase of the scale by a factor~$\ell$ reduces by~$\ell^{1-\nf d2}$, and because the influence of a ball of radius~$r$ decays like the capacitary potential~$(r/|x|)^{d-2}$. The symmetry~\ref{a.symmetry} centers these contributions and makes the effective matrix a multiple of the identity. The contrast~$\Lambda/\lambda-1$ must be small because away from the traps the proof works near the Laplacian: it needs gradients of solutions in~$L^{2d}$ and~$L^{4d}$, and it compares with harmonic functions.

Section~\ref{s.ideas} explains the ideas of the proof. Section~\ref{s.induction} states Theorem~\ref{t.structure} and the induction on scales, Section~\ref{s.propositions} the principal steps of the induction and the comparison theorem, and Section~\ref{s.deductions} deduces Theorems~\ref{t.induction} and~\ref{t.main}. Part~II contains the proofs, that of Theorem~\ref{t.structure} in Section~\ref{s.endgame}.

\subsection{Formalization in the Lean proof assistant}
\label{ss.lean}

All the theorems of this paper are fully formalized, with complete proofs, in the Lean~4 proof assistant. The formalization is available at
\begin{center}
\url{https://github.com/scottnarmstrong/drift-lean}\,.
\end{center}
It contains Theorems~\ref{t.main} and~\ref{t.structure}, with the exponent~\eqref{e.main.rate} and the estimate for sources in~$H^1$, Theorems~\ref{t.induction}, \ref{t.contraction}, \ref{t.harnack}, \ref{t.dirichlet}, \ref{t.gradient} and~\ref{t.constitutive}, and the propositions of Part~I. A table in the repository lists the formal statement of each of them. The formalization was carried out on an earlier version of this paper, which has the same main theorems and the same proof but divides Part~II differently into lemmas; the repository records the differences. It builds on the library Mathlib and on earlier formalizations of coarse-graining and of elliptic regularity. The proofs in the development have no placeholders and use no custom axioms: the main theorems depend only on the three standard axioms of Lean~4 (\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}). Theorems~\ref{t.main} and~\ref{t.structure} are also stated there in a self-contained form, whose definitions use only Mathlib, with formal proofs which connect these statements to the development.

\subsection{Use of artificial intelligence}
\label{ss.ai}

The strategy of the proof follows ideas which the authors developed many years ago, but which we had trouble making work technically. Recently, we used GPT-6.2 Astra and Gemini Neon to find the right technical induction hypothesis, which keeps track of the small traps across nine steps of the induction (see Subsection~\ref{ss.ideas.pending}). This allowed us to close the proof. The paper was written by AI agents, using the enslopification skill files, which are available at
\begin{center}
\url{https://github.com/scottnarmstrong/enslopification}\,.
\end{center}
The formalization in Lean was also written by AI agents.

\section{The ideas of the proof}
\label{s.ideas}

This section describes the proof informally. It introduces the objects of Theorem~\ref{t.structure}, which is stated in Section~\ref{s.induction}: a density and a skew-symmetric matrix field which put the equation in divergence form up to a small remaining drift, and the holes, where their construction is not perturbative.

\subsection{Gauge transformations}
\label{ss.ideas.gauge}

The variational theory of quantitative homogenization~\cite{AKM} applies to operators in divergence form, with coefficients which need not be symmetric, but not to operators with a drift. To pass from one to the other, let~$\rho$ be a positive function and~$\h$ a skew-symmetric matrix field. The product rule gives
\begin{equation}
\label{e.gauge}
\rho\bigl(-\nabla\cdot\a\nabla u+\b\cdot\nabla u\bigr)=-\nabla\cdot\bigl((\rho\a-\h)\nabla u\bigr)+\ee\cdot\nabla u\,,
\qquad
\ee\coloneqq\a^t\nabla\rho+\rho\b-\nabla\cdot\h\,,
\end{equation}
where the divergence of a matrix field is taken by columns, $(\nabla\cdot\h)_j=\sum_i\partial_i\h_{ij}$. We call~$\rho\a-\h$ the \emph{gauged coefficient} and~$\ee$ the \emph{residual} of the pair~$(\rho,\h)$. If~$\rho$ is an invariant density, then the current~$\a^t\nabla\rho+\rho\b$ is divergence-free, and~$\h$ can be a skew-symmetric potential of it. The residual then vanishes, and~\eqref{e.equation}, multiplied by~$\rho$, is in divergence form. If its coefficient homogenizes to a scalar~$\bar\sigma$, and~$\bar\rho$ is the mean of~$\rho$, then at large scales, for a slowly varying source, it becomes
\begin{equation*}
-\bar\sigma\Delta u=\bar\rho f\,,
\qquad\mbox{that is,}\quad
-\ahom\Delta u=f
\quad\mbox{with}\quad
\ahom=\frac{\bar\sigma}{\bar\rho}\,.
\end{equation*}
In the rest of this section~$\lambda=1$, which amounts to dividing the equation~\eqref{e.equation} by~$\lambda$. In the proof, $\bar\sigma$ is the limit of the reference scalars introduced below, and~$\bar\rho$ that of the mean densities. We have no invariant density; but~\eqref{e.gauge} holds for every pair~$(\rho,\h)$, and we construct a pair with a small residual by successive corrections, one length scale at a time.

\subsection{The excess and the residual}
\label{ss.ideas.quantities}

The construction proceeds by stages, each of which keeps two dimensionless quantities small. Stage~$n\in\N_0$ has a length scale~$r_n=3^{m_n}$, and the scales grow faster than geometrically, for the reason given in Subsection~\ref{ss.ideas.pending}: with a small exponent~$\tau(d,\alpha)>0$, defined in~\eqref{e.ind.exponents},
\begin{equation*}
r_{n+1}\approx r_n^{1+\nf\tau2}\,,
\qquad\mbox{with the ratio}\quad
L_n=\frac{r_{n+1}}{r_n}\approx r_n^{\nf\tau2}\,.
\end{equation*}
Stage~$n$ carries a density~$\rho_n$ and a skew-symmetric field~$\h_n$, and it uses the truncation~$\b_{m_n}$ of the drift, which has range of dependence~$r_n$. By~\eqref{e.gauge}, its gauged coefficient and its residual are
\begin{equation*}
\a_n=\rho_n\a-\h_n
\qand
\ee_n=\a^t\nabla\rho_n+\rho_n\b_{m_n}-\nabla\cdot\h_n\,.
\end{equation*}
The \emph{excess}~$E_n$ measures how far~$\a_n$ is from being homogenized at the scale~$r_n$: it compares the coarse-grained matrices~\cite{AKM,ABK} of~$\a_n$ on cubes of side length~$r_n$ with those of~$\sigma_n\Id$, where~$\sigma_n>0$ is the \emph{reference scalar} of the stage (Subsection~\ref{ss.ind.cg}). The \emph{residual}~$\beta_n\coloneqq r_n\|\ee_n\|_{\L^{2d}}$, on cubes of side length~$r_n$, is the size of the drift not yet removed, in the scale-invariant norm of a first-order term.

In general, a vector field~$\mathbf f$ has the \emph{size~$\beta$ in the unit~$r$} if~$r\|\mathbf f\|_{\L^{2d}(Q')}\leq\beta$ for every cube~$Q'$ of side length~$r$, and the unit matters: if a cube~$Q$ of side length~$Lr$ is tiled by such cubes, then averaging over the tiles gives only
\begin{equation}
\label{e.ideas.unit}
Lr\,\|\mathbf f\|_{\L^{2d}(Q)}\leq L\,\max_{Q'}\,r\,\|\mathbf f\|_{\L^{2d}(Q')}\,.
\end{equation}
So a step from~$r_n$ to~$r_{n+1}$ is of use only if it reduces the residual by more than the factor~$L_n$.

\subsection{The renormalization step}
\label{ss.ideas.step}

Step~$n$ passes from stage~$n$ to stage~$n+1$. First the pair~$(\rho_n,\h_n)$ is kept and the scale grows: this is homogenization of the fixed coefficient~$\a_n$, and it reduces the excess. Then the pair is changed so as to remove the residual: this is the \emph{update}. To leading order, for a constant~$C(d)<\infty$,
\begin{equation}
\label{e.toy}
E_{n+1}\leq\theta_nE_n+CE_n^2+CL_n\beta_n\,,
\qquad
\beta_{n+1}\leq\kappa_n\beta_n+CL_n\beta_n^2+w_n\,.
\end{equation}
Here~$\theta_nE_n+CE_n^2$ is the contraction of the excess and~$w_n$ the size of the increment~$\b_{m_{n+1}}-\b_{m_n}$ of the drift; the update has the \emph{gain}~$\kappa_n$, neglects a quadratic term~$CL_n\beta_n^2$, and adds~$CL_n\beta_n$ to the excess. The errors caused by the atypical regions of Subsections~\ref{ss.ideas.holes} and~\ref{ss.ideas.pending} are left out.

\paragraph{Contraction of the excess.}
By the renormalization argument of~\cite{AS,AKM}, the excess of the mean coarse-grained matrix of a finite-range field contracts by about~$(r/R)^{\gamma_A}$, $\gamma_A(d)>0$, from side length~$r$ to~$R$, up to a second-order term (Proposition~\ref{p.contr.ineq}). Step~$n$ applies it to~$\a_n$ from~$r_n$ to about~$L_n^{\nf34}r_n$, so~$\theta_n\approx L_n^{-3\gamma_A/4}$. A cube of side length~$r_{n+1}$ is reached by concentration: its matrix is at most the average of those of about~$L_n^{\nf d4}$ intermediate cubes, independent at a distance.

\paragraph{The update.}
Apart from the repairs of Subsection~\ref{ss.ideas.holes}, the step multiplies the density by a function~$\chi=1+\psi$ close to one, the \emph{multiplier}, and adds a skew-symmetric field~$\jj$:
\begin{equation*}
\rho_{n+1}=\chi\rho_n
\qand
\h_{n+1}=\chi\h_n+\jj\,.
\end{equation*}
By~\eqref{e.gauge}, the new residual is
\begin{equation}
\label{e.ideas.update}
\ee_{n+1}=\chi\ee_n+\bigl(\a_n^t\nabla\psi-\nabla\cdot\jj\bigr)+\rho_{n+1}(\b_{m_{n+1}}-\b_{m_n})\,.
\end{equation}
The last term is the increment of the drift; by~\ref{a.scale} its size in the unit~$r_{n+1}$ is of order~$\eta L_nr_n^{1-\alpha}$, which is~$w_n$, and it is negligible because the drift is subcritical. To cancel~$\ee_n$ to first order, $\psi$ solves
\begin{equation}
\label{e.ideas.adjoint}
-\nabla\cdot\bigl(\a_n^t\nabla\psi\bigr)=\nabla\cdot\ee_n\,,
\end{equation}
and~$\jj$ is a skew-symmetric potential of the divergence-free field~$\a_n^t\nabla\psi+\ee_n$. The middle term of~\eqref{e.ideas.update} is then~$-\ee_n$, and~$\psi\ee_n$ remains. This is the quadratic term of~\eqref{e.toy}: $\ee_n$ has the size~$L_n\beta_n$ in the unit~$r_{n+1}$, by~\eqref{e.ideas.unit}, and~$\psi$ is of the order of~$\beta_n$, up to a small power of~$L_n$.

\paragraph{The update and the excess.}
The excess of stage~$n+1$ is that of~$\a_{n+1}=\chi\a_n-\jj$. By~\eqref{e.gauge}, applied to~$\a_n$ without drift and to the pair~$(\chi,\jj)$, this change of the coefficient amounts, up to the factor~$\chi$, to a first-order term whose field is the middle term of~\eqref{e.ideas.update} with the opposite sign, hence close to~$\ee_n$: the update moves the residual into the coefficient, where the excess sees it. On a cube of side length~$r_{n+1}$ this is a perturbation of relative size~$L_n\beta_n$, by~\eqref{e.ideas.unit}: the term~$CL_n\beta_n$ of~\eqref{e.toy} (Lemma~\ref{l.S}).

\subsection{The gain of the update}
\label{ss.ideas.gain}

The next step needs~$\rho_{n+1}$ to be determined by the environment within a distance of order~$r_{n+1}$, so~\eqref{e.ideas.adjoint} is solved in balls and the solutions are glued; the error of the gluing is the term~$\kappa_n\beta_n$. Consider one passage from a scale~$s$ to~$S=\ell s$, away from the atypical regions. Its input is a vector field~$\mathbf f$, which stands for the residual: it has the size~$\beta$ in the unit~$s$, hence~$\ell\beta$ in the unit~$S$, and it is determined by the environment within a distance of order~$s$, covariantly under integer translations and signed permutations. The aim is an output of size~$\ell^{-\nf12}\beta$ in the unit~$S$.

We cover the space by balls~$B$ of radius of order~$S$ and let~$\phi_B\in H^1_0(B)$ be the solution of
\begin{equation*}
-\nabla\cdot\bigl(\a_n^t\nabla\phi_B\bigr)=\nabla\cdot\mathbf f\quad\mbox{in }B\,,
\end{equation*}
so that the current~$q_B\coloneqq\mathbf f+\a_n^t\nabla\phi_B$ is divergence-free in~$B$. We glue these \emph{local solutions} with a partition of unity~$(\zeta_B)$ at the scale~$S$, each~$\zeta_B$ supported at a distance of order~$S$ from~$\partial B$. For one passage, $\psi$ in~\eqref{e.ideas.update} is the sum~$\sum_B\zeta_B\phi_B$ and~$\jj$ a skew-symmetric field whose divergence is the glued current~$J\coloneqq\sum_B\zeta_Bq_B$, up to its average at the scale~$S$ and a term linear in~$\nabla\cdot J$ (see~\eqref{e.upd.glue}):
\begin{equation*}
\a_n^t\nabla\Bigl(\sum_B\zeta_B\phi_B\Bigr)-\nabla\cdot\jj=-\mathbf f+\mathbf g\,,
\end{equation*}
where~$\mathbf g$ is~$\a_n^t\sum_B\phi_B\nabla\zeta_B$ plus these two terms; near the support of~$\zeta_{B_0}$,
\begin{equation*}
\sum_B\phi_B\nabla\zeta_B=\sum_B(\phi_B-\phi_{B_0})\nabla\zeta_B
\qand
\nabla\cdot J=\sum_B\nabla\zeta_B\cdot(q_B-q_{B_0})\,,
\end{equation*}
because~$\sum_B\nabla\zeta_B=0$ and the currents are divergence-free. So~$\mathbf g$ contains the local solutions only through an average of~$q_{B_0}$ and the differences~$\phi_B-\phi_{B_0}$, with their gradients, which an interior estimate bounds. It remains to bound the differences by~$\ell^{-\nf12}\beta$; the average is similar.

Let~$G_B(\cdot,x)$ be the Green function of the operator~$-\nabla\cdot\a_n\nabla$ in~$B$ with pole at~$x$, extended by zero outside~$B$. Testing its equation and that of~$\phi_B$ against each other gives
\begin{equation*}
\phi_B(x)=-\int_B\mathbf f\cdot\nabla G_B(\cdot,x)\,.
\end{equation*}
We need the difference~$\phi_B-\phi_{B_0}$ only at points~$x$ near the supports of both~$\zeta_B$ and~$\zeta_{B_0}$, at distance of order~$S$ from both boundaries. For such a pole the kernel~$\nabla(G_B-G_{B_0})(\cdot,x)$ has no singularity, since~$G_B-G_{B_0}$ solves the homogeneous equation in~$B\cap B_0$; it is of order~$S^{1-d}$ in mean square, and it homogenizes at scales much smaller than~$S$.

Let the \emph{cells}~$W$ be the cubes of side length~$r_{n-1}$ of a grid, and~$u_{W,p}$ the solution of~$\nabla\cdot\a_n\nabla u=0$ near~$W$ with the affine data~$p\cdot x$. In each cell the kernel is close to~$\nabla u_{W,p_W}$, where the slope~$p_W$ is the mean over~$W$ of the same kernel for~$-\sigma_n\Delta$; the slopes are deterministic, and~$|p_W|\leq C(d)S^{1-d}$. Hence, with the coordinate vectors~$e_k$,
\begin{equation}
\label{e.ideas.masses}
\phi_B(x)-\phi_{B_0}(x)\approx-\sum_Wp_W\cdot Y_W\,,
\qquad\mbox{where}\quad
(Y_W)_k\coloneqq\int_W\mathbf f\cdot\nabla u_{W,e_k}\,.
\end{equation}
The random vectors~$Y_W$, the \emph{cell masses} of~$\mathbf f$, are local: $Y_W$ depends on the environment within a distance of order~$s$ of~$W$, and those of the cells in a cube of side length~$s$ add up to at most~$Cs^{d-1}\beta$. They are centered: by~\ref{a.stationary} and~\ref{a.symmetry}, the law of the environment, and with it that of~$(\a_n,\mathbf f)$, is invariant under the reflection in the center of the cell, which changes the sign of~$Y_W$. By~\ref{a.scale} their sums over cubes of side length~$s$ a few side lengths apart are independent.

A ball of radius~$S$ contains about~$\ell^d$ such cubes, so~\eqref{e.ideas.masses} has about~$\ell^d$ centered terms, independent at a distance, each of size at most~$CS^{1-d}s^{d-1}\beta=C\ell^{1-d}\beta$. Without cancellation they add up to~$C\ell\beta$. With it, by Hoeffding's inequality, up to a small power of~$r_n$ and outside an event of very small probability,
\begin{equation}
\label{e.ideas.gain}
\Bigl|\sum_Wp_W\cdot Y_W\Bigr|\lesssim\ell^{\nf d2}\cdot\ell^{1-d}\beta=\ell^{1-\nf d2}\beta\leq\ell^{-\nf12}\beta\,.
\end{equation}
One factor~$\ell$ of the gain~$\ell^{\nf d2}$ goes into the change of unit in~\eqref{e.ideas.unit}, and~$\ell^{\nf d2-1}$ is left: at least~$\ell^{\nf12}$ for~$d\geq3$, nothing for~$d=2$. The step tests the last bound of~\eqref{e.ideas.gain}, up to a small power of~$r_n$, for finitely many sums of this kind; where a test fails, there is an atypical region.

The comparison with the cell solutions has a homogenization error, a factor~$r_n^{-c\tau}$ with a numerical~$c>0$, relative to the bound~$\ell\beta$ without cancellation, not to~\eqref{e.ideas.gain}. It is harmless only if
\begin{equation*}
r_n^{-c\tau}\,\ell\beta\leq\ell^{-\nf12}\beta\,,
\qquad\mbox{that is,}\quad
\ell^{\nf32}\leq r_n^{c\tau}\,.
\end{equation*}
For~$\ell=L_n\approx r_n^{\nf\tau2}$ this fails, even for an error as small as~$E_n^{\nf12}\approx r_n^{-\nf\tau2}$. The update is therefore made in~$\nsub=10d$ \emph{substeps}, a convenient number, each a passage of ratio~$\ell\approx L_n^{1/\nsub}$: the first starts from~$\mathbf f=\ee_n$ at the scale~$r_n$, and each of the others from the field~$\mathbf g$ which the previous one left. Their gains multiply to~$\kappa_n$, which is~$L_n^{-\nf12}$ up to a small power of~$L_n$. The cells have the side length~$r_{n-1}$, and their homogenization error is controlled by the excess at the side length~$r_{n-2}$; hence the induction bounds the excess at the two scales below~$r_n$ as well (Figure~\ref{fig.ind}(b)).

\subsection{Two tolerances}
\label{ss.ideas.tolerances}

With a fixed ratio~$L$, \eqref{e.toy} would close in the usual order: first~$L$ so large that~$\theta_n$ and~$\kappa_n$ are at most~$\nf14$, then the constants~$C(d,L)$, then the initial sizes small. Here the ratios grow, and so does the coefficient~$CL_n$ of~$\beta_n$ in~\eqref{e.toy}. This term is the only one through which the residual enters the excess, and it is linear, so the residual must be smaller than the excess by more than the factor~$L_n$. We ask for
\begin{equation}
\label{e.tolerances}
E_n\leq\eps_n=10^{-4}r_n^{-\tau}\,,
\qquad
\beta_n\leq\eps_nL_n^{-\nf54}\,.
\end{equation}
Both tolerances decrease per stage by a small power of~$L_n$, with an exponent of order~$\tau$. The contraction beats this because~$\tau\leq\gamma_A/4$, and the gain easily. The margin~$L_n^{-\nf54}$ brings the term~$CL_n\beta_n$ below the tolerance of the excess by the factor~$L_n^{-\nf14}$; the exponent~$\nf54$ is convenient, and it has to exceed~$1+\tau$ by a margin. The quadratic terms are smaller still, and so is~$w_n$, because~$\tau\leq(\alpha-1)/16$.

\subsection{Traps, repairs and holes}
\label{ss.ideas.holes}

The update is perturbative by construction: a local solution which is too large is discarded, so the multiplier stays close to one on every realization. Where this happens, or an estimate of the step fails, the residual is not reduced, as in a trap, where the drift is strong and points inward. Such an \emph{atypical region} cannot be ignored, since its residual does not become small at any later scale, nor treated perturbatively, since near a trap an invariant density is far from constant.

Near it we solve the full adjoint equation, of which~\eqref{e.ideas.adjoint} is the linearization. Let~$\a'$ and~$\ee'$ be the gauged coefficient and the residual of the pair~$(\rho',\h')$ produced by the update, with~$\ee'$ small outside a ball about the region, the \emph{core}, and not controlled inside. In a much larger concentric ball~$B$, the \emph{repair ball}, with a cutoff~$\theta$ equal to one near the core and to zero far from it, let~$u$ solve
\begin{equation}
\label{e.ideas.repair}
\nabla\cdot\bigl((\a')^t\nabla u+u\,\theta\,\ee'\bigr)=0\quad\mbox{in }B\,,
\qquad
u=1\quad\mbox{on }\partial B\,.
\end{equation}
It is positive. For a skew-symmetric potential~$\mathbf P$ of its current, $(u\rho',u\h'+\mathbf P)$ has the residual
\begin{equation*}
u\,\ee'+(\a')^t\nabla u-\nabla\cdot\mathbf P=u\,(1-\theta)\,\ee'\,.
\end{equation*}
It vanishes where~$\theta=1$, whatever~$\ee'$ is there, and elsewhere it is at most~$u$ times the old residual. At a distance from the core exceeding its radius by a small power of the scale, $u-1$ is at most a multiple of the capacitary potential of the core, plus a small term for the drift (Lemma~\ref{l.unit}, for several cores). Both are negative powers of the scale, the first because~$d\geq3$: the dimension enters here again. Far from the core the new pair is cut off to the old one, which leaves a small residual.

Outside a smaller ball about the core, the density is as close to one after the repair as before. Inside this ball the density~$u\rho'$ can be very large or very small, and the gauged coefficient is not controlled. The region, with the neighborhood on which the residual vanishes, has become a \emph{hole}, and the set where the coefficient is not controlled is the \emph{removed set}, well inside the holes (Figure~\ref{fig.ind.holes}). The later steps keep the residual equal to zero on each hole, by an exact correction of the update there; a hole on which this is not possible lies in an atypical region. Their estimates use the coefficient only outside the removed set, with constants which do not depend on what the holes contain (Section~\ref{s.perforated}); those which cross the holes, as this correction and Harnack's inequality (Theorem~\ref{t.harnack}) do, need a lower bound for the density there.

\subsection{Pending regions and the growth of the scales}
\label{ss.ideas.pending}

A region in which step~$j$ fails has a diameter of about~$r_j$, and it cannot be repaired at once: the hole must exceed the core by a power of the scale, so that the density is close to one outside it, and be smaller than the current scale by a power, so that the later steps see small obstacles; and the repair ball must be larger still. Since~$r_{j+k}\approx r_j^{(1+\nf\tau2)^k}$, this takes several stages. A region is due at \emph{age} nine, nine stages after it was found: with the regions of ages five to eight and the recent holes near it, it forms the cores of one repair (Figure~\ref{fig.ind}(a)), which is made unless one of its tests fails or a younger region \emph{vetoes} it. From the stage after it was found until then, the region is \emph{pending}: the excess is computed with~$\sigma_n\Id$ in place of the coefficient on it, and the norm of the residual omits it. A pending region of age less than five next to the cores is neither small enough to be a core nor a place where the residual is small; it vetoes the repair, and the older region stays pending with it.

The regions are made of \emph{failures}: the holes in which the density or its inverse exceeds a small power of the scale, and the cubes in which the step failed. The step into stage~$j$ fails in a cube if one of its tests, or the bound on the increment of the drift, fails there, which has a stretched exponentially small probability, or if the cube contains more than a small multiple of~$m_j$ failures of one of the nine stages before, far apart. The density has moments of a fixed order only (Subsection~\ref{ss.ideas.moments}), so a hole is a failure with a probability no better than a negative power of the scale~$r_j$, and single failures must be accepted. But distant failures are independent, and a crowd of them has a probability of order~$r_j^{-cm_j}=3^{-cm_j^2}$, with~$c(d,\alpha)>0$; this is the source of the tail of~$\Xbd$ in~\eqref{e.minimal.scales}.

In a cube of side length~$r_n$, the pending regions found at an earlier stage~$j$ fill a volume fraction of about~$(r_j/r_n)^d$, up to a power of~$m_n$, and they change the energy of the cube by a power of this fraction. This must be below the tolerance~$\eps_n$, a negative power of~$r_n$. So~$r_n/r_j$ must be a positive power of~$r_n$, even for~$j=n-1$, and this is why~$L_n\approx r_n^{\nf\tau2}$. In return, only~$O(\log\log R)$ stages are needed to reach a scale~$R$, so a constant lost at every stage amounts to at most a power of~$\log R$.

Inductions on scales which grow in this way, in which a few bad regions are accepted and a larger number is excluded by independence, are known from the multiscale analysis of Anderson localization~\cite{FS83,vDK89}. For diffusions in a random environment, Sznitman and Zeitouni~\cite{SZ06} examine the medium a fixed number of scales below the current one, replace the bad boxes there by good ones, and compare the two media; see also~\cite{BZ88,BB}, where one bad region is accepted. Here a pending region is replaced only until it is repaired, by the solution of~\eqref{e.ideas.repair}.

\subsection{Moments of the density}
\label{ss.ideas.moments}

The density has heavy tails, even for a gradient drift made of independent bumps.

\begin{remark}[Heavy tails of the density]
\label{r.moments}
Let~$\a=\Id$ and~$\b=\b_m=-\nabla\Phi$ for every~$m$, with the potential~$\Phi=\sum_{z\in\Zd}\xi_z\varphi(\cdot-z)$, where the bump~$\varphi$ is radial, supported in~$B_{\nf14}$ and equal to one on~$B_{\nf18}$, and the~$\xi_z$ are independent and symmetric with~$\P[|\xi_z|\geq t]=e^{-t/\eta}$. Then~\ref{a.stationary}--\ref{a.symmetry} hold with~$\lambda=\Lambda=1$ and~$C(d)\eta$ in place of~$\eta$. In a ball~$B$ of radius at least one centered at the origin, the solution of the adjoint equation with unit trace on the boundary is
\begin{equation*}
\rho_B=e^\Phi v\,,
\qquad\mbox{where}\quad
\nabla\cdot\bigl(e^\Phi\nabla v\bigr)=0\quad\mbox{in }B\,.
\end{equation*}
So~$v$ lies between the extreme values of~$e^{-\Phi}$ on~$\partial B$, which do not depend on~$\xi_0$. On~$B_{\nf18}$, $\rho_B=e^{\xi_0}v$, so~$\E[\rho_B^\Upsilon]$ and~$\E[\rho_B^{-\Upsilon}]$ are infinite for every order~$\Upsilon\geq1/\eta$. The global density, $e^\Phi$ up to normalization, solves the adjoint equation on all of~$\Rd$ and has the same tails.
\end{remark}

We therefore control the density only through its moments of one fixed large order~$\Upsilon$ (Proposition~\ref{p.moments}), and the threshold~$\eta_0$ is chosen after~$\Upsilon$, so that~$\Upsilon\eta$ is small, as the example requires.

\subsection{The endgame}
\label{ss.ideas.endgame}

For Theorem~\ref{t.main} in the cube~$\cu_m$, we stop the induction at the last stage~$n$ with~$r_n\leq3^{(1-\tau/4)m}$ and multiply the equation by~$\rho_n$. By~\eqref{e.gauge}, this gives an equation with the coefficient~$\a_n$, the source~$\rho_nf$ and, as remaining drift, the residual~$\ee_n$ plus~$\rho_n$ times the drift beyond the scale~$r_n$. Its Dirichlet problem is compared with that for~$-\sigma_n\Delta w=\bar\rho f$ deterministically, by running the variational theory once, at the scale~$r_n$ (Theorem~\ref{t.dirichlet}; its hypotheses are in Theorem~\ref{t.structure}).

The stage balances two errors: $r_n$ must be well below~$3^m$, since the homogenization error is a power of~$r_n/3^m$, and cannot be much smaller, since the residual, of size~$\beta_n$ in the unit~$r_n$, has the size~$(3^m/r_n)\beta_n$ in the unit~$3^m$. The margin~$L_n^{-\nf54}$ in~\eqref{e.tolerances} lets~$3^m$ exceed~$r_n$ by a small power.

\section{The operator at large scales and the induction}
\label{s.induction}

This section states our second main result, Theorem~\ref{t.structure}, and the induction on scales which proves it. Theorem~\ref{t.structure} describes the equation~\eqref{e.equation} at each large scale after it has been multiplied by a density, and Theorem~\ref{t.main} follows from it by a deterministic comparison (Section~\ref{s.deductions}). The induction hypothesis~$\cS(n)$ is Definition~\ref{d.induction}, and Theorem~\ref{t.induction} asserts it for every stage~$n$.

\subsection{Normalization and parameters}
\label{ss.ind.parameters}

Dividing the equation~\eqref{e.equation} by~$\lambda$ replaces~$(\a,\b_m,f)$ by~$\lambda^{-1}(\a,\b_m,f)$ and~$(\lambda,\Lambda)$ by~$(1,\Lambda/\lambda)$, and it changes neither~$\eta$ nor the assumptions. In this section, in Section~\ref{s.propositions} and in Part~II we therefore assume that~$\lambda=1$; Section~\ref{s.deductions} returns to a general~$\lambda$. We denote by~$\s$ and~$\k$ the symmetric and skew-symmetric parts of~$\a$. The symmetric part of~$\a^{-1}$ is~$(\s+\k^t\s^{-1}\k)^{-1}$, so~\ref{a.elliptic} says that, almost surely and almost everywhere in~$\Rd$,
\begin{equation}
\label{e.ellipticity.sk}
\s\geq\Id
\qand
\s+\k^t\s^{-1}\k\leq\Lambda\Id\,,
\qquad\mbox{where}\quad
\Lambda\leq1+\eta\,.
\end{equation}
For a matrix, $|\cdot|$ is the operator norm, and inequalities between functions hold almost everywhere. We write~$\omega_m\coloneqq(\a,\b_0,\ldots,\b_m)$ for the environment up to the scale~$3^m$. For~$x\in\Rd$ and~$R>0$, $x+R\cu_0$ is the open cube of side length~$R$ centered at~$x$; it is \emph{integer-centered} if~$x\in\Zd$.

The parameters are chosen in the following order; Definition~\ref{d.parameters}, in Appendix~\ref{app.parameters}, gives the complete choices.

\paragraph{The constants.} First come the constants which depend only on~$d$. Besides the contraction exponent~$\gamma_A(d)\in(0,\nf1{32}]$ of Theorem~\ref{t.contraction}, three of them appear throughout: the bound~$\ceff(d)\in(0,\nf1{16}]$ on the distance from the gauged coefficient to the identity off the holes; the contrast bound~$c_0(d)\in(0,10^{-10}]$, with~$c_0\leq\ceff^2/64$; and the base~$C_d$ of the \emph{depth factor}~$\Lambda_n\coloneqq C_d^{\,n+1}$, which dominates the losses that are polynomial or exponential in the number of stages.

\paragraph{The exponents.} We define
\begin{equation}
\label{e.ind.exponents}
\tau\coloneqq\min\Bigl\{\frac1{16},\frac{\alpha-1}{16},\frac{\gamma_A}4\Bigr\},
\qquad
\nsub\coloneqq10d,
\qquad
\delta_1\coloneqq\frac{\tau}{200\,\nsub},
\qquad
\delta\coloneqq\frac{\tau\delta_1}{16}\,.
\end{equation}
The exponent~$\tau$ governs the growth of the scales and the decay of the tolerances (Subsection~\ref{ss.ideas.tolerances}), and~$\nsub$ is the number of substeps of the update (Subsection~\ref{ss.ideas.gain}). The density of stage~$n$ is \emph{atypical} where~$\rho_n$ or~$\rho_n^{-1}$ exceeds~$r_n^{\delta_1}$, and~$\delta$ is the exponent of the bound for the density in Theorem~\ref{t.structure}. We also fix a small rate~$c_\sharp(d,\alpha)>0$ and then the order~$\Upsilon(d,\alpha)\in\N$ of the moments of the density which the induction propagates (Subsection~\ref{ss.ideas.moments}).

\paragraph{The scales.} Given a base exponent~$m_{-2}(d,\alpha)\in\N$, for~$n\geq-2$ and~$j\geq0$ let
\begin{equation}
\label{e.ind.scales}
m_{n+1}\coloneqq\bigl\lceil(1+\tfrac\tau2)m_n\bigr\rceil,
\quad
r_n\coloneqq3^{m_n},
\quad
L_n\coloneqq\frac{r_{n+1}}{r_n},
\quad
\eps_n\coloneqq10^{-4}r_n^{-\tau},
\quad
N_j\coloneqq\lceil c_\sharp m_{j+1}\rceil,
\end{equation}
and, for~$n\geq0$,
\begin{equation*}
\bigl(\eps_{n,n}\,,\ \eps_{n,n-1}\,,\ \eps_{n,n-2}\bigr)\coloneqq\bigl(\eps_n\,,\ 7\eps_{n-1}\,,\ 14\eps_{n-2}\bigr)\,.
\end{equation*}
Stage~$n$ of the induction works at the scale~$r_n$. The induction starts at~$n=0$, and the indices~$-2$ and~$-1$ only provide the two scales below~$r_0$. The ratio~$L_n$ of consecutive scales is a small power of the scale (Lemma~\ref{l.entrance}(a)), for the reason given in Subsection~\ref{ss.ideas.pending}. The numbers~$\eps_{n,j}$ are the tolerances for the excess in~(\textbf{H4})(a) below, and~$\eps_n$ is that of~\eqref{e.tolerances}. The integers~$N_j$ cap the number of failures which a step accepts; each~$N_j$ used at stage~$n$ is at most~$C(d)m_n$.

The base exponent is so large that~$L_n\geq60$, that~$\Lambda_n\leq r_n^{\delta_1/10}$, and that finitely many inequalities of this kind hold at every stage; we say that such an inequality holds \emph{for the base scale large}.

\paragraph{The threshold.} The threshold~$\eta_0(d,\alpha)\in(0,c_0]$ of~\eqref{e.parameters} is chosen last. Since~$\eta\leq\eta_0\leq c_0$, the contrast satisfies~$\Lambda\leq1+c_0$ by~\eqref{e.ellipticity.sk}. The proof uses the bound on the contrast only in this form, and~$c_0$ does not depend on~$\alpha$.

\subsection{Coarse-grained matrices}
\label{ss.ind.cg}

We measure how far a coefficient field is from a constant on a given domain by its coarse-grained matrix~\cite{AKM,ABK}. Let~$U\subseteq\Rd$ be a bounded Lipschitz domain and~$\mathbf c$ a bounded, uniformly elliptic coefficient field on~$U$, with symmetric part~$\s_{\mathbf c}$ and skew-symmetric part~$\k_{\mathbf c}$. Let~$\bfA_{\mathbf c}$ be the field of symmetric~$2d\times2d$ matrices such that, for~$X=(X_1,X_2)\in\R^{2d}$,
\begin{equation*}
X\cdot\bfA_{\mathbf c}X=X_1\cdot\s_{\mathbf c}X_1+(X_2-\k_{\mathbf c}X_1)\cdot\s_{\mathbf c}^{-1}(X_2-\k_{\mathbf c}X_1)\,.
\end{equation*}
Completing the square gives~$X\cdot\bfA_{\mathbf c}X\geq2X_1\cdot X_2$, with equality exactly when~$X_2=\mathbf cX_1$: if~$X_1$ is a gradient and~$X_2$ a flux, the difference measures by how much the pair violates the constitutive relation of~$\mathbf c$. The \emph{coarse-grained matrix}~$\bfA(U;\mathbf c)$ is the symmetric~$2d\times2d$ matrix such that, for every~$P\in\R^{2d}$,
\begin{equation}
\label{e.ind.cg}
\tfrac12P\cdot\bfA(U;\mathbf c)P
=\min\Bigl\{\fint_U\tfrac12X\cdot\bfA_{\mathbf c}X\,:\,X\in P+\nabla H^1_0(U)\times L^2_{\mathrm{sol},0}(U)\Bigr\}\,,
\end{equation}
where~$L^2_{\mathrm{sol},0}(U)$ is the space of fields in~$L^2(U;\Rd)$ orthogonal to~$\nabla H^1(U)$ (Definition~\ref{d.cg}). For~$P=(p,q)$, the competitors are the pairs of a gradient with the boundary values of~$p\cdot x$ and of a divergence-free field with the normal component of~$q$ on~$\partial U$. Each of them satisfies~$\fint_UX_1\cdot X_2=p\cdot q$, so~$P\cdot\bfA(U;\mathbf c)P-2p\cdot q$ is the least mean violation of the constitutive relation among them (Lemma~\ref{l.cg}(a)).

The constant field~$\sigma\Id$, $\sigma>0$, has the coarse-grained matrix~$\mathbf B_\sigma\coloneqq\operatorname{diag}(\sigma\Id,\sigma^{-1}\Id)$ on every domain, and the \emph{excess} of~$\mathbf c$ on~$U$ relative to~$\sigma$ is
\begin{equation}
\label{e.ind.excess}
\mathcal E(U;\mathbf c,\sigma)\coloneqq\bigl[\lambda_{\max}\bigl(\mathbf B_\sigma^{-\nf12}\bfA(U;\mathbf c)\mathbf B_\sigma^{-\nf12}\bigr)-1\bigr]_+\,.
\end{equation}
We define~$\mathcal E(\bfA;\sigma)$ in the same way for a symmetric positive definite matrix~$\bfA$. The excess bounds the coarse-grained matrix from both sides (Lemma~\ref{l.cg}(c)):
\begin{equation*}
\bigl(1+\mathcal E(U;\mathbf c,\sigma)\bigr)^{-1}\mathbf B_\sigma\leq\bfA(U;\mathbf c)\leq\bigl(1+\mathcal E(U;\mathbf c,\sigma)\bigr)\mathbf B_\sigma\,.
\end{equation*}

\paragraph{The reference scalar.} A symmetric~$2d\times2d$ matrix~$\bfA$ is \emph{invariant} if it is invariant under conjugation by~$\operatorname{diag}(O,O)$ for every signed permutation matrix~$O$, as in~\ref{a.symmetry}. Its diagonal blocks are multiples of the identity, say~$\xi_1\Id$ and~$\xi_2\Id$, and if~$\bfA$ is positive definite, its \emph{reference scalar} is
\begin{equation*}
\sigma_*(\bfA)\coloneqq\sqrt{\xi_1/\xi_2}\,,
\end{equation*}
which minimizes~$\sigma\mapsto\lambda_{\max}(\mathbf B_\sigma^{-\nf12}\bfA\mathbf B_\sigma^{-\nf12})$. By~\ref{a.stationary} and~\ref{a.symmetry}, the means~$\E[\bfA(\cu_m;\a)]$ are invariant, and so are the mean matrices of the cube coefficients of Subsection~\ref{ss.ind.state}. The scalars~$\sigma_n$ of the induction are reference scalars of such means: $\sigma_0$ at the side length~$r_0$, for~$\a$, and~$\sigma_{n+1}$ at the side length~$r_{n+1}$, for the cube coefficient of stage~$n$ (Proposition~\ref{p.contraction.step}).

\subsection{Holes}
\label{ss.ind.holes}

The regions which the construction repairs become holes (Subsection~\ref{ss.ideas.holes}). Each of them is recorded by a \emph{label}
\begin{equation*}
\beta=(x_\beta,\tilde r_\beta,k_\beta)\,,
\qquad
\hat r_\beta\coloneqq C_{\rm rad}\tilde r_\beta\,,
\end{equation*}
which consists of a center, a \emph{nominal radius} and a \emph{generation}, the stage at which the region was repaired. Here~$C_{\rm rad}(d)$ is a fixed constant, as is~$R_{\rm sep}(d)\geq24C_{\rm rad}$ below (Section~\ref{s.holes}). A \emph{hierarchy at stage~$n$} is a locally finite family~$\cH$ of labels with generations in~$\{9,\ldots,n\}$; it is empty if~$n\leq8$. We write
\begin{equation*}
B_\theta[\cH]\coloneqq\bigcup_{\beta\in\cH}B_{\theta\tilde r_\beta}(x_\beta)\,,
\qquad\theta>0\,.
\end{equation*}
The hierarchy is \emph{admissible} if, for every generation~$k$:
\begin{enumerate}[label=(\roman*)]
\item distinct labels~$\beta,\beta'$ of generation~$k$ satisfy~$|x_\beta-x_{\beta'}|\geq R_{\rm sep}(\tilde r_\beta+\tilde r_{\beta'})$;
\item every label~$\beta$ of generation~$k$ satisfies~$r_{k-1}^{2.1\tau}r_{k-9}\leq\tilde r_\beta$ and~$\hat r_\beta\leq r_{k-1}^{-2.25\tau}r_k$;
\item every cube of side length~$r_k$ contains at most~$10^d(20+N_{k+3})$ centers of labels of generation~$k$.
\end{enumerate}

By~(i) and~(ii), the labels of one generation are far apart compared with their radii, and a label of generation~$k$ is larger than~$r_{k-9}$ and smaller than~$r_k$, in both cases by a power of the scale.

\paragraph{Holes and the removed set.} Section~\ref{s.holes} builds from the admissible hierarchy~$\cH_n$ of stage~$n$ (Subsection~\ref{ss.ind.structure}) a family~$\mathcal D_n$ of disjoint open sets, the \emph{holes} of stage~$n$, and an open set~$\cU_n$, the \emph{removed set}. Part~I uses three of their properties; Figure~\ref{fig.ind.holes} shows the sets about one label.
\begin{enumerate}[label=(\alph*)]
\item The holes are separated and nearly round (Definition~\ref{d.bigobstacle} and Lemma~\ref{l.holes}). Each hole~$D$ has a \emph{root ball}~$B_{r_D}(x_D)$, where~$x_D=x_\beta$ and~$r_D=3\hat r_\beta$ for a label~$\beta$, and
\begin{equation*}
B_{r_D}(x_D)\subseteq D\subseteq B_{1.01r_D}(x_D)\,.
\end{equation*}
\item The removed set increases with~$n$, and it lies well inside the holes (Proposition~\ref{p.enlargement} and Lemma~\ref{l.holes}):
\begin{equation*}
\cU_n\subseteq B_{1.51}[\cH_n]\subseteq\bigcup\mathcal D_n\,.
\end{equation*}
\item Functions can be made constant on each hole, and currents can be moved off the holes, with constants that do not depend on the coefficient inside the holes, up to the depth factor~$\Lambda_n$ (Section~\ref{s.perforated}).
\end{enumerate}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
\draw[densely dashed] (0,0) circle (2.45);
\draw[fill=gray!6] (0,0) circle (1.5);
\draw[thick,fill=gray!22] plot[smooth cycle] coordinates {(1.07,0) (0.75,0.76) (0,1.05) (-0.77,0.74) (-1.06,0) (-0.74,-0.77) (0,-1.07) (0.76,-0.74)};
\draw[dashed] (0,0) circle (0.93);
\draw[densely dotted,thick] (0,0) circle (0.44);
\fill[gray!85] plot[smooth cycle] coordinates {(0.27,0.02) (0.12,0.22) (-0.1,0.24) (-0.26,0.05) (-0.15,-0.21) (0.1,-0.23)};
\draw[very thick] (1.95,-2.85) -- (1.95,2.85);
\node[right] at (1.95,2.6) {$\partial Q$};
\node at (1.35,-2.6) {$Q$};
\draw (-1.73,1.73) -- (-3.3,2.3) node[left] {$B_{R_{\rm sep}\tilde r_\beta}(x_\beta)$};
\draw (-1.3,0.75) -- (-3.3,1.4) node[left] {$B_{4\hat r_\beta}(x_\beta)$};
\draw (-0.98,0.42) -- (-3.3,0.5) node[left] {the hole~$D$};
\draw (-0.91,-0.2) -- (-3.3,-0.4) node[left] {its root ball~$B_{r_D}(x_\beta)$};
\draw (-0.36,-0.25) -- (-3.3,-1.3) node[left] {$B_{1.51\tilde r_\beta}(x_\beta)$};
\draw (-0.05,-0.12) -- (-3.3,-2.2) node[left] {the removed set~$\cU_n$};
\end{tikzpicture}
\caption{The sets about a label~$\beta$ which is the root of a hole~$D$; not to scale. The largest ball meets a face of the cube~$Q$, so the face modification~\eqref{e.ind.face} replaces the coefficient by~$\sigma\Id$ on~$B_{4\hat r_\beta}(x_\beta)$.}
\label{fig.ind.holes}
\end{figure}

\paragraph{Face modification.} The gauged coefficient is not controlled inside the holes. By~(c), a competitor in the minimization~\eqref{e.ind.cg} on a cube can be made to vanish on a hole inside the cube; but the competitors have prescribed boundary values on the faces, and a hole near a face can spoil the coarse-grained matrix of the cube. We therefore replace the coefficient near the holes which come close to a face. For a hierarchy~$\cH$, a cube~$Q$, a scalar~$\sigma>0$ and a coefficient field~$\mathbf c$ on~$Q$, let
\begin{equation}
\label{e.ind.face}
\mathbf c^{\partial Q}_\sigma\coloneqq
\begin{cases}
\sigma\Id & \mbox{on~$Q\cap B_{4\hat r_\beta}(x_\beta)$, for each~$\beta\in\cH$ such that~$B_{R_{\rm sep}\tilde r_\beta}(x_\beta)\cap\partial Q\neq\varnothing$}\,, \\
\mathbf c & \mbox{elsewhere in~$Q$}\,.
\end{cases}
\end{equation}
The ball~$B_{4\hat r_\beta}(x_\beta)$ contains the hole whose root is~$\beta$, and the faces are detected with the larger ball~$B_{R_{\rm sep}\tilde r_\beta}(x_\beta)$.

\subsection{The operator at large scales}
\label{ss.ind.structure}

Theorem~\ref{t.structure} describes the equation~\eqref{e.equation} in~$\cu_m$ after multiplication by the density of a stage chosen for~$m$. The induction of the next two subsections produces, at each stage~$n\in\N_0$, a positive density~$\rho_n$, a skew-symmetric matrix field~$\h_n$, a scalar~$\sigma_n$ and a hierarchy~$\cH_n$. They are~$\Zd$-covariant: a translation of the environment by~$z\in\Zd$ translates the fields and the hierarchy by~$z$. Let
\begin{equation*}
\a_n\coloneqq\rho_n\a-\h_n
\qand
\mathbf d_n\coloneqq\a^t\nabla\rho_n+\rho_n\b-\nabla\cdot\h_n\,.
\end{equation*}
By the gauge identity~\eqref{e.gauge}, written for the drift~$\b$, every~$u\in H^1_{\rm loc}(\Rd)$ satisfies
\begin{equation}
\label{e.ind.gauge}
\rho_n\bigl(-\nabla\cdot\a\nabla u+\b\cdot\nabla u\bigr)=-\nabla\cdot\a_n\nabla u+\mathbf d_n\cdot\nabla u
\end{equation}
in the sense of distributions, with the left side tested against~$\rho_n\varphi$ for~$\varphi\in C^\infty_c(\Rd)$ (Lemma~\ref{l.gauge}(i)). A solution of~\eqref{e.equation} therefore solves the \emph{gauged equation}
\begin{equation*}
-\nabla\cdot\a_n\nabla u+\mathbf d_n\cdot\nabla u=\rho_nf\,.
\end{equation*}
The symmetric part of the \emph{gauged coefficient}~$\a_n$ is~$\s_{\a_n}=\rho_n\s\geq\rho_n\Id$. The \emph{remaining drift}~$\mathbf d_n$ is the residual~$\ee_n$ of Subsection~\ref{ss.ideas.quantities}, which is computed with the truncation~$\b_{m_n}$, plus~$\rho_n(\b-\b_{m_n})$. Its divergence is the defect of~$\rho_n$ in the equation of an invariant density, $\nabla\cdot(\a^t\nabla\rho_n+\rho_n\b)=\nabla\cdot\mathbf d_n$.

To a scale~$3^m$ we assign the last stage whose scale lies well below it, as in Subsection~\ref{ss.ideas.endgame},
\begin{equation}
\label{e.ind.stage}
n(m)\coloneqq\max\bigl\{n\in\N_0\,:\,m_n\leq(1-\tfrac\tau4)m\bigr\}\,,
\qquad\mbox{so that}\quad
3^{(1-\tau)m}\leq r_{n(m)}\leq3^{(1-\nf\tau4)m}
\end{equation}
for all sufficiently large~$m$ (Lemma~\ref{l.end.stage}); if the set is empty, $n(m)$ is zero. Some bounds of Theorem~\ref{t.structure} leave out the union~$B_*$ of a few \emph{exceptional balls}, each of radius~$4\sqrt d\,3^{(1-\tau/8)m}$, and the theorem measures the distance of the density from its mean in the volume-normalized dual norm
\begin{equation}
\label{e.ind.negative}
\|v\|_{\W^{-1,\infty}(U)}\coloneqq\sup\Bigl\{\Bigl|\fint_U v\varphi\Bigr|\, :\,\varphi\in W^{1,1}_0(U),\ \|\nabla\varphi\|_{\L^1(U)}\leq1\Bigr\}\,.
\end{equation}

\begin{theoremA}[The operator at large scales]
\label{t.structure}
Under~\ref{a.stationary}--\ref{a.symmetry} with~$\lambda=1$, there exist~$\bar\rho\in[\nf12,2]$, $\ahom\in[\nf14,4]$, $C(d,\alpha)<\infty$ and scales~$1\leq\Xbd\leq\X$ satisfying~\eqref{e.minimal.scales}. At stage~$n$ there exist~$\sigma_n\in[\nf12,2]$, random fields~$\rho_n>0$ and~$\h_n^t=-\h_n$ in~$W^{1,2d}_{\rm loc}(\Rd)$, and an admissible hierarchy~$\cH_n$, both fields and hierarchy being~$\Zd$-covariant.
\begin{enumerate}[label=(\roman*)]
\item For every~$n\geq0$,
\begin{equation*}
\E\Bigl[\sup_{\cu_0}\rho_n^\Upsilon+\sup_{\cu_0}\rho_n^{-\Upsilon}\Bigr]\leq4\cdot2^\Upsilon
\qand
\Bigl|\E\Bigl[\int_{\cu_0}\rho_n\Bigr]-\bar\rho\Bigr|+\Bigl|\frac{\sigma_n}{\bar\rho\,\ahom}-1\Bigr|\leq r_n^{-\nf\tau2}\,.
\end{equation*}
\item If~$3^m\geq\Xbd$, there are at most~$Cm^2$ exceptional balls with union~$B_*$ such that, for~$n=n(m)$,
\begin{align*}
|\a_n-\Id|&\leq\ceff &&\text{on }2\cu_m\setminus B_{1.60}[\cH_n],\\
\rho_n+\rho_n^{-1}&\leq3^{\delta m} &&\text{on }2\cu_m\setminus B_*,\\
\mathcal E(Q;(\a_n)^{\partial Q}_{\sigma_n},\sigma_n)&\leq3^{-\tau m/2}
&&\text{for }Q=y+\cu_{m_n}\subseteq2\cu_m\setminus B_*,\ y\in\Zd,\\
3^m\bigl\|\indc_{\cu_m\setminus B_*}\s_{\a_n}^{-\nf12}\mathbf d_n\bigr\|_{\L^{2d}(\cu_m)}&\leq C3^{-\tau m/5}\,.
\end{align*}
\item If~$3^m\geq\X$, then~\textup{(ii)} holds with~$B_*=\varnothing$, and
\begin{equation*}
3^{-m}\|\rho_{n(m)}-\bar\rho\|_{\W^{-1,\infty}(\cu_m)}\leq C3^{-\tau^2m/4}
\qand
\|\rho_{n(m)}\|_{\L^2(\cu_m)}\leq3\,.
\end{equation*}
\item Almost surely,~$\rho_n\to\bar\rho\,\rho$ locally uniformly, with~$\rho>0$, $\Zd$-covariant, in~$W^{1,2d}_{\rm loc}(\Rd)$, and
\begin{equation*}
\nabla\cdot(\a^t\nabla\rho+\rho\b)=0\,,\qquad
\E\Bigl[\int_{\cu_0}\rho\Bigr]=1\,,\qquad
\E\Bigl[\sup_{\cu_0}\rho^\Upsilon+\sup_{\cu_0}\rho^{-\Upsilon}\Bigr]\leq4\cdot4^\Upsilon\,.
\end{equation*}
\end{enumerate}
\end{theoremA}

The bounds of~(ii) and~(iii) are the hypotheses under which Theorem~\ref{t.dirichlet} compares the gauged equation in~$\cu_m$ with the equation for~$-\sigma_n\Delta$ with the source~$\bar\rho f$. By~(i), the ratio~$\sigma_n/\bar\rho$ converges to~$\ahom$, and Section~\ref{s.deductions} deduces Theorem~\ref{t.main} from these two facts. The exceptional balls cover the places near~$\cu_m$ where the density of one of the last stages, or its inverse, is large. Above~$\Xbd$ a few of them are allowed: without a source the comparison is not sensitive to them, as they have small capacity (Subsection~\ref{ss.prop.endgame}). A source enters the gauged equation as~$\rho_nf$, which is not controlled where the density is very large; so above~$\X$ there is none. The probability of a large density is bounded only by a negative power of the scale, since the density has moments of a fixed order (Subsection~\ref{ss.ideas.moments}); hence the polynomial tail of~$\X$ in~\eqref{e.minimal.scales}. Theorem~\ref{t.structure} is proved in Section~\ref{s.endgame}.

\subsection{The state and the good events}
\label{ss.ind.state}

The induction carries a state and, for each~$z\in\Zd$, a good event. The \emph{state} at stage~$n$ is
\begin{equation*}
(\rho_n,\h_n,\sigma_n,\cB_n)\,,
\qquad
\cB_n=(\cH_n,\cP_n)\,.
\end{equation*}
It consists of the density, the skew-symmetric matrix field, the reference scalar and the hierarchy of Subsection~\ref{ss.ind.structure}, and of the \emph{pending family}~$\cP_n$, defined below (Definition~\ref{d.records}(iii)). Suprema of~$\rho_n$ are taken over its continuous representative. The gauged coefficient of the state is~$\a_n$, and its residual is
\begin{equation*}
\ee_n\coloneqq\a^t\nabla\rho_n+\rho_n\b_{m_n}-\nabla\cdot\h_n\,.
\end{equation*}
The construction starts from the state
\begin{equation*}
(\rho_0,\h_0,\sigma_0,\cB_0)\coloneqq\bigl(1\,,\ 0\,,\ \sigma_*\bigl(\E[\bfA(\cu_{m_0};\a)]\bigr)\,,\ (\varnothing,\varnothing)\bigr)\,,
\end{equation*}
so that~$\a_0=\a$ and~$\ee_0=\b_{m_0}$. For~$n\geq0$, step~$n$ produces the state at stage~$n+1$ from the states and the good events through stage~$n$ and from the environment~$\omega_{m_{n+1}}$ (Subsection~\ref{ss.prop.step}).

\paragraph{Local rules.} A \emph{local rule at level~$m$ with reach~$R$} (Definition~\ref{d.local}) is a tuple of random fields, random families of balls, families~$(E(y))_{y\in\Zd}$ of events and deterministic numbers which commutes with the integer translations and the signed permutations of the environment, and such that its restriction to an open set~$U$ is determined by~$\omega_m$ within~$\ell^\infty$ distance~$R$ of~$U$, and each event~$E(y)$ by~$\omega_m$ on~$y+2R\cu_0$.

\paragraph{Good events.} The event~$\cG_n(z)$, $z\in\Zd$, says that the step into stage~$n$ went well in a neighborhood of~$z$ whose size is a fixed multiple of~$r_n$; Definition~\ref{d.state} gives the exact windows and thresholds. For~$n\geq1$,
\begin{equation*}
\cG_n(z)\coloneqq\cT_{n-1}(z)\cap\mathcal I_{n-1}(z)\cap\mathcal C_n(z)\,.
\end{equation*}
The first two events concern step~$n-1$ near~$z$. The \emph{stage test}~$\cT_{n-1}(z)$ is the event~\eqref{e.prop.stagetest}, which consists of the tests of the contraction and of the update. The \emph{increment event}~$\mathcal I_{n-1}(z)$ asks that the increment~$\b_{m_n}-\b_{m_{n-1}}$ of the drift have at most its typical size, up to a small power of the scale, on the cubes of side length~$r_{n-1}$.

The \emph{cap}~$\mathcal C_n(z)$ limits the number of failures near~$z$. A stage~$j$ \emph{fails} at a point~$w\in\Zd$ if the step into it went wrong near~$w$ or its density is atypical near~$w$, that is, on the \emph{failure event}
\begin{equation*}
F_j(w)\coloneqq\cG_j(w)^c\cup\Bigl\{\sup_{w+2r_j\cu_0}\bigl(\rho_j\vee\rho_j^{-1}\bigr)>r_j^{\delta_1}\Bigr\}\,.
\end{equation*}
The cap asks that, for each stage~$j\geq0$ with~$n-9\leq j\leq n-1$, there are no~$N_{j+8}$ points of~$\Zd$ near~$z$, far apart compared with~$r_j$, at all of which stage~$j$ fails. Single failures are thus accepted, for the reason given in Subsection~\ref{ss.ideas.pending}; they become the records below. At stage zero there is no earlier step, and~$\cG_0(z)$ asks for the bounds of~(\textbf{H4})(a) below, and of~(\textbf{H4})(b) with an extra factor~$10^{-4}$, for~$\a$ and~$\b_{m_0}$ on~$z+4r_0\cu_0$.

\paragraph{Records.} A \emph{failure site} of date~$j$ is a point of~$\Zd$ at which~$\cG_j$ fails, or the center of a hole of stage~$j$ which does not meet the pending material of that stage and on which~$\rho_j$ or~$\rho_j^{-1}$ exceeds~$r_j^{\delta_1}$. Consider the balls about these failure sites whose radius is a fixed multiple of~$r_j$. The connected components of their union are the \emph{raw clusters} of date~$j$. A raw cluster whose diameter is at most~$A_j$, a fixed multiple of~$N_{j+8}r_j$, is a \emph{record}; we denote a record by~$q$ and its \emph{date} by~$h_q$ (Definition~\ref{d.records}). A larger cluster is not recorded; by the cap, there is none near the good sites of the next nine stages (Proposition~\ref{p.records}(ii)).

At a stage~$n\geq h_q$, the record~$q$ has the \emph{age}~$n-h_q$ and the \emph{base}~$B_q(n)$. This is the ball concentric with the smallest ball which contains the cluster, with a radius larger by a factor which is~$2.1$ at age zero and increases by~$0.01$ with each stage. The record is \emph{active} until it is repaired, and at most up to age eight; Figure~\ref{fig.ind}(a) shows its life, which Subsection~\ref{ss.ideas.pending} explains.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
\begin{scope}
\node at (-1.1,0.1) {(a)};
\draw[->] (0,0) -- (6.9,0) node[right] {age};
\foreach \age in {0,...,9} {\draw (0.7*\age,-0.08) -- (0.7*\age,0.08); \node[below] at (0.7*\age,-0.06) {\age};}
\node[above] at (0,0.12) {found};
\draw (0.7,0.42) -- (2.8,0.42); \draw (0.7,0.34) -- (0.7,0.5); \draw (2.8,0.34) -- (2.8,0.5);
\node[above] at (1.75,0.45) {may veto};
\draw (3.5,0.42) -- (6.3,0.42); \draw (3.5,0.34) -- (3.5,0.5); \draw (6.3,0.34) -- (6.3,0.5);
\node[above] at (4.9,0.45) {may be repaired};
\node[below] at (6.3,-0.45) {due};
\end{scope}
\begin{scope}[shift={(0,-2.3)}]
\node at (-1.1,0.1) {(b)};
\draw[->] (0,0) -- (6.9,0) node[right] {scale};
\foreach \x/\lab in {0/{r_{n-2}},1.15/{r_{n-1}},2.3/{r_n},6.3/{r_{n+1}}} {\draw (\x,-0.1) -- (\x,0.1); \node[above] at (\x,0.1) {$\lab$};}
\foreach \x in {2.97,3.63,4.3,4.97,5.63} {\draw (\x,-0.06) -- (\x,0.06);}
\node[below] at (0,-0.08) {excess};
\node[below] at (1.15,-0.08) {cells};
\node[below] at (4.3,-0.08) {substeps};
\end{scope}
\end{tikzpicture}
\caption{(a) The life of a record, by age: the number of stages since its failures were found. (b) The scales of step~$n$: the update passes from~$r_n$ to~$r_{n+1}$ in~$\nsub$ substeps; its cells have the side length~$r_{n-1}$, and their homogenization error is controlled by the excess at the side length~$r_{n-2}$.}
\label{fig.ind}
\end{figure}

\paragraph{Pending material and the mask.} From age one on, while a record is active, its base is \emph{pending}, together with the holes that it touches. The \emph{region} of a ball~$B$ at stage~$n$ is
\begin{equation*}
I_n(B)\coloneqq B\cup\bigcup\bigl\{D\in\mathcal D_n\,:\,B_{1.85r_D}(x_D)\cap B\neq\varnothing\bigr\}\,,
\end{equation*}
so a region contains every hole which it meets. The pending family~$\cP_n$ has members of two kinds.
\begin{itemize}
\item A \emph{continuing record} is a record~$q$ of a date before~$n$ which is active at stage~$n$. Its region is~$I_n(B_q(n))$.
\item An \emph{omission} arises when a record vetoes a repair in the step into stage~$n$. Its region is that of a ball about the place of the vetoed repair.
\end{itemize}
The union~$\bigcup\cP_n$ of these regions is the \emph{pending material} of stage~$n$. The ball of an omission lies in the next base of the record which vetoed, and it is for this that the bases grow.

The update of step~$n$ must also avoid the failures of stage~$n$, which have just been found. The \emph{mask} of step~$n$ is
\begin{equation*}
\cP_n^-\coloneqq\bigcup_qI_n\bigl(B_q(n+1)\bigr)\,,
\end{equation*}
the union over the records~$q$ of date at most~$n$ active at stage~$n$. The update does not correct the residual on the mask, which contains the pending material: $\bigcup\cP_n\subseteq\cP_n^-$ (Proposition~\ref{p.records}(i)).

\paragraph{Cube coefficients.} At stage~$n$ the excess of a cube~$Q$ is taken for its \emph{cube coefficient} (Definition~\ref{d.face}): $\sigma_n\Id$ replaces~$\a_n$ on the pending material, before the face modification~\eqref{e.ind.face} for~$\cH_n$,
\begin{equation*}
\a_n^{\partial Q}\coloneqq\bigl(\indc_{\Rd\setminus\bigcup\cP_n}\,\a_n+\indc_{\bigcup\cP_n}\,\sigma_n\Id\bigr)^{\partial Q}_{\sigma_n}\,.
\end{equation*}

\subsection{The induction hypothesis}
\label{ss.ind.hypothesis}

The induction hypothesis lists what the construction carries from one stage to the next: the locality of the state, the geometry of the holes, bounds for the fields off the removed set, the two small quantities of Subsection~\ref{ss.ideas.quantities} on the good events, and two bounds which make failures rare. For the geometry, the induction carries a count of the labels which is stronger than condition~(iii) of admissibility, by a factor which leaves room for reflecting a hierarchy across the faces of a cube (Lemma~\ref{l.closure}): for a generation~$j$,
\begin{equation}
\label{e.ind.count}
\text{every cube of side length~$r_j$ contains at most~$5(20+N_{j+3})$ centers of labels of generation~$j$.}
\end{equation}

\begin{definition}[Induction hypothesis]
\label{d.induction}
$\cS(n)$ means the following, with~(\textbf{H2})--(\textbf{H3}) on every realization.
\begin{enumerate}[label=(\textbf{H\arabic*})]
\item \emph{Local rule.} The state and~$(\cG_n(z))_{z\in\Zd}$ are local rules at level~$m_n$ with respective reaches~$12r_n$ and~$30r_n$.
\item \emph{Geometry.} $\cH_n$ is admissible at stage~$n$ and satisfies the count~\eqref{e.ind.count} for every generation~$j$.
\item \emph{Bounds off the holes.} $\rho_n,\h_n\in W^{1,2d}_{\rm loc}(\Rd)$, $\rho_n>0$, $|\sigma_n-1|\le2\ceff$, and
\begin{equation*}
|\rho_n-1|+|\h_n|\le\tfrac12\ceff\bigl(1-2^{-(n+1)}\bigr)
\quad\text{almost everywhere on }\Rd\setminus\cU_n.
\end{equation*}
\item \emph{Good events.} For each~$z\in\Zd$, on the event~$\cG_n(z)$:
\begin{enumerate}
\item[(s)] \emph{Seal.} $\ee_n=0$ almost everywhere on~$(z+32r_n\cu_0)\cap\bigl(\bigcup\mathcal D_n\setminus\bigcup\cP_n\bigr)$.
\item[(a)] \emph{Excess.} For~$j\in\{n-2,n-1,n\}$ and every integer-centered cube~$Q\subseteq z+4r_n\cu_0$ of side length~$r_j$,
\begin{equation*}
\mathcal E(Q;\a_n^{\partial Q},\sigma_n)\le\eps_{n,j}\,,
\end{equation*}
except if~$j<n$ and~$Q$ meets the region of a continuing record~$q$ of~$\cP_n$ of date~$h_q\ge j$.
\item[(b)] \emph{Residual.} For every cube~$Q\subseteq z+4r_n\cu_0$ of side length~$r_n$,
\begin{equation*}
r_n\bigl\|\indc_{\Rd\setminus\bigcup\cP_n}\ee_n\bigr\|_{\L^{2d}(Q)}\le\eps_nL_n^{-\nf54}\,.
\end{equation*}
\end{enumerate}
\item \emph{Probability.} $\P[\cG_n(z)^c]\le\exp(-m_n^2)$ for every~$z\in\Zd$.
\item \emph{Moments.} $\displaystyle\sup_{z\in\Zd}\E\Bigl[\sup_{z+\cu_0}\rho_n^{\Upsilon}+\sup_{z+\cu_0}\rho_n^{-\Upsilon}\Bigr]\le4\cdot2^{\Upsilon}$.
\end{enumerate}
\end{definition}

By~\eqref{e.ellipticity.sk} with~$\Lambda\le1+c_0$, we have~$|\a-\Id|\le2c_0^{\nf12}\le\nf14\ceff$, by the choice of~$c_0$. Hence~(\textbf{H3}) implies
\begin{equation}
\label{e.contrast}
|\a_n-\Id|\le\ceff
\quad\text{almost everywhere on }\Rd\setminus\cU_n.
\end{equation}
By~(\textbf{H1}) and~\ref{a.scale}, the restrictions of the state at stage~$n$ and of the events~$\cG_n(z)$ to two sets at~$\ell^\infty$ distance at least~$62r_n$ are independent. The bound in~(\textbf{H3}) increases by~$\ceff2^{-(n+3)}$ from stage~$n$ to stage~$n+1$, which is the room that step~$n$ has for changing the fields off the removed set.

In~(\textbf{H4}), the bound~(b) is the tolerance~\eqref{e.tolerances} for the residual, the input of the update, and~(a) is the tolerance for the excess. It is asked at three side lengths for the reason given in Subsection~\ref{ss.ideas.gain}. The bound at the side length~$r_j$ is the one obtained at stage~$j$, carried through the next two steps, each of which may add a multiple of~$\eps_j$; hence the factors~$7$ and~$14$ (Proposition~\ref{p.energy}). As for the exception in~(a), the omissions, and the regions of the continuing records of a date before~$j$, are small compared with a cube of side length~$r_j$, and replacing the coefficient on them changes the energy of the cube by a power of their volume fraction only. The region of a continuing record of date~$j$ or later is not small, and the cubes of side length~$r_j$ which meet it are excepted.

\begin{theorem}[Induction]
\label{t.induction}
Assume~\ref{a.stationary}--\ref{a.symmetry} with~$\lambda=1$. Then~$\cS(n)$ holds for every~$n\in\N_0$.
\end{theorem}

The proof, in Section~\ref{s.deductions}, is by induction on~$n$, with~$\cS(0),\ldots,\cS(n)$ as the hypothesis for~$\cS(n+1)$, from the propositions of Section~\ref{s.propositions}. The base case is a separate statement. Its substance is the bound~(\textbf{H5}) for the probability of~$\cG_0(z)$, which follows from Theorem~\ref{t.contraction} and Hoeffding's inequality for the excess, and from~\ref{a.scale} for the drift (Subsection~\ref{ss.contr.zero}).

\begin{proposition}[Stage zero]
\label{p.stagezero}
Assume~\ref{a.stationary}--\ref{a.symmetry} with~$\lambda=1$. Then~$\cS(0)$ holds.
\end{proposition}

\section{The main propositions}
\label{s.propositions}

This section describes step~$n$ of the induction and states the propositions which give the clauses of~$\cS(n+1)$, the Harnack inequality which the repair and the moment bound use, and the comparison theorem behind Theorem~\ref{t.main}. Each statement is followed by the idea of its proof; the proofs are in Part~II.

\subsection{One step of the induction}
\label{ss.prop.step}

Step~$n\in\N_0$ takes the states and the good events through stage~$n$ and the environment~$\omega_{m_{n+1}}$, and it produces those of stage~$n+1$. Throughout this section, \ref{a.stationary}--\ref{a.symmetry} hold with~$\lambda=1$, and
\begin{equation*}
r\coloneqq r_n\,,
\qquad
L\coloneqq L_n\,,
\qquad
T\coloneqq r_{n+1}=Lr\,.
\end{equation*}
Part~II keeps this notation. The step performs the following operations, in this order.
\begin{enumerate}
\item \emph{The reference scalar.} The scalar~$\sigma_{n+1}$ is the reference scalar of the mean coarse-grained matrix of the cube coefficient of stage~$n$ on a cube of side length~$T$ (Proposition~\ref{p.contraction.step}).

\item \emph{Records.} The failure sites of date~$n$ are collected into records (Definition~\ref{d.records}); with the older records which are still active, they determine the mask~$\cP_n^-$ of Subsection~\ref{ss.ind.state}.

\item \emph{The update before repair.} In~$\nsub$ substeps of increasing scale, the gauge is changed by a multiplier close to one, which removes most of the residual off the mask and brings in the increment of the drift. The result is the \emph{updated pair}~$(\rho'_{n+1},\h'_{n+1})$ (Definition~\ref{d.update}).

\item \emph{Repair}, if~$n\geq8$. The records which are old enough are merged into groups, and in a ball about each group which passes its tests the adjoint equation is solved exactly (Definitions~\ref{d.admission} and~\ref{d.install}). This gives~$(\rho_{n+1},\h_{n+1})$ and~$\cH_{n+1}$, which adds to~$\cH_n$ the labels of generation~$n+1$.

\item \emph{The pending family and the good events.} The records which remain active and the regions whose repair was vetoed form~$\cP_{n+1}$, and the good events~$\cG_{n+1}(z)$ are defined as in Subsection~\ref{ss.ind.state}.
\end{enumerate}

\subsection{Contraction}
\label{ss.prop.contraction}

The contraction of the excess in~\eqref{e.toy} is quantitative homogenization of a fixed coefficient field. For~$\a$ itself, whose contrast is at most~$1+c_0$ (Subsection~\ref{ss.ind.parameters}), it reads as follows.

\begin{theorem}[Contraction for the coefficient field]
\label{t.contraction}
Let~$\a$ be a random coefficient field which is stationary and invariant in law under signed permutations, as in~\ref{a.stationary} and~\ref{a.symmetry}, with unit range of dependence and
\begin{equation*}
\s\geq\Id
\qand
\s+\k^t\s^{-1}\k\leq(1+c_0)\Id\,.
\end{equation*}
There exist constants~$\gamma_A(d)\in(0,\nf1{32}]$ and~$C(d)<\infty$ such that, for all integers~$0\le m\le m'$,
\begin{equation*}
\mathcal E\Bigl(\E\bigl[\bfA(\cu_m;\a)\bigr];\,\sigma_*\bigl(\E\bigl[\bfA(\cu_{m'};\a)\bigr]\bigr)\Bigr)\le C\,3^{-\gamma_Am}c_0^{\nf12}\,.
\end{equation*}
\end{theorem}

The proof is the renormalization argument of~\cite{AS,AKM}, for the coarse-grained matrices of Subsection~\ref{ss.ind.cg}. For the reference scalar~$\sigma$ of the largest cube, the excess of the mean matrix of a cube is bounded by the sum of two \emph{deficits}, one for~$\a$ and one for~$\a^t$; a deficit is a multiple of the expected energy of a potential of the minimizer in~\eqref{e.ind.cg} for a vector~$(p,\sigma p)$ (Lemma~\ref{l.cg}(a)). When a cube is tiled by smaller cubes, the deficit drops by exactly the same multiple of the expected energy of the difference between the potential of the cube and those of the tiles, because the minimizers of the tiles, glued together, compete in a quadratic variational problem. The crux, Proposition~\ref{p.contr.ineq}, is that the deficit of the tiles is at most a multiple of this drop, up to a term of second order which the small contrast absorbs: the potential of the cube solves an equation close to Laplace's equation, so two tiles a few side lengths apart carry the same field, up to the drop and a small error, and by independence this field is nearly deterministic. So each deficit loses a fixed fraction when the side length is multiplied by a constant~$K_A(d)$, which defines~$\gamma_A$.

\smallskip

At stage~$n$ the same argument is applied to the cube coefficient of Subsection~\ref{ss.ind.state}. It leaves seven eighths of the next tolerance for the change of gauge (Proposition~\ref{p.energy}).

\begin{proposition}[The contraction step]
\label{p.contraction.step}
Assume~$\cS(n)$ and let
\begin{equation*}
\sigma_{n+1}\coloneqq\sigma_*\Bigl(\E\bigl[\bfA\bigl(T\cu_0;\a_n^{\partial(T\cu_0)}\bigr)\bigr]\Bigr)\,.
\end{equation*}
\begin{enumerate}[label=\textup{(\alph*)}]
\item We have~$|\log(\sigma_{n+1}/\sigma_n)|\le4\eps_n$. If~$\cS(i)$ holds for every~$i\le n$, then~$|\sigma_{n+1}-1|\le2\ceff$.
\item For every~$z\in\Zd$, on the event~$\cG_{n+1}(z)$, every cube~$Q=y+T\cu_0\subseteq z+4T\cu_0$ with~$y\in\Zd$ satisfies
\begin{equation*}
\mathcal E\bigl(Q;\a_n^{\partial Q},\sigma_{n+1}\bigr)\le\tfrac18\eps_{n+1}\,.
\end{equation*}
\end{enumerate}
\end{proposition}

For~(a), the clauses~(\textbf{H4})(a) and~(\textbf{H5}), with a crude bound off the good event, bound the mean matrix at side length~$r$ by~$(1+\eps_n)\mathbf B_{\sigma_n}$, up to a negligible error, and subadditivity passes to the side length~$T$, with~$2\eps_n$. An error arises here, because the face modification~\eqref{e.ind.face} depends on the cube; Lemma~\ref{l.S} bounds it by a power of the volume fraction of a neighborhood of the faces of the subcubes. As the mean matrix at side length~$T$ is at least~$\mathbf B_{\sigma_{n+1}}$, by the inversion inequality of Lemma~\ref{l.cg}(c), comparing the diagonal blocks gives~(a), its second assertion by summing over the stages from~$1\leq\sigma_0\leq1+c_0$.

For~(b), the contraction is run from the side length~$r$ up to \emph{tiles} of side length about~$L^{\nf34}r$ (Subsection~\ref{ss.ideas.step}), with the harmonic approximation of Section~\ref{s.perforated}, as the cube coefficient is not controlled inside the holes. That~$\sigma_{n+1}$ is not the reference scalar at the intermediate side lengths causes an error of second order in~$\eps_n$, the quadratic term in the first inequality of~\eqref{e.toy}. As~$\gamma_A\geq4\tau$, the mean excess of a tile is a small fraction of~$\eps_{n+1}$.

The mean is replaced by an average over tiles. A cube of side length~$T$ consists of at least~$L^{\nf d4}$ tiles, whose matrices are independent within each residue class, by~\ref{a.scale}. Hoeffding's inequality~\cite{Hoeffding} needs them to be bounded on every realization, and for this a tile near many separated failures of stage~$n$ is given the matrix~$\mathbf B_{\sigma_n}$. The \emph{contraction test}~${\rm Contr}_n(z)$ asks that, for each cube of side length~$T$ near~$z$, the average of the matrices of its tiles, so modified, exceed~$\mathbf B_{\sigma_{n+1}}$ by at most a small fraction of~$\eps_{n+1}$. On the event~$\cG_{n+1}(z)$ the test holds and, by the cap, no tile near~$z$ was modified; subadditivity then gives~(b). The proofs are in Section~\ref{s.contraction}.

\subsection{The update before repair}
\label{ss.prop.update}

The update gives the second inequality of~\eqref{e.toy}: the gain, the quadratic term and the increment of the drift. It produces the updated pair from~$(\rho_n,\h_n)$ by a change of gauge as in Subsection~\ref{ss.ideas.step},
\begin{equation*}
\rho'_{n+1}=\chi_{n+1}\,\rho_n
\qand
\h'_{n+1}=\chi_{n+1}\,\h_n+\jj'\,,
\end{equation*}
with a positive multiplier~$\chi_{n+1}$ and a skew-symmetric field~$\jj'$. We write
\begin{equation}
\label{e.prop.update}
\begin{gathered}
\a'_{n+1}\coloneqq\rho'_{n+1}\a-\h'_{n+1}\,,
\qquad
\ee'_{n+1}\coloneqq\a^t\nabla\rho'_{n+1}+\rho'_{n+1}\b_{m_{n+1}}-\nabla\cdot\h'_{n+1}\,,
\\
M_g\coloneqq r^{\delta_1}L^{1/\nsub}\eps_nL^{-\nf54}
\end{gathered}
\end{equation}
for its gauged coefficient and residual, and the bound on~$\chi_{n+1}-1$ which the construction enforces.

The update consists of~$\nsub$ substeps, each a passage as in Subsection~\ref{ss.ideas.gain} between scales which increase from~$r$ to~$T$ by factors of about~$L^{1/\nsub}$; its local solutions, in balls about the integer points, are the \emph{trials}. Three features of the construction enter the statement. On the mask the update does not use the residual. A trial whose size exceeds a deterministic bound is discarded, which keeps the multiplier close to one on every realization. And each trial is made constant on each component of the \emph{old obstacle}, a set between~$B_{1.51}[\cH_n]$ and~$\bigcup\mathcal D_n$ (Section~\ref{s.holes}) with complement~$V_\ext$, because~$\a_n$ is not controlled on the removed set. On the \emph{selected} holes of~$\mathcal D_n$, those which miss the mask and on which~$\ee_n=0$ and~$r^{-\delta_1}\leq\rho_n\leq r^{\delta_1}$, exact solutions remove the residual which this creates; a selected hole \emph{passes} if the increment~$\b_{m_{n+1}}-\b_{m_n}$ of the drift is small on it, in the sense of~\eqref{e.upd.pass}.

The set~$\cW_4$ is obtained from~$\cU_n$ by four slight dilations of its balls of generation~$n$, the lower generations being rebuilt each time, and it satisfies~$\cU_n\subseteq\cW_4\subseteq B_{1.51}[\cH_n]$ (Proposition~\ref{p.enlargement}). The \emph{stage test} at~$z\in\Zd$ is the intersection of the contraction test and of~$\nsub$ \emph{substep tests}, one for each substep (Definition~\ref{d.upd.tests}):
\begin{equation}
\label{e.prop.stagetest}
\cT_n(z)\coloneqq{\rm Contr}_n(z)\cap\bigcap_{\nu<\nsub}\cT^{\rm sub}_{n,\nu}(z)\,.
\end{equation}

\begin{proposition}[The update before repair]
\label{p.update}
Assume~$\cS(i)$ for every~$i\leq n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The updated pair belongs to~$W^{1,2d}_{\rm loc}$ and is a local rule of reach~$9T$ at level~$m_{n+1}$. The multiplier~$\chi_{n+1}$ is positive, and
\begin{equation*}
\|\chi_{n+1}-1\|_{L^\infty}+\|\indc_{V_\ext}\jj'\|_{L^\infty}\le\Lambda_nM_g\,.
\end{equation*}
On~$\Rd\setminus\cW_4$,
\begin{equation*}
|\rho'_{n+1}-\rho_n|+|\h'_{n+1}-\h_n|\le\ceff2^{-(n+4)}
\qand
|\a'_{n+1}-\Id|\le2\ceff\,.
\end{equation*}
\item The residual~$\ee'_{n+1}$ vanishes almost everywhere on every selected hole that passes.
\item For every~$z\in\Zd$, on the event~$\cG_{n+1}(z)$, every selected hole meeting~$z+34T\cu_0$ passes, and every cube~$W\subseteq z+34T\cu_0$ of side length~$T$ satisfies
\begin{equation*}
T\,\bigl\|\indc_{\Rd\setminus\cP_n^-}\ee'_{n+1}\bigr\|_{\L^{2d}(W)}\le\tfrac12\eps_{n+1}L_{n+1}^{-\nf54}\,.
\end{equation*}
\item The events~$\cT_n(z)$, $z\in\Zd$, are covariant under both symmetries, each of them is Borel in~$\omega_{m_n}|_{z+58T\cu_0}$, and
\begin{equation*}
\P\bigl[\cT_n(z)^c\bigr]\le\exp\bigl(-r^{1.8\delta_1}\bigr)\,.
\end{equation*}
\end{enumerate}
\end{proposition}

Parts~(a) and~(b) come from the construction: the bounds from the bound imposed on the trials, the reach by adding the ranges of the substeps, and~(b) from the corrections on the selected holes.

Part~(c) is the gain of Subsection~\ref{ss.ideas.gain}: in the unit~$T$ the residual~$\ee_n$ has the size~$L\cdot\eps_nL^{-\nf54}$, by~\eqref{e.ideas.unit}, and the update gains~$L^{\nf32}$, up to a small power of~$L$. The heart of the proof is Lemma~\ref{l.upd.homog}: near a good site, the averages of a trial and of its current against suitable test functions are sums of \emph{cell masses}, up to a homogenization error. Theorem~\ref{t.constitutive}(b) controls this error through the excess at side length~$r_{n-2}$ in~(\textbf{H4})(a) and the lower bound for the density on the selected holes. The cell masses (Subsection~\ref{ss.upd.masses}) are modeled on~\eqref{e.ideas.masses}: a smooth partition of unity replaces the indicators of the cells, and a cell whose double meets the mask has the mass zero.

The \emph{substep test}~$\cT^{\rm sub}_{n,\nu}(z)$ asks that finitely many such sums near~$z$, with deterministic weights of the size of the slopes in~\eqref{e.ideas.masses}, have the size~\eqref{e.ideas.gain} which Hoeffding's inequality predicts, up to a small power of~$r$. On the event~$\cG_{n+1}(z)$, induction over the substeps shows that, near~$z$, no trial is discarded and each output has the size aimed at in Subsection~\ref{ss.ideas.gain}, up to such a power.

For~(d), the masses are centered, by~\ref{a.stationary} and~\ref{a.symmetry}, and bounded on every realization, because a cell near which the residual is too large also has the mass zero, and their sums over separated blocks of cells are independent, by~\ref{a.scale}. Hoeffding's inequality and a union bound, with the bound for the contraction test, give~(d). The proof is in Section~\ref{s.update}.

\subsection{Repair}
\label{ss.prop.repair}

If~$n\geq8$, the step includes a repair (Subsection~\ref{ss.ideas.holes}), which produces the seal~(\textbf{H4})(s).

\paragraph{Groups.}
The active records of ages five to nine, merged with the nearby labels of the last four generations, form the \emph{cores}. Larger concentric balls about the cores, merged again, are the \emph{candidates}~$\alpha$, with centers~$x_\alpha$ and radii~$\tilde r_\alpha$; the records merged into a candidate are its \emph{ancestry}. A candidate \emph{qualifies} if its ancestry contains a record of age nine, and an active record of age at most four \emph{vetoes} it if their regions meet. The qualifying candidates which no record vetoes are merged into \emph{groups}~$\gamma$. A group has an enclosing ball~$\overline B_{R_{\rm rep}}(x_\gamma)$, which contains its candidates, and a \emph{repair ball}
\begin{equation*}
W_\gamma\coloneqq B_{2R_{\rm rep}}(x_\gamma)\,,
\end{equation*}
and the repair balls of distinct groups are disjoint. A merge joins balls which are close compared with their radii, and it discards a cluster which contains more balls than a cap of the order of~$m_n$. A group is \emph{admitted} if it passes three tests (Definition~\ref{d.admission}): on the number of records near it; on the size of~$\ee'_{n+1}$ near its candidates and outside its cores; and on the old obstacle, on which~$\ee'_{n+1}$ must vanish there, and whose components in annuli about the cores must be small. The candidates of the admitted groups are the labels of generation~$n+1$, and
\begin{equation*}
\mathcal N_{n+1}\coloneqq\bigcup_\alpha B_{3.5\hat r_\alpha}(x_\alpha)\,,
\end{equation*}
the union being over these labels; if~$n\leq7$, there are none, and this set is empty.

\paragraph{The repair of a group.}
Let~$\gamma$ be an admitted group, and~$\theta_\gamma\in[0,1]$ a cutoff which equals one on the balls~$B_{3.5\hat r_\alpha}(x_\alpha)$ of its candidates and vanishes outside the balls~$B_{4\hat r_\alpha}(x_\alpha)$. As in~\eqref{e.ideas.repair}, the problem
\begin{equation*}
u\in1+H^1_0(W_\gamma)\,,
\qquad
\nabla\cdot\bigl((\a'_{n+1})^t\nabla u+u\,\theta_\gamma\ee'_{n+1}\bigr)=0
\quad\mbox{in }W_\gamma\,,
\end{equation*}
has a unique solution~$u_\gamma$, and it is positive (Lemma~\ref{l.unit}). On~$B_{1.5R_{\rm rep}}(x_\gamma)$, its current~$(\a'_{n+1})^t\nabla u_\gamma+u_\gamma\theta_\gamma\ee'_{n+1}$ is the divergence of a skew-symmetric field~$\mathbf P_\gamma$, taken from Proposition~\ref{p.sweep}. Let~$\zeta_\gamma\in[0,1]$ be a cutoff which is supported in this ball, equals one on a smaller ball which contains the candidates, and has a gradient which vanishes on the holes of stage~$n$ (Definition~\ref{d.install}). With
\begin{equation*}
g_\gamma\coloneqq1+\zeta_\gamma(u_\gamma-1)
\qand
\h^{\rm add}_\gamma\coloneqq\zeta_\gamma\mathbf P_\gamma\,,
\end{equation*}
extended by~$1$ and by~$0$ outside~$W_\gamma$, the fields of stage~$n+1$ are
\begin{equation*}
\rho_{n+1}\coloneqq g_{\rm all}\,\rho'_{n+1}\,,
\qquad
\h_{n+1}\coloneqq g_{\rm all}\,\h'_{n+1}+\h^{\rm add}_{\rm all}\,,
\qquad\mbox{where}\quad
g_{\rm all}\coloneqq\prod_\gamma g_\gamma
\qand
\h^{\rm add}_{\rm all}\coloneqq\sum_\gamma\h^{\rm add}_\gamma\,,
\end{equation*}
the product and the sum being over the groups admitted in this step; if~$n\leq7$, the fields of stage~$n+1$ are the updated pair. The cutoff~$\zeta_\gamma$ leaves in the residual the term
\begin{equation}
\label{e.prop.cutoff}
\mathbf r_\gamma\coloneqq\bigl[(u_\gamma-1)(\a'_{n+1})^t-\mathbf P_\gamma^t\bigr]\nabla\zeta_\gamma\,.
\end{equation}
The \emph{profile} of the group is
\begin{equation*}
\mathcal P_\gamma(x)\coloneqq H_0^{N^{\rm core}_\gamma}\sum_i\Bigl(\frac{r_{{\rm core},i}}{|x-y_i|}\Bigr)^{d-2}
+r^{-2.05\tau}\sum_{\alpha}\min\Bigl\{1,\frac{4\hat r_\alpha}{|x-x_\alpha|}\Bigr\}^{d-2}\,,
\end{equation*}
where the first sum is over the cores~$\overline B_{r_{{\rm core},i}}(y_i)$ of~$\gamma$, $N^{\rm core}_\gamma$ is their number, the second sum is over its candidates, and~$H_0(d)$ is the constant of Lemma~\ref{l.unit}.

\begin{proposition}[The installed fields]
\label{p.install}
Assume~$n\geq8$ and~$\cS(i)$ for every~$i\leq n$. There exists~$C(d)<\infty$ such that, on every realization:
\begin{enumerate}[label=(\roman*)]
\item The fields~$\rho_{n+1}$ and~$\h_{n+1}$ belong to~$W^{1,2d}_{\rm loc}(\Rd)$. In each repair ball~$W_\gamma$,
\begin{equation*}
\ee_{n+1}=\bigl(g_\gamma-\zeta_\gamma u_\gamma\theta_\gamma\bigr)\ee'_{n+1}+\mathbf r_\gamma\,,
\end{equation*}
and~$\ee_{n+1}=\ee'_{n+1}$ outside~$\bigcup_\gamma W_\gamma$. In particular, $\ee_{n+1}=0$ almost everywhere on~$\mathcal N_{n+1}$.
\item In~$\Rd\setminus\cU_{n+1}$,
\begin{equation*}
|g_\gamma-1|+|\h^{\rm add}_\gamma|\leq2^{C(n+10)^2}(\log r)\,\mathcal P_\gamma\,.
\end{equation*}
Hence~$|g_{\rm all}-1|+|\h^{\rm add}_{\rm all}|\leq Cr^{-.17\tau}$ in~$\Rd\setminus\cU_{n+1}$.
\item The terms~\eqref{e.prop.cutoff} satisfy~$T\bigl\|\sum_\gamma\mathbf r_\gamma\bigr\|_{L^\infty(\Rd)}\leq Cr^{-2.19\tau}$.
\item For every cube~$Q=x+T\cu_0$, the set~$Q_0\coloneqq Q\setminus\bigcup_\alpha B_{4\hat r_\alpha}(x_\alpha)$, the union being over the labels of generation~$n+1$, satisfies~$|Q_0|\geq\nf12|Q|$ and
\begin{equation*}
\bigl\|(g_{\rm all}-1,\h^{\rm add}_{\rm all})\,\indc_{\Rd\setminus\cU_{n+1}}\bigr\|_{\L^{2d/(2d-1)}(Q_0)}\leq Cr^{-2.55\tau}\,.
\end{equation*}
\end{enumerate}
\end{proposition}

Part~(i) is the rule for a change of gauge (Lemma~\ref{l.gauge}(ii)), with the multiplier~$g_\gamma$ and the skew-symmetric field~$\h^{\rm add}_\gamma$; on~$\mathcal N_{n+1}$ both cutoffs equal one, and its right side vanishes.

The heart of the proof is~(ii). For~$u_\gamma-1$, it is Lemma~\ref{l.unit}. The Harnack inequality of Theorem~\ref{t.harnack}, in an annulus about each core, where the third admission test is used, compares the values of~$u_\gamma$ near the core. A truncation argument crosses the cores, losing a constant factor for each, and the maximum principle then compares~$u_\gamma-1$ with the capacitary potentials of the profile. For~$\mathbf P_\gamma$, Proposition~\ref{p.sweep} gives a bound at a point~$x$ off the removed set by an integral of~$|x-y|^{1-d}$ against a current which agrees with that of~$u_\gamma$ off the removed set and is controlled by it on each component. An energy estimate bounds this current on a ball by the profile there, and each of the at most~$C(d)\log r$ dyadic shells about~$x$ contributes a multiple of~$\mathcal P_\gamma(x)$.

Parts~(iii) and~(iv) follow. The gradient of~$\zeta_\gamma$ is supported at a distance of order~$R_{\rm rep}$ from the group, which exceeds the radii of the cores and of the candidates by a power of~$r$; and the profile is integrable to the power~$2d/(2d-1)$, which is less than~$d/(d-2)$. The proof is in Section~\ref{s.repair}.

\smallskip

The last statement concerns the construction which, from the states and the good events through stage~$n$, the updated pair and~$\omega_{m_{n+1}}$, produces the records of date~$n$, the new labels, the pending family~$\cP_{n+1}$ and the pair~$(\rho_{n+1},\h_{n+1})$. The \emph{owner} of a continuing record is the record itself, and that of an omission is the record which vetoed the candidate.

\begin{proposition}[Records and sealing]
\label{p.records}
Assume~$\cS(i)$ for every~$i\leq n$.
\begin{enumerate}[label=(\roman*)]
\item $\bigcup\cP_{n+1}\subseteq\cP_{n+1}^-$, and each pending region lies within distance~$T$ of the raw cluster of its owner.
\item For every~$z\in\Zd$, on the event~$\cG_{n+1}(z)$, each raw cluster of a date~$j\in[\max(0,n-8),n]$ which meets~$z+58T\cu_0$ has diameter at most~$A_j$.
\item For every~$z\in\Zd$, on the event~$\cG_{n+1}(z)$, stage~$n+1$ satisfies~\textup{(\textbf{H4})(s)} and~\textup{(\textbf{H4})(b)} at~$z$, and
\begin{equation*}
\cP_n^-\cap(z+32T\cu_0)\subseteq\bigcup\cP_{n+1}\cup\mathcal N_{n+1}\,.
\end{equation*}
\item The new labels satisfy the conditions of admissibility and the count~\eqref{e.ind.count}. Each admitted group has~$R_{\rm rep}\leq T$, and the raw clusters of its ancestry lie in~$\overline B_{R_{\rm rep}}(x_\gamma)$.
\item The construction is Borel and commutes with integer translations and signed permutations. Its output on a bounded open set depends only on the inputs within~$\ell^\infty$ distance~$3T$ of that set.
\end{enumerate}
\end{proposition}

Parts~(i), (iv) and~(v) follow from the definitions, since a merge joins a bounded number of balls, and~(ii) from the cap. The main assertion is~(iii); we assume~$\cG_{n+1}(z)$ and argue near~$z$. A hole of~$\mathcal D_n$ which misses the mask is selected (Lemma~\ref{l.upd.records}) and passes, so the updated residual vanishes on it, by Proposition~\ref{p.update}(b),(c).

The main step is that every group is admitted. By the cap, the records are fewer than the caps of the merges, so no cluster is discarded; hence every active record of age at least five lies in a core, with its region, and the first test holds. Near the candidates of a group and outside its cores there is no point of the mask: a record of age at most four whose region came there would veto the candidate, and a record of age at least five lies in a core, of this group or of another candidate, and distinct candidates are far apart. So Proposition~\ref{p.update}(c) gives the second test. The third holds because the holes there are sealed and, by the conditions on the radii of the labels and the construction of the cores, the old holes about a core are small compared with it.

Consequently, there are three cases for a record which is active at stage~$n$. It remains active, and each hole of its region lies in~$\mathcal N_{n+1}$ or is a hole of stage~$n+1$ with the same root, hence in its new region (Lemma~\ref{l.rep.rebuild}). Or it belongs to the ancestry of an admitted group, and its region lies in a core, hence in~$\mathcal N_{n+1}$. Or it has reached age nine in a vetoed candidate, and its region lies in an omission. This is the inclusion in~(iii). The seal and the residual bound follow, by Propositions~\ref{p.update}(c) and~\ref{p.install}(i),(iii). A hole of stage~$n+1$ off the pending material lies in~$\mathcal N_{n+1}$, or it is a hole of stage~$n$ which misses the mask, on which~$\ee'_{n+1}=0$ and~$\nabla\zeta_\gamma=0$. Elsewhere off the pending material, the identity of Proposition~\ref{p.install}(i) multiplies~$\ee'_{n+1}$ by a factor between zero and a number close to one and adds~$\mathbf r_\gamma$. The proof is in Section~\ref{s.repair}.

\subsection{The excess at the next stage}
\label{ss.prop.energy}

The field~$\a_{n+1}$ is obtained from~$\a_n$ by the change of gauge with the multiplier~$\rho_{n+1}/\rho_n$, and Lemma~\ref{l.S} bounds the effect of such a change on a coarse-grained matrix; this is the term of~\eqref{e.toy} through which the residual enters the excess. For two coefficient fields on a cube which are related by a change of gauge off a closed set~$F$, the lemma bounds the difference of their coarse-grained matrices, under hypotheses stated there and up to the depth factor~$\Lambda_n$ and a constant from these hypotheses, by three terms: a power of the volume fraction of~$F$; a norm of the change of the coefficient off~$F$ and away from the holes; and the norms in~$L^d$ of the residuals which the change of gauge and its inverse create, as in~\eqref{e.ideas.update}, divided by a lower bound for the symmetric parts of the two fields off~$F$. In its proof each minimizer is tested against the other, with potentials made constant near the holes, so that inside the holes the change is seen only through the residuals.

\begin{proposition}[Excess at the next stage]
\label{p.energy}
Assume~$\cS(i)$ for every~$i\le n$, let~$z\in\Zd$, and suppose that~$\cG_{n+1}(z)$ holds. Let~$(\rho_{n+1},\h_{n+1},\sigma_{n+1},\cB_{n+1})$ be the state at stage~$n+1$, and~$\a_{n+1}^{\partial Q}$ its cube coefficient.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every cube~$Q=y+T\cu_0\subseteq z+4T\cu_0$ with~$y\in\Zd$ satisfies
\begin{equation*}
\mathcal E\bigl(Q;\a_{n+1}^{\partial Q},\sigma_{n+1}\bigr)\le\eps_{n+1}\,.
\end{equation*}
\item Let~$j\in\{n-1,n\}$. Every cube~$Q=y+r_j\cu_0\subseteq z+4T\cu_0$ with~$y\in\Zd$ which does not meet the region~$I_{n+1}(B_q(n+1))$ of any continuing record~$q$ of~$\cP_{n+1}$ of date~$h_q\ge j$ satisfies
\begin{equation*}
\mathcal E\bigl(Q;\a_{n+1}^{\partial Q},\sigma_{n+1}\bigr)\le\eps_{n+1,j}\,.
\end{equation*}
\end{enumerate}
\end{proposition}

For~(i), Proposition~\ref{p.contraction.step}(b) gives the excess~$\nf18\eps_{n+1}$ for~$\a_n^{\partial Q}$, and Lemma~\ref{l.S} passes to~$\a_{n+1}^{\partial Q}$. Its set~$F$ consists of the pending material of both stages, a thin strip along the faces of~$Q$ and balls about the new labels, enlarged so that it does not cut through the neighborhood of a hole (Lemma~\ref{l.mark}); on the good event the corresponding term is far below~$\eps_{n+1}$, as in Subsection~\ref{ss.ideas.pending}. Off~$F$ the densities~$\rho_n$ and~$\rho_{n+1}$ are at least a multiple of~$r^{-\delta_1}$, because a hole on which~$\rho_n$ is atypical is a failure site and lies in the pending material of stage~$n+1$. By Lemma~\ref{l.gauge}(ii), the residual which the change of gauge creates is
\begin{equation*}
\ee_{n+1}-\frac{\rho_{n+1}}{\rho_n}\,\ee_n-\rho_{n+1}\bigl(\b_{m_{n+1}}-\b_{m_n}\bigr)\,.
\end{equation*}
Its three terms are bounded by~(\textbf{H4})(b) at stage~$n+1$, which is Proposition~\ref{p.records}(iii); by~(\textbf{H4})(b) at stage~$n$, which gives the term linear in the residual of Subsection~\ref{ss.ideas.tolerances}; and by the increment event. The change of the coefficient is bounded by Propositions~\ref{p.update}(a) and~\ref{p.install}(iv).

For~(ii) the bound is inherited from stage~$n$: by the condition on~$Q$, the good event of stage~$n$ holds at the center of~$Q$, and~$Q$ is not excepted in~(\textbf{H4})(a) at stage~$n$. Lemma~\ref{l.S} bounds the effect of the change of gauge, now by~$\nf12\eps_n$; at most one repair acts on~$Q$, with an effect bounded by integrating the profile of Proposition~\ref{p.install}(ii). Replacing~$\sigma_n$ by~$\sigma_{n+1}$ multiplies~$1+\mathcal E$ by at most~$e^{4\eps_n}$, by Proposition~\ref{p.contraction.step}(a), and the tolerances~$\eps_{n+1,j}$ allow for both. The proof is in Section~\ref{s.energy}.

\subsection{Harnack's inequality}
\label{ss.prop.harnack}

The repair, for~$u_\gamma$ around its cores, and the moment bound, for the density, compare the values of a positive solution of an adjoint equation across holes, in which the coefficient has no upper bound and only the lower bound given by the density. In the next theorem this lower bound~$\lambda$ enters only through the drift inside the holes, and as a power. Other centers are treated by translation.

\begin{theorem}[Harnack inequality in perforated domains]
\label{t.harnack}
There exists a constant~$C_{\rm H}(d)<\infty$ such that the following holds. Let~$\cH$ be an admissible hierarchy and~$s>0$, and assume that
\begin{equation}
\label{e.harnack.size}
\tilde r_\beta\le10^{-3}s\qquad\text{for every }\beta\in\cH\text{ such that }B_{2.10\tilde r_\beta}(x_\beta)\text{ meets }B_{2s}\,.
\end{equation}
Let~$\lambda\in(0,1]$, and let~$\a_\circ\in L^\infty(B_{2s};\R^{d\times d})$, with symmetric part~$\s_\circ$, satisfy~$\s_\circ\ge\lambda\Id$ on~$B_{2s}$, and~$|\a_\circ|\le2$ and~$\s_\circ\ge\nf12\Id$ on~$B_{2s}\setminus\overline{B_{1.60}[\cH]}$. Let~$\b_\circ\in L^{2d}(B_{2s};\Rd)$, and let~$h\in H^1_{\rm loc}(B_{2s})$ be positive and satisfy~$\nabla\cdot(\a_\circ^t\nabla h+h\,\b_\circ)=0$ weakly in~$B_{2s}$. Then
\begin{equation}
\label{e.harnack}
\operatorname*{ess\,osc}_{B_{s/2}}\log h
\le C_{\rm H}\Bigl(1+s\,\bigl\|\indc_{\Rd\setminus\overline{B_{2.10}[\cH]}}\,\b_\circ\bigr\|_{\L^{2d}(B_{2s})}
+\lambda^{-\frac{4d-3}{8d-12}}\,s\,\bigl\|\indc_{\overline{B_{2.10}[\cH]}}\,\s_\circ^{-\nf12}\b_\circ\bigr\|_{\L^{2d}(B_{2s})}\Bigr)\,.
\end{equation}
\end{theorem}

Off the balls of radii~$1.60\,\tilde r_\beta$ the field must satisfy bounds of order one, which hold for~$\a_n$ and for the field~$\a'_{n+1}$ of the repair because these are close to the identity there, by~(\textbf{H3}) and Proposition~\ref{p.update}(a). The proof is Moser's iteration, run on the sublevel sets of a quotient distance for which each ball of radius~$2.10\,\tilde r_\beta$ has diameter zero, so that the cutoff functions are constant on these balls, and for a measure which gives them the weight of a power of~$\lambda$. For this measure a Sobolev inequality holds, because functions can be extended across a fixed obstacle which fits between the two families of balls. A weighted estimate for~$\log h$ and the lemma of Bombieri and Giusti~\cite[Theorem~4]{BG} connect the bounds for the supremum and for the infimum of~$h$, and the bound is linear in the drift because the iteration is run for~$h^{1/\Theta}$, where~$\Theta$, defined in~\eqref{e.harnack.Theta}, is at most~$C(d)$ times the bracket on the right of~\eqref{e.harnack}. The proof is in Section~\ref{s.harnack}.

\subsection{Probability and moments}
\label{ss.prop.probability}

The last two clauses of~$\cS(n+1)$ are the bounds which make failures rare.

\begin{proposition}[Probability of the good event]
\label{p.probability}
Assume~$\cS(i)$ for every~$i\leq n$. Then, for every~$z\in\Zd$,
\begin{equation*}
\P\bigl[\cG_{n+1}(z)^c\bigr]\leq e^{-m_{n+1}^2}\,.
\end{equation*}
\end{proposition}

The stage test and the increment event fail with probabilities which are stretched exponentially small in~$r$ (Proposition~\ref{p.update}(d), Lemma~\ref{l.drift}). For the cap, failure events of a date~$j$ at points far apart compared with~$r_j$ are independent, by~(\textbf{H1}) and~\ref{a.scale}, and each has a probability which is a large negative power of~$r_j$, by~(\textbf{H5}), (\textbf{H6}) and Markov's inequality; as~$N_{j+8}\geq c_\sharp m_{n+1}$ and~$\Upsilon$ is large compared with~$1/(\delta_1c_\sharp)$, the count of Subsection~\ref{ss.ideas.pending} gives a probability far below~$e^{-m_{n+1}^2}$ (Lemma~\ref{l.separated}). The proof is in Section~\ref{s.probability}.

\smallskip

The moment bound~(\textbf{H6}) at stage~$n+1$ is where large densities are paid for.

\begin{proposition}[Moments of the density]
\label{p.moments}
Assume~$\cS(i)$ for every~$i\leq n$ and~\textup{(\textbf{H1})--(\textbf{H4})} at stage~$n+1$. Then
\begin{equation*}
\sup_{z\in\Zd}\E\Bigl[\sup_{z+\cu_0}\rho_{n+1}^{\,\Upsilon}+\sup_{z+\cu_0}\rho_{n+1}^{-\Upsilon}\Bigr]\leq4\cdot2^\Upsilon\,.
\end{equation*}
\end{proposition}

We follow the supremum of~$\rho_i\vee\rho_i^{-1}$ over a unit cube through the stages~$i\leq n+1$. Each step multiplies the density by the multiplier of the update, and the logarithms of these multipliers have a sum less than~$\log2$ over the stages (Proposition~\ref{p.update}(a)). It also multiplies it by the factor~$g_{\rm all}$ of the repair, which equals one on the cube unless the cube meets a repair ball of that stage. If it does, but stays away from the cores, the factor and its inverse are at most exponential in the number of cores of the group (Lemma~\ref{l.unit}); and since each core requires a separated failure of an earlier stage near the cube, the expectation of a high power of this exponential, over the event of contact, is polynomially small in the scale (Lemma~\ref{l.contact}).

The heart of the proof is the bound for the density at the last stage~$j\leq n+1$ at which the cube comes close to a core. The cube then lies in~$\mathcal N_j$, where the residual vanishes; so, near the core, $\rho_j$ solves the adjoint equation of~$\a$ with the drift~$\b_{m_j}$, and it is controlled at a point of a sphere about the core. The oscillation of~$\log\rho_j$ between this point and the cube is bounded along a tree of cubes which descends through the scales~$r_i$, $i<j$.

At the scale~$r_i$, on balls away from the cells which are \emph{marked}, that is, near a failure of one of the last nine dates, Theorem~\ref{t.harnack} applies with~$\lambda=r_i^{-\delta_1}$ to~$\rho_j/\rho_i$, which solves the adjoint equation of~$\a_i$ with the drift~$\ee_i+\rho_i(\b_{m_j}-\b_{m_i})$. A truncation estimate crosses the clusters of marked cells, and a cube with too many marked cells is passed on to its subcubes. The resulting bound is a constant for each cube of the tree and each marked cell which it meets, plus terms linear in the increments of the drift. A Peierls count bounds its exponential moments: cells are marked with a probability polynomially small in their scale, independently at a distance, and the increments have small exponential moments by~\ref{a.scale}, because~$\eta_0$ is chosen last. The proof is in Section~\ref{s.probability}.

\subsection{The endgame}
\label{ss.prop.endgame}

The comparison theorem behind Theorem~\ref{t.main} is deterministic: it holds on every realization for which the bounds of Theorem~\ref{t.structure} hold at~$m$.

\begin{theorem}[Dirichlet comparison at a finite stage]
\label{t.dirichlet}
Assume~\ref{a.stationary}--\ref{a.symmetry} with~$\lambda=1$. There exist a constant~$R_{\rm D}(d,\alpha)<\infty$ and, for every~$p\in(d,\infty)$ and~$s\in(0,1]$, a constant~$C(d,\alpha,p,s)<\infty$ such that, almost surely, the following holds with the exponent~$\gamma$ of~\eqref{e.main.rate}. Let~$m\in\N$ with~$3^m\geq R_{\rm D}$, let~$n\coloneqq n(m)$, and suppose that the bounds of Theorem~\ref{t.structure}\textup{(ii)} hold. Let~$g\in W^{1,p}(\cu_m)$ and~$f\in C^{0,s}(\overline{\cu}_m)$ and, if~$f\neq0$, suppose that the bounds of Theorem~\ref{t.structure}\textup{(iii)} hold as well. Then the solutions~$u,w\in g+H^1_0(\cu_m)$ of
\begin{equation*}
-\nabla\cdot\a_n\nabla u+\mathbf d_n\cdot\nabla u=\rho_nf
\qand
-\sigma_n\Delta w=\bar\rho f
\qquad\text{in }\cu_m
\end{equation*}
satisfy
\begin{equation*}
3^{-m}\|u-w\|_{\L^2(\cu_m)}
\leq C3^{-\gamma m}\Bigl(\|\nabla g\|_{\L^p(\cu_m)}+3^m\|f\|_{\L^2(\cu_m)}+3^{(1+s)m}[f]_{C^{0,s}(\cu_m)}\Bigr)\,.
\end{equation*}
For~$f\in H^1(\cu_m)$, the same holds with~$s=1$ and~$\|\nabla f\|_{\L^2(\cu_m)}$ in place of~$[f]_{C^{0,1}(\cu_m)}$.
\end{theorem}

The boundary datum is first replaced by one which is constant on each hole; as~$p>d$, Morrey's inequality bounds the change. Next, $u$ is compared with the solution~$V$ of~$-\nabla\cdot\a_{n(m)}\nabla V=\bar\rho f$ with the same boundary values, by an energy estimate which absorbs the drift term, because the weighted norm of~$\mathbf d_{n(m)}$ is small. The exceptional balls are cut out, and after rescaling they have small capacity, since~$d\geq3$; with a source, the term~$(\rho_{n(m)}-\bar\rho)f$ is paired with the difference through the weak norm~\eqref{e.ind.negative}, after a H\"older source has been smoothed. Finally, $V$ is compared with~$w$ by duality with solutions of Poisson's equation, and this is where the excess enters: by Theorem~\ref{t.constitutive}(a), on the cubes of a suitable grid of side length~$r_{n(m)}$ away from the exceptional balls and the boundary, the averages of the flux~$\a_{n(m)}\nabla V$ are close in mean square to those of~$\sigma_{n(m)}\nabla V$, both modified near the holes; the rest contributes little. The proof is in Section~\ref{s.endgame}.

\paragraph{The proof of Theorem~\ref{t.structure}.}
For~(i), off the repair balls each step multiplies the density by a factor close to one, and a unit cube rarely meets a repair ball; with the moment bound, the mean densities change by a summable amount from one stage to the next, and the reference scalars converge by Proposition~\ref{p.contraction.step}(a). For the minimal scales (Proposition~\ref{p.cover}), a neighborhood of~$\cu_m$ is divided into boxes of side length about~$3^{(1-\tau/8)m}$, and the exceptional balls are balls about the boxes in which the density of one of the last stages, or its inverse, exceeds a threshold of the order of~$3^{\delta m}$; they also contain the pending material. Above~$\Xbd$, at most a multiple of~$m^2$ boxes are of this kind, the good events of the last stages hold in the neighborhood, and the pieces of the drift beyond the stage~$n(m)$ are bounded; the induction hypothesis then gives~(ii). The tail of~$\Xbd$ follows from~(\textbf{H5}) and~\ref{a.scale}, and because such a box has a polynomially small probability and separated boxes are independent. Above~$\X$ there is no such box, and the averages of the density over cubes of an intermediate side length are close to its mean, by a moment bound for its centered increments from one stage to the next, which gives~(iii). For~(iv), almost surely a compact set meets the repair balls of finitely many stages only, and elsewhere the changes of the density are summable, so the densities converge locally uniformly; by~(ii) the remaining drift tends to zero on compact sets, which gives the adjoint equation for the limit. The proofs are in Section~\ref{s.endgame}.

\section{Proofs of Theorems~\ref{t.induction} and~A}
\label{s.deductions}

Theorem~\ref{t.induction} follows from the propositions of Section~\ref{s.propositions}, and Theorem~\ref{t.main} from Theorems~\ref{t.structure} and~\ref{t.dirichlet}.

\subsection{Proof of Theorem~\ref{t.induction}}
\label{ss.ded.induction}

\begin{proof}[Proof of Theorem~\ref{t.induction}]
Proposition~\ref{p.stagezero} gives~$\cS(0)$. Let~$n\geq0$, and assume~$\cS(0),\ldots,\cS(n)$. We prove the clauses of~$\cS(n+1)$ in turn.

\smallskip

\emph{The local rule~\textup{(\textbf{H1})}.} The inputs of step~$n$ are local rules at level~$m_{n+1}$ with reach at most~$9r_{n+1}$: the updated pair by Proposition~\ref{p.update}(a), and the states and the good events through stage~$n$ by~(\textbf{H1}) at these stages, whose reaches are at most~$30r_n\leq\nf12r_{n+1}$, since~$L_n\geq60$. By Proposition~\ref{p.records}(v), the state at stage~$n+1$ reads them within distance~$3r_{n+1}$, and it contains no events; so Lemma~\ref{l.compose} gives it the reach~$12r_{n+1}$.

The event~$\cG_{n+1}(z)$ is the intersection of three events (Definition~\ref{d.state}), and each of them is determined by~$\omega_{m_{n+1}}$ in~$z+60r_{n+1}\cu_0$, which gives the reach~$30r_{n+1}$. The stage test is determined in~$z+58r_{n+1}\cu_0$, by Proposition~\ref{p.update}(d). The increment event concerns cubes of side length~$r_n$ which meet~$z+59.5r_{n+1}\cu_0$. The cap concerns the events~$F_j(w)$ with~$j\leq n$ and~$w\in z+59r_{n+1}\cu_0$, each determined in~$w+60r_j\cu_0$ (Lemma~\ref{l.separated}(i)).

\smallskip

\emph{The geometry~\textup{(\textbf{H2})}.} Admissibility and the count~\eqref{e.ind.count} are conditions on each generation separately. The generations of~$\cH_n$ satisfy them by~(\textbf{H2}) at stage~$n$, and the labels of generation~$n+1$, which~$\cH_{n+1}$ adds, by Proposition~\ref{p.records}(iv).

\smallskip

\emph{The bounds off the holes~\textup{(\textbf{H3})}.} The regularity of~$\rho_{n+1}$ and~$\h_{n+1}$ is in Propositions~\ref{p.update}(a) and~\ref{p.install}(i), and~$\rho_{n+1}$ is positive because~$\chi_{n+1}$ is and, if~$n\geq8$, each factor~$g_\gamma=(1-\zeta_\gamma)+\zeta_\gamma u_\gamma$ of~$g_{\rm all}$ is. As~$\cU_n\subseteq\cW_4\subseteq\cU_{n+1}$ (Proposition~\ref{p.enlargement}), off~$\cU_{n+1}$ the update changes the pair by at most~$\ceff2^{-(n+4)}$, by Proposition~\ref{p.update}(a), so that~$|\rho'_{n+1}|+|\h'_{n+1}|\leq2$ there, by~(\textbf{H3}) at stage~$n$. If~$n\geq8$, the repair changes it by
\begin{equation*}
|\rho_{n+1}-\rho'_{n+1}|+|\h_{n+1}-\h'_{n+1}|
\leq|g_{\rm all}-1|\bigl(|\rho'_{n+1}|+|\h'_{n+1}|\bigr)+|\h^{\rm add}_{\rm all}|
\leq Cr_n^{-.17\tau}
\leq\ceff2^{-(n+4)}\,,
\end{equation*}
by Proposition~\ref{p.install}(ii) and, for the last inequality, Lemma~\ref{l.entrance}(b). Hence, almost everywhere on~$\Rd\setminus\cU_{n+1}$,
\begin{equation*}
|\rho_{n+1}-1|+|\h_{n+1}|\leq\tfrac12\ceff\bigl(1-2^{-(n+1)}\bigr)+2\,\ceff2^{-(n+4)}=\tfrac12\ceff\bigl(1-2^{-(n+2)}\bigr)\,.
\end{equation*}
Finally, $|\sigma_{n+1}-1|\leq2\ceff$ by Proposition~\ref{p.contraction.step}(a).

\smallskip

\emph{The remaining clauses.} On the event~$\cG_{n+1}(z)$, the clauses~(s) and~(b) of~(\textbf{H4}) are Proposition~\ref{p.records}(iii). The clause~(a) is Proposition~\ref{p.energy}(i) for the cubes of side length~$r_{n+1}$, and Proposition~\ref{p.energy}(ii) for those of side lengths~$r_n$ and~$r_{n-1}$, whose condition on the cube is the exception made in~(\textbf{H4})(a). Proposition~\ref{p.probability} is~(\textbf{H5}), and Proposition~\ref{p.moments} is~(\textbf{H6}); its hypotheses are~$\cS(0),\ldots,\cS(n)$ and the clauses~(\textbf{H1})--(\textbf{H4}) at stage~$n+1$, which we have just proved.
\end{proof}

\subsection{Proof of Theorem~\ref{t.main}}
\label{ss.ded.main}

\begin{proof}[Proof of Theorem~\ref{t.main}]
As in Subsection~\ref{ss.ind.parameters}, we may assume that~$\lambda=1$: dividing the equations~\eqref{e.main.BVPs} by~$\lambda$ replaces~$(\a,\b_m,f,\ahom)$ by~$\lambda^{-1}(\a,\b_m,f,\ahom)$ and does not change~$u$ and~$\uhom$.

Let~$\bar\rho$, $\ahom$, $\Xbd$ and~$\X$ be given by Theorem~\ref{t.structure}. The scales are those of Proposition~\ref{p.cover}, so~$\Xbd\geq R_0\geq R_{\rm D}$, and the bounds for~$r_{n(m)}$ in~\eqref{e.ind.stage} hold for~$3^m\geq R_0$ (Subsection~\ref{ss.end.minimal}). For every~$m\in\N$, the problems~\eqref{e.main.BVPs} have unique solutions, by Lemma~\ref{l.rough}(i) and the Lax--Milgram lemma.

Let~$m$, $g$ and~$f$ be as in the theorem, with~$3^m\geq\Xbd$ if~$f=0$ and~$3^m\geq\X$ otherwise. Then~$3^m\geq R_{\rm D}$, and the bounds of Theorem~\ref{t.structure}(ii) hold, as do those of Theorem~\ref{t.structure}(iii) if~$f\neq0$. By~\eqref{e.ind.gauge}, the solution~$u$ of the first problem in~\eqref{e.main.BVPs} solves the first equation of Theorem~\ref{t.dirichlet}; let~$w\in g+H^1_0(\cu_m)$ solve the second. That theorem, applied with~$s=1$ if~$f=0$, gives its estimate for~$u-w$, whose right side is that of the estimate of~(ii).

If~$f=0$, then~$w=\uhom$ because both functions are harmonic with boundary values~$g$, and this is the estimate of~(i). Otherwise, $w-\uhom\in H^1_0(\cu_m)$ and
\begin{equation*}
-\Delta(w-\uhom)=\Bigl(\frac{\bar\rho}{\sigma_{n(m)}}-\frac1{\ahom}\Bigr)f
\quad\mbox{in }\cu_m\,.
\end{equation*}
By Theorem~\ref{t.structure}(i) and the lower bound for~$r_{n(m)}$ in~\eqref{e.ind.stage}, and since~$\ahom\geq\nf14$,
\begin{equation*}
\Bigl|\frac{\bar\rho}{\sigma_{n(m)}}-\frac1{\ahom}\Bigr|\leq Cr_{n(m)}^{-\nf\tau2}\leq C3^{-\tau m/4}\,.
\end{equation*}
Testing the equation with~$w-\uhom$ and using Poincar\'e's inequality in~$\cu_m$, we obtain
\begin{equation*}
3^{-m}\|w-\uhom\|_{\L^2(\cu_m)}\leq C3^{-\tau m/4}\,3^m\|f\|_{\L^2(\cu_m)}\,.
\end{equation*}
As~$\gamma\leq\nf\tau4$ by~\eqref{e.main.rate}, this bound, the bound for~$u-w$ and the triangle inequality give the estimate of~(ii), and its variant for a source in~$H^1(\cu_m)$.
\end{proof}

\part{Proofs}

\section{Preliminaries}
\label{s.prelim}

This section proves the facts which the proofs of Part~II share, on the drift on integer cubes (Lemma~\ref{l.drift}), coarse-grained matrices (Lemma~\ref{l.cg}), changes of gauge (Lemma~\ref{l.gauge}) and equations with a drift in~$L^{2d}$ (Lemma~\ref{l.rough}), and makes precise the local rules and the good events of Section~\ref{s.induction}.

\subsection{Standing assumptions and notation}
\label{ss.prelim.notation}

We fix the assumptions and conventions of Part~II. Throughout Part~II, the assumptions~\ref{a.stationary}--\ref{a.symmetry} hold with~$\lambda=1$, the parameters are those of Definition~\ref{d.parameters}, and we use the ellipticity condition~\ref{a.elliptic} in the form~\eqref{e.ellipticity.sk}, with~$\Lambda\leq1+c_0$, as in Subsection~\ref{ss.ind.parameters}. An inequality holds \emph{for the base scale large} in the sense of that subsection, and Subsection~\ref{ss.params.base} states the convention on what the base scale absorbs, which we use throughout Part~II. We keep the notation of Subsections~\ref{ss.assumptions} and~\ref{ss.ind.parameters}. A \emph{coefficient field} on a set is a measurable field~$\mathbf c$ of~$d\times d$ matrices; as in Subsection~\ref{ss.ind.cg}, its symmetric and skew-symmetric parts are~$\s_{\mathbf c}$ and~$\k_{\mathbf c}$, and those of~$\a$ are~$\s$ and~$\k$.

\paragraph{Measurability and covariance.}
Every object, every event and every test which we construct is obtained from the environment, and from objects constructed before it, by canonical choices: explicit formulas, minimizers and solutions of Dirichlet problems which are unique, and fixed orderings, such as that of the generations. Such an object is a Borel function of the restrictions of its inputs to the region which its locality statement names, and it is covariant under the integer translations and the signed permutations; Subsection~\ref{ss.prelim.local} specifies the topologies and the two actions. In particular, an event determined by~$\omega_m$ in a set belongs to the~$\sigma$-algebra generated by the restriction of~$\omega_m$ to this set, the events of a family indexed by~$\Zd$ are re-indexed by the two actions, and a construction which reads its inputs within distance~$R'$ of a set satisfies the hypotheses of Lemma~\ref{l.compose}. The verification is routine in each case, and we do not repeat it.

\subsection{The drift on integer cubes}
\label{ss.prelim.drift}

We bound the drift~$\b_m$ and its increments on the integer cubes (Lemma~\ref{l.drift}). Since~$\lambda=1$, the bound~\eqref{e.increments} has the amplitude~$\eta\,3^{-\alpha m}$. For~$m\in\N_0$ and~$z\in\Zd$, the cube~$z+\cu_m$ lies in~$z+\cu_{m+1}$ and has~$3^{-d}$ times its volume. Since~$3^{\nf12-\alpha}\leq1$, the bound~\eqref{e.increments} at the index~$m+1$ therefore gives
\begin{equation}
\label{e.increments.m}
\|\b_{m+1}-\b_m\|_{\L^{2d}(z+\cu_m)}\leq\O_{\Gamma_1}\bigl(\eta\,3^{-\alpha m}\bigr)\,.
\end{equation}

\begin{lemma}[The drift on integer cubes]
\label{l.drift}
There exists a constant~$C_\b(d)<\infty$ such that, for all integers~$0\leq m<m'$ and every~$z\in\Zd$,
\begin{equation*}
\|\b_m\|_{\L^{2d}(z+\cu_{m+2})}\leq\O_{\Gamma_1}\bigl(C_\b\,\eta\bigr)
\end{equation*}
and
\begin{equation*}
\|\b_{m'}-\b_m\|_{\L^{2d}(z+\cu_m)}\leq\O_{\Gamma_1}\bigl(C_\b\,\eta\,3^{-\alpha m}\bigr)\,.
\end{equation*}
\end{lemma}

\begin{proof}
We pass through the moments. For a random variable~$Y\geq0$ and~$A\geq0$,
\begin{equation}
\label{e.drift.moments}
\begin{aligned}
Y\leq\O_{\Gamma_1}(A)
\quad&\implies\quad
\E\bigl[Y^p\bigr]^{\nf1p}\leq2pA\quad\mbox{for every }p\geq1\,,
\\
\E\bigl[Y^p\bigr]^{\nf1p}\leq pA\quad\mbox{for every }p\geq2d
\quad&\implies\quad
Y\leq\O_{\Gamma_1}(2edA)\,.
\end{aligned}
\end{equation}
The first implication follows by integrating the tail, the second from Markov's inequality at the order~$p=2dt$, $t\geq1$. By the second, it suffices that, for every~$p\geq2d$, the two norms of the statement have moments~$\E[\,\cdot^{\,p}]^{\nf1p}$ of at most~$3p\eta$ and~$3p\eta\,3^{-\alpha m}$; then the lemma holds with~$C_\b=6ed$.

Fix~$p\geq2d$ and a piece~$\b_l-\b_{l-1}$ of the drift, $l\geq0$. For~$k\geq l$, since~$3^{k-l}$ is odd, the cube~$z+\cu_k$ is tiled, up to a null set, by the cubes~$z'+\cu_l$ with~$z'\in z+3^l\Zd$ which it contains, and the power~$2d$ of the norm of the piece in~$\L^{2d}(z+\cu_k)$ is the average of these powers over the tiles. Since~$p/2d\geq1$, the triangle inequality in~$L^{p/2d}(\P)$, the bound~\eqref{e.increments} and the first implication of~\eqref{e.drift.moments} give
\begin{equation*}
\E\Bigl[\|\b_l-\b_{l-1}\|_{\L^{2d}(z+\cu_k)}^p\Bigr]^{\nf1p}\leq\max_{z'}\,\E\Bigl[\|\b_l-\b_{l-1}\|_{\L^{2d}(z'+\cu_l)}^p\Bigr]^{\nf1p}\leq2p\eta\,3^{-\alpha l}\,.
\end{equation*}
We sum this bound over the pieces of~$\b_m=\sum_{l=0}^m(\b_l-\b_{l-1})$, on the cube~$z+\cu_{m+2}$. Since~$\alpha>1$, the first norm of the statement has a moment of at most
\begin{equation*}
\sum_{l\geq0}2p\eta\,3^{-\alpha l}\leq3p\eta\,.
\end{equation*}
For~$l>m$, the ratio of the volumes gives~$\|\b_l-\b_{l-1}\|_{\L^{2d}(z+\cu_m)}\leq3^{\nf{(l-m)}2}\|\b_l-\b_{l-1}\|_{\L^{2d}(z+\cu_l)}$. Summing over the pieces of~$\b_{m'}-\b_m$, we bound the moment of the second norm by
\begin{equation*}
\sum_{l>m}3^{\frac{l-m}2}\,2p\eta\,3^{-\alpha l}\leq3p\eta\,3^{-\alpha m}\,. \qedhere
\end{equation*}
\end{proof}

\subsection{Coarse-grained matrices}
\label{ss.prelim.cg}

We make the definitions of Subsection~\ref{ss.ind.cg} precise and prove the properties which we use, following~\cite[Chapter~10]{AKM} and~\cite[Section~2.1]{ABK}; part~(c) of Lemma~\ref{l.cg} is the inequality~$\bfA_*(U)\leq\bfA(U)$ in~\cite[(2.38)]{ABK}. For a coefficient field~$\mathbf c$ with~$\s_{\mathbf c}$ positive definite, the matrix~$\bfA_{\mathbf c}$ of that subsection is, in block form,
\begin{equation}
\label{e.cg.block}
\bfA_{\mathbf c}=
\begin{pmatrix}
\s_{\mathbf c}+\k_{\mathbf c}^t\s_{\mathbf c}^{-1}\k_{\mathbf c} & -\k_{\mathbf c}^t\s_{\mathbf c}^{-1}\\
-\s_{\mathbf c}^{-1}\k_{\mathbf c} & \s_{\mathbf c}^{-1}
\end{pmatrix}\,.
\end{equation}
For~$X=(X_1,X_2)\in\R^{2d}$, its quadratic form is
\begin{equation}
\label{e.cg.form}
X\cdot\bfA_{\mathbf c}X=X_1\cdot\s_{\mathbf c}X_1+(X_2-\k_{\mathbf c}X_1)\cdot\s_{\mathbf c}^{-1}(X_2-\k_{\mathbf c}X_1)\,,
\end{equation}
and since~$X_1\cdot\k_{\mathbf c}X_1=0$, it can also be written as
\begin{equation}
\label{e.cg.square}
X\cdot\bfA_{\mathbf c}X=2X_1\cdot X_2+\bigl|\s_{\mathbf c}^{-\nf12}(X_2-\mathbf cX_1)\bigr|^2\,.
\end{equation}

\begin{definition}[Coarse-grained matrices]
\label{d.cg}
Let~$U\subseteq\Rd$ be a bounded Lipschitz domain, and let~$\mathbf c$ be a bounded coefficient field on~$U$ whose symmetric part is uniformly positive definite. Let
\begin{equation*}
L^2_{\mathrm{sol},0}(U)\coloneqq\Bigl\{\mathbf g\in L^2(U;\Rd)\,:\,\int_U\mathbf g\cdot\nabla\phi=0\ \ \mbox{for every }\phi\in H^1(U)\Bigr\}\,.
\end{equation*}
The \emph{coarse-grained matrix}~$\bfA(U;\mathbf c)$ is the symmetric~$2d\times2d$ matrix such that, for every~$P\in\R^{2d}$,
\begin{equation}
\label{e.cg.def}
\tfrac12P\cdot\bfA(U;\mathbf c)P
=\min\Bigl\{\fint_U\tfrac12X\cdot\bfA_{\mathbf c}X\,:\,X\in P+\nabla H^1_0(U)\times L^2_{\mathrm{sol},0}(U)\Bigr\}\,.
\end{equation}
The fields~$X$ in the set on the right are called \emph{admissible at~$P$}. The matrix~$\mathbf B_\sigma$ and the excesses~$\mathcal E(\bfA;\sigma)$ and~$\mathcal E(U;\mathbf c,\sigma)$ relative to~$\sigma>0$ are those of Subsection~\ref{ss.ind.cg}.
\end{definition}

\begin{lemma}[Properties of coarse-grained matrices]
\label{l.cg}
Let~$U$ and~$\mathbf c$ be as in Definition~\ref{d.cg}, and let~$P=(p,q)\in\R^{2d}$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Minimizer.} The minimum in~\eqref{e.cg.def} is attained at a unique field~$X=(X_1,X_2)$, and there exist~$u,v\in H^1(U)$ such that
\begin{equation}
\label{e.cg.minimizer}
X_1=\nabla u+\nabla v\,,
\qquad
X_2=\mathbf c\nabla u-\mathbf c^t\nabla v\,,
\qquad
\nabla\cdot\mathbf c\nabla u=0=\nabla\cdot\mathbf c^t\nabla v\quad\mbox{in }U\,.
\end{equation}
Every field~$X$ which is admissible at~$P$ satisfies~$\fint_UX_1\cdot X_2=p\cdot q$ and
\begin{equation}
\label{e.cg.energy}
\fint_UX\cdot\bfA_{\mathbf c}X=2p\cdot q+\fint_U\bigl|\s_{\mathbf c}^{-\nf12}(X_2-\mathbf cX_1)\bigr|^2\,.
\end{equation}
In particular,
\begin{equation*}
P\cdot\bfA(U;\mathbf c)P=2p\cdot q+4\fint_U\nabla v\cdot\s_{\mathbf c}\nabla v\,.
\end{equation*}
\item \emph{Subadditivity.} If~$U_1,\ldots,U_N\subseteq U$ are disjoint bounded Lipschitz domains which cover~$U$ up to a set of measure zero, then
\begin{equation*}
\bfA(U;\mathbf c)\leq\sum_{i=1}^N\frac{|U_i|}{|U|}\,\bfA(U_i;\mathbf c)\,.
\end{equation*}
\item \emph{Inversion.} Let~$\sigma>0$. The matrix~$\bfA(U;\mathbf c)$ is positive definite, and its normalization by~$\mathbf B_\sigma$ dominates the inverse of this normalization with the two components exchanged:
\begin{equation}
\label{e.cg.inversion}
(q,p)\cdot\bigl(\mathbf B_\sigma^{-\nf12}\bfA(U;\mathbf c)\mathbf B_\sigma^{-\nf12}\bigr)^{-1}(q,p)\leq P\cdot\mathbf B_\sigma^{-\nf12}\bfA(U;\mathbf c)\mathbf B_\sigma^{-\nf12}P\,.
\end{equation}
Consequently,
\begin{equation*}
\bigl(1+\mathcal E(U;\mathbf c,\sigma)\bigr)^{-1}\mathbf B_\sigma\leq\bfA(U;\mathbf c)\leq\bigl(1+\mathcal E(U;\mathbf c,\sigma)\bigr)\mathbf B_\sigma\,.
\end{equation*}
If~$\mathbf c$ is a random coefficient field and~$\bfA(U;\mathbf c)$ is integrable, then both assertions also hold with~$\E[\bfA(U;\mathbf c)]$ in place of~$\bfA(U;\mathbf c)$, and the excess of this matrix in place of~$\mathcal E(U;\mathbf c,\sigma)$.
\item \emph{Transposition.} The matrix~$\bfA(U;\mathbf c^t)$ is the conjugate of~$\bfA(U;\mathbf c)$ by~$\operatorname{diag}(\Id,-\Id)$, which reverses the second component. Hence~$\mathcal E(U;\mathbf c^t,\sigma)=\mathcal E(U;\mathbf c,\sigma)$ for every~$\sigma>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The admissible fields form a closed affine subspace of~$L^2(U;\R^{2d})$, and the integrand in~\eqref{e.cg.def} is comparable to~$|X|^2$. So the minimizer exists, is unique and depends linearly on~$P$, and the minimum is a quadratic form in~$P$. Let~$X=(p+\nabla\phi,q+\mathbf g)$ be admissible at~$P$. The fields~$\nabla\phi$ and~$\mathbf g$ have mean zero, the second because the coordinate functions belong to~$H^1(U)$, and they are orthogonal in~$L^2(U)$. Therefore~$\fint_UX_1\cdot X_2=p\cdot q$, and averaging~\eqref{e.cg.square} gives~\eqref{e.cg.energy}.

Now let~$X$ be the minimizer. The first variation of~\eqref{e.cg.def} is
\begin{equation}
\label{e.cg.firstvar}
\int_U\bfA_{\mathbf c}X\cdot Y=0
\quad\mbox{for every }Y\in\nabla H^1_0(U)\times L^2_{\mathrm{sol},0}(U)\,.
\end{equation}
By~\eqref{e.cg.block}, the second component of~$\bfA_{\mathbf c}X$ is~$\s_{\mathbf c}^{-1}(X_2-\k_{\mathbf c}X_1)$, and by~\eqref{e.cg.firstvar} with~$Y=(0,\mathbf g)$ it is orthogonal to~$L^2_{\mathrm{sol},0}(U)$, whose orthogonal complement is~$\nabla H^1(U)$, closed by the Poincar\'e--Wirtinger inequality. So this component and~$X_1$ are gradients: for some~$u,v\in H^1(U)$,
\begin{equation*}
X_1=\nabla u+\nabla v
\qand
\s_{\mathbf c}^{-1}(X_2-\k_{\mathbf c}X_1)=\nabla u-\nabla v\,.
\end{equation*}
Solving for~$X_2$ gives the second formula of~\eqref{e.cg.minimizer}, and then, by~\eqref{e.cg.block},
\begin{equation*}
\bfA_{\mathbf c}X=\bigl(\mathbf c\nabla u+\mathbf c^t\nabla v\,,\ \nabla u-\nabla v\bigr)\,.
\end{equation*}
The first component of this field is divergence-free in~$U$, by~\eqref{e.cg.firstvar} with~$Y=(\nabla\phi,0)$, and so is~$X_2$, because~$X_2\in q+L^2_{\mathrm{sol},0}(U)$. Their sum and their difference give the two equations of~\eqref{e.cg.minimizer}. Finally~$X_2-\mathbf cX_1=-2\s_{\mathbf c}\nabla v$, and~\eqref{e.cg.energy} gives the formula for~$P\cdot\bfA(U;\mathbf c)P$.

(b) Let~$X$ be the field on~$U$ which equals, on each~$U_i$, the minimizer for~$U_i$ at~$P$. It is admissible at~$P$: the zero extensions of the functions~$\phi$ of the pieces add up to an element of~$H^1_0(U)$, and the fields~$\mathbf g$ form an element of~$L^2_{\mathrm{sol},0}(U)$, since functions in~$H^1(U)$ restrict to functions in~$H^1(U_i)$. Its energy on~$U$ is the average of those of the pieces with the weights~$|U_i|/|U|$.

(c) Let~$X,X'\in\R^{2d}$. At every point of~$U$,
\begin{equation}
\label{e.cg.pointwise}
X_1\cdot X_2'+X_1'\cdot X_2=X_1\cdot(X_2'-\k_{\mathbf c}X_1')+X_1'\cdot(X_2-\k_{\mathbf c}X_1)\leq\bigl(X\cdot\bfA_{\mathbf c}X\bigr)^{\nf12}\bigl(X'\cdot\bfA_{\mathbf c}X'\bigr)^{\nf12}\,.
\end{equation}
The terms with~$\k_{\mathbf c}$ cancel, and the inequality is that of Cauchy and Schwarz, by~\eqref{e.cg.form}. We apply~\eqref{e.cg.pointwise} to the minimizers~$X$ and~$X'$ at~$P$ and~$P'=(p',q')$. As in~(a), $\fint_UX_1\cdot X_2'=p\cdot q'$ and~$\fint_UX_1'\cdot X_2=p'\cdot q$. Averaging over~$U$ and using the Cauchy--Schwarz inequality again gives
\begin{equation}
\label{e.cg.duality}
\bigl|p\cdot q'+p'\cdot q\bigr|\leq\bigl(P\cdot\bfA(U;\mathbf c)P\bigr)^{\nf12}\bigl(P'\cdot\bfA(U;\mathbf c)P'\bigr)^{\nf12}
\quad\mbox{for all }P,P'\in\R^{2d}\,.
\end{equation}
If~$\mathbf c$ is random, the expectation and the Cauchy--Schwarz inequality once more give~\eqref{e.cg.duality} for~$\E[\bfA(U;\mathbf c)]$, and the rest of the argument is the same for both matrices.

With~$P'=(q,p)$, the left side of~\eqref{e.cg.duality} is~$|P|^2$, so the matrix~$\bfA(U;\mathbf c)$ is positive definite. The left side does not change if~$P$ and~$P'$ are replaced by~$\mathbf B_\sigma^{-\nf12}P$ and~$\mathbf B_\sigma^{-\nf12}P'$, so~\eqref{e.cg.duality} also holds for the normalized matrix~$\mathbf B_\sigma^{-\nf12}\bfA(U;\mathbf c)\mathbf B_\sigma^{-\nf12}$. For this matrix, the supremum over~$P'$ of the square of~$p\cdot q'+p'\cdot q$, divided by the quadratic form at~$P'$, is the left side of~\eqref{e.cg.inversion}. Finally, the normalized matrix is at most~$1+\mathcal E(U;\mathbf c,\sigma)$ times the identity, by~\eqref{e.ind.excess}, so its inverse is at least the reciprocal of this number times the identity, and~\eqref{e.cg.inversion} gives the lower bound.

(d) The field~$\mathbf c^t$ has the skew-symmetric part~$-\k_{\mathbf c}$, so by~\eqref{e.cg.block} the matrix~$\bfA_{\mathbf c^t}$ is the conjugate of~$\bfA_{\mathbf c}$ by~$\operatorname{diag}(\Id,-\Id)$, and the map~$(X_1,X_2)\mapsto(X_1,-X_2)$ sends the fields admissible at~$(p,q)$ onto those admissible at~$(p,-q)$. This gives the first assertion. The second follows because~$\operatorname{diag}(\Id,-\Id)$ is orthogonal and commutes with~$\mathbf B_\sigma$.
\end{proof}

\subsection{Changes of gauge}
\label{ss.prelim.gauge}

The next lemma states the product rule~\eqref{e.gauge} with the regularity under which we use it, and the general form of the rule~\eqref{e.ideas.update} for a change of the pair. Since~$2d>d$, the elements of~$W^{1,2d}_{\rm loc}(V)$ are continuous, by Morrey's inequality, and we always take their continuous representatives.

\begin{lemma}[Gauge transformations]
\label{l.gauge}
Let~$V\subseteq\Rd$ be open, let~$\a$ be a bounded coefficient field on~$V$, and let~$\b'\in L^{2d}_{\rm loc}(V;\Rd)$. For a function~$\rho\in W^{1,2d}_{\rm loc}(V)$ and a field~$\h\in W^{1,2d}_{\rm loc}(V;\R^{d\times d}_{\rm skew})$ of skew-symmetric matrices, let
\begin{equation}
\label{e.gauge.def}
\a_{\rho,\h}\coloneqq\rho\a-\h
\qand
\ee_{\rho,\h}(\b')\coloneqq\a^t\nabla\rho+\rho\b'-\nabla\cdot\h\,.
\end{equation}
\begin{enumerate}[label=(\roman*)]
\item For every~$u\in H^1_{\rm loc}(V)$, in the sense of distributions in~$V$,
\begin{equation}
\label{e.gauge.identity}
\rho\bigl(-\nabla\cdot\a\nabla u+\b'\cdot\nabla u\bigr)=-\nabla\cdot\a_{\rho,\h}\nabla u+\ee_{\rho,\h}(\b')\cdot\nabla u
\end{equation}
and
\begin{equation*}
\nabla\cdot\bigl(\a^t\nabla\rho+\rho\b'\bigr)=\nabla\cdot\ee_{\rho,\h}(\b')\,,
\end{equation*}
where the left side of the first identity is the distribution
\begin{equation*}
\varphi\mapsto\int_V\bigl(\a\nabla u\cdot\nabla(\rho\varphi)+\rho\varphi\,\b'\cdot\nabla u\bigr)\,,
\qquad\varphi\in C^\infty_c(V)\,.
\end{equation*}
\item Let~$(\rho_-,\h_-)$ and~$(\rho_+,\h_+)$ be such pairs with~$\rho_->0$ in~$V$, and~$\b_-,\b_+\in L^{2d}_{\rm loc}(V;\Rd)$. Let
\begin{equation*}
\chi\coloneqq\frac{\rho_+}{\rho_-}
\qand
\jj\coloneqq\h_+-\chi\h_-\,.
\end{equation*}
Then~$\chi\in W^{1,2d}_{\rm loc}(V)$, $\jj\in W^{1,2d}_{\rm loc}(V;\R^{d\times d}_{\rm skew})$,
\begin{equation*}
\a_{\rho_+,\h_+}=\chi\,\a_{\rho_-,\h_-}-\jj
\end{equation*}
and
\begin{equation}
\label{e.gauge.change}
\ee_{\rho_+,\h_+}(\b_+)=\chi\,\ee_{\rho_-,\h_-}(\b_-)+\bigl(\a_{\rho_-,\h_-}^t\nabla\chi-\nabla\cdot\jj\bigr)+\rho_+(\b_+-\b_-)\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let~$\varphi\in C^\infty_c(V)$. We expand~$\nabla(\rho\varphi)$ on the left side and insert~\eqref{e.gauge.def} on the right; all the integrals converge, by H\"older's inequality. The terms without~$\h$ cancel, and~\eqref{e.gauge.identity} reduces to
\begin{equation}
\label{e.gauge.parts}
\int_V\h\nabla u\cdot\nabla\varphi=-\int_V\varphi\,(\nabla\cdot\h)\cdot\nabla u\,.
\end{equation}
For smooth~$u$ this is an integration by parts, in which the term with~$\sum_{i,k}\h_{ik}\partial_i\partial_ku$ vanishes because~$\h$ is skew-symmetric; and both sides of~\eqref{e.gauge.parts} are continuous in~$u\in H^1_{\rm loc}(V)$. The second identity says that~$\nabla\cdot(\nabla\cdot\h)=0$, which is true for the same reason.

(ii) Products of elements of~$W^{1,2d}_{\rm loc}(V)$, and quotients by positive ones, belong to this space and obey the product rule; this gives the regularity of~$\chi$ and~$\jj$. Substituting~$\rho_+=\chi\rho_-$ and~$\h_+=\chi\h_-+\jj$ in~$\rho_+\a-\h_+$ gives the first identity. For the second, the divergence of a matrix field is taken by columns, as in~\eqref{e.gauge}, so~$\nabla\cdot(\chi\h_-)=\chi\,\nabla\cdot\h_-+\h_-^t\nabla\chi$, and the same substitution gives
\begin{equation*}
\ee_{\rho_+,\h_+}(\b_+)-\chi\,\ee_{\rho_-,\h_-}(\b_-)=\bigl(\rho_-\a-\h_-\bigr)^t\nabla\chi-\nabla\cdot\jj+\rho_+(\b_+-\b_-)\,,
\end{equation*}
in which~$\rho_-\a-\h_-=\a_{\rho_-,\h_-}$.
\end{proof}

\subsection{Equations with rough coefficients}
\label{ss.prelim.rough}

The construction solves Dirichlet problems for the operators~$-\nabla\cdot\mathbf c\nabla+\ee\cdot\nabla$ and their adjoints, in which~$\mathbf c$ is a gauged coefficient and the drift~$\ee\in L^{2d}$ need not be small. The next lemma adapts the weak maximum principle of~\cite[Theorem~8.1]{GilbargTrudinger} to the operators themselves, without a source, and the Calder\'on--Zygmund estimate for a perturbation of the Laplacian to both; where the coefficient is close to a constant, the latter puts the bounded solutions of adjoint equations, which become factors of the density, in~$W^{1,2d}_{\rm loc}$. The hypothesis~\eqref{e.rough.hyp} is adapted to gauged coefficients: if~$\rho>0$ and~$\h$ are continuous, then in a small ball~$\rho\a-\h$ is close to a constant multiple of~$\a$, which is close to the identity, plus a constant skew-symmetric matrix, which does not contribute to the operator.

\begin{lemma}[Equations with rough coefficients]
\label{l.rough}
\leavevmode
\begin{enumerate}[label=(\roman*),beginpenalty=10000]
\item Let~$U$ be a bounded Lipschitz domain, let~$\mathbf c$ be a bounded coefficient field on~$U$ whose symmetric part is uniformly positive definite, and let~$\ee\in L^{2d}(U;\Rd)$. For all~$g\in H^1(U)$ and~$f\in H^{-1}(U)$, there exists a unique~$u\in g+H^1_0(U)$ such that
\begin{equation}
\label{e.rough.primal}
-\nabla\cdot\mathbf c\nabla u+\ee\cdot\nabla u=f\quad\mbox{in }U\,.
\end{equation}
If~$f=0$ and~$(g-a)_+\in H^1_0(U)$ for some~$a\in\R$, then~$u\leq a$ in~$U$. Also, there exists a unique~$v\in1+H^1_0(U)$ such that
\begin{equation}
\label{e.rough.adjoint}
\nabla\cdot\bigl(\mathbf c^t\nabla v+v\,\ee\bigr)=0\quad\mbox{in }U\,.
\end{equation}
\item There exists~$c_2(d)\in(0,\nf12]$ such that the following holds. Let~$B_r=B_r(x_0)$ be a ball, $\kappa>0$, and~$\mathbf k_0$ a constant skew-symmetric matrix. Let~$\mathbf c$ be a coefficient field on~$B_r$ such that
\begin{equation}
\label{e.rough.hyp}
\bigl|\mathbf c-\kappa(\Id+\mathbf k_0)\bigr|\leq c_2\kappa\quad\mbox{in }B_r\,,
\end{equation}
and let~$\ee,F\in L^{2d}(B_r;\Rd)$ and~$f\in L^d(B_r)$. Suppose that either~$u\in H^1(B_r)$ solves
\begin{equation*}
-\nabla\cdot\mathbf c\nabla u+\ee\cdot\nabla u=\nabla\cdot F+f\quad\mbox{in }B_r\,,
\end{equation*}
or~$u\in H^1(B_r)\cap L^\infty(B_r)$ solves
\begin{equation*}
-\nabla\cdot\bigl(\mathbf c^t\nabla u+u\,\ee\bigr)=\nabla\cdot F+f\quad\mbox{in }B_r\,.
\end{equation*}
Then~$\nabla u\in L^{2d}(B_{r/2})$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of~\textup{(i)}]
The maximum principle needs no smallness of~$\ee$ and gives uniqueness; existence then follows from the Fredholm alternative.

Let~$u\in g+H^1_0(U)$ solve~\eqref{e.rough.primal} with~$f=0$, where~$(g-a)_+\in H^1_0(U)$, and suppose that the essential supremum of~$u$ is larger than~$a$. For a level~$a'\geq a$ below this supremum, the truncation~$(u-a')_+$ belongs to~$H^1_0(U)$, because its trace on~$\partial U$ is at most that of~$(g-a)_+$, and its gradient is~$\nabla u$ on the set~$\{u>a'\}$ and vanishes elsewhere. Testing the equation with this truncation, and using the inequalities of H\"older and Sobolev, we obtain
\begin{equation}
\label{e.rough.trunc}
\begin{aligned}
\int_U\nabla(u-a')_+\cdot\mathbf c\nabla(u-a')_+
&=-\int_U(u-a')_+\,\ee\cdot\nabla(u-a')_+
\\
&\leq C(d)\,\bigl\|\indc_{\{u>a',\,\nabla u\neq0\}}\ee\bigr\|_{L^d(U)}\,\|\nabla(u-a')_+\|_{L^2(U)}^2\,.
\end{aligned}
\end{equation}
The left side is at least a positive multiple of~$\|\nabla(u-a')_+\|_{L^2(U)}^2$, by the lower bound for the symmetric part of~$\mathbf c$. As~$a'$ increases to this supremum, the measure of the set~$\{u>a',\,\nabla u\neq0\}$ tends to zero, because~$\nabla u=0$ almost everywhere on a level set of~$u$, and so does the norm of~$\ee$ on the right. For~$a'$ close to it, \eqref{e.rough.trunc} forces~$(u-a')_+=0$, a contradiction. Hence~$u\leq a$.

Applied to~$w$ and to~$-w$ with~$g=0$ and~$a=0$, this shows that the operator is injective on~$H^1_0(U)$. In its weak form, the operator pairs~$w\in H^1(U)$ with~$\varphi\in H^1_0(U)$ by
\begin{equation*}
\int_U\mathbf c\nabla w\cdot\nabla\varphi+\int_U\varphi\,\ee\cdot\nabla w\,,
\end{equation*}
and both integrals are bounded bilinear forms, by the same inequalities. On~$H^1_0(U)$, the first integral defines an invertible operator into~$H^{-1}(U)$, by the Lax--Milgram lemma, and the second a compact one, because~$w\mapsto\ee\cdot\nabla w$ is bounded from this space into~$L^{2d/(d+1)}(U)$, and the embedding of~$H^1_0(U)$ into the dual~$L^{2d/(d-1)}(U)$ of the latter is compact. By the Fredholm alternative, the sum of the two operators, which is injective, is invertible, and so is its adjoint. This gives the solution of~\eqref{e.rough.primal}, and that of~\eqref{e.rough.adjoint}: a function~$v=1+w$ with~$w\in H^1_0(U)$ solves~\eqref{e.rough.adjoint} if and only if
\begin{equation*}
\int_U\mathbf c\nabla\varphi\cdot\nabla w+\int_Uw\,\ee\cdot\nabla\varphi=-\int_U\ee\cdot\nabla\varphi
\quad\mbox{for every }\varphi\in H^1_0(U)\,,
\end{equation*}
and the right side is a bounded functional of~$\varphi$.
\end{proof}

\begin{proof}[Proof of~\textup{(ii)}]
A cutoff of~$u$ solves a perturbation of Poisson's equation. Because of the drift term, the Calder\'on--Zygmund estimate for it lowers~$\nf1p$ only by~$\nf1{2d}$, and we apply it~$d-1$ times.

We first fix~$c_2$. The operator~$\nabla(-\Delta)^{-1}\nabla\cdot$ sends a field in~$L^2(\Rd;\Rd)$ to minus its orthogonal projection onto the gradients. It is a matrix of products of Riesz transforms, so its norm on~$L^p(\Rd;\Rd)$ is bounded uniformly in~$p\in[2,2d]$, by~\cite[Chapter~III, \S1]{Stein} and the Riesz--Thorin theorem. Let~$c_2$ be half the reciprocal of a bound for these norms; as the norm on~$L^2$ is one, $c_2\leq\nf12$.

We claim that, if~$\mathbf c$ is a coefficient field on~$\Rd$ with~$|\mathbf c-\Id|\leq c_2$, and if~$w\in H^1(\Rd)$ and~$G\in L^2\cap L^p(\Rd;\Rd)$, for some~$p\in[2,2d]$, satisfy
\begin{equation}
\label{e.rough.CZ}
-\nabla\cdot\mathbf c\nabla w=\nabla\cdot G\quad\mbox{in }\Rd\,,
\end{equation}
then~$\nabla w\in L^p(\Rd)$. Indeed, the equation says that
\begin{equation*}
-\Delta w=\nabla\cdot\bigl((\mathbf c-\Id)\nabla w+G\bigr)\quad\mbox{in }\Rd\,,
\end{equation*}
so the difference of~$\nabla w$ and the image of the field~$(\mathbf c-\Id)\nabla w+G$ under~$\nabla(-\Delta)^{-1}\nabla\cdot$ is the gradient of a harmonic function. It belongs to~$L^2(\Rd)$, so it vanishes. Thus~$\nabla w$ is a fixed point in~$L^2$ of the map~$H\mapsto\nabla(-\Delta)^{-1}\nabla\cdot\bigl((\mathbf c-\Id)H+G\bigr)$, which is a contraction on~$L^2$ and on~$L^p$, by the choice of~$c_2$. Its iterates starting from zero converge in both spaces, and their limit is~$\nabla w$.

We reduce to the first equation with~$\kappa=1$ and~$\mathbf k_0=0$. A bounded solution of the second equation solves the first without drift, for the field~$\mathbf c^t$, which satisfies~\eqref{e.rough.hyp} with~$-\mathbf k_0$, and with~$F+u\,\ee\in L^{2d}(B_r;\Rd)$ in place of~$F$. In the first equation, a constant skew-symmetric matrix does not contribute to the operator, so, dividing by~$\kappa$, we may replace~$\mathbf c$ by~$\kappa^{-1}\mathbf c-\mathbf k_0$ and~$(\ee,F,f)$ by~$\kappa^{-1}(\ee,F,f)$. Then~$|\mathbf c-\Id|\leq c_2$ in~$B_r$, and we extend~$\mathbf c$ by the identity outside this ball.

Let~$\nf r2\leq s'<s\leq r$, and let~$\psi\in C^\infty_c(B_s)$ be equal to one on~$B_{s'}$. Testing the equation of~$u$ with~$\psi\varphi$, for~$\varphi\in C^\infty_c(\Rd)$, we find that the function~$\psi u\in H^1(\Rd)$ satisfies
\begin{equation}
\label{e.rough.local}
-\nabla\cdot\mathbf c\nabla(\psi u)=\nabla\cdot\bigl(\psi F-u\,\mathbf c\nabla\psi\bigr)+\psi\bigl(f-\ee\cdot\nabla u\bigr)-\nabla\psi\cdot\bigl(F+\mathbf c\nabla u\bigr)\quad\mbox{in }\Rd\,.
\end{equation}
The last two terms form a function with compact support, which is minus the divergence of the gradient of its Newtonian potential; so~\eqref{e.rough.local} has the form~\eqref{e.rough.CZ}. Suppose that~$\nabla u\in L^{2d/(d-k)}(B_s)$ for some~$0\leq k\leq d-2$. Then the field~$\psi F-u\,\mathbf c\nabla\psi$ belongs to~$L^2\cap L^{2d/(d-k-1)}$, its second term by the Sobolev embedding. By H\"older's inequality, the function belongs to~$L^{2d/(d-k+1)}$, the least integrable term being~$\psi\,\ee\cdot\nabla u$. The Hardy--Littlewood--Sobolev inequality~\cite[Chapter~V, \S1]{Stein}, with the exponents~$2d/(d-k+1)$ and~$2d/(d+2)$, puts the gradient of its Newtonian potential in~$L^2\cap L^{2d/(d-k-1)}$, and the claim gives~$\nabla u=\nabla(\psi u)\in L^{2d/(d-k-1)}(B_{s'})$. Starting from~$\nabla u\in L^2(B_r)$, we reach~$\nabla u\in L^{2d}(B_{r/2})$ after~$d-1$ such steps along decreasing radii.
\end{proof}

\subsection{Local rules}
\label{ss.prelim.local}

We make precise the notion of a local rule of Subsection~\ref{ss.ind.state}, in terms of which~(\textbf{H1}) is stated, and show that a local construction turns local rules into a local rule (Lemma~\ref{l.compose}). A \emph{realization} of the environment is a sequence~$\omega=(\a,\b_0,\b_1,\ldots)$ in which~$\a$ is a coefficient field on~$\Rd$ which satisfies~\eqref{e.ellipticity} almost everywhere and~$\b_m\in L^{2d}_{\rm loc}(\Rd;\Rd)$ for every~$m$. The \emph{realization space} is the set of the realizations, each component with the topology of~$L^1_{\rm loc}$; by~\ref{a.elliptic} and~\ref{a.scale}, the environment belongs to it almost surely. For an open set~$U\subseteq\Rd$, we denote by
\begin{equation*}
\mathcal F_m(U)\quad\mbox{the~$\sigma$-algebra generated by the restriction of~$\omega_m$ to~$U$}\,,
\end{equation*}
and, for~$R\geq0$, by~$U^{(R)}$ the union of~$U$ and the set of the points at~$\ell^\infty$ distance less than~$R$ from~$U$. The group~$\Zd$ acts on the realization space by the translations~$\omega\mapsto\omega(\cdot+z)$, and the signed permutation matrices~$O$ of~\ref{a.symmetry} act by
\begin{equation*}
\omega\mapsto\bigl(O^t\a(O\,\cdot)O,\,O^t\b_0(O\,\cdot),\,O^t\b_1(O\,\cdot),\ldots\bigr)\,.
\end{equation*}

\begin{definition}[Local rules]
\label{d.local}
Let~$m\in\N_0$ and~$R\geq0$. A \emph{local rule at level~$m$ with reach~$R$} is a finite tuple of functions on the realization space, each of one of four kinds:
\begin{itemize}
\item a random field with values in~$L^1_{\rm loc}(\Rd)$, a random set being represented by its indicator function;
\item a random locally finite family of balls with marks in a fixed Polish space (generations, dates, radii, finitely many further balls), which carries the vague topology;
\item a family~$(E(y))_{y\in\Zd}$ of events;
\item a deterministic number;
\end{itemize}
which has the following two properties.
\begin{enumerate}[leftmargin=3.8em]
\item[(\textbf{Loc})] \emph{Locality.} For every bounded open set~$U$, the restrictions to~$U$ of its fields and of its families of balls are~$\mathcal F_m(U^{(R)})$-measurable, where a family of balls is restricted to its members which meet~$U$. Each of its events~$E(y)$ belongs to~$\mathcal F_m(y+2R\cu_0)$; consequently the restriction~$(E(y))_{y\in\Zd\cap U}$ of a family of events is~$\mathcal F_m(U^{(R)})$-measurable as well.
\item[(\textbf{Eqv})] \emph{Covariance.} The tuple commutes with the two actions. Under each of them, its fields transform as the components of a realization do, the balls, also those in the marks, move with their centers, the events are re-indexed accordingly, and the numbers are unchanged.
\end{enumerate}
\end{definition}

Since~$\mathcal F_m(U)$ increases with~$m$ and with~$U$, a local rule at level~$m$ with reach~$R$ is also a local rule at every level~$m'\geq m$ with every reach~$R'\geq R$. By~\ref{a.stationary} and~\ref{a.symmetry}, its law is invariant under the two actions. By~\ref{a.scale}, its restrictions to two bounded open sets at~$\ell^\infty$ distance greater than~$2R+3^m$ are independent, and so are two of its events~$E(y)$ and~$E(y')$ with~$|y-y'|_\infty>2R+3^m$.

\begin{lemma}[Composition of local rules]
\label{l.compose}
Let~$\Phi_1,\ldots,\Phi_k$ be local rules at level~$m$ with reach~$R$, and let~$R'\geq0$. Consider a map which assigns to~$(\omega_m,\Phi_1,\ldots,\Phi_k)$ a finite tuple of fields, families of balls and numbers as in Definition~\ref{d.local}. Suppose that it commutes with the integer translations and the signed permutations, and that, for every bounded open set~$U$, the restriction of the assigned tuple to~$U$ is a Borel function of the restrictions of~$\omega_m,\Phi_1,\ldots,\Phi_k$ to~$U^{(R')}$. Then the assigned tuple is a local rule at level~$m$ with reach~$R+R'$.
\end{lemma}

\begin{proof}
Let~$U$ be a bounded open set. A point at distance less than~$R$ from~$U^{(R')}$ is at distance less than~$R+R'$ from~$U$. By~(\textbf{Loc}), the restrictions of~$\omega_m$ and the~$\Phi_i$ to~$U^{(R')}$ are~$\mathcal F_m(U^{(R+R')})$-measurable, and so is the restriction of the assigned tuple to~$U$, a Borel function of them. This is~(\textbf{Loc}), as the tuple has no families of events, and~(\textbf{Eqv}) is inherited from the~$\Phi_i$ and the map.
\end{proof}

\subsection{The state and the good events}
\label{ss.prelim.state}

We complete Subsection~\ref{ss.ind.state} with the exact windows and thresholds of the good events.

\begin{definition}[State and good events]
\label{d.state}\leavevmode
\begin{enumerate}[label=(\roman*),beginpenalty=10000]
\item \emph{The state.} The state~$(\rho_n,\h_n,\sigma_n,\cB_n)$ at stage~$n\in\N_0$, with its gauged coefficient~$\a_n$, its residual~$\ee_n$, its cube coefficients~$\a_n^{\partial Q}$ and its value at stage zero, is that of Subsection~\ref{ss.ind.state}; the pending family~$\cP_n$ is that of Definition~\ref{d.records}(iii). The operations of step~$n$, listed in Subsection~\ref{ss.prop.step}, are defined in Proposition~\ref{p.contraction.step} and in Definitions~\ref{d.update}, \ref{d.records}, \ref{d.admission} and~\ref{d.install}.
\item \emph{Good events.} Let~$z\in\Zd$. The event~$\cG_0(z)$ is that
\begin{equation}
\label{e.state.zero}
\mathcal E(Q;\a,\sigma_0)\leq\eps_{0,j}
\qand
r_0\,\|\b_{m_0}\|_{\L^{2d}(Q')}\leq10^{-4}\,\eps_0L_0^{-\nf54}
\end{equation}
for every integer-centered cube~$Q\subseteq z+4r_0\cu_0$ of side length~$r_j$, $j\in\{-2,-1,0\}$, and for every cube~$Q'\subseteq z+4r_0\cu_0$ of side length~$r_0$. For~$n\geq1$,
\begin{equation}
\label{e.state.good}
\cG_n(z)=\cT_{n-1}(z)\cap\mathcal I_{n-1}(z)\cap\mathcal C_n(z)\,,
\end{equation}
where the three events are the following.
\begin{itemize}
\item The \emph{stage test}~$\cT_{n-1}(z)$ is the event~\eqref{e.prop.stagetest} of step~$n-1$.
\item The \emph{increment event}~$\mathcal I_{n-1}(z)$ is that
\begin{equation*}
\|\b_{m_n}-\b_{m_{n-1}}\|_{\L^{2d}(y+r_{n-1}\cu_0)}\leq C_\b\,\eta\,r_{n-1}^{-\alpha+2\delta_1}
\end{equation*}
for every~$y\in z+r_{n-1}\Zd$ such that the cube~$y+r_{n-1}\cu_0$ meets~$z+59.5\,r_n\cu_0$, where~$C_\b$ is the constant of Lemma~\ref{l.drift}.
\item The \emph{cap}~$\mathcal C_n(z)$ is the event that, for every~$j$ with~$\max\{0,n-9\}\leq j\leq n-1$, there are no~$N_{j+8}$ points~$w$ of~$\Zd\cap(z+59r_n\cu_0)$, at mutual~$\ell^\infty$ distance at least~$65r_j$, at all of which the failure event of Subsection~\ref{ss.ind.state},
\begin{equation}
\label{e.state.failure}
F_j(w)=\cG_j(w)^c\cup\Bigl\{\sup_{w+2r_j\cu_0}\bigl(\rho_j\vee\rho_j^{-1}\bigr)>r_j^{\delta_1}\Bigr\}\,,
\end{equation}
occurs.
\end{itemize}
\end{enumerate}
\end{definition}

\section{Hole families}
\label{s.holes}

This section constructs the holes and the removed sets of an admissible hierarchy and proves the properties~(a) and~(b) of Subsection~\ref{ss.ind.holes} (Proposition~\ref{p.enlargement} and Lemma~\ref{l.holes}); property~(c) is the subject of Section~\ref{s.perforated}. The estimates of that section require unions of balls of a regular shape, which the unions~$B_\theta[\cH]$ are not: a small ball may touch a much larger one from outside, or sit in any position near the edge along which two large spheres meet. We therefore work with \emph{attached unions} (Definition~\ref{d.attached}), in which a ball either stays away from the balls of the higher generations or meets them only in a controlled position, and we build them in two ways: as \emph{fixed obstacles} (Proposition~\ref{p.fixed}), of which the holes are connected components, and by a rule which never uncovers a ball (Proposition~\ref{p.enlargement}), because the removed sets must increase with the stage. Lemma~\ref{l.quotient} provides cutoffs which are constant on each ball of a family.

\subsection{Admissible hierarchies}
\label{ss.holes.hier}

We fix the constants of the section and prove the consequences of admissibility on which the constructions rest (Lemma~\ref{l.hierarchy}). The constructions involve the dimensional constants
\begin{equation}
\label{e.Crad}
C_{\rm rad}\coloneqq2(12^d+3)
\end{equation}
and
\begin{equation}
\label{e.enl.Cattach}
M\coloneqq4\sqrt{2(d+1)}+2\,,
\qquad
C_{\rm attach}\coloneqq M^J\,,
\end{equation}
where~$J(d)\geq2d$ is an integer such that the unit sphere of~$\Rd$ does not contain more than~$J$ points at mutual distances greater than~$(33\sqrt d\,(d+1))^{-1}$; thus~$C_{\rm attach}\geq C_{\rm rad}$. The separation~$R_{\rm sep}(d)$ of Subsection~\ref{ss.ind.holes} is chosen after these constants and after the thresholds~$c_\star,R_\star,g_\star,v_\star$ of Section~\ref{s.perforated}, so large that
\begin{equation}
\label{e.Rsep}
R_{\rm sep}\geq10^9\sqrt d\,C_{\rm rad}C_{\rm attach}
\qand
\frac{R_{\rm sep}}{2C_{\rm rad}C_{\rm attach}}-1\geq R_\star\,.
\end{equation}
The base scale is then so large (Lemma~\ref{l.entrance}) that
\begin{equation}
\label{e.gamma.star}
\gamma_*\coloneqq r_0^{-\tau/4}\leq10^{-100}R_{\rm sep}^{-2}\,,
\qquad
g\coloneqq2C_{\rm rad}C_{\rm attach}\,\gamma_*\leq g_\star\,,
\end{equation}
that
\begin{equation}
\label{e.holes.sums}
\sum_{k\geq9}r_{k-9}^{-\tau/16}\leq10^{-3}
\qand
\sum_{k\geq9}r_{k-9}^{-d\tau/8}\leq v_\star\,,
\end{equation}
and that
\begin{equation}
\label{e.holes.count}
C_{\rm count}\,(20+N_{k+3})\leq r_{k-9}^{\tau/100}
\quad\mbox{for every~$k\geq9$,}
\qquad\mbox{where}\quad
C_{\rm count}\coloneqq\bigl(10^8C_{\rm rad}C_{\rm attach}\bigr)^d\,.
\end{equation}
In particular~$g\leq10^{-100}(d\,C_{\rm rad}C_{\rm attach})^{-1}$, and we use without comment that~$g$ is negligible against the dimensional constants of this section.

\begin{definition}[Admissible hierarchy]
\label{d.hierarchy}
Let~$n\geq0$. A \emph{hierarchy at stage~$n$} is a locally finite family~$\cH$ of labels~$\beta=(x_\beta,\tilde r_\beta,k_\beta)\in\Rd\times(0,\infty)\times\{9,\ldots,n\}$; it is empty if~$n\leq8$. With~$\hat r_\beta=C_{\rm rad}\tilde r_\beta$ as in Subsection~\ref{ss.ind.holes}, the hierarchy is \emph{admissible} if, for every generation~$k$:
\begin{enumerate}[label=(\roman*)]

\item distinct labels~$\beta,\beta'$ of generation~$k$ satisfy~$|x_\beta-x_{\beta'}|\geq R_{\rm sep}(\tilde r_\beta+\tilde r_{\beta'})$;

\item every label~$\beta$ of generation~$k$ satisfies~$r_{k-1}^{2.1\tau}r_{k-9}\leq\tilde r_\beta$ and~$\hat r_\beta\leq r_{k-1}^{-2.25\tau}r_k$;

\item every cube of side length~$r_k$ contains at most~$10^d(20+N_{k+3})$ centers of labels of generation~$k$.
\end{enumerate}
\end{definition}

Condition~(ii) confines the radii of generation~$k$ to a \emph{window}, with the \emph{lower end}~$r_{k-1}^{2.1\tau}r_{k-9}$ and the \emph{upper end}~$r_{k-1}^{-2.25\tau}r_k$. The lower ends increase with~$k$, and the upper ends at least double from one generation to the next, by Lemma~\ref{l.entrance}(a). Hence
\begin{equation}
\label{e.holes.geom}
\sum_{9\leq k\leq n}r_{k-1}^{-2.25\tau}\,r_k\leq2\,r_{n-1}^{-2.25\tau}\,r_n\,.
\end{equation}

For~$A\geq1$, an \emph{$A$-rescaled list} of a hierarchy~$\cH$ is a family~$(z_\beta,\rho_\beta)_{\beta\in\cH'}$ of centers and radii, indexed by a subfamily~$\cH'\subseteq\cH$, such that
\begin{equation*}
\tilde r_\beta\leq\rho_\beta\leq A\,\tilde r_\beta
\qand
|z_\beta-x_\beta|\leq A\,\tilde r_\beta
\qquad\mbox{for every~$\beta\in\cH'$.}
\end{equation*}
The \emph{members}~$(z_\beta,\rho_\beta)$ of the list, and its balls~$B_{\rho_\beta}(z_\beta)$, inherit the generations of their labels.

\begin{lemma}[Consequences of admissibility]
\label{l.hierarchy}
Let~$\cH$ be an admissible hierarchy at stage~$n$.
\begin{enumerate}[label=(\alph*)]

\item \emph{Separation.} Let~$1\leq A\leq2C_{\rm rad}C_{\rm attach}$, and let~$(z_\beta,\rho_\beta)_{\beta\in\cH'}$ be an~$A$-rescaled list of~$\cH$. If~$k_\beta<k_{\beta'}$, then~$\rho_\beta\leq g\,\rho_{\beta'}$. If~$\beta\neq\beta'$ have the same generation, then
\begin{equation*}
|z_\beta-z_{\beta'}|\geq\Bigl(\frac{R_{\rm sep}}A-1\Bigr)(\rho_\beta+\rho_{\beta'})\geq10^8(\rho_\beta+\rho_{\beta'})\,.
\end{equation*}

\item \emph{Total diameter.} For every~$k$ and every cube~$Q$ of side length~$r_k$,
\begin{equation*}
\sum_{\beta\in\cH:\,k_\beta=k,\ x_\beta\in Q}2\hat r_\beta\leq r_k\,r_{k-1}^{-2\tau}\,.
\end{equation*}

\item \emph{Volume.} Let~$y\in\Rd$ and~$s>0$. For every~$k\geq9$ such that~$r_k\leq s$, or such that the lower end~$r_k^{2.1\tau}r_{k-8}$ of the window of generation~$k+1$ is at most~$10\,C_{\rm rad}\,s$,
\begin{equation*}
\Bigl|\,B_s(y)\cap\bigcup_{\beta\in\cH:\,k_\beta=k}B_{6C_{\rm attach}\hat r_\beta}(x_\beta)\Bigr|\leq r_{k-9}^{-d\tau/8}\,|B_s(y)|\,,
\end{equation*}
and the fractions of~$B_s(y)$ which these generations cover in this way, raised to the power~$1/(2d)$, have a sum of at most~$10^{-3}$. If~$1\leq\theta\leq6C_{\rm rad}C_{\rm attach}$, and~$\theta\tilde r_\beta\leq s/4$ for every~$\beta$ such that~$B_{\theta\tilde r_\beta}(x_\beta)$ meets~$B_s(y)$, then
\begin{equation*}
\bigl|B_s(y)\setminus B_\theta[\cH]\bigr|\geq\tfrac12\,|B_s(y)|\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
Parts~(a) and~(c) rest on a comparison of the upper end of a window with the lower end of the next,
\begin{equation}
\label{e.window.step}
r_{j-1}^{-2.25\tau}\,r_j\leq3^9\,r_{j-9}^{-0.35\tau}\,r_j^{2.1\tau}\,r_{j-8}\,,
\qquad j\geq9\,,
\end{equation}
which follows from the recursion~$m_{i+1}=\lceil(1+\nf\tau2)m_i\rceil$, from~$\tau\leq\nf1{128}$ and from~$r_{j-8}\geq r_{j-9}$.

\smallskip

(a) Let~$k_\beta=j<k_{\beta'}$. As the lower ends of the windows increase, \eqref{e.window.step} and~\eqref{e.gamma.star} give
\begin{equation*}
\hat r_\beta\leq r_{j-1}^{-2.25\tau}\,r_j\leq3^9\,r_{j-9}^{-0.35\tau}\,r_j^{2.1\tau}\,r_{j-8}\leq r_{j-9}^{-\tau/4}\,\tilde r_{\beta'}\leq\gamma_*\,\tilde r_{\beta'}\,.
\end{equation*}
Hence~$\rho_\beta\leq A\tilde r_\beta\leq A\gamma_*\rho_{\beta'}\leq g\,\rho_{\beta'}$. For two labels of one generation, the assertion follows from Definition~\ref{d.hierarchy}(i), the triangle inequality and~\eqref{e.Rsep}.

\smallskip

(b) The cube~$Q$ contains at most~$10^d(20+N_{k+3})$ centers of generation~$k$, each of these labels has~$2\hat r_\beta\leq2r_{k-1}^{-2.25\tau}r_k$, and~$2\cdot10^d(20+N_{k+3})\leq r_{k-1}^{\nf\tau4}$ by~\eqref{e.holes.count}.

\smallskip

(c) Fix~$k\geq9$. Suppose that the radii~$6C_{\rm attach}\hat r_\beta$ of generation~$k$ are at most~$\eta s$, for some~$\eta\leq1$, and that~$B_{2s}(y)$ is covered by~$P$ cubes of side length~$r_k$. The balls of generation~$k$ which meet~$B_s(y)$ have their centers in~$B_{2s}(y)$, so by Definition~\ref{d.hierarchy}(iii) they cover at most the fraction
\begin{equation}
\label{e.holes.vk}
P\cdot10^d(20+N_{k+3})\cdot\eta^d
\end{equation}
of~$B_s(y)$. If~$r_k\leq s$, this holds with~$\eta=6C_{\rm attach}r_{k-1}^{-2.25\tau}r_k/s$ and~$P=(5s/r_k)^d$. If~$r_k>s$ and~$r_k^{2.1\tau}r_{k-8}\leq10C_{\rm rad}s$, then~\eqref{e.window.step} allows
\begin{equation*}
\eta=60\cdot3^9\,C_{\rm rad}C_{\rm attach}\,r_{k-9}^{-0.35\tau}\,,
\end{equation*}
and~$P=4^d$. In both cases~\eqref{e.holes.count} bounds~\eqref{e.holes.vk} by~$r_{k-9}^{-d\tau/8}$, and the powers~$1/(2d)$ of these bounds sum to at most~$10^{-3}$, by~\eqref{e.holes.sums}.

For the last assertion, the generations to which this bound applies cover at most the fraction~$10^{-3}$ of~$B_s(y)$, because~$\theta\tilde r_\beta\leq6C_{\rm attach}\hat r_\beta$. A ball~$B_{\theta\tilde r_\beta}(x_\beta)$ of a generation whose window has a lower end greater than~$10C_{\rm rad}s$ does not meet~$B_s(y)$, by the hypothesis, because~$\theta\tilde r_\beta\geq\tilde r_\beta>s/4$.

As the lower ends increase with the generation, at most one generation remains. Its balls which meet~$B_s(y)$ have radii at most~$s/4$ and centers in~$B_{1.25s}(y)$. One such ball covers at most the fraction~$4^{-d}$ of~$B_s(y)$, and several cover at most the fraction~$(5\theta/R_{\rm sep})^d\leq10^{-3}$, by a comparison with the balls~$B_{R_{\rm sep}\tilde r_\beta/2}(x_\beta)$, which are disjoint and contained in~$B_{2.5s}(y)$ by Definition~\ref{d.hierarchy}(i).
\end{proof}

\subsection{The quotient distance}
\label{ss.holes.quotient}

Cutoff functions which are constant on each ball of a family come from a distance for which the steps inside a ball are free; for the balls of a rescaled list, it is comparable to the Euclidean distance above the scale of the balls (Lemma~\ref{l.quotient}). Let~$\mathcal F$ be a locally finite family of closed balls. The \emph{paid length} of a polygonal path with the vertices~$y_0,\ldots,y_m$ is
\begin{equation*}
\sum\bigl\{|y_i-y_{i-1}|\,:\,1\leq i\leq m\ \ \mbox{and no ball of~$\mathcal F$ contains both~$y_{i-1}$ and~$y_i$}\bigr\}\,,
\end{equation*}
and the steps which do not enter this sum are \emph{free}. The \emph{quotient distance}~$\dist_{\mathcal F}(x,y)$ is the infimum of the paid lengths of the polygonal paths from~$x$ to~$y$, and for a nonempty closed set~$G$ we let
\begin{equation*}
\dist_{\mathcal F}(x,G)\coloneqq\inf_{y\in G}\dist_{\mathcal F}(x,y)\,.
\end{equation*}

\begin{lemma}[Quotient distance]
\label{l.quotient}
Let~$\mathcal F$ be a locally finite family of closed balls and~$G\subseteq\Rd$ a nonempty closed set.
\begin{enumerate}[label=(\alph*)]

\item The function~$\dist_{\mathcal F}(\cdot,G)$ is~$1$-Lipschitz, and it is constant on every ball of~$\mathcal F$.

\item Suppose that~$\mathcal F$ consists of the balls~$\overline B_{\rho_\beta}(z_\beta)$ of an~$A$-rescaled list of an admissible hierarchy, with~$1\leq A\leq2C_{\rm rad}C_{\rm attach}$. Let~$W\subseteq\Rd$ be a closed set and~$b\geq0$ a number such that every ball of~$\mathcal F$ which meets~$W$ has radius at most~$b$. Then the paid length of every polygonal path in~$W$ from~$x$ to~$y$ is at least
\begin{equation*}
0.76\,|x-y|\ \ \mbox{if~$|x-y|\geq10\,b$,}
\qqand
0.99\,|x-y|\ \ \mbox{if~$|x-y|\geq1000\,b$.}
\end{equation*}

\item In the setting of~\textup{(b)}, let~$s>0$ and~$x\in\Rd$, and suppose that every ball of~$\mathcal F$ which meets~$\overline B_{2s}(x)$ has radius at most~$s/10$. Then~$\min\{\dist_{\mathcal F}(x,G),s\}$ depends only on~$G\cap\overline B_{2s}(x)$ and on the balls of~$\mathcal F$ which meet~$\overline B_{2s}(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A path from~$x'$ to a point of~$G$, preceded by the step from~$x$ to~$x'$, is a path from~$x$; the added step pays at most~$|x-x'|$, and nothing if a ball of~$\mathcal F$ contains~$x$ and~$x'$.

\smallskip

(b) Let~$y_0=x,\ldots,y_m=y$ be the vertices of the path; we may assume that~$|x-y|\geq10b$. Deleting the vertices between two vertices which lie in one ball of~$\mathcal F$ does not increase the paid length, so we may also assume that each ball contains at most two vertices, and that they are consecutive. Each free step can then be assigned to a ball which contains its endpoints, of radius at most~$b$, and no ball receives two steps. Let~$\ell$ be the length of the path and~$\ell_k$ the total length of the free steps assigned to balls of generation~$k$, so that the paid length is~$\ell-\sum_k\ell_k$.

Consider first a generation~$k$ with~$r_k\leq|x-y|$, and a ball~$\overline B_{\rho_\beta}(z_\beta)$ of this generation which receives a step. It contains a vertex, so~$x_\beta$ lies within~$2A\tilde r_\beta\leq4C_{\rm attach}\hat r_\beta\leq r_k/4$ of the path, and the step is not longer than~$4C_{\rm attach}\hat r_\beta$. So these centers lie within~$3r_k/4$ of at most~$\ell/r_k+2$ points of the path, at arclength spacing~$r_k$, hence in~$2^d(\ell/r_k+2)$ cubes of side length~$r_k$. By Lemma~\ref{l.hierarchy}(b),
\begin{equation*}
\ell_k\leq2^{d+1}C_{\rm attach}\,(\ell+2r_k)\,r_{k-1}^{-2\tau}\leq\ell\,r_{k-9}^{-\tau/16}\,,
\end{equation*}
because~$r_k\leq|x-y|\leq\ell$. By~\eqref{e.holes.sums}, these generations save at most~$10^{-3}\,\ell$ in all.

Consider now a generation~$k$ with~$r_k>|x-y|$. A ball of this generation which receives a step has~$r_{k-9}\leq\tilde r_\beta\leq\rho_\beta\leq b<|x-y|$, so~$r_{k-9}<|x-y|<r_k$, and there are at most nine such generations. We list the balls of generation~$k$ which receive steps in the order in which the path meets them, with the radii~$\rho_1,\ldots,\rho_p$. By~Lemma~\ref{l.hierarchy}(a), the stretches of the path between the steps of two consecutive balls are disjoint and have length at least~$10^7(\rho_i+\rho_{i+1})$. Therefore
\begin{equation*}
\ell_k\leq2\sum_{i\leq p}\rho_i\leq\sum_{i<p}(\rho_i+\rho_{i+1})+2\max_{i\leq p}\rho_i\leq10^{-7}\,\ell+2\max_{i\leq p}\rho_i\,.
\end{equation*}
By~Lemma~\ref{l.hierarchy}(a) again, the largest radius of one generation is at most~$g$ times that of a higher one, so these maxima sum to at most~$(1+2g)\,b$. Altogether, the paid length is at least
\begin{equation*}
\ell-\bigl(10^{-3}+9\cdot10^{-7}\bigr)\,\ell-2(1+2g)\,b\geq0.998\,|x-y|-2.01\,b\,,
\end{equation*}
which is at least~$0.76\,|x-y|$ if~$|x-y|\geq10b$, and at least~$0.99\,|x-y|$ if~$|x-y|\geq1000b$.

\smallskip

(c) A polygonal path from~$x$ which leaves~$\overline B_{2s}(x)$ pays at least~$1.52\,s$ before its first exit point, by~(b), because this point is at distance~$2s=20\,(s/10)$ from~$x$. Hence~$\min\{\dist_{\mathcal F}(x,G),s\}$ can be computed with the paths in~$\overline B_{2s}(x)$, which involve only~$G\cap\overline B_{2s}(x)$ and the balls which meet~$\overline B_{2s}(x)$.
\end{proof}

\subsection{Attached unions}
\label{ss.holes.attached}

We define attached unions and show that their connected components are nearly round and separated (Lemma~\ref{l.attached}). For points~$a\neq y$ of~$\Rd$ we write
\begin{equation*}
\nu_a(y)\coloneqq\frac{y-a}{|y-a|}
\end{equation*}
for the outward unit normal at~$y$ of the sphere centered at~$a$ through~$y$. If~$|e|<|y-a|$, then
\begin{equation}
\label{e.lin}
0\leq|y+e-a|-|y-a|-e\cdot\nu_a(y)\leq\frac{|e|^2}{2(|y-a|-|e|)}
\qand
|\nu_a(y+e)-\nu_a(y)|\leq\frac{2|e|}{|y-a|}\,.
\end{equation}

\begin{definition}[Attached union]
\label{d.attached}
Let~$\cH$ be an admissible hierarchy and~$0\leq\vartheta\leq1/(3(d+1))$. An \emph{attached union on~$\cH$ with offset~$\vartheta$} is the union of the balls of a~$2C_{\rm rad}C_{\rm attach}$-rescaled list of~$\cH$, the balls of the union, which satisfy the following two conditions.
\begin{enumerate}[label=(\roman*)]

\item Each ball~$B_b(p)$ of the union is either a \emph{root}, which means that~$B_{2.4b}(p)$ meets no ball of a higher generation, or \emph{attached}: there are balls~$B_{b_j}(p_j)$ of higher generations, at least one, the \emph{parents} of~$B_b(p)$, and a unit vector~$u$ such that
\begin{equation*}
B_{2b}(p)\cap\bigcup\bigl\{B'\,:\,B'\mbox{ a ball of a higher generation}\bigr\}=B_{2b}(p)\cap\bigcup_jB_{b_j}(p_j)
\end{equation*}
and every parent satisfies
\begin{equation}
\label{e.attached.three}
|p-p_j|\leq b_j+\vartheta\,b\,,
\qquad
(p-p_j)\cdot u\geq\frac{|p-p_j|}{\sqrt{2(d+1)}}\,,
\qquad
B_{b/(7\sqrt d)}\bigl(p-\tfrac12bu\bigr)\subseteq B_{b_j}(p_j)\,.
\end{equation}

\item Every connected component~$D$ of the union contains exactly one root~$B_{r_D}(x_D)$, and~$D\subseteq B_{(1+10\sqrt g)r_D}(x_D)$. Distinct components~$D,D'$ satisfy~$\dist(D,D')\geq1.2\min\{r_D,r_{D'}\}$.
\end{enumerate}
\end{definition}

\begin{lemma}[Components of an attached union]
\label{l.attached}
In Definition~\ref{d.attached}, condition~\textup{(ii)} follows from the other requirements, and the root of a connected component is its ball of the highest generation.
\end{lemma}

\begin{proof}
Let~$b^{\max}_k$ be the supremum of the radii of the balls of generation~$k$, or zero if there are none. By~Lemma~\ref{l.hierarchy}(a),
\begin{equation}
\label{e.attached.geom}
\sum_{k<j}b^{\max}_k\leq\tfrac32\,g\,b\quad\mbox{for every ball~$B_b(p)$ of generation~$j$.}
\end{equation}
We prove, by descending induction on~$j$, that every connected component~$D$ of the union of the balls of generation at least~$j$ contains exactly one root~$B_{r_D}(x_D)$, whose generation~$k_D$ is the highest in~$D$; that~$D$ lies within distance~$2\sum_{j\leq k<k_D}b^{\max}_k$ of this root; and that every other component~$D'$ with~$k_{D'}\leq k_D$ satisfies
\begin{equation}
\label{e.attached.ind}
\dist(D,D')\geq1.4\,r_{D'}-4\sum_{j\leq k<k_{D'}}b^{\max}_k\,.
\end{equation}
For~$j=9$ this gives the lemma, by~\eqref{e.attached.geom}. Suppose that the three assertions hold for~$j+1$. A root of generation~$j$ is at distance at least~$1.4$ times its radius from the balls of the higher generations, and much farther from the other balls of its generation, by~Lemma~\ref{l.hierarchy}(a). An attached ball~$B_b(p)$ of generation~$j$ meets its parents, by the third condition in~\eqref{e.attached.three}, and its diameter is smaller than the distance between two of the components for~$j+1$, which is at least~$(1.4-6g)\,b/g$ by~\eqref{e.attached.ind}, \eqref{e.attached.geom} and~Lemma~\ref{l.hierarchy}(a). So it meets exactly one of these components, which grows by at most~$2b^{\max}_j$, and it touches no other ball of its generation. Hence the assertions hold for~$j$.
\end{proof}

\subsection{Fixed obstacles}
\label{ss.holes.fixed}

The union of the balls~$B_{t\rho_\beta}(z_\beta)$ of a rescaled list need not be an attached union. Orthogonal insertion corrects this while descending through the generations: a ball which is not covered by the union built so far, but is close to it, is replaced by a larger ball centered \emph{on} the boundary of this union, on as many of its spheres as pass nearby. A small ball centered on a large sphere meets it at nearly a right angle (Figure~\ref{fig.holes}(a)), and the result is an attached union (Proposition~\ref{p.fixed}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.25,font=\footnotesize]
\begin{scope}
\fill[gray!15] (-2.6,-2.05) -- plot[domain=106.8:73.2,samples=40] ({9*cos(\x)},{-9+9*sin(\x)}) -- (2.6,-2.05) -- cycle;
\draw[thick] plot[domain=106.8:73.2,samples=40] ({9*cos(\x)},{-9+9*sin(\x)});
\draw[thick] (0.48,-0.01) circle (1.5);
\draw[dashed] (0.5,0.35) circle (0.25);
\fill (0.5,0.35) circle (0.025);
\fill (0.48,-0.01) circle (0.025);
\node[above] at (0.5,0.58) {$z$};
\node[below] at (0.48,-0.05) {$p$};
\node at (-2.1,-1.6) {$U$};
\draw (1.23,1.29) -- (1.6,1.7) node[right] {$B_{15\rho}(p)$};
\draw (0.32,0.53) -- (-1.2,1.7) node[left] {$B_{t\rho}(z)$};
\node at (0,-2.4) {(a)};
\end{scope}

\begin{scope}[shift={(6.4,0)}]
\fill[gray!15] (-2.6,-2.05) -- plot[domain=106.8:73.2,samples=40] ({9*cos(\x)},{-9+9*sin(\x)}) -- (2.6,-2.05) -- cycle;
\draw[thick] plot[domain=106.8:73.2,samples=40] ({9*cos(\x)},{-9+9*sin(\x)});
\draw[thick] (0,-0.49) circle (1.4);
\draw[densely dotted] (0,0.21) circle (0.7);
\draw[dashed] (0,0.21) circle (0.35);
\fill (0,0.21) circle (0.025);
\fill (0,-0.49) circle (0.025);
\draw[->] (0,0.15) -- (0,-0.43);
\node[left] at (-0.02,0.21) {$p$};
\node[left] at (-0.02,-0.55) {$p'$};
\node at (-2.1,-1.6) {$U$};
\draw (0.25,0.46) -- (1.5,1.5) node[right] {$B_R(p)$};
\draw (-0.99,0.5) -- (-1.5,1.5) node[left] {$B_{MR}(p')$};
\node at (0,-2.4) {(b)};
\end{scope}
\end{tikzpicture}

\caption{(a) Orthogonal insertion with one parent: the ball~$B_{t\rho}(z)$ (dashed), close to~$\partial U$, is replaced by~$B_{15\rho}(p)$, centered at the point~$p$ of~$\partial U$ nearest to~$z$. (b) A move in Definition~\ref{d.enlargement}: the trial~$B_R(p)$ (dashed) is replaced by~$B_{MR}(p')$, with~$p'=p-(M-2)Ru$, which contains~$B_{2R}(p)$ (dotted). Not to scale.}
\label{fig.holes}
\end{figure}

\begin{definition}[Orthogonal insertion]
\label{d.insertion}
Let~$\cH$ be an admissible hierarchy at stage~$n$, let~$\mathcal L=(z_\beta,\rho_\beta)_{\beta\in\cH'}$ be an~$A$-rescaled list of~$\cH$ with~$1\leq A\leq2C_{\rm attach}$, and let~$1.05\leq t\leq2.50$. \emph{Orthogonal insertion} treats the generations~$k=n,n-1,\ldots,9$ in this order, and for each member of~$\mathcal L$ it retains at most one ball, which carries the label of the member. Let~$U$ be the union of the balls retained at the generations above~$k$. For each member~$(z,\rho)$ of generation~$k$:
\begin{enumerate}[label=(\roman*)]

\item if~$B_{t\rho}(z)\subseteq U$, no ball is retained;

\item otherwise, if~$\dist(z,U)\geq6\rho$, the ball~$B_{t\rho}(z)$ is retained;

\item otherwise, let~$m\leq d$ be the largest integer for which there are~$m$ balls, retained at the generations above~$k$, and a point of~$\partial U$ on the spheres of all of them at distance less than~$12^m\rho$ from~$z$. Let~$p$ be a point of~$\partial U$ on the spheres of these~$m$ balls which is nearest to~$z$. The ball~$B_{(12^m+3)\rho}(p)$ is retained, and the~$m$ balls are its \emph{parents}.
\end{enumerate}
The \emph{fixed obstacle}~$K^{(t)}(\mathcal L)$ is the union of the retained balls.
\end{definition}

At the highest generation which has members, $U$ is empty and every member is in case~(ii). In case~(iii) we have~$m\geq1$, as~$\partial U$ has a point within distance~$6\rho$ of~$z$, and Lemma~\ref{l.fixed.spheres} shows that the parents and~$p$ are unique. Whatever the choice, the ball~$B_b(p)$ retained for~$(z,\rho)$ satisfies
\begin{equation}
\label{e.fixed.radii}
t\rho\leq b\leq(12^d+3)\,\rho
\qand
|p-z|\leq12^d\rho\,.
\end{equation}
Since~$\rho\leq A\tilde r_\beta$ and~$|z-x_\beta|\leq A\tilde r_\beta$ with~$A\leq2C_{\rm attach}$, its label~$\beta$ satisfies
\begin{equation}
\label{e.fixed.list}
1.05\,\tilde r_\beta\leq b\leq C_{\rm rad}C_{\rm attach}\,\tilde r_\beta
\qand
|p-x_\beta|\leq C_{\rm rad}C_{\rm attach}\,\tilde r_\beta\,.
\end{equation}
So the retained balls form a~$C_{\rm rad}C_{\rm attach}$-rescaled list of~$\cH$, to which~Lemma~\ref{l.hierarchy}(a) applies. The rule is also local: by~\eqref{e.fixed.radii}, the ball retained for~$(z,\rho)$ lies in~$B_{(2\cdot12^d+3)\rho}(z)$, and it is decided by the balls retained at the higher generations which meet~$B_{2\cdot12^d\rho}(z)$.

\begin{lemma}[Retained spheres]
\label{l.fixed.spheres}
Let~$\cH$, $\mathcal L$ and~$t$ be as in Definition~\ref{d.insertion}. In case~\textup{(iii)} of orthogonal insertion the parents and the point~$p$ are unique, and the retained balls have the following two properties.
\begin{enumerate}[label=(\alph*)]

\item Let~$B_b(p)$ and~$B_{b'}(p')$ be retained balls with~$b<b'$, and let~$q\in\partial B_b(p)$ and~$q'\in\partial B_{b'}(p')$ be points with~$|q-q'|\leq3gb$. Then~$B_{b'}(p')$ is a parent of~$B_b(p)$, so that~$|p-p'|=b'$, and
\begin{equation*}
|\nu_p(q)\cdot\nu_{p'}(q')|\leq5g\,.
\end{equation*}

\item Let~$B_b(p)$ be a ball retained in case~\textup{(iii)}. Then the closure of a ball which is retained at a higher generation and is not a parent of~$B_b(p)$ does not meet~$B_{3b}(p)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We argue by descending induction over the generations: we fix a generation~$k$, denote by~$U$ the union of the balls retained at the generations above~$k$, and suppose that these balls have been retained without ambiguity and that~(a) holds for them. The heart of the proof is Step~1, which proves~(b) at the generation~$k$ for every choice of the parents and of~$p$ which the rule allows; it uses the factor~$12$ of the rule.

\smallskip

\emph{Step 1.} We prove~(b). Let~$(z,\rho)$ be a member of generation~$k$ in case~(iii), let the parents~$B_{b_j}(p_j)$, $1\leq j\leq m$, and the point~$p$ be allowed by the rule, and let~$b=(12^m+3)\rho$. As~$p$ lies on the spheres of the parents, (a) with~$q=q'=p$ gives
\begin{equation}
\label{e.fixed.ortho}
|\nu_{p_j}(p)\cdot\nu_{p_{j'}}(p)|\leq5g\quad\mbox{for~$j\neq j'$.}
\end{equation}
So these normals are linearly independent; let~$w$ be the vector of their span with~$\nu_{p_j}(p)\cdot w=1/b_j$ for every~$j$. A point~$p+y$ lies on the sphere of~$B_{b_j}(p_j)$ if and only if
\begin{equation*}
\nu_{p_j}(p)\cdot\bigl(y+\tfrac12|y|^2\,w\bigr)=0\,.
\end{equation*}
Hence the spheres of the parents intersect in a round sphere of dimension~$d-m$ through~$p$, a pair of points if~$m=d$, their \emph{common sphere}; its tangent space at~$p$ is the orthogonal complement of the normals, and its radius is~$1/|w|$. As~$b_j\geq b/g$ by~Lemma~\ref{l.hierarchy}(a), \eqref{e.fixed.ortho} gives~$1/|w|\geq b/(g\sqrt{2d})$.

Suppose now that the closure of a ball~$B_{b'}(p')$ of~$U$ which is not a parent meets~$B_{3b}(p)$. As~$p$ lies in no ball of~$U$, the sphere of this ball contains a point~$q'\in B_{3b}(p)$. The radius~$3b$ is at most~$3g$ times that of every ball of~$U$, so~(a) applies to this ball and to each parent, with the points~$q'$ and~$p$: the normal of the ball at the first is orthogonal to the normals of the parents at the second, up to inner products of at most~$5g$. So its orthogonal projection onto the tangent space of the common sphere has length at least~$0.99$, and in particular~$m<d$.

We follow the great circle of the common sphere which starts at~$p$ in the direction opposite to this projection. Along an arc of length~$3.1b$, the velocity and the normal~$\nu_{p'}$ change by at most~$Cg$, for a constant~$C(d)$, by the lower bound for the radius of the common sphere and by~\eqref{e.lin}; so the distance to~$p'$ decreases at a rate greater than~$0.98$ and, as~$b'\leq|p-p'|<b'+3b$, it equals~$b'$ at a point of the arc. Let~$q$ be the first point of the arc, possibly~$p$ itself, which lies in the closure of a ball of~$U$ which is not a parent. It is a point of~$\partial U$ on the spheres of~$m+1$ balls, the parents and this ball. But
\begin{equation*}
|q-z|\leq|q-p|+|p-z|<3.1\,(12^m+3)\,\rho+12^m\rho<12^{m+1}\rho\,,
\end{equation*}
which contradicts the maximality of~$m$.

\smallskip

\emph{Step 2.} We show that the parents and~$p$ are unique. By Step~1,
\begin{equation}
\label{e.fixed.local}
U\cap B_{3b}(p)=B_{3b}(p)\cap\bigcup_{j\leq m}B_{b_j}(p_j)\,,
\end{equation}
and the part of the common sphere in~$B_{3b}(p)$ lies in~$\partial U$. If the rule also allows~$m$ other balls, with a point of~$\partial U$ on their spheres within distance~$12^m\rho$ of~$z$, then this point lies within~$2\cdot12^m\rho<3b$ of~$p$; so these balls are parents, again by Step~1, and hence they are the~$m$ parents.

A point of~$\partial U$ on the spheres of the parents which is nearest to~$z$ also lies within~$2\cdot12^m\rho$ of~$p$, so by~\eqref{e.fixed.local} it is a local minimum on the common sphere of the function~$|\cdot-z|^2$. On a round sphere this function is the restriction of an affine function, which is not constant here, because~$|z-p|$ is smaller than the radius of the common sphere; so it has only one local minimum if~$m<d$. If~$m=d$, the second point of the common sphere is at distance greater than~$3b$ from~$p$.

\smallskip

\emph{Step 3.} We prove~(a), in its notation, for a ball~$B_b(p)$ of generation~$k$. By~Lemma~\ref{l.hierarchy}(a), the spheres of two balls of one generation are farther apart than~$3gb$, and of two balls of different generations the one of the higher generation is the larger. So~$B_{b'}(p')$ belongs to~$U$, and~$b\leq gb'$.

The point~$q'\in\overline U$ lies within~$(1+3g)\,b$ of~$p$. In case~(ii) the center of the retained ball is at distance at least~$2.4$ times its radius from~$U$; so~$B_b(p)$ was retained in case~(iii), and~$B_{b'}(p')$ is one of its parents, by~(b). Thus~$|p-p'|=b'$. The law of cosines in the triangle formed by the two centers and~$q$, with~$\bigl||q-p'|-b'\bigr|\leq|q-q'|\leq3gb$, gives~$|\nu_p(q)\cdot(p-p')|\leq3.6\,gb'$. As~$|b'\nu_{p'}(q')-(p-p')|=|q'-p|\leq1.1\,gb'$, this gives~$|\nu_p(q)\cdot\nu_{p'}(q')|\leq5g$.
\end{proof}

\begin{proposition}[Fixed obstacles]
\label{p.fixed}
Let~$\cH$, $\mathcal L$ and~$t$ be as in Definition~\ref{d.insertion}. The fixed obstacle~$K^{(t)}(\mathcal L)$ is an attached union on~$\cH$ with offset~$0$. Its roots are the balls retained in case~\textup{(ii)}, which are balls~$B_{t\rho_\beta}(z_\beta)$, and a ball retained in case~\textup{(iii)} is attached to its parents.
\begin{enumerate}[label=(\alph*)]

\item \emph{Orthogonality.} Every attached ball~$B_b(p)$ has at most~$d$ parents~$B_{b_j}(p_j)$. Its center lies on their spheres, $|p-p_j|=b_j$, and their normals satisfy~$|\nu_{p_j}(p)\cdot\nu_{p_{j'}}(p)|\leq\sqrt g$ for~$j\neq j'$.

\item \emph{Size.} The obstacle contains the balls~$B_{t\rho_\beta}(z_\beta)$ of the members of~$\mathcal L$, and it is contained in the union of the balls~$B_{(1+10\sqrt g)t\rho_\beta}(z_\beta)$.

\item \emph{Monotonicity in~$t$.} If~$1.05\leq t_1<t_2\leq2.50$ and~$t_2-t_1\geq t_1/25$, then~$B_{1.02b}(p)\subseteq K^{(t_2)}(\mathcal L)$ for every ball~$B_b(p)$ retained in~$K^{(t_1)}(\mathcal L)$.

\item \emph{Removal of components.} Let~$\mathcal D$ be a union of connected components of~$K^{(t)}(\mathcal L)$. Then orthogonal insertion on the list of the members of~$\mathcal L$ with~$B_{t\rho_\beta}(z_\beta)\not\subseteq\mathcal D$ retains exactly the balls of~$K^{(t)}(\mathcal L)$ which are not contained in~$\mathcal D$.

\item \emph{Regularity.} Every connected component of~$K^{(t)}(\mathcal L)$ has a Lipschitz boundary.

\item \emph{Locality.} The retained balls which meet a set~$S$ are determined by the members of~$\mathcal L$ whose centers lie within distance~$r_n$ of~$S$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let~$B_b(p)$ be a ball retained in case~(iii) at the generation~$k$, with the parents~$B_{b_j}(p_j)$, $1\leq j\leq m$, and let~$U$ be the union of the balls retained at the generations above~$k$. This ball is not a root, as~$p\in\partial U$. By Lemma~\ref{l.fixed.spheres}(b), $U$ coincides in~$B_{2b}(p)$ with the union of the parents, and~$|p-p_j|=b_j$, which is the first condition of~\eqref{e.attached.three} with~$\vartheta=0$. Let~$u$ be the unit vector in the direction of the sum of the normals~$\nu_{p_j}(p)$. By~\eqref{e.fixed.ortho} and~$m\leq d$,
\begin{equation*}
\nu_{p_j}(p)\cdot u\geq\frac{0.99}{\sqrt d}\geq\frac1{\sqrt{2(d+1)}}\quad\mbox{for every~$j$,}
\end{equation*}
which is the second condition and, by~\eqref{e.lin}, implies the third. A ball retained in case~(ii) is a root, because~$\dist(z,U)\geq6\rho\geq2.4\,t\rho$. As the retained balls form a rescaled list, by~\eqref{e.fixed.list}, Lemma~\ref{l.attached} shows that the obstacle is an attached union with offset~$0$ and with the stated roots.

\smallskip

(a), (b) Part~(a) is~$m\leq d$ and~\eqref{e.fixed.ortho}, as~$5g\leq\sqrt g$. For~(b), the ball~$B_{t\rho}(z)$ of a member lies in~$U$ in case~(i), is retained in case~(ii), and lies in the retained ball in case~(iii), because~$|p-z|+t\rho<(12^m+3)\rho$. The second assertion follows from Definition~\ref{d.attached}(ii), since the roots are balls~$B_{t\rho_\beta}(z_\beta)$.

\smallskip

(c) A root of~$K^{(t_1)}(\mathcal L)$ is a ball~$B_{t_1\rho_\beta}(z_\beta)$, and~$1.02\,t_1\leq t_2$, so for a root the claim is contained in~(b) for~$t_2$. An attached ball has its center on the sphere of a parent~$B_{b_j}(p_j)$, and~$b\leq gb_j$; so~$B_{1.02b}(p)\subseteq B_{1.02b_j}(p_j)$, and we conclude by descending induction on the generation.

\smallskip

(d) The ball~$B_{t\rho}(z)$ of a member and the ball retained for it, if any, lie in one component of the obstacle; so the list of~(d), the \emph{reduced list}, consists of the members whose balls lie in components outside~$\mathcal D$. We argue by descending induction on the generation~$k$: let~$U$ be the union of the balls retained for the full list~$\mathcal L$ above this generation, and suppose that the corresponding union for the reduced list is~$U\setminus\mathcal D$. Since~$\mathcal D$ and the rest of the obstacle are disjoint open sets, $\partial(U\setminus\mathcal D)\subseteq\partial U$, and, for given balls of~$U\setminus\mathcal D$, at least one, the points of the boundary on all their spheres are the same for both.

A member of the reduced list of generation~$k$ which is in case~(i) or~(ii) for the full list is in the same case for the reduced list, because its ball~$B_{t\rho}(z)$ does not meet~$\mathcal D$. If it is in case~(iii) for the full list, with the retained ball~$B_b(p)$, then the parents, which meet this ball, lie in~$U\setminus\mathcal D$, and~$U\setminus\mathcal D$ coincides with~$U$ in~$B_{3b}(p)$, by Lemma~\ref{l.fixed.spheres}(b). As~$B_{3b}(p)$ contains~$B_{6\rho}(z)$, the member is in case~(iii) for the reduced list as well, with the same parents and the same point~$p$.

\smallskip

(e) Let~$q\in\partial K^{(t)}(\mathcal L)$. The finitely many retained balls whose closures contain~$q$ have distinct generations, and the inner products of their outward normals at~$q$ are at most~$5g$ in absolute value, by Lemmas~\ref{l.hierarchy}(a) and~\ref{l.fixed.spheres}(a). So there are at most~$d$ of them and, as for~$u$ above, some unit vector has inner product at least~$0.99/\sqrt d$ with each of their normals. Near~$q$ the obstacle is the union of these balls, hence the subgraph in this direction of a Lipschitz function, and distinct components are at a positive distance from each other, by Definition~\ref{d.attached}(ii).

\smallskip

(f) By the remark after Definition~\ref{d.insertion} and by~\eqref{e.fixed.radii}, the ball retained for a member~$(z,\rho)$ of generation~$k$ is decided by balls whose members, of generations~$k'>k$, have their centers within~$C(d)$ times the sum of the upper ends of the windows of~$k$ and~$k'$ from~$z$, and these depend in turn on members of still higher generations. By~\eqref{e.holes.geom}, the ball is therefore determined by the members whose centers lie within~$Cr_{n-1}^{-2.25\tau}r_n$ of~$z$, and~$z$ lies within the same distance of~$S$ if the ball meets~$S$. For the base scale large, $2Cr_{n-1}^{-2.25\tau}\leq1$.
\end{proof}

\subsection{Increasing removed sets}
\label{ss.holes.increasing}

We construct the removed sets~$\cU_n$ and, for each step~$n$, six intermediate sets between~$\cU_n$ and~$\cU_{n+1}$, and we prove that all of them are attached unions (Proposition~\ref{p.enlargement}). Each of the seven enlargements of a step contains a neighborhood of every ball of the previous set, of a width proportional to the radius of the ball, which Section~\ref{s.perforated} needs for its estimates on pairs of nested sets. It is built like a fixed obstacle, from the top generation down (Figure~\ref{fig.holes}(b)), by a rule which involves the constant~$M$ of~\eqref{e.enl.Cattach} and the numbers
\begin{equation*}
\vartheta_d\coloneqq\frac1{3(d+1)}\,,
\qquad
\kappa_d\coloneqq\frac1{\sqrt{2(d+1)}}\,,
\qquad
\mu_n\coloneqq(2d)^{-(n+10)}\,,
\end{equation*}
for which~$(M-2)\kappa_d=4$. For a ball~$B=B_b(p)$ and~$c>0$ we write~$cB\coloneqq B_{cb}(p)$, and~$b-|y-p|$ is the \emph{depth} of~$y$ in~$B$, or of~$B$ at~$y$.

\begin{definition}[Increasing removed sets]
\label{d.enlargement}
Let~$\cH$ be an admissible hierarchy at stage~$N\geq1$, and let~$\cH_k$ be the family of its labels of generation at most~$k$. The sets below are unions of balls which carry labels of the hierarchy, at most one ball for each label. Let~$\cU_0\coloneqq\varnothing$. For~$0\leq n<N$, \emph{step~$n$} starts from~$\cW_0\coloneqq\cU_n$ and builds~$\cW_1,\ldots,\cW_7$ in seven \emph{phases}; then~$\cV^{\rm new}_{n+1}\coloneqq\cW_6$ and~$\cU_{n+1}\coloneqq\cW_7$. In phase~$i$ the set~$\cW_i$ is built from~$\cW_{i-1}$, from its top generation down.
\begin{itemize}

\item \emph{The top generation.} For~$1\leq i\leq5$ the top generation of~$\cW_i$ is~$n$, and its balls are the balls of generation~$n$ of~$\cW_{i-1}$, dilated by the factor~$1+\mu_n$. For~$i=6$ and for~$i=7$ the top generation is~$n+1$, and its balls are the balls~$B_{1.10\tilde r_\beta}(x_\beta)$ and~$B_{1.50\tilde r_\beta}(x_\beta)$, respectively, of the labels~$\beta$ of generation~$n+1$.

\item \emph{The lower generations.} Let~$j$ be a generation below the top one, let~$U$ be the union of the balls of~$\cW_i$ of the generations above~$j$, and let~$B$ be a ball of~$\cW_{i-1}$ of generation~$j$. If~$(1+\nf14\mu_n)B\subseteq U$, the label of~$B$ is \emph{omitted}: it has no ball in~$\cW_i$, nor in the later sets. Otherwise the \emph{trial}~$(1+\mu_n)B$ is tested.

\item \emph{The test of a trial~$B_R(p)$.} If~$B_R(p)\subseteq U$, the label is omitted. Otherwise, the \emph{neighbors} of the trial are the balls of~$U$ whose sphere meets~$\partial U$ in~$B_{10\sqrt dR}(p)$, and its \emph{close neighbors} are the neighbors which meet~$B_{2.5R}(p)$. If the depth of~$p$ in every close neighbor is at least~$-\vartheta_dR$, the trial is \emph{retained}: it is the ball of~$\cW_i$ with this label. Otherwise the label is \emph{moved}: the trial is replaced by the ball
\begin{equation*}
B_{MR}\bigl(p-(M-2)Ru\bigr)\,,
\end{equation*}
where~$u$ is the unit vector in the direction of the element of least norm of the convex hull of the normals~$\nu_x(p)$ of the neighbors~$B_b(x)$, and the new trial is tested in the same way. The close neighbors in which the depth of~$p$ is less than~$-\vartheta_dR$ are the \emph{triggers} of the move.
\end{itemize}
\end{definition}

The set~$\cU_n$ is the \emph{removed set} of~$\cH_n$; it is empty for~$n\leq8$. By construction, the sets~$\cW_0,\ldots,\cW_5$ of step~$n$ depend only on~$\cH_n$.

\begin{proposition}[Increasing removed sets]
\label{p.enlargement}
Let~$n\geq0$, let~$\cH_{n+1}$ be an admissible hierarchy at stage~$n+1$, and let~$\cH_k$ be the family of its labels of generation at most~$k$. In the construction of Definition~\ref{d.enlargement} no label is moved more than~$J$ times in all, so that every test ends. The sets of step~$n$ are open and satisfy
\begin{equation*}
\cU_n=\cW_0\subseteq\cW_1\subseteq\cdots\subseteq\cW_6=\cV^{\rm new}_{n+1}\subseteq\cW_7=\cU_{n+1}\,,
\end{equation*}
and the following holds for~$0\leq i\leq7$.
\begin{enumerate}[label=(\alph*)]

\item \emph{Attached union.} The set~$\cW_i$ is an attached union on~$\cH_{n+1}$ with offset~$\vartheta_d$. Each of its balls~$B_b(p)$, with label~$\beta$, satisfies~$1.10\,\tilde r_\beta\leq b\leq1.51\,C_{\rm attach}\tilde r_\beta$ and~$|p-x_\beta|<b$.

\item \emph{Room.} If~$i\geq1$, then~$(1+\nf14\mu_n)B\subseteq\cW_i$ for every ball~$B$ of~$\cW_{i-1}$. This remains true when, for some~$j$, the balls of the generations below~$j$ are deleted from both~$\cW_{i-1}$ and~$\cW_i$.

\item \emph{Size.} $\cW_4\subseteq B_{1.51}[\cH_n]$, \ $B_{1.10}[\cH_{n+1}\setminus\cH_n]\subseteq\cV_{n+1}^{\rm new}$ \ and \ $B_{1.50}[\cH_{n+1}]\subseteq\cU_{n+1}\subseteq B_{1.51}[\cH_{n+1}]$.

\item \emph{Locality.} The balls of~$\cW_i$ which meet a set~$S$ are determined by the labels whose centers lie within distance~$r_{n+1}$ of~$S$.
\end{enumerate}
\end{proposition}

\begin{proof}
The heart of the proof is the bound for the number of moves (Steps~3 to~5): a move carries the center of the ball into its triggers, and deeper into the triggers of its earlier moves, whereas the trigger of a later move has the center outside it; so the normals of the successive triggers are separated points of the unit sphere. Below, \emph{earlier} and \emph{later} refer to the order of the construction, and a ball is \emph{in place} if it belongs to one of the sets, or to the part of the current set, built so far. We argue by induction along the construction and suppose that, up to the present moment, no label has been moved more than~$J$ times.

\smallskip

\emph{Step 1.} We bound the radii. A label~$\beta$ enters the construction with the ball~$B_{1.10\tilde r_\beta}(x_\beta)$, which the next phase replaces by~$B_{1.50\tilde r_\beta}(x_\beta)$. Each later phase multiplies its radius by a factor~$1+\mu_{n'}$, and the product of all these factors is less than~$1.0001$; each move multiplies it by~$M$ and displaces the center by~$M-2$ times the radius before the move. Summing a geometric series, we find that a trial or a ball~$B_R(p)$ of a label which has been moved~$l$ times satisfies
\begin{equation}
\label{e.enl.radii}
1.10\,\tilde r_\beta\leq R\leq1.501\,M^l\,\tilde r_\beta
\qand
|p-x_\beta|\leq\frac{M-2}{M-1}\,R<R\,.
\end{equation}
As~$l\leq J$, all the balls in place and all the trials, past and present, are members of~$1.51\,C_{\rm attach}$-rescaled lists, and~Lemma~\ref{l.hierarchy}(a) applies to any two of them with distinct labels.

\smallskip

\emph{Step 2.} We show that no ball is uncovered, which gives~(b). A move replaces the trial~$B_R(p)$ by a ball which contains~$B_{2R}(p)$, because~$M-(M-2)=2$. So all the trials of a label, and its retained ball, contain its first trial~$(1+\mu_n)B$, and a label is omitted only if~$(1+\nf14\mu_n)B$, or a trial which contains this ball, lies in~$U$. Hence
\begin{equation}
\label{e.enl.buffer}
(1+\tfrac14\mu_n)B\ \ \mbox{lies in the union of the balls of~$\cW_i$ of generation at least that of~$B$,}
\end{equation}
for every ball~$B$ of~$\cW_{i-1}$; at the top generation of~$\cW_i$ this holds by the definition, as~$1.10\,(1+\nf14\mu_n)\leq1.50$. This is~(b), including its form with deleted generations, and it gives~$\cW_{i-1}\subseteq\cW_i$. Applying~\eqref{e.enl.buffer} repeatedly, we see that, when a label of generation~$j$ is tested against~$U$,
\begin{equation}
\label{e.enl.past}
\mbox{every ball of a generation above~$j$ which was in place earlier is contained in~$U$.}
\end{equation}

\smallskip

\emph{Step 3.} We show that the spheres near a trial have a common outward direction. In the test of a trial~$B_R(p)$ against~$U$, we claim that
\begin{equation}
\label{e.enl.pairs}
\nu_x(p)\cdot\nu_{x'}(p)>-\frac1{2(d+1)}\quad\mbox{for all distinct neighbors~$B_b(x)$ and~$B_{b'}(x')$ of the trial.}
\end{equation}
Let~$y$ and~$y'$ be points of~$\partial U\cap B_{10\sqrt dR}(p)$ on the spheres of~$B_b(x)$ and of~$B_{b'}(x')$. As~$|y-y'|<20\sqrt d\,R$, and~$R$ is at most~$g$ times each of the two radii, the two balls have different generations, by~Lemma~\ref{l.hierarchy}(a); let~$B_b(x)$ be the one of the lower generation. It was retained in the current phase, after a test against a union which is contained in~$U$ and contained~$B_{b'}(x')$. The point~$y'$ lies on the boundary of that union, and~$|y'-x|<b+20\sqrt d\,R<2.5\,b$. So~$B_{b'}(x')$ was a close neighbor in that test, and since the trial was retained,
\begin{equation*}
|x-x'|\leq b'+\vartheta_d\,b\,.
\end{equation*}
But~$|y-x'|\geq b'$, because~$y\notin U$. As~$x=y-b\,\nu_x(y)$, expanding~$|x-x'|^2$ gives~$\nu_x(y)\cdot\nu_{x'}(y)\geq-\vartheta_d$. By~\eqref{e.lin}, each normal changes by at most~$20\sqrt d\,g$ between~$y$ and~$p$, and~\eqref{e.enl.pairs} follows.

Now let~$v$ be the element of least norm of the convex hull of the normals~$\nu_x(p)$ of the neighbors. By Carath\'eodory's theorem, $v$ is a convex combination of at most~$d+1$ of them, and~\eqref{e.enl.pairs} then gives~$|v|>\kappa_d$. By the minimality of~$|v|$, every element of the hull has inner product at least~$|v|^2$ with~$v$. With~$u=v/|v|$, we conclude that
\begin{equation}
\label{e.enl.common}
\nu_x(p)\cdot u>\kappa_d\quad\mbox{for every neighbor~$B_b(x)$ of the trial.}
\end{equation}
The same holds for the close neighbors alone, if there are any, with their own direction.

\smallskip

\emph{Step 4.} We show that a move carries the center into the triggers. Consider a move of a label from the trial~$B_R(p)$ to the new center~$p-(M-2)Ru$. We claim that every ball which is a trigger of this move, or was a trigger of an earlier move of the same label, has depth greater than~$\nf13R$ at the new center, and that in the second case its depth at the new center is larger than its depth at~$p$. In this step and the next, the errors of~\eqref{e.lin} are at most~$\nf1{100}R$, because the displacements are at most~$10\sqrt d\,R$ and the radii are at least~$R/g$.

A trigger of this move meets~$B_{2.5R}(p)$, so its depth at~$p$ is more than~$-2.5R$. By~\eqref{e.enl.common} and~$(M-2)\kappa_d=4$, the displacement~$-(M-2)Ru$ reduces the distance to its center by at least~$3.99R$, so its depth at the new center is greater than~$R$.

Let now~$B_b(x)$ be a trigger of an earlier move, at its position at that time. Its depth at~$p$ is positive, by the claim for the earlier moves, because the center does not change between two moves; and~$B_b(x)\subseteq U$, by~\eqref{e.enl.past}. Let~$y\in B_R(p)\setminus U$, and let~$y'$ be the point with
\begin{equation*}
y'-y=(M-2)R\,u-\tfrac32R\,\nu_x(p)\,.
\end{equation*}
The segment from~$y$ to~$y'$ lies in~$B_{10\sqrt dR}(p)$, and it does not enter~$U$: where it entered~$U$ it would cross inwards the sphere of a neighbor of the trial, but by~\eqref{e.enl.common} and~\eqref{e.lin} the distance to the center of every neighbor increases along the segment, since~$(M-2)\kappa_d>\nf32$. In particular~$y'\notin B_b(x)$, and~\eqref{e.lin} at the point~$p$ gives
\begin{equation*}
b\leq|y'-x|\leq|p-x|+R+(M-2)R\,u\cdot\nu_x(p)-\tfrac32R+\tfrac1{100}R\,.
\end{equation*}
Thus~$(M-2)R\,u\cdot\nu_x(p)$ exceeds the depth at~$p$ by at least~$0.49R$, and by~\eqref{e.lin} once more the depth at the new center is at least twice the depth at~$p$, plus~$0.48R$.

\smallskip

\emph{Step 5.} We show that a label is moved at most~$J$ times. Consider a move of a label from the trial~$B_R(p)$, let~$B_{b'}(x')$ be one of its triggers, and let~$B_b(x)$ be a trigger of an earlier move of this label. Since the last move the center has not changed, and the radius has been multiplied by~$M$ and by dilations; so by Step~4 the depth~$b-|p-x|$ of the earlier trigger at~$p$ is greater than~$R/(4M)$. Let~$q$ be a point of~$\partial U\cap B_{10\sqrt dR}(p)$ on the sphere of the trigger of this move. It does not lie in~$B_b(x)$, by~\eqref{e.enl.past}, and expanding~$|q-x|^2$ about~$p$ gives
\begin{equation*}
(q-p)\cdot\nu_x(p)\geq b-|p-x|-\frac{|q-p|^2}{2|p-x|}>0\,.
\end{equation*}
On the other hand, the function~$|\cdot-x'|$ is convex, and a trigger satisfies~$|p-x'|>b'+\vartheta_dR$, so that
\begin{equation*}
(q-p)\cdot\nu_{x'}(p)\leq|q-x'|-|p-x'|=b'-|p-x'|<-\vartheta_d\,R\,.
\end{equation*}
As~$|q-p|<10\sqrt d\,R$, the two inequalities give
\begin{equation}
\label{e.enl.angle}
|\nu_x(p)-\nu_{x'}(p)|>\frac{\vartheta_d}{10\sqrt d}\,.
\end{equation}

Now number the moves of the label, choose a trigger~$B_{b_l}(x_l)$ of the~$l$th move, and let~$p_l$ be the center of the trial at that move. Between two of its moves the center of the label is displaced by less than the later radius~$R$, by Step~1, and~$R\leq g\,b_l$ by~Lemma~\ref{l.hierarchy}(a). So by~\eqref{e.lin} the normal of an earlier trigger changes by at most~$4g$ between the center of its move and~$p$, and~\eqref{e.enl.angle} gives
\begin{equation*}
|\nu_{x_l}(p_l)-\nu_{x_{l'}}(p_{l'})|>\frac{\vartheta_d}{10\sqrt d}-4g>\frac1{33\sqrt d\,(d+1)}\quad\mbox{for~$l\neq l'$.}
\end{equation*}
By the choice of~$J$, the label is moved at most~$J$ times. This completes the induction.

\smallskip

\emph{Step 6.} We show that a retained trial is a root or is attached. Let~$B_R(p)$ be a retained trial, tested against~$U$. If it has no close neighbor, then~$U$ does not meet~$B_{2.5R}(p)$: otherwise this ball would contain a point of~$U$ and, as the trial does not lie in~$U$, a point outside~$U$, and the segment between them would cross~$\partial U$ on the sphere of a close neighbor. So~$B_R(p)$ is a root.

Suppose now that the trial has close neighbors. We verify condition~(i) of Definition~\ref{d.attached} with the close neighbors as parents and with the direction which Step~3 gives for them. Since the trial was retained, every close neighbor~$B_b(x)$ satisfies~$|p-x|\leq b+\vartheta_dR$, which is the first condition of~\eqref{e.attached.three} with~$\vartheta=\vartheta_d$. The second is~\eqref{e.enl.common} for the close neighbors, and by~\eqref{e.lin} the two imply the third, because~$\sqrt d\,(\nf12\kappa_d-\vartheta_d)\geq0.16$ for~$d\geq3$. It remains to show that
\begin{equation}
\label{e.enl.local}
B_{2R}(p)\cap U=B_{2R}(p)\cap\bigcup\bigl\{B\,:\,B\mbox{ a close neighbor of the trial}\bigr\}\,.
\end{equation}
The other neighbors do not meet~$B_{2.5R}(p)$, so it suffices to show that every point~$y\in U\cap B_{2R}(p)$ lies in a neighbor. Suppose that~$y$ does not, and let~$u$ be the direction of Step~3 for the neighbors. By~\eqref{e.enl.common} and~\eqref{e.lin}, a displacement along~$u$ inside~$B_{10\sqrt dR}(p)$ increases the distance to the center of every neighbor, and the displacement by~$(M-2)Ru$ increases it by more than~$3.9R$. The trial contains a point~$y_0\notin\overline U$: it contains a point outside~$U$, which we displace slightly along~$u$ if it lies on~$\partial U$. The path
\begin{equation*}
y\ \longrightarrow\ y+(M-2)Ru\ \longrightarrow\ y_0+(M-2)Ru\ \longrightarrow\ y_0
\end{equation*}
lies in~$B_{10\sqrt dR}(p)$, its middle segment is shorter than~$3R$, and after its starting point it does not meet the closure of any neighbor. But it starts in the open set~$U$ and ends outside~$U$, so its first point outside~$U$ lies on~$\partial U$, on the sphere of a neighbor. This contradiction proves~\eqref{e.enl.local}.

\smallskip

\emph{Step 7.} We prove~(a), (c) and~(d). By Steps~1 and~6 and Lemma~\ref{l.attached}, $\cW_i$ is an attached union with offset~$\vartheta_d$, and~\eqref{e.enl.radii} gives the bounds of~(a). The center of a label which has been moved lies inside a trigger, by Step~4, hence in~$U$, by~\eqref{e.enl.past}; so such a label never gives a root, and every root is a ball~$B_b(x_\beta)$ with~$b\leq1.501\,\tilde r_\beta$, by~\eqref{e.enl.radii} with~$l=0$.

By Definition~\ref{d.attached}(ii), every connected component of~$\cW_i$ therefore lies in the ball~$B_{1.51\tilde r_\beta}(x_\beta)$ of the label of its root, which belongs to~$\cH_n$ if~$i\leq5$. This gives the two upper inclusions of~(c). The inclusion for~$\cV^{\rm new}_{n+1}$ holds by construction, and~$B_{1.50}[\cH_{n+1}]\subseteq\cU_{n+1}$ because~$B_{1.50\tilde r_\beta}(x_\beta)$ is a ball of~$\cU_{k_\beta}$ and the removed sets increase. Finally, (d) is proved as Proposition~\ref{p.fixed}(f): the test of a trial~$B_R(p)$ with the label~$\beta$ reads only the balls of~$U$ which meet~$B_{11\sqrt dR}(p)\subseteq B_{C\tilde r_\beta}(x_\beta)$, with a constant~$C(d)$, and one sums the reaches also over the seven phases of each step up to~$n$.
\end{proof}

\subsection{Holes and auxiliary lists}
\label{ss.holes.holes}

Lemma~\ref{l.holes} completes the proof of the properties~(a) and~(b) of Subsection~\ref{ss.ind.holes}, and Lemma~\ref{l.closure} gives two kinds of lists to which Proposition~\ref{p.fixed} applies.

\begin{definition}[Holes and the old obstacle]
\label{d.bigobstacle}
Let~$\cH$ be an admissible hierarchy at stage~$n$. The \emph{holes} of~$\cH$ are the connected components of the fixed obstacle~$K^{(2.50)}$ built on the list~$(x_\beta,1.2\,\hat r_\beta)_{\beta\in\cH}$. Each hole~$D$ contains exactly one root of this obstacle (Definition~\ref{d.attached}(ii)), which is the \emph{root ball}~$B_{r_D}(x_D)$ of~$D$. The \emph{old obstacle}~$\mathcal K(\cH)$ is the fixed obstacle~$K^{(2.50)}$ built on the list~$(x_\beta,\tilde r_\beta)_{\beta\in\cH}$.
\end{definition}

\begin{lemma}[Holes, old obstacle and removed sets]
\label{l.holes}
Let~$\cH$ be an admissible hierarchy at stage~$n$.
\begin{enumerate}[label=(\roman*)]

\item For every hole~$D$ of~$\cH$ there is a label~$\beta\in\cH$ such that~$x_D=x_\beta$ and~$r_D=3\hat r_\beta\leq r_n$, and
\begin{equation*}
B_{r_D}(x_D)\subseteq D\subseteq B_{1.01r_D}(x_D)\,.
\end{equation*}
Distinct holes~$D,D'$ satisfy~$\dist(D,D')\geq1.2\min\{r_D,r_{D'}\}$.

\item The old obstacle satisfies
\begin{equation*}
B_{2.50}[\cH]\subseteq\mathcal K(\cH)\subseteq B_{2.6}[\cH]\subseteq\bigcup\bigl\{D\,:\,D\mbox{ a hole of~$\cH$}\bigr\}\,.
\end{equation*}
Each of its connected components lies in one hole~$D$. Its root is a ball~$B_b(p)$ with~$p=x_\beta$ and~$b=2.50\,\tilde r_\beta$ for a label~$\beta\in\cH$, and~$\overline B_{1.7b}(p)\subseteq D$.

\item The removed set of~$\cH$ and the sets~$\cW_0,\ldots,\cW_4$ of step~$n$ satisfy
\begin{equation*}
\cU_n=\cW_0\subseteq\cW_1\subseteq\cdots\subseteq\cW_4\subseteq B_{1.51}[\cH]\subseteq\mathcal K(\cH)\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The first list of Definition~\ref{d.bigobstacle} is~$A$-rescaled with~$A=1.2\,C_{\rm rad}\leq2C_{\rm attach}$. By Proposition~\ref{p.fixed}, its obstacle is an attached union with the roots~$B_{3\hat r_\beta}(x_\beta)$, and~$3\hat r_\beta\leq3r_{k-1}^{-2.25\tau}r_k\leq r_n$ for a label of generation~$k$. The inclusions and the separation are Definition~\ref{d.attached}(ii), since~$10\sqrt g\leq0.01$.

(ii) Proposition~\ref{p.fixed}(b) for the list~$(x_\beta,\tilde r_\beta)$ gives the first two inclusions, as~$2.50\,(1+10\sqrt g)\leq2.6$. For the list of the holes it shows that their union contains~$B_{3\hat r_\beta}(x_\beta)$ for every~$\beta$, which gives the third. A component of~$\mathcal K(\cH)$ is connected, so it lies in one hole~$D$. Its root is a ball~$B_{2.50\tilde r_\beta}(x_\beta)$, and the ball~$\overline B_{4.25\tilde r_\beta}(x_\beta)$ lies in~$B_{3\hat r_\beta}(x_\beta)$, a connected subset of the union of the holes which meets~$D$.

(iii) This is Proposition~\ref{p.enlargement}(b),(c) and the first inclusion of~(ii).
\end{proof}

\begin{lemma}[Auxiliary lists]
\label{l.closure}
\leavevmode
\begin{enumerate}[label=(\roman*)]

\item \emph{Reflected lists.} Let~$\cH$ be an admissible hierarchy at stage~$n$ and~$Q$ an open cube. Let~$\cH_Q\subseteq\cH$ be a set of labels with~$B_{R_{\rm sep}\tilde r_\beta}(x_\beta)\subseteq Q$ such that, for every~$k$, every cube of side length~$r_k$ contains at most~$5(20+N_{k+3})$ centers of its labels of generation~$k$. For~$\epsilon\in\{-1,0,1\}^d$ let~$\Phi_\epsilon$ be the composition of the reflections in the faces of~$Q$ which separate it from its translate by~$\epsilon$ times its side length; it maps~$Q$ onto this translate.

Then the labels~$(\Phi_\epsilon x_\beta,\tilde r_\beta,k_\beta)$, $\beta\in\cH_Q$, $\epsilon\in\{-1,0,1\}^d$, form an admissible hierarchy at stage~$n$. If~$\mathcal L=(z_\beta,\rho_\beta)_{\beta\in\cH'}$ is an~$A$-rescaled list of~$\cH_Q$ with~$1\leq A\leq2C_{\rm attach}$, and~$1.05\leq t\leq2.50$, then the fixed obstacle~$K^{(t)}$ of the list of all the members~$(\Phi_\epsilon z_\beta,\rho_\beta)$ is
\begin{equation*}
\bigcup_{\epsilon\in\{-1,0,1\}^d}\Phi_\epsilon K^{(t)}(\mathcal L)\,.
\end{equation*}

\item \emph{Lists from the removed sets.} The balls of each set~$\cW_i$ of Proposition~\ref{p.enlargement} form a~$1.51\,C_{\rm attach}$-rescaled list of~$\cH_{n+1}$, so that Proposition~\ref{p.fixed} applies to this list and to its sublists.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The cubes~$\Phi_\epsilon Q$ are disjoint, and the point~$\Phi_\epsilon x_\beta$ lies in its cube at distance at least~$R_{\rm sep}\tilde r_\beta$ from the boundary; so two copies of one label are at least~$2R_{\rm sep}\tilde r_\beta$ apart. The copies of two distinct labels are as far apart as the labels, because the map which folds~$3Q$ onto~$\overline Q$, and equals~$\Phi_\epsilon$ on the closure of~$\Phi_\epsilon Q$, is~$1$-Lipschitz. A cube of side length~$r_k$ contains at most~$5\cdot3^d(20+N_{k+3})\leq10^d(20+N_{k+3})$ centers of generation~$k$, at most~$5(20+N_{k+3})$ from each~$\Phi_\epsilon Q$.

Let now~$(z,\rho)=(\Phi_\epsilon z_\beta,\rho_\beta)$ be a member of the reflected list. By the remark after Definition~\ref{d.insertion}, the ball retained for it lies in~$B_{(2\cdot12^d+3)\rho}(z)$ and is decided by the balls retained at the higher generations which meet~$B_{2\cdot12^d\rho}(z)$; and the closures of these two balls lie in~$\Phi_\epsilon Q$, because~$(2\cdot12^d+4)A<R_{\rm sep}$. By descending induction over the generations, the members which come from~$\Phi_\epsilon Q$ therefore retain the balls which orthogonal insertion retains for the list~$(\Phi_\epsilon z_\beta,\rho_\beta)_{\beta\in\cH'}$ alone, and the union of these balls is~$\Phi_\epsilon K^{(t)}(\mathcal L)$, because the rule involves only distances and~$\Phi_\epsilon$ is an isometry.

(ii) This is Proposition~\ref{p.enlargement}(a), since~$1.51\,C_{\rm attach}\leq2C_{\rm attach}$.
\end{proof}

\section{Analysis on perforated domains}
\label{s.perforated}

This section proves the deterministic estimates in the complement of the holes: currents which vanish on an obstacle and a Poincar\'e inequality (Proposition~\ref{p.clearing}); an extension operator (Proposition~\ref{p.extension}); the flattening and the fill, which make a function constant near each hole (Lemma~\ref{l.flattening}, Proposition~\ref{p.fill}); skew-symmetric potentials (Proposition~\ref{p.sweep}); the harmonic approximation (Proposition~\ref{p.harmonic}); gradient estimates (Theorem~\ref{t.gradient}, Proposition~\ref{p.faces}); and supremum bounds (Lemma~\ref{l.truncation}). Their constants do not depend on the coefficient in the holes, which is the property~(c) of Subsection~\ref{ss.ind.holes}. Each construction treats one generation of balls at a time, using the properties of the hierarchy in Lemma~\ref{l.hierarchy}.

\subsection{Obstacles and their geometry}
\label{ss.perf.obstacles}

We define the obstacles off which the estimates hold, state the geometry used in the proofs, and show that large balls of an obstacle leave a cone of free directions in a small ball (Lemma~\ref{l.perf.large}).

\begin{definition}[Obstacles]
\label{d.obstacle}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item A \emph{fixed obstacle} at stage~$n$ is the closure~$K$ of a set~$K^{(t)}(\mathcal L)$ of Proposition~\ref{p.fixed}, for a hierarchy which is admissible at stage~$n$. The retained balls are called the \emph{balls of~$K$}, and each of them has the generation of its label.

\item An \emph{admissible pair} consists of two fixed obstacles~$K_1\subseteq K_2$, the closures of~$K^{(t_1)}(\mathcal L)$ and of~$K^{(t_2)}(\mathcal L)$ for the same list~$\mathcal L$, with~$1.05\leq t_1$ and~$1.04\,t_1\leq t_2\leq2.50$.

\item An \emph{increasing pair} at stage~$n\geq8$ consists of two consecutive sets~$U=\cW_{i-1}$ and~$V=\cW_i$, $1\leq i\leq7$, of Proposition~\ref{p.enlargement}.

\item Let~$\Omega\subseteq\Rd$ be open and~$K\subseteq\Rd$ measurable. A coefficient field~$\a$ on~$\Omega$ is \emph{near the identity off~$K$ on~$\Omega$} if it is bounded, its symmetric part is bounded below by a positive constant, and~$|\a-\Id|\leq2\ceff$ almost everywhere on~$\Omega\setminus K$.
\end{enumerate}
\end{definition}

As in Section~\ref{s.holes}, $cB$ denotes the ball~$B_{cb}(p)$ concentric with a ball~$B=B_b(p)$, and~$\operatorname{Max}$ is the Hardy--Littlewood maximal operator. By Proposition~\ref{p.fixed}(c), an admissible pair satisfies
\begin{equation}
\label{e.perf.room}
B_{1.02\,b}(p)\subseteq K_2
\quad\mbox{for every ball~$B_b(p)$ of~$K_1$,}
\end{equation}
while an increasing pair satisfies only~$(1+\nf14\mu_n)D\subseteq V$ for the balls~$D$ of~$U$ (Proposition~\ref{p.enlargement}(b)).

\paragraph{Standing assumptions.}
Throughout the section, the parameters of the hierarchy satisfy
\begin{equation}
\label{e.perf.thresholds}
\ceff\leq c_\star\,,
\qquad
\frac{R_{\rm sep}}{2C_{\rm rad}C_{\rm attach}}-1\geq R_\star\,,
\qquad
g\leq g_\star\,,
\qquad
\sum_{k\geq9}r_{k-9}^{-d\tau/8}\leq v_\star\,.
\end{equation}
Here~$g$ is the constant of~\eqref{e.gamma.star}, and~$c_\star,g_\star,v_\star\in(0,1]$ and~$R_\star\in[1,\infty)$ depend only on~$d$; the parameters are chosen so that~\eqref{e.perf.thresholds} holds (Appendix~\ref{app.parameters}). A proof which needs one of them small or large states the bound and cites~\eqref{e.perf.thresholds}.

\paragraph{The geometry.}
We use Lemma~\ref{l.hierarchy} as follows, for the family of the balls of a fixed obstacle or of one of the sets~$\cW_i$ of Proposition~\ref{p.enlargement}; either is an attached union (Definition~\ref{d.attached}).
\begin{itemize}
\item \emph{Separation.} Two distinct balls~$B_b(p)$ and~$B_{b'}(p')$ of the family of the same generation satisfy
\begin{equation}
\label{e.perf.sep}
|p-p'|\geq R_\star(b+b')\,.
\end{equation}

\item \emph{Ratio.} If a ball~$B_b(p)$ of the family has a lower generation than another ball~$B_{b'}(p')$, then
\begin{equation}
\label{e.perf.ratio}
b\leq g\,b'\leq g_\star\,b'\,.
\end{equation}

\item \emph{Sparseness.} For a ball~$B_b(p)$ of the family of generation~$k$, and for~$s\geq b/(10C_{\rm rad})$ and~$y\in\Rd$,
\begin{equation}
\label{e.perf.sparse}
\Bigl|\,B_s(y)\cap\bigcup\bigl\{2D\,:\,D\mbox{ in the family, of generation less than }k\bigr\}\Bigr|\leq v_\star\,|B_s|\,.
\end{equation}
\end{itemize}
The first two are Lemma~\ref{l.hierarchy}(a), the third Lemma~\ref{l.hierarchy}(c): for a generation~$j<k$, the lower end of the window of generation~$j+1$ is at most that of generation~$k$, hence at most~$b\leq10C_{\rm rad}s$.

A ball~$B_b(p)$ of a fixed obstacle is either a \emph{root}, and then~$B_{2.4b}(p)$ meets no ball of a higher generation, or it has at most~$d$ \emph{parents}. These are balls~$B_{b_i}(p_i)$ of higher generations with~$|p-p_i|=b_i$, which cover the balls of the higher generations inside~$B_{2b}(p)$ (Definition~\ref{d.attached}, Proposition~\ref{p.fixed}(a)), and whose outward normals at~$p$ are nearly orthogonal: with the notation~$\nu_a(y)$ of Subsection~\ref{ss.holes.attached},
\begin{equation}
\label{e.perf.normals}
\bigl|\nu_{p_i}(p)\cdot\nu_{p_{i'}}(p)\bigr|\leq g^{\nf12}
\quad\mbox{for }i\neq i'\,.
\end{equation}

\begin{lemma}[Large balls]
\label{l.perf.large}
There exists a constant~$M_0(d)\in[2,\infty)$ such that the following holds. Let~$K$ be a fixed obstacle and~$B_\varrho(z)$ a ball which is not contained in~$K$, and call a ball of~$K$ \emph{large} if it meets~$B_\varrho(z)$ and its radius is at least~$M_0\varrho$. Then there exists a unit vector~$\nu_*$ such that a segment in~$B_\varrho(z)$ which starts at a point of no large ball, and whose direction differs from~$\nu_*$ by less than~$3/(4\sqrt d)$, meets no large ball.
\end{lemma}

\begin{proof}
Let~$M_0\coloneqq64d$; by~\eqref{e.perf.thresholds}, $g^{\nf12}+8g\leq\nf1{32d}$. If there are large balls, let~$B_{b_0}(p_0)$ be one of the lowest generation. By~\eqref{e.perf.sep}, the others have higher generations, and as~$B_\varrho(z)\subseteq B_{2b_0}(p_0)$, they meet~$B_\varrho(z)$ only inside the parents~$B_{b_i}(p_i)$, $1\leq i\leq m$, of~$B_{b_0}(p_0)$ which meet it.

At a point~$y_0\in B_\varrho(z)\setminus K$, the mutual inner products of the vectors~$\nu_{p_i}(y_0)$, $0\leq i\leq m$, are at most~$\nf1{16d}$ in absolute value: for two parents by~\eqref{e.perf.normals}, because~$\nu_{p_i}(y_0)$ is within~$4g$ of~$\nu_{p_i}(p_0)$, by~\eqref{e.lin}, and for~$i=0$ and a parent by the cosine law in the triangle of~$y_0$ and the two centers. So there are at most~$d$ of these vectors, and their sum, divided by its length, is a unit vector~$\nu_*$ with
\begin{equation*}
\nu_*\cdot\nu_{p_i}(y)\geq\frac3{4\sqrt d}
\quad\mbox{for every~$0\leq i\leq m$ and~$y\in B_\varrho(z)$,}
\end{equation*}
because~$|\nu_{p_i}(y)-\nu_{p_i}(y_0)|\leq4/M_0$, by~\eqref{e.lin}. So the distance to each~$p_i$ increases along a segment as in the statement, which therefore meets none of the balls~$B_{b_i}(p_i)$, and no large ball.
\end{proof}

\subsection{Currents off a fixed obstacle}
\label{ss.perf.currents}

For a fixed obstacle~$K$, we construct vector fields with a prescribed divergence which vanish on~$K$; by duality, they give a Poincar\'e inequality in the complement of~$K$. Section~\ref{s.update} uses part~(i) of the next proposition to restore the divergence of a current which has been cut off near a hole; part~(ii) is behind the extension operator and the Harnack inequality of Section~\ref{s.harnack}.

\begin{proposition}[Annular lift and Poincar\'e inequality off a fixed obstacle]
\label{p.clearing}
There exists a constant~$C(d)\in[1,\infty)$ such that the following holds for every fixed obstacle~$K$.
\begin{enumerate}[label=(\roman*)]
\item \emph{Annular lift.} Let~$B_R(x_*)$ be a root of~$K$. For every~$f\in L^{2d}(\Rd)$ of mean zero which vanishes on~$K$ and outside the annulus~$B_{1.6R}(x_*)\setminus\overline B_{1.1R}(x_*)$, there exists a vector field~$G\in L^{4d}(\Rd;\Rd)$, which depends linearly on~$f$ and vanishes on~$K$ and outside a compact subset of the larger annulus~$B_{1.62R}(x_*)\setminus\overline B_{1.08R}(x_*)$, such that~$-\nabla\cdot G=f$ in~$\Rd$ and
\begin{equation}
\label{e.perf.lift}
\|G\|_{L^{4d}(\Rd)}\leq CR^{\nf34}\,\|f\|_{L^{2d}(\Rd)}\,.
\end{equation}
The field~$G$ is determined by~$f$ and by the balls of~$K$ which meet the larger annulus.

\item \emph{Poincar\'e inequality.} For every ball~$B_R(x_0)$ and every~$u\in W^{1,\nf32}(B_{CR}(x_0)\setminus K)$,
\begin{equation}
\label{e.perf.poincare}
\inf_{c\in\R}\|u-c\|_{L^{\nf32}(B_R(x_0)\setminus K)}\leq CR\,\|\nabla u\|_{L^{\nf32}(B_{CR}(x_0)\setminus K)}\,.
\end{equation}
\end{enumerate}
\end{proposition}

By H\"older's inequality, \eqref{e.perf.lift} implies that~$\|G\|_{L^p(\Rd)}\leq CR\,\|f\|_{L^p(\Rd)}$ for~$p\in\{2d,4d\}$. We write~$C_{\eqref{e.perf.poincare}}$ for the constant of part~(ii), which is both the dilation of the ball and the factor in~\eqref{e.perf.poincare}.

Both parts start from a field with the right divergence which ignores the small balls of~$K$. Lemma~\ref{l.perf.removal} removes it from these balls, one generation at a time: the field is cut off near a ball~$D$ of generation~$j$, and its divergence is restored by solving a Neumann problem in the \emph{crescent} of~$D$, the part of~$2D\setminus\overline D$ outside the closures of the balls of~$K$ of generation greater than~$j$ (Lemma~\ref{l.perf.crescent}).

\paragraph{Neumann problems in balls and shells.}
Let~$S$ be a ball of radius~$b$, or a round shell of outer radius~$b$ and of one of finitely many fixed proportions. For~$1<q<\infty$ and~$Y\in L^q(S;\Rd)$, the \emph{gradient projection} of~$Y$ in~$S$ is the field~$\nabla w$, where~$w\in W^{1,q}(S)$ is a solution of
\begin{equation}
\label{e.perf.proj}
\int_S\nabla w\cdot\nabla\varphi=\int_SY\cdot\nabla\varphi
\quad\mbox{for every }\varphi\in W^{1,q'}(S)\,.
\end{equation}
The projection has norm one on~$L^2(S)$ and at most~$C(d,q)$ on~$L^q(S)$ \cite[Theorem~1,~(44)]{AuQ02}.

The \emph{Neumann problem} in~$S$ with a datum~$F\in L^{2d/(d+2)}(S)$ of mean zero is~$\int_S\nabla w\cdot\nabla\varphi=\int_SF\varphi$ for every~$\varphi\in H^1(S)$, and the \emph{Neumann gradient} of~$F$ in~$S$ is the field~$\nabla w$, extended by zero; its divergence in~$\Rd$ is~$-F\,\indc_S$. If~$s>1$, $2\leq q<\infty$ and~$\nf1s-\nf1q\leq\nf1d$, then
\begin{equation}
\label{e.perf.neumann}
\|\nabla w\|_{\L^q(S)}\leq C(d,s,q)\,b\,\|F\|_{\L^s(S)}\,,
\end{equation}
because~$\nabla w$ is the gradient projection of a field~$Y$ with~$\|Y\|_{\L^q(S)}\leq Cb\,\|F\|_{\L^s(S)}$, which the Sobolev--Poincar\'e inequality and the Hahn--Banach theorem provide.

\begin{lemma}[The Neumann problem in a crescent]
\label{l.perf.crescent}
There exists a constant~$C(d)<\infty$ such that the following holds. Let~$K$ be a fixed obstacle, let~$D=B_b(p)$ be a ball of~$K$, and let~$(s,q)$ be~$(2d,8d)$ or~$(3,6d/(2d-3))$. For every~$f\in L^s(2D)$ of mean zero which vanishes outside the crescent of~$D$, the Neumann problem in the crescent with the datum~$f$ has a unique solution~$u$ of mean zero in~$H^1$ of the crescent, and its gradient, extended by zero, satisfies
\begin{equation}
\label{e.perf.crescent}
\|\nabla u\|_{\L^q(2D)}\leq C\,b\,\|f\|_{\L^s(2D)}\,.
\end{equation}
\end{lemma}

\begin{proof}
Let~$p=0$ and~$b=1$. For a root, the crescent is the shell~$B_2\setminus\overline B_1$, and the lemma is~\eqref{e.perf.neumann}.

Otherwise~$D$ has~$m\leq d$ parents~$B_{b_i}(p_i)$, and a point~$y$ lies outside the closure of the~$i$-th parent if and only if~$\nu_{p_i}(0)\cdot y+|y|^2/(2b_i)>0$. Let~$N$ be the~$d\times d$ matrix whose first~$m$ rows are the~$\nu_{p_i}(0)$ and whose other rows form an orthonormal basis of their orthogonal complement, and let
\begin{equation*}
\Phi(y)\coloneqq|y|\,\frac{Ny+|y|^2\bigl(\tfrac1{2b_1},\ldots,\tfrac1{2b_m},0,\ldots,0\bigr)}{\bigl|Ny+|y|^2\bigl(\tfrac1{2b_1},\ldots,\tfrac1{2b_m},0,\ldots,0\bigr)\bigr|}\,.
\end{equation*}
By~\eqref{e.perf.normals}, $N$ is within~$Cg^{\nf12}$ of an orthogonal matrix, and~$1/b_i\leq g$ by~\eqref{e.perf.ratio}. So~$\Phi$ is a bi-Lipschitz map of the shell onto itself whose derivative is within~$Cg^{\nf12}$ of an orthogonal matrix, and it maps the crescent onto the part of the shell in which the first~$m$ coordinates are positive. In particular, Poincar\'e's inequality holds in the crescent, and~$u$ exists and is unique.

The extension~$v$ of~$u\circ\Phi^{-1}$ to the shell which is even in each of these coordinates solves a Neumann problem in the shell, with a symmetric coefficient field~$A$ such that~$|A-\Id|\leq Cg^{\nf12}$ and a datum~$F$ of mean zero such that~$\|F\|_{L^s}\leq C\|f\|_{L^s}$: with the integrals over the shell,
\begin{equation*}
\int\nabla v\cdot\nabla\varphi=\int F\varphi+\int(\Id-A)\nabla v\cdot\nabla\varphi
\quad\mbox{for every~$\varphi$ in~$H^1$ of the shell.}
\end{equation*}
So~$\nabla v$ is the sum of the Neumann gradient of~$F$ and of the gradient projection of~$(\Id-A)\nabla v$. By~\eqref{e.perf.thresholds}, the map which sends a field~$X$ to the gradient projection of~$(\Id-A)X$ has norm at most~$Cg^{\nf12}\leq\nf12$ on~$L^2$ and on~$L^q$ of the shell. Hence~$\nabla v$, the only solution in~$L^2$ of this equation, lies in~$L^q$, with at most twice the norm of the Neumann gradient of~$F$, and~\eqref{e.perf.neumann} gives~\eqref{e.perf.crescent}.
\end{proof}

\begin{lemma}[Removal]
\label{l.perf.removal}
There exists a constant~$C(d)<\infty$ such that the following holds. Let~$K$ be a fixed obstacle, and let~$(s,t,q)$ be one of the triples
\begin{equation*}
(2d,4d,8d)
\qand
\Bigl(3\,,\,\frac{12d}{4d-3}\,,\,\frac{6d}{2d-3}\Bigr)\,.
\end{equation*}
Let~$k\geq9$ and~$\varrho>0$, and let~$S\subseteq\Rd$ be a compact set such that every ball~$D$ of~$K$ of generation less than~$k$ for which~$2D$ meets~$S+\overline B_{5\varrho}$ has radius at most~$\varrho$. Let~$f\in L^s(\Rd)$ and~$G\in L^t(\Rd;\Rd)$ vanish outside~$S$, with
\begin{equation*}
-\nabla\cdot G=f\quad\mbox{in }\Rd\,,
\end{equation*}
and suppose that~$f$ vanishes on~$K$ and that~$G$ vanishes on every ball of~$K$ of generation at least~$k$. Then there exists a field~$\widetilde G\in L^t(\Rd;\Rd)$, which depends linearly on~$(f,G)$, such that~$-\nabla\cdot\widetilde G=f$ in~$\Rd$, such that~$\widetilde G$ vanishes on~$K$ and outside~$S+\overline B_{5\varrho}$, and such that
\begin{equation}
\label{e.perf.removal}
\|\widetilde G\|_{L^t(\Rd)}\leq C\bigl(\|G\|_{L^t(\Rd)}+\varrho^{\nf34}\|f\|_{L^s(\Rd)}\bigr)\,.
\end{equation}
\end{lemma}

\begin{proof}
The heart of the proof is the estimate~\eqref{e.perf.absorb} of Step~2: a correction is passed on to the lower generations only through its values on their balls~$2D$, which fill a small part of its support, and there it is integrable to a higher power.

\smallskip

\emph{Step 1.} We construct~$\widetilde G$ by a recursion over the generations~$j=k-1,k-2,\ldots,9$, which starts from the set~$S_k\coloneqq S$ and the field~$G_{k-1}\coloneqq G$ of the statement. A ball~$D$ of~$K$ of generation~$j$ is \emph{processed} if the closure of~$2D$ meets~$S_{j+1}$, and~$S_j$ is the union of~$S_{j+1}$ and of these closures. By~\eqref{e.perf.ratio} and the hypothesis of the lemma, the processed balls of a generation have radii at most~$\varrho$ and, as~$g\leq\nf15$, at most a fifth of those of the higher generations, so that~$S_9\subseteq S+\overline B_{5\varrho}$.

We index the processed balls of all the generations by~$\beta$, and we write~$D_\beta=B_{\rho_\beta}(p_\beta)$ for the ball and~$j(\beta)$ for its generation. Let~$\zeta_\beta$ be a smooth function with values in~$[0,1]$ which equals one on~$D_\beta$, vanishes outside~$\nf32D_\beta$ and satisfies~$|\nabla\zeta_\beta|\leq C/\rho_\beta$, and let
\begin{equation}
\label{e.perf.rec}
G_{j-1}\coloneqq\Bigl(1-\sum_{j(\beta)=j}\zeta_\beta\Bigr)G_j+\sum_{j(\beta)=j}h_\beta\,,
\end{equation}
where~$h_\beta$ is the gradient, extended by zero, of the solution of Lemma~\ref{l.perf.crescent} in the crescent of~$D_\beta$ with the datum~$\zeta_\beta f-\nabla\zeta_\beta\cdot G_j$. The field of the statement is~$\widetilde G\coloneqq G_8$.

By induction, $-\nabla\cdot G_j=f$ in~$\Rd$, and~$G_j$ vanishes outside~$S_{j+1}$ and on the balls of~$K$ of generation greater than~$j$. Indeed, the datum of~$h_\beta$ then vanishes outside the crescent of~$D_\beta$, because~$f$ vanishes on~$K$ and the cutoff is constant on~$D_\beta$; it has mean zero, by the equation of~$G_j$ tested with the cutoff; and the balls~$2D_\beta$ of one generation are disjoint, by~\eqref{e.perf.sep}.
\smallskip

\emph{Step 2.} We prove~\eqref{e.perf.removal}. For each~$\beta$, let~$m_\beta$ be the indicator function of the union of the balls~$2D_{\beta'}$ with~$j(\beta')<j(\beta)$. By~\eqref{e.perf.sparse},
\begin{equation}
\label{e.perf.half}
\fint_{2D_\beta}m_\beta\leq v_\star\,,
\end{equation}
so the sets~$2D_\beta\cap\{m_\beta=0\}$ are disjoint, and each fills at least half of~$2D_\beta$, as~$v_\star\leq\nf12$. Let
\begin{equation*}
\|h\|_X\coloneqq\Bigl(\sum_\beta|2D_\beta|\,\|h_\beta\|_{\L^q(2D_\beta)}^t\Bigr)^{\nf1t}\,.
\end{equation*}
For~$1\leq a_1<a_2<\infty$, the maximal theorem in~$L^{a_2/a_1}(\Rd)$, integrated over these disjoint sets, gives
\begin{equation}
\label{e.perf.max1}
\Bigl(\sum_\beta|2D_\beta|\,\|w\|_{\L^{a_1}(2D_\beta)}^{a_2}\Bigr)^{\nf1{a_2}}\leq C(d,a_2/a_1)\,\|w\|_{L^{a_2}(\Rd)}
\quad\mbox{for every }w\in L^{a_2}(\Rd)\,.
\end{equation}
Let~$a$ be the exponent with~$\nf1a=1-\nf1q-\nf1{16d}$; then~$a<t'$, because~$\nf1t-\nf1q\geq\nf1{8d}$ for both triples. By duality, H\"older's inequality on~$2D_\beta$ with the exponents~$16d$, $q$ and~$a$, and~\eqref{e.perf.max1} with~$(a_1,a_2)=(a,t')$, every family of measurable sets~$E_\beta\subseteq2D_\beta$ satisfies
\begin{equation}
\label{e.perf.max2}
\Bigl\|\sum_\beta\indc_{E_\beta}|h_\beta|\Bigr\|_{L^t(\Rd)}\leq C\,\sup_\beta\Bigl(\frac{|E_\beta|}{|2D_\beta|}\Bigr)^{\!\nf1{16d}}\,\|h\|_X\,.
\end{equation}

By~\eqref{e.perf.rec}, the field~$G_j$ is the sum of~$G$ and of the fields~$h_{\beta'}$ of the generations greater than~$j$, each multiplied by a function with values in~$[0,1]$, and for these~$\beta'$ the function~$m_{\beta'}$ equals one on~$2D_\beta$ if~$j(\beta)=j$. Hence Lemma~\ref{l.perf.crescent} and the bound for~$\nabla\zeta_\beta$ give
\begin{equation*}
\|h_\beta\|_{\L^q(2D_\beta)}\leq C\rho_\beta\,\|f\|_{\L^s(2D_\beta)}+C\,\Bigl\||G|+\sum_{\beta'}m_{\beta'}\,|h_{\beta'}|\Bigr\|_{\L^s(2D_\beta)}\,.
\end{equation*}
We take the norm of~$X$ on both sides. The term with~$f$ contributes at most~$C\varrho^{\nf34}\|f\|_{L^s(\Rd)}$, because~$d(\nf1s-\nf1t)=\nf14$ for both triples, $t>s$, the balls~$2D_\beta$ of one generation are disjoint, and the largest radii of the generations decrease geometrically. For the other term we use~\eqref{e.perf.max1} with~$(a_1,a_2)=(s,t)$, and then~\eqref{e.perf.max2} for the sets~$2D_\beta\cap\{m_\beta=1\}$, with~\eqref{e.perf.half}. The result is
\begin{equation}
\label{e.perf.absorb}
\|h\|_X\leq C\,\|G\|_{L^t(\Rd)}+C\varrho^{\nf34}\|f\|_{L^s(\Rd)}+C\,v_\star^{\nf1{16d}}\,\|h\|_X\,.
\end{equation}
By~\eqref{e.perf.thresholds}, $Cv_\star^{\nf1{16d}}\leq\nf12$, and the last term is absorbed. As~$|\widetilde G|\leq|G|+\sum_\beta|h_\beta|$, \eqref{e.perf.max2} for the sets~$2D_\beta$ then gives~\eqref{e.perf.removal}.
\end{proof}

\paragraph{Segment currents.}
Let~$\psi$ be a bounded probability density and~$f\in L^1(\Rd)$, both with compact support. The \emph{segment current}~$G_\psi[f]$ is the field such that, for every bounded continuous field~$X$,
\begin{equation}
\label{e.perf.segment}
\int G_\psi[f]\cdot X=\int f(y)\int\psi(a)\int_0^1(y-a)\cdot X\bigl(y+\sigma(a-y)\bigr)\,d\sigma\,da\,dy\,.
\end{equation}
For~$X=\nabla\varphi$ the inner integral is~$\varphi(y)-\varphi(a)$. Therefore
\begin{equation}
\label{e.perf.segdiv}
-\nabla\cdot G_\psi[f]=f-\Bigl(\int f\Bigr)\psi\quad\mbox{in }\Rd\,.
\end{equation}
The field~$G_\psi[f]$ vanishes outside the union of the segments from the support of~$f$ to that of~$\psi$. If both supports lie in a ball of radius~$\varrho$, the substitution~$x=y+\sigma(a-y)$ gives
\begin{equation}
\label{e.perf.segkernel}
\bigl|G_\psi[f](x)\bigr|\leq C\varrho^d\,\|\psi\|_{L^\infty}\int|x-y|^{1-d}|f(y)|\,dy\,.
\end{equation}

\begin{proof}[Proof of Proposition~\ref{p.clearing}]
(i) Let~$k$ be the generation of the root. By~\eqref{e.perf.sep}, \eqref{e.perf.ratio} and the definition of a root, no ball of~$K$ of generation at least~$k$ meets the larger annulus, and those of the lower generations have radii at most~$gR$. We apply Lemma~\ref{l.perf.removal} to~$f$ and its Neumann gradient in the smaller annulus, with the first triple, the generation~$k$, the radius~$gR$ and the closed smaller annulus as the compact set. Its field~$G$ is linear in~$f$, vanishes on~$K$ and outside the closed~$5gR$-neighborhood of the smaller annulus, a compact subset of the larger one as~$5g<\nf1{50}$ by~\eqref{e.perf.thresholds}, and involves only the balls of~$K$ which meet the larger annulus. Finally, \eqref{e.perf.removal} and~\eqref{e.perf.neumann} give~\eqref{e.perf.lift}.

\smallskip

(ii) We may assume that~$|B_R(x_0)\setminus K|>0$. By duality, and by approximation of~$u$ by restrictions of smooth functions (the components of~$K$ have Lipschitz boundaries, Proposition~\ref{p.fixed}(e)), it suffices to construct, for every function~$f$ of mean zero which vanishes outside~$B_R(x_0)\setminus K$ and satisfies~$\|f\|_{L^3(\Rd)}\leq1$, a field~$\widetilde G\in L^3(\Rd;\Rd)$ which vanishes on~$K$ and outside a compact subset of~$B_{CR}(x_0)$, such that~$-\nabla\cdot\widetilde G=f$ in~$\Rd$ and
\begin{equation}
\label{e.perf.dualG}
\|\widetilde G\|_{L^3(\Rd)}\leq CR\,.
\end{equation}
Let~$\nu_*$ be the unit vector of Lemma~\ref{l.perf.large} for the ball~$B_{10\sqrt dR}(x_0)$, and let~$\psi$ be a smooth probability density which is supported in~$B_R(x_0+8\sqrt d\,R\,\nu_*)$ and bounded by~$CR^{-d}$. The segments from the points of~$B_R(x_0)\setminus K$ to the support of~$\psi$ lie in~$B_{10\sqrt dR}(x_0)$, and their directions are as close to~$\nu_*$ as Lemma~\ref{l.perf.large} requires. So the segment current~$G_\psi[f]$, whose divergence is~$-f$ by~\eqref{e.perf.segdiv}, vanishes outside this ball and on every ball of~$K$ of radius at least~$10\sqrt dM_0R$ which meets it. By~\eqref{e.perf.segkernel} and Young's inequality, for the exponent~$t=12d/(4d-3)$ of the second triple of Lemma~\ref{l.perf.removal},
\begin{equation*}
\|G_\psi[f]\|_{L^t(\Rd)}\leq CR^{\nf34}\|f\|_{L^3(\Rd)}\leq CR^{\nf34}\,.
\end{equation*}

By~\eqref{e.perf.sep} and~\eqref{e.perf.ratio}, with~$R_\star\geq16$ by~\eqref{e.perf.thresholds}, there is a generation~$k$ such that the balls~$D$ of~$K$ for which~$2D$ meets~$\overline B_{10\sqrt d(1+5M_0)R}(x_0)$ have radii at most~$10\sqrt dM_0R$ if their generation is less than~$k$, and greater otherwise; the field~$G_\psi[f]$ vanishes on those of the second kind which meet~$B_{10\sqrt dR}(x_0)$.

So Lemma~\ref{l.perf.removal} applies to~$f$ and~$G_\psi[f]$, with the second triple, the generation~$k$, the set~$\overline B_{10\sqrt dR}(x_0)$ and the radius~$10\sqrt dM_0R$. Its field~$\widetilde G$ vanishes on~$K$ and outside~$\overline B_{10\sqrt d(1+5M_0)R}(x_0)$, and~\eqref{e.perf.removal}, the bound for~$G_\psi[f]$ and H\"older's inequality on this ball give~\eqref{e.perf.dualG}, with~$C\geq10\sqrt d(1+6M_0)$.
\end{proof}

\subsection{Extension}
\label{ss.perf.extension}

The next proposition gives an extension operator across a fixed obstacle~$K$, and with it Sobolev's and Morrey's inequalities in the complement of~$K$. It adapts Whitney's construction~\cite[Chapter~VI]{Stein}: the extension at a point of~$K$ is an average of the function over the nearby part of the complement, and the Poincar\'e inequality~\eqref{e.perf.poincare} bounds its gradient.

\begin{proposition}[Extension across a fixed obstacle]
\label{p.extension}
There exists a constant~$C(d)<\infty$ such that the following holds. For every fixed obstacle~$K$ there is a linear operator~$\operatorname{Ext}$, which acts on the functions on~$\Rd\setminus K$ that are integrable on every bounded set, such that~$\operatorname{Ext}u=u$ on~$\Rd\setminus K$ and~$\operatorname{Ext}1=1$, and such that, for~$p\in\{2,2d,4d\}$:
\begin{enumerate}[label=(\roman*)]
\item If~$u\in W^{1,p}(\Rd\setminus K)$, then~$\operatorname{Ext}u\in W^{1,p}(\Rd)$,
\begin{equation}
\label{e.perf.ext}
\|\nabla\operatorname{Ext}u\|_{L^p(\Rd)}\leq C\,\|\nabla u\|_{L^p(\Rd\setminus K)}
\end{equation}
and
\begin{equation*}
\|\operatorname{Ext}u\|_{L^p(\Rd)}\leq C\,\|u\|_{L^p(\Rd\setminus K)}\,.
\end{equation*}
The bound~\eqref{e.perf.ext} also holds, for~$p\in\{2d,4d\}$, if~$u\in H^1(\Rd\setminus K)$ and~$\nabla u\in L^p(\Rd\setminus K)$.

\item \emph{Local form.} Let~$\eta_{\rm ext}\coloneqq(1000\,C_{\eqref{e.perf.poincare}})^{-1}$, and let~$B_R(x_0)$ be a ball such that every ball of~$K$ which meets it has radius at most~$\eta_{\rm ext}R$. Then the restriction of~$\operatorname{Ext}u$ to~$B_R(x_0)$ depends only on the restriction of~$u$ to~$B_{2R}(x_0)\setminus K$, and~\textup{(i)} holds with~$B_R(x_0)$ in place of~$\Rd$ on the left sides and~$B_{2R}(x_0)\setminus K$ in place of~$\Rd\setminus K$ on the right sides.
\end{enumerate}
\end{proposition}

\begin{proof}
The complement of~$K$ is thick: there is a constant~$c(d)>0$ such that
\begin{equation}
\label{e.perf.thick}
|B_l(z)\setminus K|\geq c\,|B_l|\quad\mbox{for every~$l>0$ and every~$z$ in the closure of~$\Rd\setminus K$,}
\end{equation}
and
\begin{equation}
\label{e.perf.depth}
\dist(x,\Rd\setminus K)\leq3b\quad\mbox{for every point~$x$ of a ball~$B_b(p)$ of~$K$.}
\end{equation}

For~\eqref{e.perf.thick}, let~$\epsilon(d)>0$ be small. By~\eqref{e.perf.sep}, \eqref{e.perf.ratio} and~\eqref{e.perf.thresholds}, for~$r=l$ or for~$r=\epsilon l/(2M_0)$, every ball of~$K$ which meets~$B_r(z)$ is either large, in the sense of Lemma~\ref{l.perf.large} for~$B_r(z)$, or of radius less than~$\epsilon r$. A ball of radius comparable to~$r$, at the distance~$\nf12r$ from~$z$ in the direction~$\nu_*$ of that lemma, meets no large ball, and by~\eqref{e.perf.sep} and~\eqref{e.perf.sparse} the other balls of~$K$ cover a small fraction of it.

The bound~\eqref{e.perf.depth} is proved in the same way, with a ball at the distance~$\nf32b$ from~$p$ in the direction of the sum of the normals~$\nu_{p_i}(p)$ of the parents of~$B_b(p)$, or in any direction if~$B_b(p)$ is a root, since then~$B_{2.4b}(p)$ meets no ball of a higher generation.

Let~$\psi\in C^\infty_c(B_3)$ be a radial function with values in~$[0,1]$ which equals one on~$B_2$. Let~$\operatorname{Ext}u\coloneqq u$ on~$\Rd\setminus K$ and, for~$x$ in the interior of~$K$,
\begin{equation}
\label{e.perf.whitney}
\operatorname{Ext}u(x)\coloneqq\frac{\displaystyle\int_{\Rd\setminus K}\psi\Bigl(\frac{y-x}{\dist(x,\Rd\setminus K)}\Bigr)u(y)\,dy}{\displaystyle\int_{\Rd\setminus K}\psi\Bigl(\frac{y-x}{\dist(x,\Rd\setminus K)}\Bigr)\,dy}\,.
\end{equation}
By~\eqref{e.perf.thick}, the denominator is at least~$c\,\dist(x,\Rd\setminus K)^d$, so~$\operatorname{Ext}$ is linear and~$\operatorname{Ext}1=1$. The distance to~$\Rd\setminus K$ is~$1$-Lipschitz. Subtracting from~$u$ the constant of~\eqref{e.perf.poincare} for the ball of three times this distance about~$x$, and differentiating~\eqref{e.perf.whitney}, we obtain, almost everywhere in~$K$,
\begin{equation}
\label{e.perf.pointwise}
|\nabla\operatorname{Ext}u(x)|\leq C\,\bigl\|\indc_{\Rd\setminus K}\nabla u\bigr\|_{\L^{\nf32}(B_\rho(x))}\leq C\Bigl(\operatorname{Max}\bigl(\indc_{\Rd\setminus K}|\nabla u|^{\nf32}\bigr)(x)\Bigr)^{\nf23}\,,
\end{equation}
where~$\rho=3C_{\eqref{e.perf.poincare}}\dist(x,\Rd\setminus K)$. In the same way, $|\operatorname{Ext}u(x)|\leq C\operatorname{Max}(\indc_{\Rd\setminus K}|u|)(x)$.

As~$\partial K$ is a null set, the maximal theorem gives the two bounds of~(i), with the pointwise gradient of~$\operatorname{Ext}u$. This is its weak gradient in~$\Rd$: the components of~$K$ have Lipschitz boundaries (Proposition~\ref{p.fixed}(e)), $\operatorname{Ext}u$ is continuous in~$\Rd$ if~$u$ is the restriction of a function in~$C^\infty_c(\Rd)$, and these are dense in~$W^{1,p}(\Rd\setminus K)$. The last assertion of~(i) follows from the case~$p=2$ and~\eqref{e.perf.pointwise}.

For~(ii), let~$x\in B_R(x_0)\cap K$. By~\eqref{e.perf.depth} and the definition of~$\eta_{\rm ext}$, the radius~$\rho$ of~\eqref{e.perf.pointwise} is less than~$\nf1{100}R$. So~$\operatorname{Ext}u(x)$ depends only on~$u$ in~$B_{2R}(x_0)\setminus K$, and~\eqref{e.perf.pointwise} holds at~$x$ with the indicator function of~$B_{2R}(x_0)\setminus K$ in place of that of~$\Rd\setminus K$.
\end{proof}

\subsection{Flattening}
\label{ss.perf.flattening}

The flattening replaces a function, near each hole, by its mean over a ball, so that its gradient vanishes on the hole. Its transpose turns a current into a current with the same divergence which does not see the original current in the holes (Lemma~\ref{l.flattening}).

Let~$\Omega\subseteq\Rd$ be open, and let~$B_{s_\alpha}(x_\alpha)$ be finitely many balls whose closures lie in~$\Omega$, the \emph{sampling balls}. Each has a generation~$k_\alpha$, and those of one generation are disjoint. For each~$\alpha$, let~$\zeta_\alpha$ be a Lipschitz function with values in~$[0,1]$ and compact support in~$B_{s_\alpha}(x_\alpha)$ such that
\begin{equation}
\label{e.flat.cutoffs}
|\nabla\zeta_\alpha|\leq\frac{C_{\eqref{e.flat.cutoffs}}}{s_\alpha}
\qand
\zeta_\alpha\ \mbox{ is constant on every sampling ball of a lower generation,}
\end{equation}
where~$C_{\eqref{e.flat.cutoffs}}<\infty$, and let~$K_\alpha\subseteq\{\zeta_\alpha=1\}$ be a measurable set, the \emph{plateau} of~$\alpha$. In the applications it contains a hole, and the cutoffs are functions of the quotient distance of Lemma~\ref{l.quotient}. Let
\begin{equation}
\label{e.flat.partition}
\omega_\alpha\coloneqq\zeta_\alpha\!\!\prod_{\alpha'\,:\,k_{\alpha'}>k_\alpha}\!\!(1-\zeta_{\alpha'})
\qand
\Pi\coloneqq\prod_{\alpha}(1-\zeta_\alpha)\,.
\end{equation}
The cutoffs of one generation have disjoint supports, so the sum of the~$\omega_\alpha$ telescopes:
\begin{equation}
\label{e.flat.unity}
\Pi+\sum_\alpha\omega_\alpha=1\,.
\end{equation}
Here~$\Pi$ vanishes on the plateaux and~$\omega_\alpha$ is supported in the sampling ball of~$\alpha$. With~$(v)_U\coloneqq\fint_Uv$ for the mean of~$v$ over a set~$U$, the \emph{flattening} of~$v\in H^1(\Omega)$ is
\begin{equation}
\label{e.flat}
v^\flat\coloneqq\Pi\,v+\sum_\alpha\omega_\alpha\,(v)_{B_{s_\alpha}(x_\alpha)}\,.
\end{equation}

\begin{lemma}[Flattening]
\label{l.flattening}
In this setting, there exists~$C(d,C_{\eqref{e.flat.cutoffs}})<\infty$ such that the following holds.
\begin{enumerate}[label=(\roman*)]
\item For every~$v\in H^1(\Omega)$, the function~$v^\flat-v$ belongs to~$H^1_0(\Omega)$ and vanishes outside the supports of the cutoffs~$\zeta_\alpha$, the function~$v^\flat$ is constant on each plateau~$K_\alpha$, and
\begin{equation}
\label{e.flat.grad}
|\nabla v^\flat|\leq C\operatorname{Max}\bigl(\indc_\Omega|\nabla v|\bigr)
\quad\mbox{almost everywhere in }\Omega\,.
\end{equation}

\item Let~$\mathbf q\in L^2(\Omega;\Rd)$ and~$f\in L^2(\Omega)$ satisfy~$\int_\Omega\mathbf q\cdot\nabla h=\int_\Omega fh$ for every~$h\in H^1_0(\Omega)$. There exists a field~$\widetilde{\mathbf q}\in L^2(\Omega;\Rd)$, which is linear in~$(\mathbf q,f)$ and is determined by~$f$ and by the restriction of~$\mathbf q$ to the complement of the plateaux, with the following two properties. First,
\begin{equation}
\label{e.flat.R}
\widetilde{\mathbf q}-\mathbf q=\sum_\alpha R_\alpha\,,
\end{equation}
where the field~$R_\alpha$ vanishes outside the closed sampling ball of~$\alpha$ and is orthogonal in~$L^2$ to~$\nabla v$ for every~$v\in H^1(B_{s_\alpha}(x_\alpha))$. Second, for every measurable set~$E\subseteq\Omega$ which contains every sampling ball that it meets,
\begin{equation}
\label{e.flat.q}
\|\widetilde{\mathbf q}\|_{L^2(E)}\leq C\,\|\mathbf q\|_{L^2(E\setminus\bigcup_\alpha K_\alpha)}+C\,\Bigl\|f\sum_\alpha s_\alpha\,\omega_\alpha\Bigr\|_{L^2(E)}\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
It suffices to treat the plateaux~$K_\alpha=\{\zeta_\alpha=1\}$. For~$Y\in L^2(\Omega;\Rd)$ and~$x\in B_{s_\alpha}(x_\alpha)$, let
\begin{equation*}
Y_\alpha(x)\coloneqq\fint_{B_{s_\alpha}(x_\alpha)}\int_0^1(y-x)\cdot Y\bigl(x+\sigma(y-x)\bigr)\,d\sigma\,dy\,.
\end{equation*}
Let~$G_\alpha[F]$ be the segment current~\eqref{e.perf.segment} of~$F\in L^2(B_{s_\alpha}(x_\alpha))$, with the normalized indicator function of this ball as~$\psi$; then~$\int FY_\alpha=-\int G_\alpha[F]\cdot Y$. So~$|Y_\alpha|\leq Cs_\alpha\operatorname{Max}(\indc_\Omega|Y|)$, by~\eqref{e.perf.segkernel}, and
\begin{equation}
\label{e.flat.D}
Y_\alpha=(v)_{B_{s_\alpha}(x_\alpha)}-v
\quad\mbox{if~$Y=\nabla v$ in the sampling ball of~$\alpha$, with~$v$ in~$H^1$ of this ball.}
\end{equation}
By~\eqref{e.flat.unity}, \eqref{e.flat.D} and the product rule, for every~$v\in H^1(\Omega)$ and~$Y=\nabla v$,
\begin{equation*}
v^\flat-v=\sum_\alpha\omega_\alpha\,Y_\alpha
\end{equation*}
and
\begin{equation*}
\nabla v^\flat=\Pi\,Y+\sum_\alpha Y_\alpha\,\nabla\omega_\alpha\,.
\end{equation*}

At almost every point, at most one of the gradients~$\nabla\omega_\alpha$ is nonzero, and it is bounded by~$C_{\eqref{e.flat.cutoffs}}/s_\alpha$: two sampling balls which meet have different generations, and the cutoff of the higher one is constant on the ball of the lower one. On a plateau, $\Pi=0$ and every~$\omega_\alpha$ is constant. Hence, for every~$Y\in L^2(\Omega;\Rd)$, the field~$\Pi\,Y+\sum_\alpha Y_\alpha\nabla\omega_\alpha$ vanishes almost everywhere on the plateaux,
\begin{equation}
\label{e.flat.GBbounds}
\Bigl|\Pi\,Y+\sum_\alpha Y_\alpha\,\nabla\omega_\alpha\Bigr|\leq C\operatorname{Max}\bigl(\indc_\Omega|Y|\bigr)
\end{equation}
and
\begin{equation}
\label{e.flat.Bbound}
\Bigl|\sum_\alpha\omega_\alpha\,Y_\alpha\Bigr|\leq C\,\Bigl(\sum_\alpha s_\alpha\,\omega_\alpha\Bigr)\operatorname{Max}\bigl(\indc_\Omega|Y|\bigr)\,.
\end{equation}
If~$Y$ vanishes outside a set~$E$ as in~(ii), then so do the left sides. This gives~(i).

For~(ii), let~$\widetilde{\mathbf q}\in L^2(\Omega;\Rd)$ be the field such that, for every~$Y\in L^2(\Omega;\Rd)$,
\begin{equation*}
\int_\Omega\widetilde{\mathbf q}\cdot Y=\int_\Omega\mathbf q\cdot\Bigl(\Pi\,Y+\sum_\alpha Y_\alpha\,\nabla\omega_\alpha\Bigr)-\int_\Omega f\sum_\alpha\omega_\alpha\,Y_\alpha\,;
\end{equation*}
the right side is a bounded functional of~$Y$ on~$L^2(\Omega;\Rd)$, by~\eqref{e.flat.GBbounds}, \eqref{e.flat.Bbound} and the maximal theorem. This field is linear in~$(\mathbf q,f)$ and determined by~$f$ and by~$\mathbf q$ outside the plateaux, and testing with the fields~$Y$ which vanish outside~$E$ gives~\eqref{e.flat.q}. Writing~$\mathbf q=\Pi\,\mathbf q+\sum_\alpha\omega_\alpha\mathbf q$, we obtain~\eqref{e.flat.R} with
\begin{equation*}
R_\alpha\coloneqq-\omega_\alpha\,\mathbf q-G_\alpha\bigl[\mathbf q\cdot\nabla\omega_\alpha-f\,\omega_\alpha\bigr]\,.
\end{equation*}
This field vanishes outside the closed sampling ball of~$\alpha$, and it is orthogonal to~$\nabla v$ for every~$v$ in~$H^1$ of this ball, by~\eqref{e.flat.D} and the equation of~$\mathbf q$, tested with~$\omega_\alpha((v)_{B_{s_\alpha}(x_\alpha)}-v)\in H^1_0(\Omega)$.
\end{proof}

\subsection{Fills}
\label{ss.perf.fill}

The bound~\eqref{e.flat.grad} for the flattening involves the gradient of~$v$ inside the holes, which the energy of a solution does not control. The fill replaces a function, near a hole, by its mean over an annulus around the hole, so that the result depends only on the function outside the holes. Section~\ref{s.energy} uses part~(i) of the next proposition, and Sections~\ref{s.update} and~\ref{s.endgame} use part~(ii).

In this subsection, $\mathcal J$ is a finite set of labels of a hierarchy~$\cH$ admissible at stage~$n$, and
\begin{equation*}
H(c)\coloneqq\bigcup_{\beta\in\mathcal J}B_{c\hat r_\beta}(x_\beta)\,,
\qquad c>0\,.
\end{equation*}

\begin{proposition}[Fills near the holes]
\label{p.fill}
There exists a constant~$C(d)<\infty$ such that the following holds. All the maps below are linear, and they act componentwise: on each connected component of~$H(9)$ in~\textup{(i)}, and of~$H(3.6)$ in~\textup{(ii)}, the result depends only on the labels and the argument there.
\begin{enumerate}[label=(\roman*)]
\item \emph{Interior fill.} Let~$\Omega$ be an open cube with~$\overline{H(9)}\subseteq\Omega$. There exist a map~$S_{\mathcal J}$ of~$H^1(\Omega)$ into itself and a map~$L_{\mathcal J}$ of~$L^{(4d)'}(\Omega;\Rd)$ into itself, with transpose~$L_{\mathcal J}^*$, such that:
\begin{enumerate}[label=(\alph*)]
\item $\nabla S_{\mathcal J}w=L_{\mathcal J}\nabla w$, and~$S_{\mathcal J}w-w$ belongs to~$H^1_0(\Omega)$ and vanishes outside~$\overline{H(8)}$;

\item $L_{\mathcal J}Y=Y$ outside~$\overline{H(8)}$; the fields~$L_{\mathcal J}Y$ and~$L_{\mathcal J}^*Y$ vanish on~$H(6)$; and~$L_{\mathcal J}Y=L_{\mathcal J}^*Y=0$ if~$Y$ vanishes outside~$H(6)$;

\item $\|L_{\mathcal J}Y\|_{L^t(\Omega)}+\|L_{\mathcal J}^*Y\|_{L^t(\Omega)}\leq C^{n+1}\|Y\|_{L^t(\Omega)}$ for~$t\in\{2,4d,(4d)'\}$;

\item if~$Y\in L^2(\Omega;\Rd)$ and~$q\in\Rd$ satisfy~$\int_\Omega(Y-q)\cdot\nabla\psi=0$ for every~$\psi\in H^1(\Omega)$, then so does~$L_{\mathcal J}^*Y$; likewise with~$H^1_0(\Omega)$ in place of~$H^1(\Omega)$.
\end{enumerate}

\item \emph{Fill on components.} Select finitely many connected components of the union of the balls~$B_{3.6\hat r_\beta}(x_\beta)$ over all the labels of~$\cH$, and let~$\mathcal J$ consist of all the labels of~$\cH$ whose ball lies in one of them, so that~$H(3.6)$ is the union of the selected components.

Let~$D$ be this union, or its intersection~$U\cap H(3.6)$ with an open cube or ball~$U$; in the second case we consider only the functions~$w\in H^1(D)$ whose extension by zero to~$H(3.6)\setminus U$ belongs to~$H^1(H(3.6))$. There exists a map~$w\mapsto S_Dw$ such that~$S_Dw-w$ belongs to~$H^1_0(D)$ and vanishes outside~$\overline{H(3.50)}$, and such that:
\begin{enumerate}[label=(\alph*)]
\item $\|\nabla S_Dw\|_{L^2(D)}\leq C^{n+1}\|\nabla w\|_{L^2(D\setminus H(3.20))}$;

\item $S_Dw$, extended by zero to~$H(3.6)\setminus U$ in the second case, is constant on every ball~$B_{3.20\hat r_\beta}(x_\beta)$ with~$\beta\in\mathcal J$, and it depends only on the restriction of~$w$ to~$D\setminus H(3.20)$;

\item if~$D=H(3.6)$, then~$S_Dw$ takes its values in the closed convex hull of the essential range of~$w$ on~$D\setminus H(3.20)$, and~$\|\nabla S_Dw\|_{L^\infty(D)}\leq C\|\nabla w\|_{L^\infty(D)}$;

\item if~$D=U\cap H(3.6)$, then~$\|S_Dw\|_{L^\infty(D)}\leq\|w\|_{L^\infty(D)}$.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
The fill is a composition of steps, one for each label.

\smallskip

\emph{Step 1.} We define the step at one label. We use five radii~$p_0<p_1<p_2<p_3<p_4$, namely
\begin{equation*}
(6,\,7,\,7.8,\,8,\,9)\ \mbox{ in (i)}
\qand
(3.20,\,3.30,\,3.46,\,3.50,\,3.58)\ \mbox{ in (ii).}
\end{equation*}
The balls~$B_{p_4\hat r_\beta}(x_\beta)$ form a rescaled list, so~\eqref{e.perf.sep} and~\eqref{e.perf.ratio} hold for them. For each label~$\beta$, let~$\xi_\beta$ be a Lipschitz function with values in~$[0,1]$ such that
\begin{equation}
\label{e.fill.cutoff}
\xi_\beta=1\ \mbox{ on }B_{p_1\hat r_\beta}(x_\beta)\,,
\qquad
\xi_\beta=0\ \mbox{ outside }B_{p_2\hat r_\beta}(x_\beta)\,,
\qquad
|\nabla\xi_\beta|\leq\frac C{\hat r_\beta}\,,
\end{equation}
and which is constant on each ball~$\overline B_{p_3\hat r_{\beta'}}(x_{\beta'})$ of a lower generation in the component of~$H(p_4)$ which contains~$x_\beta$; it is a function of the quotient distance to~$x_\beta$ of Lemma~\ref{l.quotient}. The \emph{annulus} of~$\beta$ is the set~$B_{p_4\hat r_\beta}(x_\beta)\setminus\overline B_{p_1\hat r_\beta}(x_\beta)$. The \emph{step} at~$\beta$ acts on functions and on vector fields by
\begin{equation}
\label{e.fill.step}
S_\beta z\coloneqq(1-\xi_\beta)\,z+\xi_\beta\,(z)_{B_{p_4\hat r_\beta}(x_\beta)\setminus\overline B_{p_1\hat r_\beta}(x_\beta)}
\qand
L_\beta Y\coloneqq(1-\xi_\beta)\,Y-w\,\nabla\xi_\beta\,,
\end{equation}
where~$w$ is the mean-zero annular primitive of~$Y$: the function of mean zero on the annulus of~$\beta$ whose gradient is the gradient projection of~$Y$ in the annulus. If~$Y=\nabla z$, then~$w$ is the difference of~$z$ and its mean over the annulus, and therefore
\begin{equation}
\label{e.fill.grad}
\nabla S_\beta z=L_\beta\nabla z\,.
\end{equation}
By the bounds for the gradient projection~\eqref{e.perf.proj} and Poincar\'e's inequality in the annulus,
\begin{equation}
\label{e.fill.L}
\|L_\beta Y\|_{L^t}\leq C\,\|Y\|_{L^t}\quad\mbox{for }t\in\{2,4d,(4d)'\}\,.
\end{equation}
The step has four properties.
\begin{enumerate}[label=(S\arabic*)]
\item It acts only in~$\overline B_{p_2\hat r_\beta}(x_\beta)$, where the result depends only on the argument in the annulus of~$\beta$.

\item On~$B_{p_1\hat r_\beta}(x_\beta)$, the function~$S_\beta z$ is constant and the field~$L_\beta Y$ vanishes.

\item If~$Y$ vanishes on the annulus of~$\beta$, then~$L_\beta Y=(1-\xi_\beta)Y$.

\item Let~$E$ be a subset of one of the balls~$\overline B_{p_3\hat r_{\beta'}}(x_{\beta'})$ on which~$\xi_\beta$ is constant. If~$z$ is constant on~$E$, then so is~$S_\beta z$, and if~$Y$ vanishes on~$E$, then so does~$L_\beta Y$.
\end{enumerate}

\smallskip

\emph{Step 2.} We compose the steps, the lowest generation first; those of one generation act in disjoint balls. Let~$S_{\mathcal J}$ and~$L_{\mathcal J}$ be the compositions of the maps~$S_\beta$ and~$L_\beta$. Then~$\nabla S_{\mathcal J}w=L_{\mathcal J}\nabla w$, by~\eqref{e.fill.grad}, both maps act componentwise, and, with at most~$n+1$ generations, \eqref{e.fill.L} gives
\begin{equation}
\label{e.fill.depth}
\|L_{\mathcal J}Y\|_{L^t}\leq C^{n+1}\,\|Y\|_{L^t}\quad\mbox{for }t\in\{2,4d,(4d)'\}\,.
\end{equation}
The function~$S_{\mathcal J}w$ is constant, and the field~$L_{\mathcal J}Y$ vanishes, on every ball~$B_{p_1\hat r_\beta}(x_\beta)$: this holds after the step at~$\beta$, by~(S2), and a later step either acts in a ball which is disjoint from~$B_{p_4\hat r_\beta}(x_\beta)$, or its cutoff is constant on~$\overline B_{p_3\hat r_\beta}(x_\beta)$, so it preserves the property, by~(S1) and~(S4).

We claim that~$L_{\mathcal J}Y=0$ if~$Y$ vanishes outside~$H(p_0)$. Let~$\delta_j$ be the sum, over the generations~$i<j$, of the largest diameter of a ball~$B_{p_4\hat r_{\beta'}}(x_{\beta'})$ of generation~$i$. By~\eqref{e.perf.ratio}, in which~$150\,g_\star\leq1$ by~\eqref{e.perf.thresholds},
\begin{equation*}
\delta_j\leq4p_4\,g\,\hat r_\beta<(p_1-p_0)\,\hat r_\beta
\quad\mbox{for every label~$\beta$ of generation at least~$j$.}
\end{equation*}
By induction on~$j$, before the steps of generation~$j$ the field vanishes outside the~$\delta_j$-neighborhoods of the balls~$B_{p_0\hat r_\beta}(x_\beta)$ of these labels: at a label~$\beta$ of generation~$j$, either~$B_{p_4\hat r_\beta}(x_\beta)$ lies in the~$\delta_{j+1}$-neighborhood of a ball~$B_{p_0\hat r_{\beta''}}(x_{\beta''})$ of a higher generation, or the field is supported in~$B_{p_1\hat r_\beta}(x_\beta)$ there, and the step removes it, by~(S3).

\smallskip

\emph{Step 3.} We prove~(i), and~(ii) for~$D=H(3.6)$. For~(i) we take the first set of radii. Then~(c) is~\eqref{e.fill.depth} and its dual, and~(a) holds because~$S_{\mathcal J}w-w$ is the sum of the changes~$S_\beta z-z$ made by the steps, which are functions in~$H^1(\Omega)$ with compact supports in~$H(8)$. Part~(b) consists of~(S1), of the two properties of~$L_{\mathcal J}$ proved in Step~2, and of their transposes. Part~(d) follows by testing its hypothesis with~$S_{\mathcal J}\psi$, because~$\nabla S_{\mathcal J}\psi=L_{\mathcal J}\nabla\psi$ and~$S_{\mathcal J}\psi-\psi\in H^1_0(\Omega)$.

For~(ii) we take the second set of radii and~$S_D\coloneqq S_{\mathcal J}$. As in~(i), the function~$S_Dw-w$ belongs to~$H^1_0(D)$ and vanishes outside~$\overline{H(3.50)}$, and~$S_Dw$ is constant on each ball~$B_{3.20\hat r_\beta}(x_\beta)$. By Step~2,
\begin{equation*}
\nabla S_Dw=L_{\mathcal J}\nabla w=L_{\mathcal J}\bigl(\indc_{D\setminus H(3.20)}\nabla w\bigr)\,,
\end{equation*}
which gives~(a), by~\eqref{e.fill.depth}, and~(b), as~$S_Dw=w$ near the boundary of each component of~$D$.

For~(c), by~(b), we may truncate~$w$ to the closed convex hull of its essential range on~$D\setminus H(3.20)$; each step preserves the functions with values in this interval, as it forms convex combinations of values and means of its argument. For the same reason, and by the count of Step~2, the argument of the step at~$\beta$ takes in~$B_{p_4\hat r_\beta}(x_\beta)$ values which are averages of values of~$w$ in~$B_{3.6\hat r_\beta}(x_\beta)$, a convex subset of~$D$. So it differs from its mean over the annulus of~$\beta$ by at most~$8\,\hat r_\beta\,\|\nabla w\|_{L^\infty(D)}$ there. As almost everywhere at most one~$\nabla\xi_\beta$ is nonzero, \eqref{e.fill.cutoff} gives the bound for~$\nabla S_Dw$.

\smallskip

\emph{Step 4.} We prove~(ii) for~$D=U\cap H(3.6)$. We extend all functions by zero to~$H(3.6)\setminus U$, and at every label~$\beta$ such that~$\overline B_{p_3\hat r_\beta}(x_\beta)$ is not contained in~$U$ we replace the mean in~\eqref{e.fill.step} by zero, so that the step multiplies its argument by~$1-\xi_\beta$; the other steps act inside~$U$. So every step preserves the functions which vanish on~$H(3.6)\setminus U$ and changes its argument by a function in~$H^1_0(D)$, and we let~$S_Dw$ be the restriction to~$D$ of the result of the composition.

At such a label, the part of the annulus of~$\beta$ outside~$\overline U$ contains a ball of radius~$\hat r_\beta/100$, because~$U$ is convex, and the argument~$z$ of the step vanishes on this part. Let
\begin{equation*}
L'_\beta Y\coloneqq(1-\xi_\beta)\,Y-(w-c)\,\nabla\xi_\beta\,,
\end{equation*}
where~$w$ is the mean-zero annular primitive of~$Y$ and~$c$ is the mean of~$w$ over this part. If~$Y=\nabla z$, then~$z=w-c$ on the annulus, so the gradient of~$(1-\xi_\beta)z$ is~$L'_\beta\nabla z$. This map satisfies~\eqref{e.fill.L} and~(S1)--(S4), so~(a) and~(b) follow as in Step~3, and~(d) holds because each step forms convex combinations of values and means of its argument and of zero.
\end{proof}

\subsection{Skew-symmetric potentials}
\label{ss.perf.sweep}

A divergence-free field~$J$ in a ball is the divergence of a skew-symmetric matrix field which is bounded at each point by the Riesz potential of~$|J|$. In the applications, $J$ is the current of a solution, which is controlled only off the removed set. So we first replace~$J$ by a current~$\widetilde J$ which is controlled everywhere by the values of~$J$ off the removed set, and which differs from~$J$ by the divergence of a skew-symmetric field supported near the removed set; we call this a \emph{sweep}.

\paragraph{Potentials in a ball.}
For a ball~$B$, let~$I_B$ and~$R_B$ be the integral operators of Poincar\'e and of Bogovski\u{\i} type of Costabel and McIntosh~\cite{CM}, for forms of degree~$d-1$ and a radial bump function supported in~$\nf14B$. They are bounded linear operators from~$L^{2d}(B;\Rd)$ to~$W^{1,2d}(B;\R^{d\times d}_{\rm skew})$ with the following properties~\cite[(3.14), Corollary~3.4, Remark~3.5 and Proposition~4.1(ii)]{CM}. If a field~$Y$ is divergence-free in~$B$, then~$\nabla\cdot I_BY=Y$ there. If the extension of~$Y$ by zero is divergence-free in~$\Rd$, then~$R_BY\in W^{1,2d}_0(B)$ and~$\nabla\cdot R_BY=Y$.

The value of either potential at~$x$ is an integral of~$Y$ over the segments through~$x$ which start in the support of the bump function: over the part before~$x$ for~$I_B$, and over the part beyond~$x$ for~$R_B$, with~$Y$ extended by zero. So~$R_BY$ vanishes outside the convex hull of~$S\cup\nf14\overline B$ if~$Y$ vanishes outside a compact set~$S\subseteq B$, and a change of variables gives, for~$x\in B$ and a constant~$C(d)$,
\begin{equation}
\label{e.perf.riesz}
\bigl|I_BY(x)\bigr|+\bigl|R_BY(x)\bigr|\leq C\int_B|x-z|^{1-d}\,|Y(z)|\,dz\,.
\end{equation}

\paragraph{The setting.}
Let~$U\subseteq V$ be an increasing pair at stage~$n$, let~$B=B_\rho(x_0)$ be a ball, and let~$J$ be a vector field in one of the following two situations.
\begin{itemize}
\item \emph{Outward case.} $J\in L^{2d}(\Rd;\Rd)$ is divergence-free in~$\Rd$ and vanishes outside~$B$.

\item \emph{Inward case.} $J\in L^{2d}(B';\Rd)$ is divergence-free in a larger concentric ball~$B'=B_{\rho'}(x_0)$, which contains every connected component of~$V$ that meets~$\overline B$.
\end{itemize}
A connected component of~$V$ which meets~$\overline B$ is \emph{active} if~$J$ does not vanish almost everywhere on the part of~$U$ which it contains. The active family may also be prescribed: it may be any family of components of~$V$ which meet~$\overline B$ that contains all the components which are active in this sense. Let~$V_A$ be the union of the active components; in the outward case we assume that~$\overline{V_A}\subseteq B$.

Each ball~$B_b(p)$ of~$U$ has a \emph{sweep radius}~$b^+$ and the \emph{sweep ball}~$B_{b^+}(p)$. The sweep radius is~$(1+\nf14\mu_n)b$, except if the ball is~$B_{1.10\tilde r_\beta}(x_\beta)$ for a label~$\beta$ of generation~$n+1$, in which case it is~$1.25\,\tilde r_\beta$. In both cases the sweep ball lies in~$V$, by Proposition~\ref{p.enlargement}(b),(c). Let~$W_A$ be the union of the sweep balls of the balls of~$U$ which lie in~$V_A$.

\begin{proposition}[Skew-symmetric potentials with estimates off the holes]
\label{p.sweep}
There exists a constant~$C(d)<\infty$ such that the following holds. In the setting above, there exist a vector field~$\widetilde J$ and a skew-symmetric matrix field~$\iota\in W^{1,2d}(B)$ such that:
\begin{enumerate}[label=(\roman*)]
\item $\nabla\cdot\iota=J$ in~$B$. In the outward case~$\iota\in W^{1,2d}_0(B)$, and~$\iota$ has compact support in~$B$ if~$J$ has.

\item $J-\widetilde J$ is the divergence of a skew-symmetric matrix field in~$W^{1,2d}_0(V_A)$, extended by zero, and~$\widetilde J=J$ outside~$W_A$. Each component~$W$ of~$W_A$ lies in one component of~$V_A$, and
\begin{equation}
\label{e.sweep.J}
\|\widetilde J\|_{L^p(W)}\leq2^{C(n+10)^2}\,\|J\|_{L^p(W\setminus U)}
\quad\mbox{for }p\in\{2,2d\}\,.
\end{equation}

\item For every~$x\in B\setminus V_A$,
\begin{equation}
\label{e.sweep.theta}
|\iota(x)|\leq C\int_B|x-y|^{1-d}\,|\widetilde J(y)|\,dy\,,
\end{equation}
and hence, with~$\Rd$ in place of~$B'$ in the outward case,
\begin{equation*}
\sup_{B\setminus V_A}|\iota|\leq2^{C(n+10)^2}\rho^{\nf12}\,\|J\|_{L^{2d}(B'\setminus U)}\,.
\end{equation*}

\item For a prescribed active family, $\widetilde J$, $\iota$ and the matrix field of~\textup{(ii)} depend linearly on~$J$. They are determined by~$J$, by~$B$ and by the balls of~$U$ and of~$V$ which meet~$B'$ (which meet~$B$, in the outward case).
\end{enumerate}
\end{proposition}

\begin{proof}
We sweep the balls of~$U$ one generation at a time, the smallest first. To sweep a ball we subtract from the current its cutoff in the shell between the ball and its sweep ball, plus a correction which restores the divergence. Only the correction is then left on the ball, so it must be bounded by the current outside~$U$; where the shell lies inside a ball of a higher generation, it is instead a segment current which stays inside that ball, and which is removed when that ball is swept.

\smallskip

\emph{Step 1.} We sweep one ball. Let~$D=B_b(p)$ be a ball of~$U$ in~$V_A$, of generation~$j$, let~$U_{>j}$ be the union of the balls of~$U$ of higher generations, and let~$Y$ be a divergence-free field in~$L^{2d}$ of the sweep ball of~$D$.

Let~$\zeta_D$ be a smooth radial cutoff which equals one on~$B_{b+\nf14(b^+-b)}(p)$ and vanishes outside~$B_{b+\nf12(b^+-b)}(p)$, with~$|\nabla\zeta_D|\leq C/(\mu_nb)$. The divergence~$\nabla\zeta_D\cdot Y$ of~$\zeta_DY$ has mean zero, and we split it into two functions of mean zero, $f^{\rm out}$ and~$f^{\rm in}$, the second of which vanishes outside the closure of the part of the sweep ball in~$U_{>j}$.

If~$D$ is a root of~$U$, then its sweep ball does not meet~$U_{>j}$, and~$f^{\rm in}\coloneqq0$. Otherwise the part of the sweep ball in~$U_{>j}$ is the union of its intersections with the parents of~$D$, which are convex and contain a common ball of radius~$b/(7\sqrt d)$ (Definition~\ref{d.attached}(i)). Let~$\psi$ be the normalized indicator function of the set of the points~$a$ such that the segment~$[y,a]$ lies in the closure of this part for every point~$y$ of the closure. This set contains the common ball, so~$\psi$ is bounded by~$Cb^{-d}$. We let
\begin{equation*}
f^{\rm out}\coloneqq\indc_{\Rd\setminus U_{>j}}\,\nabla\zeta_D\cdot Y-\Bigl(\int_{\Rd\setminus U_{>j}}\nabla\zeta_D\cdot Y\Bigr)\psi
\end{equation*}
and~$f^{\rm in}\coloneqq\nabla\zeta_D\cdot Y-f^{\rm out}$.

Let~$\nabla w$ be the Neumann gradient of~$f^{\rm out}$ in the sweep ball. The segment current~$G_\psi[f^{\rm in}]$ of~\eqref{e.perf.segment} vanishes outside the closure of the part of the sweep ball in~$U_{>j}$, by the choice of~$\psi$, and it belongs to~$L^{2d}(\Rd)$, by~\eqref{e.perf.segkernel}. By~\eqref{e.perf.neumann}, the bound for~$\nabla\zeta_D$ and H\"older's inequality,
\begin{equation}
\label{e.sweep.w}
\|\nabla w\|_{L^p(\Rd)}\leq\frac C{\mu_n}\,\|Y\|_{L^p(\supp\nabla\zeta_D\setminus U_{>j})}
\quad\mbox{for }p\in\{2,2d\}\,.
\end{equation}
By~\eqref{e.perf.segdiv}, the field
\begin{equation}
\label{e.sweep.H}
H_D\coloneqq\zeta_D\,Y+\nabla w+G_\psi[f^{\rm in}]
\end{equation}
is divergence-free in~$\Rd$ and vanishes outside the closed sweep ball. So the potential~$\iota_D\coloneqq R_{B_{b^+}(p)}H_D$ belongs to~$W^{1,2d}_0(B_{b^+}(p))$, and~$\nabla\cdot\iota_D=H_D$.

\smallskip

\emph{Step 2.} We sweep the generations and prove~(ii). Let~$J_8\coloneqq J$ and, for~$j=9,\ldots,n+1$,
\begin{equation*}
J_j\coloneqq J_{j-1}-\sum_DH_D\,,
\end{equation*}
where the sum is over the balls~$D$ of~$U$ of generation~$j$ in~$V_A$, and~$H_D$ is the field~\eqref{e.sweep.H} for~$Y=J_{j-1}$; their sweep balls are disjoint, by~\eqref{e.perf.sep}, and lie in~$V_A$, where~$J_{j-1}$ is divergence-free.

Let~$\widetilde J\coloneqq J_{n+1}$. Then~$J-\widetilde J$ is the divergence of the sum of the potentials~$\iota_D$ of all the swept balls, which belongs to~$W^{1,2d}_0(V_A)$, and~$\widetilde J=J$ outside~$W_A$. A component~$W$ of~$W_A$ lies in one component of~$V_A$, and every ball of~$U$ which meets it is swept.

On the sweep ball of a ball~$D$ of generation~$j$, with the cutoff and the fields of Step~1,
\begin{equation*}
J_j=(1-\zeta_D)\,J_{j-1}-\nabla w-G_\psi[f^{\rm in}]\,.
\end{equation*}
On the part of this sweep ball outside the closure of~$U_{>j}$, the segment current vanishes, $(1-\zeta_D)J_{j-1}$ vanishes on~$\overline D$, hence outside the complement of the closure of~$U_{>j-1}$, and~$\nabla w$ is bounded by~\eqref{e.sweep.w} in terms of~$J_{j-1}$ on a set in this complement. Hence, for every component~$W$ of~$W_A$ and~$p\in\{2,2d\}$,
\begin{equation*}
\|J_j\|_{L^p(W\setminus\overline{U_{>j}})}\leq\bigl(1+C\mu_n^{-1}\bigr)\,\|J_{j-1}\|_{L^p(W\setminus\overline{U_{>j-1}})}\,.
\end{equation*}
Here~$U_{>8}=U$ and~$U_{>n+1}=\emptyset$. Iterating over~$j=9,\ldots,n+1$, with~$\mu_n^{-1}=(2d)^{n+10}$, gives~\eqref{e.sweep.J}.

\smallskip

\emph{Step 3.} We define the potential and prove the other assertions. In the outward case, $\widetilde J$ is divergence-free in~$\Rd$ and vanishes outside~$B$, because~$\overline{V_A}\subseteq B$. Let
\begin{equation*}
\iota\coloneqq\sum_D\iota_D+
\begin{cases}
R_B\widetilde J&\mbox{in the outward case,}\\
I_B\widetilde J&\mbox{in the inward case,}
\end{cases}
\end{equation*}
where the sum is over all the swept balls. The properties of~$R_B$ and~$I_B$ give~(i). For~$x\in B\setminus V_A$ the sum vanishes, and~\eqref{e.perf.riesz} gives~\eqref{e.sweep.theta}. Outside~$W_A$ we have~$\widetilde J=J$, and there~$J$ vanishes almost everywhere on~$U$: a point of~$U\cap B$ outside~$W_A$ lies in a component of~$V$ which meets~$\overline B$ and is not active. So~\eqref{e.sweep.theta} gives the bound for the supremum, by H\"older's inequality and~\eqref{e.sweep.J} on the components of~$W_A$. Part~(iv) holds by construction.
\end{proof}

\subsection{Harmonic approximation}
\label{ss.perf.harmonic}

The gradient estimates below and the contraction of the excess in Section~\ref{s.contraction} rest on the comparison of a solution with a harmonic function, in a ball in which the holes are small (Proposition~\ref{p.harmonic}). The proof projects an extension of the solution onto the harmonic functions, and it uses the equation only through flattened test functions, whose gradients vanish in the holes.

\begin{proposition}[Harmonic approximation]
\label{p.harmonic}
There exists a constant~$C(d)<\infty$ such that the following holds. Let~$K$ be a fixed obstacle, $B_{4s}(x)$ a ball and~$0<\kappa\leq2\ceff$. Let~$\a$ be near the identity off~$K$ on~$B_{4s}(x)$, with~$|\a-\Id|\leq\kappa$ almost everywhere on~$B_{4s}(x)\setminus K$.

Assume that every ball of~$K$ which meets~$B_{2s}(x)$ has radius at most~$\eta_{\rm ext}s$, with~$\eta_{\rm ext}$ as in Proposition~\ref{p.extension}, and let~$\omega\in[0,1]$ bound the fraction of~$B_{1.6s}(x)$ which is covered by the union of their concentric~$1.5$-dilates. Let~$h\in H^1(B_{4s}(x))$ solve~$\nabla\cdot(\a\nabla h)=0$ in~$B_{4s}(x)$, and let
\begin{equation*}
N\coloneqq\|\indc_{\Rd\setminus K}\nabla h\|_{\L^2(B_{4s}(x))}\,.
\end{equation*}
Then there exists a harmonic function~$h_\Delta$ in~$B_{3s/2}(x)$ such that~$\|\nabla h_\Delta\|_{L^\infty(B_{3s/2}(x))}\leq CN$ and
\begin{equation}
\label{e.harm}
\Bigl(\fint_{B_{5s/4}(x)}\Bigl(\indc_{\Rd\setminus K}\,|\nabla(h-h_\Delta)|^2+\indc_K\,|\s^{\nf12}\nabla h|^2\Bigr)\Bigr)^{\nf12}\leq C\bigl(\kappa+\omega^{\min\{\nf14,\nf1d\}}\bigr)\,N\,.
\end{equation}
\end{proposition}

\begin{proof}
Let~$x=0$ and~$s=1$; we do not rescale the obstacle, as the estimates which we use hold at every scale. Balls are centered at the origin, and norms are not normalized.

\smallskip

\emph{Step 1.} We extend~$h$ and project. Proposition~\ref{p.extension}(ii) gives~$\tilde h\in H^1(B_2)$, equal to~$h$ on~$B_2\setminus K$, with
\begin{equation*}
\|\nabla\tilde h\|_{L^2(B_2)}\leq C\,\|\nabla h\|_{L^2(B_4\setminus K)}\leq CN\,.
\end{equation*}
Let~$h_\Delta$ be the orthogonal projection of~$\tilde h$ in~$L^2(B_{1.55})$ onto the harmonic functions, whose orthogonal complement is the closure of the functions~$\Delta\varphi$, $\varphi\in C^\infty_c(B_{1.55})$ (Weyl's lemma). So
\begin{equation}
\label{e.harm.proj}
\|\tilde h-h_\Delta\|_{L^2(B_{1.55})}=\sup\Bigl\{\int\tilde h\,\Delta\varphi\ :\ \varphi\in C^\infty_c(B_{1.55})\,,\ \|\Delta\varphi\|_{L^2}\leq1\Bigr\}\,.
\end{equation}
As constants are harmonic, Poincar\'e's inequality and the interior estimates give
\begin{equation}
\label{e.harm.lip}
\|\nabla h_\Delta\|_{L^\infty(B_{3/2})}\leq C\inf_{c\in\R}\|\tilde h-c\|_{L^2(B_{1.55})}\leq CN\,.
\end{equation}

\smallskip

\emph{Step 2.} We show that
\begin{equation}
\label{e.harm.L2}
\|\tilde h-h_\Delta\|_{L^2(B_{1.55})}\leq C\bigl(\kappa+\omega^{\nf1d}\bigr)\,N\,.
\end{equation}
Let~$D_\alpha$ be the balls of~$K$ which meet~$B_{1.58}$. The dilates~$1.5D_\alpha$ lie in~$B_{1.6}$, with diameters at most~$\nf1{100}$, and their union has measure at most~$C\omega$. We flatten in~$B_{1.6}$ as in Subsection~\ref{ss.perf.flattening}, with the sampling balls~$1.5D_\alpha$, the plateaux~$\overline D_\alpha$ and cutoffs~$\zeta_\alpha$ as in~\eqref{e.flat.cutoffs} equal to one on~$\overline D_\alpha$.

For~$\varphi$ as in~\eqref{e.harm.proj}, extended by zero, the flattening~$\varphi^\flat$ belongs to~$H^1_0(B_{1.6})$, and~$\nabla\varphi^\flat=0$ almost everywhere on~$K$; so the equation of~$h$ gives~$\int_{\Rd\setminus K}\a\nabla h\cdot\nabla\varphi^\flat=0$. Therefore
\begin{equation*}
\int\nabla\tilde h\cdot\nabla\varphi=\int_{\Rd\setminus K}(\Id-\a)\nabla h\cdot\nabla\varphi+\int_{\Rd\setminus K}\a\nabla h\cdot\nabla(\varphi-\varphi^\flat)+\int_K\nabla\tilde h\cdot\nabla\varphi\,.
\end{equation*}
The first term on the right is at most~$C\kappa N$. The integrands of the other two vanish outside the union of the dilates. By Lemma~\ref{l.flattening}(i), H\"older's inequality, the maximal theorem and Sobolev's inequality, the norms of~$\nabla\varphi$ and of~$\nabla\varphi^\flat$ in~$L^2$ of this union are at most
\begin{equation*}
C\,\omega^{\nf1d}\,\bigl\|\operatorname{Max}(|\nabla\varphi|)\bigr\|_{L^{2d/(d-2)}(\Rd)}\leq C\,\omega^{\nf1d}\,\|\nabla^2\varphi\|_{L^2}\leq C\,\omega^{\nf1d}\,,
\end{equation*}
since~$\|\nabla^2\varphi\|_{L^2}=\|\Delta\varphi\|_{L^2}$. So these two terms are at most~$C\omega^{\nf1d}N$, and~\eqref{e.harm.proj} gives~\eqref{e.harm.L2}.

\smallskip

\emph{Step 3.} We prove~\eqref{e.harm}. Let~$\zeta$ be the flattening of a radial cutoff which equals one on~$B_{1.3}$ and vanishes outside~$B_{1.4}$, and let~$v$ be the flattening of an extension of~$h_\Delta|_{B_{3/2}}$ to~$\Rd$ with the Lipschitz constant~$CN$ of~\eqref{e.harm.lip}. A flattening forms convex combinations of values and of means over balls of diameter at most~$\nf1{100}$. So~$\zeta$ equals one on~$B_{5/4}$ and vanishes outside~$B_{1.45}$; on~$B_{1.45}$, the function~$h_\Delta-v$ is bounded by~$CN$ and vanishes outside the union of the dilates; and, with~\eqref{e.flat.grad},
\begin{equation*}
|\nabla\zeta|\leq C\,,
\qquad
|\nabla v|\leq CN\,,
\qquad
\nabla\zeta=\nabla v=0\ \mbox{ a.e.\ on }K\cap B_{1.45}\,.
\end{equation*}
We test the equation of~$h$ with~$\zeta^2(h-v)$ and the equation~$\Delta h_\Delta=0$ with~$\zeta^2(\tilde h-v)$; these functions agree on~$\Rd\setminus K$, and their gradients on~$K$ are~$\zeta^2\nabla h$ and~$\zeta^2\nabla\tilde h$. We subtract. The result is
\begin{multline*}
\bigl\|\zeta\,\indc_{\Rd\setminus K}\nabla(h-h_\Delta)\bigr\|_{L^2}^2+\int_K\zeta^2\,|\s^{\nf12}\nabla h|^2
=-\int_{\Rd\setminus K}\zeta^2(\a-\Id)\nabla h\cdot\nabla(h-h_\Delta)
\\
-\int_{\Rd\setminus K}(\a\nabla h-\nabla h_\Delta)\cdot\nabla\bigl(\zeta^2(h_\Delta-v)\bigr)
-2\int_{\Rd\setminus K}\zeta\,(\tilde h-h_\Delta)\,(\a\nabla h-\nabla h_\Delta)\cdot\nabla\zeta
\\
+\int_K\zeta^2\,\nabla h_\Delta\cdot\nabla\tilde h\,.
\end{multline*}
The gradient of~$\zeta^2(h_\Delta-v)$ is bounded by~$CN\zeta$ and vanishes outside the union of the dilates, which contains~$K\cap\supp\zeta$, and
\begin{equation*}
\bigl\|\zeta\,\indc_{\Rd\setminus K}(\a\nabla h-\nabla h_\Delta)\bigr\|_{L^2}\leq\bigl\|\zeta\,\indc_{\Rd\setminus K}\nabla(h-h_\Delta)\bigr\|_{L^2}+C\kappa N\,.
\end{equation*}
So the first three terms on the right of the identity are at most the right side of this inequality times~$C\kappa N$, $CN\omega^{\nf12}$ and~$C\|\tilde h-h_\Delta\|_{L^2(B_{1.55})}$, respectively, and the fourth is at most~$C\omega^{\nf12}N^2$. With~\eqref{e.harm.L2} and Young's inequality, this gives~\eqref{e.harm}.
\end{proof}

\subsection{Gradient estimates off the holes}
\label{ss.perf.gradient}

We bound the gradient of a solution in~$L^{2d}$ and~$L^{4d}$, off the holes, by its energy off the holes and the forcing. Two sets occur: the data are measured off the smaller, the gradient off the larger.

\begin{theorem}[Gradient estimates off the holes]
\label{t.gradient}
There exists a constant~$C(d)<\infty$ such that the following holds. Let~$B=B_R(y)$ be a ball, and let~$u\in H^1(2B)$ and~$\mathbf F\in L^{2d}(2B;\Rd)$ satisfy
\begin{equation*}
\nabla\cdot\bigl(\a\nabla u+\mathbf F\bigr)=0\quad\mbox{in }2B\,.
\end{equation*}
\begin{enumerate}[label=(\roman*)]
\item Let~$K_1\subseteq K_2$ be an admissible pair, and let~$\a$ be near the identity off~$K_1$ on~$2B$. Then, for~$p\in\{2d,4d\}$,
\begin{equation}
\label{e.grad.i}
\|\indc_{\Rd\setminus K_2}\nabla u\|_{\L^p(B)}\leq C\Bigl(\|\indc_{\Rd\setminus K_1}\nabla u\|_{\L^2(2B)}+\|\s^{-\nf12}\mathbf F\|_{\L^p(2B)}\Bigr)\,.
\end{equation}

\item Let~$U\subseteq V$ be an increasing pair at stage~$n$, and let~$\a$ be near the identity off~$U$ on~$2B$. Then
\begin{equation}
\label{e.grad.ii}
\|\indc_{\Rd\setminus V}\nabla u\|_{\L^{2d}(B)}\leq2^{C(n+10)^2}\Bigl(\|\indc_{\Rd\setminus U}\nabla u\|_{\L^2(2B)}+\|\s^{-\nf12}\mathbf F\|_{\L^{2d}(2B)}\Bigr)\,.
\end{equation}
\end{enumerate}
\end{theorem}

\paragraph{A maximal function which ignores the small scales near the holes.}
Part~(i) follows the Calder\'on--Zygmund argument of~\cite[Chapter~7]{AKM}, in which~$u$ is approximated in small balls by functions with bounded gradients. Here these are the harmonic functions of Proposition~\ref{p.harmonic}, which exist in a ball only if the holes which meet it are small compared with it. So our maximal function, near a ball of~$K_1$ of radius~$a$, uses only the radii larger than a fixed fraction of~$a$.

Let~$K_1\subseteq K_2$ be an admissible pair, let~$B_{a_i}(\xi_i)$ be the balls of~$K_1$, let~$B=B_R(y)$ be a ball, and let~$\a$ be near the identity off~$K_1$ on~$2B$. Let~$Z$ be a measurable set on which~$\s\geq\nf12\Id$, with
\begin{equation}
\label{e.grad.Z}
2B\setminus K_1\subseteq Z\subseteq2B\,.
\end{equation}
By~\eqref{e.perf.room}, the distance from~$B_{a_i}(\xi_i)$ to the complement of~$K_2$ is at least~$\nf1{50}a_i$, so the function
\begin{equation}
\label{e.grad.floor}
l(x)\coloneqq\frac18\,\sup_i\Bigl(\frac{a_i}{50}-\dist\bigl(x,B_{a_i}(\xi_i)\bigr)\Bigr)_+
\end{equation}
is~$\nf18$-Lipschitz and vanishes outside~$K_2$. Our maximal function uses only the radii above~$l$:
\begin{equation}
\label{e.grad.N}
\operatorname{Max}_lf(x)\coloneqq\sup_{t>l(x)}\fint_{B_t(x)}|f|\,,
\qquad f\in L^1_{\rm loc}(\Rd)\,.
\end{equation}

\begin{lemma}[Maximal function estimate]
\label{l.grad.max}
There exists~$C(d)<\infty$ such that, in the setting above, for~$u$ and~$\mathbf F$ as in Theorem~\ref{t.gradient} and~$p\in\{2d,4d\}$, with~$\indc_Z|\nabla u|^2$ extended by zero outside~$2B$,
\begin{equation}
\label{e.grad.max}
\Bigl\|\bigl(\operatorname{Max}_l\bigl(\indc_Z|\nabla u|^2\bigr)\bigr)^{\nf12}\Bigr\|_{\L^p(\frac32B)}\leq C\Bigl(\|\indc_Z\nabla u\|_{\L^2(2B)}+\|\s^{-\nf12}\mathbf F\|_{\L^p(2B)}\Bigr)\,.
\end{equation}
\end{lemma}

\begin{proof}
The heart of the proof is Step~3: a hole whose radius is comparable to the scale obstructs the harmonic approximation, but at a given point only at boundedly many scales, and by one hole.

We fix the constants of the proof in this order; they depend only on~$d$. First, $C_{\eqref{e.grad.harm}}$ is the constant of Step~1, $\psi\in(0,\nf18]$ satisfies~$C_{\eqref{e.grad.harm}}+1\leq\psi^{-\nf1{16d}}$, and~$\theta\in(0,\eta_{\rm ext}]$ satisfies~$4C_{\eqref{e.grad.harm}}\theta^{\nf14}\leq\psi^{d/2}$. Next, $C_{\eqref{e.grad.iter}}$ is the constant of~\eqref{e.grad.iter}, and~$A_*>3^d$ satisfies~$4^dC_{\eqref{e.grad.iter}}^2\leq\nf14A_*$ and~$C_{\eqref{e.grad.harm}}^2C_{\eqref{e.grad.iter}}^2\leq\nf1{16}A_*$. Then~$\epsilon\in(0,\theta]$ satisfies~$C_{\eqref{e.grad.rare}}\epsilon^{\nf14}\leq(8\cdot5^dA_*^{2d})^{-1}$, for the constant of~\eqref{e.grad.rare}. Finally,
\begin{equation}
\label{e.grad.A0}
\gamma\coloneqq\frac{\epsilon^{\nf14}}{64\cdot400^d\,A_*^{2d}}
\qand
A_0\coloneqq A_*\,\epsilon^{-\nf1{8d}}\,.
\end{equation}
The thresholds of~\eqref{e.perf.thresholds} are fixed after these constants, and they satisfy
\begin{equation}
\label{e.grad.thresholds}
c_\star+R_\star^{-\nf14}+v_\star^{\nf1{4d}}\leq\epsilon^{\nf14}\,,
\qquad
R_\star\geq\frac{10^8}{\theta\epsilon}\,,
\qquad
g_\star\leq10^{-8}\,\theta\,\epsilon^2\,.
\end{equation}

\smallskip

\emph{Step 1.} We approximate the gradient of a solution by a bounded field. Let~$B_{4s}(x)\subseteq2B$, let~$v\in H^1(B_{4s}(x))$ solve~$\nabla\cdot(\a\nabla v)=0$ in~$B_{4s}(x)$, and let~$e_x(s)\coloneqq\|\indc_Z\nabla v\|_{\L^2(B_{4s}(x))}$. If every ball of~$K_1$ which meets~$B_{2s}(x)$ has radius at most~$\eta s$, where~$\eta\leq\eta_{\rm ext}$, then there is a vector field~$Y$ on~$B_{6s/5}(x)$, bounded by~$Ce_x(s)$, such that
\begin{equation}
\label{e.grad.harm}
\|\indc_Z\nabla v-Y\|_{\L^2(B_{6s/5}(x))}\leq C\Bigl(\ceff+\eta^{\nf14}+R_\star^{-\nf14}+v_\star^{\nf1{4d}}\Bigr)\,e_x(s)\,.
\end{equation}
Indeed, let~$Y\coloneqq\indc_{\Rd\setminus K_1}\nabla h_\Delta$, with~$h_\Delta$ as in Proposition~\ref{p.harmonic} for~$K=K_1$ and~$\kappa=2\ceff$. There, $N\leq e_x(s)$, by~\eqref{e.grad.Z}, and~$|\nabla v|^2\leq2|\s^{\nf12}\nabla v|^2$ on~$Z\cap K_1$, where~$Y=0$; and~$\omega\leq C(\eta^d+R_\star^{-d})+v_\star$, by~\eqref{e.perf.sep} for the balls of the highest generation which meet~$B_{2s}(x)$ and by~\eqref{e.perf.sparse} for the others. By~\eqref{e.grad.thresholds}, the right side of~\eqref{e.grad.harm} is at most~$2C\eta^{\nf14}e_x(s)$ if~$\eta\geq\epsilon$.

\smallskip

\emph{Step 2.} We reduce~\eqref{e.grad.max} to a local bound for the function~$f\coloneqq\indc_Z|\nabla u|^2$. By the usual integration over the heights and iteration over the radii, the lemma follows if, for~$\nf32\leq\sigma<\sigma'\leq2$ and for every~$\lambda\geq C(\sigma'-\sigma)^{-d}\,\|\indc_Z\nabla u\|_{\L^2(2B)}^2$,
\begin{multline}
\label{e.grad.dist}
\bigl|B_{\sigma R}(y)\cap\{\operatorname{Max}_lf>A_0\lambda\}\bigr|\leq\frac1{4A_0^{2d}}\,\bigl|B_{\sigma'R}(y)\cap\{\operatorname{Max}_lf>\lambda\}\bigr|
\\
+\bigl|2B\cap\bigl\{\operatorname{Max}\bigl(\indc_{2B}\,|\s^{-\nf12}\mathbf F|^2\bigr)>\gamma\lambda\bigr\}\bigr|\,.
\end{multline}
For a suitable constant in the lower bound for~$\lambda$, the open set~$\{\operatorname{Max}_lf>\lambda\}$ contains no ball of radius~$\nf1{100}(\sigma'-\sigma)R$, by the weak type~$(1,1)$ bound. For a point~$z$ of this set, let~$r$ be five times its distance to~$\{\operatorname{Max}_lf\leq\lambda\}$. By Vitali's covering lemma for the balls~$B_{r/5}(z)$, \eqref{e.grad.dist} follows from the \emph{local bound}: for every~$z\in B_{\sigma R}(y)$ at which~$\operatorname{Max}_lf>A_0\lambda$ and~$\operatorname{Max}(\indc_{2B}|\s^{-\nf12}\mathbf F|^2)\leq\gamma\lambda$,
\begin{equation}
\label{e.grad.local}
\bigl|B_r(z)\cap\{\operatorname{Max}_lf>A_0\lambda\}\bigr|\leq\frac1{4\cdot5^d\,A_0^{2d}}\,|B_r|\,.
\end{equation}

Fix such a triple~$(z,\lambda,r)$, and a point~$z'$ at the distance~$\nf15r$ from~$z$ with~$\operatorname{Max}_lf(z')\leq\lambda$; the ball~$B_{16r}(z)$ lies in~$B_{\sigma'R}(y)$.

As~$\lambda<3^{-d}\operatorname{Max}_lf(z)$ and~$l$ is~$\nf18$-Lipschitz: (a)~$l(z)<r$, and hence every ball of~$K_1$ which meets~$B_{16r}(z)$ has radius at most~$1200\,r$; (b)~the mean of~$f$ over this ball is at most~$C\lambda$; (c)~for~$x\in B_r(z)$, its mean over~$B_t(x)$ is at most~$3^d\lambda$ if~$t\geq r$ and~$t>l(x)$.

Let~$h\in u+H^1_0(B_{16r}(z))$ be the solution of~$\nabla\cdot(\a\nabla h)=0$ in~$B_{16r}(z)$. Testing the equation of~$u-h$ with~$u-h$, and using that~$\s\geq\nf12\Id$ on~$Z$, we obtain
\begin{equation*}
\fint_{B_{16r}(z)}\indc_Z|\nabla(u-h)|^2\leq2\fint_{B_{16r}(z)}|\s^{-\nf12}\mathbf F|^2\leq2\gamma\lambda\,,
\end{equation*}
and hence~$\|\indc_Z\nabla h\|_{\L^2(B_{16r}(z))}\leq C\lambda^{\nf12}$, by~(b).

Now let~$x\in B_r(z)$ with~$\operatorname{Max}_lf(x)>A_0\lambda$. By~(c), the mean of~$f$ over~$B_t(x)$ exceeds~$A_0\lambda$ for some~$t\in(l(x),r)$. So the mean over~$B_t(x)$ of~$\indc_Z|\nabla(u-h)|^2$, or that of~$\indc_Z|\nabla h|^2$, exceeds~$\nf14A_0\lambda$. By the weak type~$(1,1)$ bound, the first alternative holds on a set of measure at most~$8\cdot80^d\,\gamma A_0^{-1}|B_r|$.

\smallskip

\emph{Step 3.} We show that the second alternative does not hold with~$t\geq10^{-5}\epsilon r$. We use Step~1 for~$v=h$. Let~$x\in B_r(z)$ and~$\max\{10^{-5}\epsilon r,l(x)\}\leq q\leq r$, and follow the scales~$s=r,\psi r,\psi^2r,\ldots$ down to~$q$. A scale~$s$ is \emph{obstructed} if some ball of~$K_1$ which meets~$B_{2s}(x)$ has radius greater than~$\theta s$. At the other scales, the bounds of Step~1 with~$\eta=\theta$ and the choices of~$\theta$ and~$\psi$ give
\begin{equation*}
e_x(\psi s)\leq C_{\eqref{e.grad.harm}}\Bigl(1+2\Bigl(\frac3{10\psi}\Bigr)^{\!\nf d2}\theta^{\nf14}\Bigr)\,e_x(s)\leq\psi^{-\nf1{16d}}\,e_x(s)\,,
\end{equation*}
and at an obstructed scale we use the trivial factor~$\psi^{-d/2}$.

If a ball~$B_{a_i}(\xi_i)$ obstructs a scale~$s\geq q$, then~$\theta s<a_i<500\,s$ and~$|\xi_i-x|<(2\theta^{-1}+1)a_i$, by the definition~\eqref{e.grad.floor} of~$l$. So the balls which obstruct scales between~$10^{-5}\epsilon r$ and~$r$ have comparable radii, hence the same generation, by~\eqref{e.perf.ratio} and~\eqref{e.grad.thresholds}, and their centers are too close for~\eqref{e.perf.sep}. One ball causes all the obstructions at~$x$, and there are at most~$m=m(\theta,\psi)$ of them. Altogether
\begin{equation}
\label{e.grad.iter}
e_x(q)\leq\psi^{-(m+1)d/2}\,\Bigl(\frac rq\Bigr)^{\!\nf1{16d}}\,e_x(r)\leq C_{\eqref{e.grad.iter}}\,\epsilon^{-\nf1{16d}}\,\lambda^{\nf12}
\qquad\mbox{for }\max\{10^{-5}\epsilon r,l(x)\}\leq q\leq r\,;
\end{equation}
here~$r/q\leq10^5/\epsilon$ and~$e_x(r)\leq C\|\indc_Z\nabla h\|_{\L^2(B_{16r}(z))}$. So a ball~$B_t(x)$ with~$10^{-5}\epsilon r\leq t<r$ and~$t>l(x)$ has a mean of~$\indc_Z|\nabla h|^2$ at most~$4^dC_{\eqref{e.grad.iter}}^2\epsilon^{-\nf1{8d}}\lambda\leq\nf14A_0\lambda$, by the choice of~$A_*$ and~\eqref{e.grad.A0}.

\smallskip

\emph{Step 4.} We show that the second alternative with~$t<10^{-5}\epsilon r$ is rare. It holds only at points of the set~$B_r(z)\cap\{l<10^{-5}\epsilon r\}$. We claim that, for~$s=r$ or for~$s=10^{-4}\epsilon r$, every ball of~$K_1$ which meets~$B_{2s}(x)$, for a point~$x$ of this set, has radius at most~$\epsilon s$. If no ball of~$K_1$ of radius greater than~$\epsilon r$ meets~$B_{16r}(z)$, this holds with the first choice. Otherwise, by~(a), \eqref{e.perf.sep}, \eqref{e.perf.ratio} and~\eqref{e.grad.thresholds}, exactly one such ball meets it, and the others have radii at most~$10^{-4}\epsilon^2r$. The distance from this ball to a point of the set exceeds~$4\cdot10^{-4}\epsilon r$, by~\eqref{e.grad.floor}, so the claim holds with the second choice.

We cover the set by balls~$B_s(x_j)$, centered at its points, with~$\sum_j|B_s(x_j)|\leq C|B_r|$. By~\eqref{e.grad.iter} with~$q=s$, and by Step~1 with~$\eta=\epsilon$, for each~$j$ there is a field~$Y_j$ on~$B_{6s/5}(x_j)$ such that
\begin{equation*}
|Y_j|^2\leq C_{\eqref{e.grad.harm}}^2\,C_{\eqref{e.grad.iter}}^2\,\epsilon^{-\nf1{8d}}\lambda\leq\tfrac1{16}A_0\lambda
\end{equation*}
and
\begin{equation*}
\fint_{B_{6s/5}(x_j)}|\indc_Z\nabla h-Y_j|^2\leq4\,C_{\eqref{e.grad.harm}}^2\,C_{\eqref{e.grad.iter}}^2\,\epsilon^{\nf12-\nf1{8d}}\lambda\,.
\end{equation*}
If the second alternative holds at~$x\in B_s(x_j)$ with~$t<10^{-5}\epsilon r$, then~$B_t(x)\subseteq B_{6s/5}(x_j)$, and on it the mean of~$|\indc_Z\nabla h-Y_j|^2$ exceeds~$\nf1{16}A_0\lambda$. By the weak type~$(1,1)$ bound and~\eqref{e.grad.A0}, these points form a set of measure at most
\begin{equation}
\label{e.grad.rare}
C\sum_j|B_s(x_j)|\,\frac{C_{\eqref{e.grad.iter}}^2\,\epsilon^{\nf12-\nf1{8d}}\lambda}{A_0\lambda}\leq C\,\epsilon^{\nf12}\,|B_r|\,,
\end{equation}
where the last constant is independent of~$\epsilon$. By~\eqref{e.grad.A0}, the right side of~\eqref{e.grad.local} is~$\epsilon^{\nf14}|B_r|/(4\cdot5^dA_*^{2d})$. By the choice of~$\epsilon$ and~$\gamma$, this and the bound of Step~2 are each at most half of it, proving~\eqref{e.grad.local}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t.gradient}]
(i) Let~$Z\coloneqq2B\setminus K_1$; then~$\s\geq\nf12\Id$ on~$Z$, because~$|\a-\Id|\leq2\ceff$ there. As~$l$ vanishes outside~$K_2$, Lebesgue's differentiation theorem gives~$|\nabla u|^2\leq\operatorname{Max}_l(\indc_Z|\nabla u|^2)$ almost everywhere on~$B\setminus K_2$, and Lemma~\ref{l.grad.max} gives~\eqref{e.grad.i}.

\smallskip

(ii) Lemma~\ref{l.grad.max}, for an admissible pair built on the balls of~$U$, bounds the gradient away from these balls. The other points of the complement of~$V$ lie near a ball~$D$ of~$U$, outside~$(1+\nf14\mu_n)D$. We cover them by balls of radius of order~$\mu_n$ times that of~$D$, which meet only balls of~$U$ of lower generations, and we repeat the argument in each of these balls, at most~$n$ times.

\smallskip

\emph{Step 1.} We bound the gradient in one ball~$B'$ with~$2B'\subseteq2B$, away from the balls of~$U$. The balls of~$U$ which meet~$2B'$ form a rescaled list to which Proposition~\ref{p.fixed} applies (Lemma~\ref{l.closure}). The closures of the sets~$K^{(1.05)}$ and~$K^{(1.50)}$ built on this list form an admissible pair, and the smaller of them contains~$U\cap2B'$, by Proposition~\ref{p.fixed}(b). So Lemma~\ref{l.grad.max} applies to this pair, the ball~$B'$ and the set~$2B'\setminus U$, on which~$\s\geq\nf12\Id$, with~$p=2d$. If~$l'$ is the function~\eqref{e.grad.floor} of this pair, then
\begin{equation}
\label{e.grad.O}
\int_{\frac32B'}\bigl(\operatorname{Max}_{l'}\bigl(\indc_{2B'\setminus U}|\nabla u|^2\bigr)\bigr)^d\leq C\,\Bigl(|B'|\,\|\indc_{\Rd\setminus U}\nabla u\|_{\L^2(2B')}^{2d}+\int_{2B'}|\s^{-\nf12}\mathbf F|^{2d}\Bigr)
\end{equation}
and
\begin{equation}
\label{e.grad.leb}
|\nabla u|^2\leq\operatorname{Max}_{l'}\bigl(\indc_{2B'\setminus U}|\nabla u|^2\bigr)\quad\mbox{almost everywhere on }\{l'=0\}\cap B'\setminus V\,.
\end{equation}
We call the quantity in the large brackets on the right of~\eqref{e.grad.O} the \emph{energy} of~$B'$.

\smallskip

\emph{Step 2.} We cover the rest of~$B'\setminus V$. A ball of the smaller obstacle of Step~1 which is assigned to the member~$B_b(o)$ of the list has radius at most~$Cb$ and center within~$Cb$ of~$o$. So, for a constant~$C'(d)$, it contributes to the supremum~\eqref{e.grad.floor} only in~$B_{(C'-1)b}(o)$.

Let~$x\in B'\setminus V$ with~$l'(x)>0$. Among the balls~$B_b(o)$ of~$U$ which meet~$2B'$ and satisfy~$|x-o|<C'b$, let~$B_{b_x}(o_x)$ be one of the largest radius. First, the ball~$B_{10^{-2}\mu_nb_x}(x)$ lies in~$2B'$, because~$\nf14\mu_nb_x\leq\dist(x,B_{b_x}(o_x))$, since~$x\notin V$, and~$B_{b_x}(o_x)$ meets~$2B'$.

Second, every ball of~$U$ which meets~$B_{10^{-2}\mu_nb_x}(x)$ has a lower generation than~$B_{b_x}(o_x)$: one of radius~$b\geq b_x$ has distance at least~$\nf14\mu_nb$ from~$x$, and~\eqref{e.perf.sep}, in which~$R_\star\geq C'+1$ by~\eqref{e.perf.thresholds}, excludes the others of this generation. Third, for every~$z\in B_{10^{-3}\mu_nb_x}(x)$,
\begin{equation*}
\fint_{B_{10^{-2}\mu_nb_x}(x)}\indc_{\Rd\setminus U}|\nabla u|^2\leq C\mu_n^{-d}\,\operatorname{Max}_{l'}\bigl(\indc_{2B'\setminus U}|\nabla u|^2\bigr)(z)\,,
\end{equation*}
because only members of radius at most~$b_x$ contribute to~$l'(z)$, so that a ball centered at~$z$ of radius~$Cb_x$, which contains~$B_{10^{-2}\mu_nb_x}(x)$, is admitted in the supremum~\eqref{e.grad.N}.

By Vitali's covering lemma, there are countably many points~$x$ with disjoint balls~$B_{10^{-3}\mu_nb_x}(x)$ such that the balls~$B''=B_{5\cdot10^{-3}\mu_nb_x}(x)$, the \emph{children} of~$B'$, cover~$\{l'>0\}\cap B'\setminus V$; they satisfy~$2B''\subseteq2B'$. As the disjoint balls lie in~$\nf32B'$, the third property and~\eqref{e.grad.O} bound the sum over the children of the first terms of their energies by~$C\mu_n^{-d^2}$ times the energy of~$B'$.

For the forcing, each point lies in at most~$Cn$ of the balls~$2B''$: those of the same ball~$B_{b_x}(o_x)$ have equal radii and disjoint concentric balls of a tenth of their radii, and those of different balls of one generation are disjoint. Hence
\begin{equation}
\label{e.grad.children}
\sum_{B''}\bigl(\mbox{energy of }B''\bigr)\leq C\bigl(\mu_n^{-d^2}+n\bigr)\,\bigl(\mbox{energy of }B'\bigr)\,.
\end{equation}

\smallskip

\emph{Step 3.} We iterate. We start from~$B'=B$ and repeat the construction in every child, in every child of a child, and so on. The highest generation of a ball of~$U$ which meets~$2B'$ decreases from a ball to its children, and~$B'$ has no children if~$2B'$ meets no ball of~$U$. So there are at most~$n$ levels, and by~\eqref{e.grad.children} the sum of the energies of all these balls is at most~$n\,(C\mu_n^{-d^2}+Cn)^n$ times the energy of~$B$. Every point of~$B\setminus V$ lies in one of these balls~$B'$ and satisfies~$l'=0$ there. So~\eqref{e.grad.O} and~\eqref{e.grad.leb}, summed over these balls, and~$\mu_n^{-1}=(2d)^{n+10}$ give~\eqref{e.grad.ii}.
\end{proof}

\subsection{Cube energies up to the faces}
\label{ss.perf.faces}

Sections~\ref{s.contraction} and~\ref{s.energy} need that the coarse-grained matrix of a cube~$Q$ is bounded, and that the potentials of its minimizers have gradients in~$L^{4d}$ off the holes, up to the faces of~$Q$, uniformly in the coefficient in the holes. The holes stay away from the faces, as after the face modification~\eqref{e.ind.face}.

\begin{proposition}[Cube energies up to the faces]
\label{p.faces}
There exists a constant~$C(d)<\infty$ such that the following holds. Let~$Q$ be an open cube, let~$\cH$ be a hierarchy which is admissible at stage~$n$, and let~$\mathcal J\subseteq\cH$ be a set of labels such that~$B_{R_{\rm sep}\tilde r_\beta}(x_\beta)\subseteq Q$ for every~$\beta\in\mathcal J$.

Let~$K_1\subseteq K_2$ be an admissible pair built on a list~$(x_\beta,\rho_\beta)_{\beta\in\mathcal J}$ with~$\tilde r_\beta\leq\rho_\beta\leq2C_{\rm rad}\tilde r_\beta$, let~$\a$ be near the identity off~$K_1$ on~$Q$, and let~$P=(p,q)\in\R^{2d}$.
\begin{enumerate}[label=(\roman*)]
\item There exist a function~$w^{\rm a}\in p\cdot x+H^1_0(Q)$ and a field~$Y^{\rm a}\in q+L^2_{\mathrm{sol},0}(Q)$, which depend linearly on~$P$, such that
\begin{equation}
\label{e.faces.trial}
\bigl(\nabla w^{\rm a},Y^{\rm a}\bigr)=
\begin{cases}
(p,q) & \mbox{outside }\ \bigcup_{\beta\in\mathcal J}B_{7\hat r_\beta}(x_\beta)\,,\\[2pt]
(0,0) & \mbox{on }\ \bigcup_{\beta\in\mathcal J}B_{6\hat r_\beta}(x_\beta)\,,
\end{cases}
\end{equation}
and
\begin{equation*}
|\nabla w^{\rm a}|+|Y^{\rm a}|\leq C|P|\ \mbox{ in }Q\,.
\end{equation*}
The union of the balls~$B_{6\hat r_\beta}(x_\beta)$ contains~$K_2$.

\item $P\cdot\bfA(Q;\a)P\leq C|P|^2$. If the labels of~$\mathcal J$ satisfy the count~\eqref{e.ind.count}, then the potentials~$u$ and~$v$ of the minimizer of~\eqref{e.cg.def} at~$P$, given by Lemma~\ref{l.cg}(a), satisfy
\begin{equation}
\label{e.faces.grad}
\bigl\|\indc_{Q\setminus K_2}\,(\nabla u,\nabla v)\bigr\|_{\L^{4d}(Q)}\leq C|P|\,.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let~$x^\flat$ be the componentwise flattening~\eqref{e.flat} of the identity map, for the sampling balls~$B_{8\hat r_\beta}(x_\beta)$, $\beta\in\mathcal J$, with the generations of the labels, and for cutoffs~$\zeta_\beta$ which equal one on~$B_{6\hat r_\beta}(x_\beta)$, vanish outside~$B_{7\hat r_\beta}(x_\beta)$ and satisfy~\eqref{e.flat.cutoffs} with a constant~$C_{\eqref{e.flat.cutoffs}}(d)$. The sampling balls have closures in~$Q$, as~$8C_{\rm rad}<R_{\rm sep}$, and those of one generation are disjoint (Definition~\ref{d.hierarchy}(i)).

By Lemma~\ref{l.flattening}(i), the map~$x^\flat-x$ is Lipschitz with compact support in the union of the balls~$B_{7\hat r_\beta}(x_\beta)$, and~$|\nabla x^\flat|\leq C$, with~$\nabla x^\flat=0$ almost everywhere on the balls~$B_{6\hat r_\beta}(x_\beta)$. Let
\begin{equation*}
w^{\rm a}\coloneqq p\cdot x^\flat
\qand
Y^{\rm a}\coloneqq\frac1{d-1}\,\nabla\cdot\bigl(x^\flat\otimes q-q\otimes x^\flat\bigr)\,.
\end{equation*}
With~$x$ in place of~$x^\flat$, the second formula gives~$q$. So~$w^{\rm a}-p\cdot x\in H^1_0(Q)$, and~$Y^{\rm a}-q$ is the divergence of a Lipschitz skew-symmetric field with compact support in~$Q$, hence orthogonal to~$\nabla H^1(Q)$. Both~$\nabla w^{\rm a}$ and~$Y^{\rm a}$ are linear in~$\nabla x^\flat$, which gives~\eqref{e.faces.trial} and the bound below it. Finally, the balls~$B_{6\hat r_\beta}(x_\beta)$ cover~$K_2$, by Proposition~\ref{p.fixed}(b) and~$\rho_\beta\leq2\hat r_\beta$.

\smallskip

(ii) Off~$K_1$, the integrand~$X\cdot\bfA_\a X$ of~\eqref{e.cg.def} is at most~$C|X|^2$, because~$|\a-\Id|\leq2\ceff$ there, and the competitor of~(i) vanishes on~$K_1$. This gives~$P\cdot\bfA(Q;\a)P\leq C|P|^2$. Let~$X=(X_1,X_2)$ be the minimizer at~$P$, with the potentials~$u$ and~$v$ of Lemma~\ref{l.cg}(a), so that~$X_1=\nabla u+\nabla v$ and~$X_2=\a\nabla u-\a^t\nabla v$. Then~$X\cdot\bfA_\a X=2|\s^{\nf12}\nabla u|^2+2|\s^{\nf12}\nabla v|^2$, and therefore
\begin{equation}
\label{e.faces.energy}
\fint_Q\Bigl(|\s^{\nf12}\nabla u|^2+|\s^{\nf12}\nabla v|^2\Bigr)=\frac12\,P\cdot\bfA(Q;\a)P\leq C|P|^2\,.
\end{equation}

We add constants to~$u$ and~$v$ so that~$u+v-w^{\rm a}\in H^1_0(Q)$, and we continue~$u$ across the faces of~$Q$ by reflections of~$-v$ and of~$u$, corrected by~$w^{\rm a}$.

For~$\epsilon\in\{-1,0,1\}^d$ let~$\Phi_\epsilon$ be the composition of reflections in the faces of~$Q$ of Lemma~\ref{l.closure}, so that the cubes~$\Phi_\epsilon Q$ tile~$3Q$, and let~$D_\epsilon$ be the linear part of~$\Phi_\epsilon$. We call the tile~$\Phi_\epsilon Q$ \emph{even} if~$\det D_\epsilon=1$ and \emph{odd} otherwise; two tiles with a common face have different parities. We define
\begin{equation*}
\bigl(\tilde u,\tilde\a,\widetilde{\mathbf F}\bigr)\coloneqq
\begin{cases}
\Bigl(\bigl(u-\tfrac12w^{\rm a}\bigr)\circ\Phi_\epsilon\,,\ D_\epsilon(\a\circ\Phi_\epsilon)D_\epsilon\,,\ \tfrac12D_\epsilon\bigl[(\a\nabla w^{\rm a}-Y^{\rm a})\circ\Phi_\epsilon\bigr]\Bigr) & \mbox{on even tiles,}\\[4pt]
\Bigl(\bigl(-v+\tfrac12w^{\rm a}\bigr)\circ\Phi_\epsilon\,,\ D_\epsilon(\a^t\circ\Phi_\epsilon)D_\epsilon\,,\ -\tfrac12D_\epsilon\bigl[(\a^t\nabla w^{\rm a}+Y^{\rm a})\circ\Phi_\epsilon\bigr]\Bigr) & \mbox{on odd tiles.}
\end{cases}
\end{equation*}
As~$u+v=w^{\rm a}$ on~$\partial Q$, we have~$\tilde u\in H^1(3Q)$, and
\begin{equation}
\label{e.faces.eq}
\nabla\cdot\bigl(\tilde\a\nabla\tilde u+\widetilde{\mathbf F}\bigr)=0\quad\mbox{in }3Q\,.
\end{equation}
Indeed, for~$\varphi\in C^\infty_c(3Q)$, let~$\varphi_+$ and~$\varphi_-$ be the sums of~$\varphi\circ\Phi_\epsilon$ on~$Q$ over the even and the odd tiles. A change of variables in each tile reduces~\eqref{e.faces.eq}, tested with~$\varphi$, to the equations of~$u$ and~$v$, tested with~$\varphi_+-\varphi_-\in H^1_0(Q)$, and to the orthogonality of~$X_2-q$ and~$Y^{\rm a}-q$ to~$\nabla(\varphi_++\varphi_-)$.

By the count~\eqref{e.ind.count} and Lemma~\ref{l.closure}, the reflected labels form an admissible hierarchy, and the fixed obstacles built on the reflected list are the sets~$\widetilde K_j\coloneqq\bigcup_\epsilon\Phi_\epsilon K_j$, $j=1,2$. So~$\widetilde K_1\subseteq\widetilde K_2$ is an admissible pair, and~$\tilde\a$ is near the identity off~$\widetilde K_1$ on~$3Q$. By~(i), the forcing~$\widetilde{\mathbf F}$ vanishes on~$\widetilde K_1$ and is bounded by~$C|P|$, and~$\int_{3Q\setminus\widetilde K_1}|\nabla\tilde u|^2\leq C|Q|\,|P|^2$ by~\eqref{e.faces.energy}.

We cover the closure of~$2Q$ by~$C(d)$ balls~$B$ with~$2B\subseteq3Q$ and apply~\eqref{e.grad.i} with~$p=4d$ in each. As almost every point of~$Q$ has an image in~$2Q$ under a map~$\Phi_\epsilon$ of each parity, this bounds the gradients of~$u-\nf12w^{\rm a}$ and of~$v-\nf12w^{\rm a}$ off~$K_2$, and~$|\nabla w^{\rm a}|\leq C|P|$ gives~\eqref{e.faces.grad}.
\end{proof}

\subsection{Supremum bounds by truncation}
\label{ss.perf.truncation}

Part~(i) of the next lemma is the classical bound by truncation for the supremum of a solution of~$\nabla\cdot(\a\nabla u+\mathbf F)=0$, in a form where the lower bound for~$\s$ and Sobolev's inequality are available only off the holes, where the source lives. Part~(ii) is the analogue for the logarithm of a positive solution of an equation with a drift, in a domain with finitely many compact sets removed.

\begin{lemma}[Truncation for additive and multiplicative sources]
\label{l.truncation}
There exists a constant~$C(d)<\infty$ such that the following holds. Let~$\Omega\subseteq\Rd$ be a bounded open set, and let~$H_1,\ldots,H_m\subseteq\Omega$, $m\geq0$, be pairwise disjoint compact sets. Let~$\a$ be a bounded coefficient field on~$\Omega$ whose symmetric part~$\s$ is bounded below by a positive constant. Let~$Z\subseteq E\subseteq\Omega\setminus\bigcup_jH_j$ be measurable sets and~$\lambda>0$ such that~$\s\geq\lambda\Id$ on~$E$, and let~$C_{\eqref{e.trunc.sob}}<\infty$ be a constant such that
\begin{equation}
\label{e.trunc.sob}
\|w\|_{L^{2d/(d-2)}(Z)}\leq C_{\eqref{e.trunc.sob}}\,\|\indc_E\nabla w\|_{L^2(\Omega)}
\end{equation}
for every~$w\in H^1_0(\Omega)$ which is constant on a neighborhood of each~$H_j$.
\begin{enumerate}[label=(\roman*)]
\item \emph{Additive source.} Let~$m=0$. Let~$\mathbf F\in L^{2d}(\Omega;\Rd)$ vanish outside~$Z$, let~$u\in H^1(\Omega)$ solve~$\nabla\cdot(\a\nabla u+\mathbf F)=0$ in~$\Omega$, and let~$M\in\R$ be such that~$(u-M)_+\in H^1_0(\Omega)$. Then
\begin{equation}
\label{e.trunc.i}
\operatorname*{ess\,sup}_\Omega u\leq M+C\,C_{\eqref{e.trunc.sob}}\,\lambda^{-\nf12}\,|Z|^{\nf1{2d}}\,\|\s^{-\nf12}\mathbf F\|_{L^{2d}(Z)}\,.
\end{equation}

\item \emph{Multiplicative source.} Let~$Z=E$, let~$\Omega$ be a ball or a cube, and let~$\mathbf D\in L^{2d}(\Omega;\Rd)$ vanish on~$\Omega\setminus(Z\cup\bigcup_jH_j)$. Let~$h\in H^1(\Omega)$ be continuous in~$\Omega$, with~$0<\inf_\Omega h\leq\sup_\Omega h<\infty$, and solve~$\nabla\cdot(\a\nabla h+h\,\mathbf D)=0$ in~$\Omega$. Suppose that either
\begin{enumerate}[label=(\alph*)]
\item $h\in C(\overline\Omega)$, and let~$I_0\coloneqq[\min_{\partial\Omega}\log h,\max_{\partial\Omega}\log h]$; or

\item $h-1\in H^1_0(\Omega)$, and let~$I_0\coloneqq\{0\}$.
\end{enumerate}
Let~$I_j\coloneqq[\min_{\partial H_j}\log h,\max_{\partial H_j}\log h]$ for~$1\leq j\leq m$. Then
\begin{equation}
\label{e.trunc.ii}
\osc_{\Omega\setminus\bigcup_jH_j}\log h\leq\Bigl|\bigcup_{j=0}^mI_j\Bigr|+C\,C_{\eqref{e.trunc.sob}}\,\lambda^{-\nf12}\,|Z|^{\nf1{2d}}\,\|\s^{-\nf12}\mathbf D\|_{L^{2d}(Z)}\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let~$f$ be a measurable function on~$Z$, let~$k_0\in\R$ and~$\Gamma\geq0$, and suppose that
\begin{equation}
\label{e.trunc.level}
(k'-k)\,\bigl|Z\cap\{f>k'\}\bigr|^{\frac{d-2}{2d}}\leq\Gamma\,\bigl|Z\cap\{f>k\}\bigr|^{\frac{d-1}{2d}}
\quad\mbox{for all }k'>k\geq k_0\,.
\end{equation}
Then~$f\leq k_0+2^{d-1}\,\Gamma\,|Z|^{\nf1{2d}}$ almost everywhere on~$Z$: the measures of the sets~$Z\cap\{f>k\}$ at the levels~$k=k_0+2^{d-1}\Gamma|Z|^{\nf1{2d}}(1-2^{-j})$ satisfy a superlinear recursion and tend to zero.

\smallskip

(i) For~$k\geq M$ we test the equation with~$(u-k)_+\in H^1_0(\Omega)$. As~$\mathbf F$ vanishes outside~$Z$, the Cauchy--Schwarz and H\"older inequalities give
\begin{equation}
\label{e.trunc.energy}
\|\s^{\nf12}\nabla(u-k)_+\|_{L^2(\Omega)}\leq\|\s^{-\nf12}\mathbf F\|_{L^{2d}(Z)}\,\bigl|Z\cap\{u>k\}\bigr|^{\frac{d-1}{2d}}\,.
\end{equation}
On the other hand, by~\eqref{e.trunc.sob} and~$\s\geq\lambda\Id$ on~$E$, for~$k'>k\geq M$,
\begin{equation*}
(k'-k)\,\bigl|Z\cap\{u>k'\}\bigr|^{\frac{d-2}{2d}}\leq\|(u-k)_+\|_{L^{2d/(d-2)}(Z)}\leq C_{\eqref{e.trunc.sob}}\,\lambda^{-\nf12}\,\|\s^{\nf12}\nabla(u-k)_+\|_{L^2(\Omega)}\,.
\end{equation*}
So~\eqref{e.trunc.level} holds for~$f=u$, with~$k_0=M$ and~$\Gamma=C_{\eqref{e.trunc.sob}}\lambda^{-\nf12}\|\s^{-\nf12}\mathbf F\|_{L^{2d}(Z)}$, and~$u\leq M+2^{d-1}\Gamma|Z|^{\nf1{2d}}$ almost everywhere on~$Z$. Hence the right side of~\eqref{e.trunc.energy} vanishes at the level~$k=M+2^{d-1}\Gamma|Z|^{\nf1{2d}}$; as~$\s$ is bounded below by a positive constant in~$\Omega$, so does~$(u-k)_+\in H^1_0(\Omega)$, which is~\eqref{e.trunc.i}.

\smallskip

(ii) The function~$\log h$ belongs to~$H^1(\Omega)$ and is continuous. Fix~$\varepsilon>0$, let~$I^\varepsilon$ be the union of the intervals~$I_j$, $0\leq j\leq m$, each enlarged by~$\varepsilon$ at both ends, and fix~$t_0\in I_0$. The function
\begin{equation*}
g(t)\coloneqq\int_{t_0}^t\indc_{\R\setminus I^\varepsilon}(\tau)\,d\tau
\end{equation*}
is constant on each interval of~$I^\varepsilon$ and has slope one elsewhere. Hence, for~$t_1\leq t_2$,
\begin{equation}
\label{e.trunc.g}
t_2-t_1\leq|I^\varepsilon|+g(t_2)-g(t_1)\,.
\end{equation}

We bound the function~$g(\log h)$ on~$\Omega\setminus\bigcup_jH_j$. For~$a\geq0$ and for each of the two signs, we use the truncation~$(\pm g(\log h)-a)_+$ and the test function
\begin{equation}
\label{e.trunc.test}
\varphi\coloneqq\int_{t_0}^{\log h}e^{-\tau}\,\indc_{\{\tau\notin I^\varepsilon,\ \pm g(\tau)>a\}}\,d\tau\,.
\end{equation}
These are Lipschitz functions of~$\log h$ which are constant on each interval of~$I^\varepsilon$ and vanish at~$t_0$. By continuity, $\log h$ takes its values in the enlarged interval~$I_j$ near~$\partial H_j$; so both functions are constant there, and we extend them to~$H_j$ by this constant. Near~$\partial\Omega$ they vanish in case~(a), for the same reason and as~$t_0\in I_0$; in case~(b) they are Lipschitz functions of~$h$ which vanish at~$h=1$. So they belong to~$H^1_0(\Omega)$ and are constant near each~$H_j$, and outside these sets their gradients are
\begin{equation*}
\nabla\bigl(\pm g(\log h)-a\bigr)_+=\pm\,\indc_{\{\log h\notin I^\varepsilon,\ \pm g(\log h)>a\}}\nabla\log h
\end{equation*}
and
\begin{equation*}
\nabla\varphi=\pm\,h^{-1}\,\nabla\bigl(\pm g(\log h)-a\bigr)_+\,.
\end{equation*}
We test the equation of~$h$ with the function~\eqref{e.trunc.test}. As~$\mathbf D$ vanishes on~$\Omega\setminus(Z\cup\bigcup_jH_j)$,
\begin{equation*}
\bigl\|\s^{\nf12}\nabla\bigl(\pm g(\log h)-a\bigr)_+\bigr\|_{L^2(\Omega)}^2=\mp\int_Z\mathbf D\cdot\nabla\bigl(\pm g(\log h)-a\bigr)_+\,.
\end{equation*}
By the Cauchy--Schwarz and H\"older inequalities, this gives~\eqref{e.trunc.energy} for the truncation, with~$\mathbf D$ in place of~$\mathbf F$ and~$Z\cap\{\pm g(\log h)>a\}$ in place of~$Z\cap\{u>k\}$, and the truncations are admissible in~\eqref{e.trunc.sob}. So the argument of~(i), with~$k_0=0$ and~$\Gamma=C_{\eqref{e.trunc.sob}}\lambda^{-\nf12}\|\s^{-\nf12}\mathbf D\|_{L^{2d}(Z)}$, gives
\begin{equation*}
|g(\log h)|\leq2^{d-1}\,\Gamma\,|Z|^{\nf1{2d}}
\end{equation*}
almost everywhere on~$\Omega\setminus\bigcup_jH_j$, hence everywhere, as~$g(\log h)$ is continuous. By~\eqref{e.trunc.g}, any two values~$t_1\leq t_2$ of~$\log h$ on this set satisfy~$t_2-t_1\leq|I^\varepsilon|+2^d\Gamma|Z|^{\nf1{2d}}$, and letting~$\varepsilon\to0$ gives~\eqref{e.trunc.ii}.
\end{proof}

\section{Harnack inequality in perforated domains}
\label{s.harnack}

This section proves Theorem~\ref{t.harnack}, by which the repair (Section~\ref{s.repair}) and the moment bound (Section~\ref{s.probability}) compare the values of a positive solution of an adjoint equation across holes; the idea of the proof is described after its statement, in Subsection~\ref{ss.prop.harnack}. The argument is Moser's iteration~\cite[Chapter~8]{GilbargTrudinger}, with the lemma of Bombieri and Giusti~\cite[Theorem~4]{BG} in place of the John--Nirenberg inequality; we give in detail what differs from the classical proof.

\subsection{Cutoffs and functional inequalities}
\label{ss.harnack.tools}

We construct cutoff functions which are constant on the balls of radii~$2.10\,\tilde r_\beta$ (Lemma~\ref{l.harnack.cutoff}), and we prove a Sobolev inequality for a weighted measure and a Poincar\'e inequality off these balls (Lemma~\ref{l.harnack.sobolev}). The hypotheses of Theorem~\ref{t.harnack} are in force throughout the section, and we write the proof for~$s=1$, in the ball~$U\coloneqq B_2$. This is a matter of notation: the dilation which replaces~$h$, $\a_\circ$ and~$\b_\circ$ by~$h(s\,\cdot)$, $\a_\circ(s\,\cdot)$ and~$s\,\b_\circ(s\,\cdot)$ preserves the equation and both sides of~\eqref{e.harnack}, and the statements of Sections~\ref{s.holes} and~\ref{s.perforated} which we apply to the hierarchy have the same form at every scale.

The \emph{inner ball} and the \emph{outer ball} of a label~$\beta\in\cH$ are~$B_{1.60\tilde r_\beta}(x_\beta)$ and~$B_{2.10\tilde r_\beta}(x_\beta)$. With~$V^\theta_\ext\coloneqq\Rd\setminus\overline{B_\theta[\cH]}$ for~$\theta\in\{1.60,2.10\}$, the set~$U\cap V^{1.60}_\ext$ is the part of~$U$ outside the closed inner balls, and~$U\cap V^{2.10}_\ext$ the part outside the closed outer balls. By hypothesis, the coefficient is bounded and uniformly elliptic off the inner balls:
\begin{equation}
\label{e.harnack.exterior}
|\a_\circ|\leq2
\qand
\tfrac12\,\Id\leq\s_\circ\leq2\,\Id
\qquad\mbox{in }U\cap V^{1.60}_\ext\,.
\end{equation}
By~\eqref{e.harnack.size}, every outer ball which meets~$U$ has radius at most~$\nf1{400}$, so the volume bound of Lemma~\ref{l.hierarchy}(c) applies in~$B_{1/2}$:
\begin{equation}
\label{e.harnack.vol}
\bigl|B_{1/2}\cap V^{2.10}_\ext\bigr|\geq\tfrac12\,|B_{1/2}|\,.
\end{equation}

Let~$\mathcal F$ be the family of the closed outer balls, and~$\dist_{\mathcal F}$ its quotient distance (Lemma~\ref{l.quotient}). The function~$\dist_{\mathcal F}(\,\cdot\,,0)$ takes the place of~$|x|$ in Moser's iteration, and its sublevel sets that of the concentric balls. The cutoff functions are
\begin{equation*}
\xi_{r,r'}\coloneqq\min\Bigl\{1,\frac{\bigl(r'-\dist_{\mathcal F}(\,\cdot\,,0)\bigr)_+}{r'-r}\Bigr\}\,,
\qquad0<r<r'\,.
\end{equation*}

\begin{lemma}[Cutoffs]
\label{l.harnack.cutoff}
The function~$\dist_{\mathcal F}(\,\cdot\,,0)$ is $1$-Lipschitz and constant on every closed outer ball, and
\begin{equation}
\label{e.harnack.V}
B_r\subseteq\bigl\{\dist_{\mathcal F}(\,\cdot\,,0)<r\bigr\}\subseteq B_{4r/3}
\qquad\mbox{for every }r\in\bigl[\tfrac1{10},\tfrac32\bigr)\,.
\end{equation}
Consequently, for~$\nf1{10}\leq r<r'<\nf32$, the function~$\xi_{r,r'}$ equals one where~$\dist_{\mathcal F}(\,\cdot\,,0)<r$ and vanishes where~$\dist_{\mathcal F}(\,\cdot\,,0)\geq r'$, hence outside a compact subset of~$U$; it has the Lipschitz constant~$(r'-r)^{-1}$, and~$\nabla\xi_{r,r'}=0$ almost everywhere in~$U\setminus V^{2.10}_\ext$.
\end{lemma}

\begin{proof}
The first assertion is Lemma~\ref{l.quotient}(a). It gives~$\dist_{\mathcal F}(x,0)\leq|x|$, as the distance vanishes at the origin; this is the first inclusion of~\eqref{e.harnack.V}. The second follows from Lemma~\ref{l.quotient}(b), applied to a polygonal path from the origin to a point outside~$B_{4r/3}$, stopped at the sphere~$\partial B_{4r/3}$: the outer balls which meet the ball~$\overline B_{4r/3}\subseteq U$ have radii at most~$\nf1{400}$, less than a tenth of its radius, so the paid length of the stopped path, hence of the path, is at least~$\nf34\cdot\nf43r=r$. Finally, Lipschitz functions of~$\dist_{\mathcal F}(\,\cdot\,,0)$ are constant on the closed outer balls, which cover~$U\setminus V^{2.10}_\ext$.
\end{proof}

With the exponent
\begin{equation}
\label{e.harnack.kappa}
\varkappa\coloneqq\frac{d}{d-\frac32}\,,
\qquad\mbox{so that}\quad
\frac{1+\varkappa}4=\frac{4d-3}{8d-12}\,,
\end{equation}
let~$\mu$ be the measure on~$U$ which gives the outer balls the weight~$\lambda^\varkappa$,
\begin{equation*}
d\mu\coloneqq\bigl(\indc_{V^{2.10}_\ext}+\lambda^\varkappa\,\indc_{U\setminus V^{2.10}_\ext}\bigr)\,dx\,.
\end{equation*}
It lies below Lebesgue measure and has the same null sets.

\begin{lemma}[Sobolev and Poincar\'e inequalities]
\label{l.harnack.sobolev}
There exists a constant~\mbox{$C(d)<\infty$} such that the following holds.
\begin{enumerate}[label=(\roman*)]
\item For every~$f\in H^1(U)$ which vanishes outside a compact subset of~$U$,
\begin{equation}
\label{e.harnack.wsob}
\|f\|_{L^{2\varkappa}(U,\mu)}\leq C\,\bigl\|\s_\circ^{\nf12}\nabla f\bigr\|_{L^2(U)}\,.
\end{equation}
\item For every~$v\in H^1(B_{5/4})$, there exists~$m\in\R$ such that
\begin{equation}
\label{e.harnack.poincare}
\|v-m\|_{L^1(B_1\cap V^{2.10}_\ext)}\leq C\,\|\nabla v\|_{L^2(B_{5/4}\cap V^{1.60}_\ext)}\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let~$K$ be the closure of the set~$K^{(2.05)}$ of Proposition~\ref{p.fixed}, for the list of the balls~$B_{\tilde r_\beta}(x_\beta)$ of the labels whose outer balls meet~$U$. By its part~(b), and as~$(1+10\sqrt g)\,2.05<2.10$, this fixed obstacle contains every closed inner ball which meets~$U$, and it lies in the union of the open outer balls. Hence
\begin{equation}
\label{e.harnack.sandwich}
U\cap V^{2.10}_\ext\subseteq U\setminus K\subseteq U\cap V^{1.60}_\ext\,.
\end{equation}

\smallskip

(i) By Proposition~\ref{p.extension}(i), $f$ coincides in~$U\setminus K$ with a function of~$H^1(\Rd)$ whose gradient is bounded in~$L^2(\Rd)$ by~$C\|\nabla f\|_{L^2(U\setminus K)}$. With Sobolev's inequality and~\eqref{e.harnack.sandwich}, this gives
\begin{equation}
\label{e.harnack.sobolev}
\|f\|_{L^{2d/(d-2)}(U\cap V^{2.10}_\ext)}\leq C\,\|\nabla f\|_{L^2(U\setminus K)}\leq C\,\|\nabla f\|_{L^2(U\cap V^{1.60}_\ext)}\,.
\end{equation}
As~$2\varkappa<2d/(d-2)$, H\"older's inequality on each of the two parts of~$U$ gives
\begin{equation*}
\int_U|f|^{2\varkappa}\,d\mu\leq C\,\|f\|_{L^{2d/(d-2)}(U\cap V^{2.10}_\ext)}^{2\varkappa}+C\lambda^\varkappa\,\|f\|_{L^{2d/(d-2)}(U)}^{2\varkappa}\,.
\end{equation*}
By~\eqref{e.harnack.sobolev} and~\eqref{e.harnack.exterior}, the first term on the right is at most~$C\|\s_\circ^{\nf12}\nabla f\|_{L^2(U)}^{2\varkappa}$. So is the second, by Sobolev's inequality in~$U$ and~$\s_\circ\geq\lambda\Id$: the weight~$\lambda^\varkappa$ cancels the factor~$\lambda^{-\varkappa}$.

\smallskip

(ii) We chain the Poincar\'e inequality of Proposition~\ref{p.clearing}(ii), in which the gradient is taken over the dilation of the ball by the factor~$C_{\eqref{e.perf.poincare}}$, along balls of the radius
\begin{equation*}
\ell\coloneqq\frac1{8\,C_{\eqref{e.perf.poincare}}}\,.
\end{equation*}
Call a label \emph{big} if its outer ball meets~$B_{5/4}$ and has radius larger than~$\nf\ell8$. All big labels have the same generation, by Lemma~\ref{l.hierarchy}(a) and because~$g\leq10^{-3}C_{\eqref{e.perf.poincare}}^{-1}$ for the base scale large (Appendix~\ref{app.parameters}). So their centers are far apart compared with their radii, by Definition~\ref{d.hierarchy}(i). We enlarge the outer ball of each big label, increasing its radius by~$\nf\ell2$, hence by a factor less than five. The closures of the enlarged balls are disjoint, so the following set is connected:
\begin{equation*}
\overline B_{1+\ell/2}\setminus\bigcup_{\beta\ \mathrm{big}}B_{2.10\tilde r_\beta+\ell/2}(x_\beta)\,.
\end{equation*}

Let~$(z_i)$ be a maximal family of points of this set at mutual distances at least~$\nf\ell4$; it has at most~$C$ members. The balls~$B_{\ell/4}(z_i)$ cover the set, so the graph in which~$z_i$ and~$z_j$ are joined when~$|z_i-z_j|<\nf\ell2$ is connected. The balls~$B_\ell(z_i)$ cover~$B_1\cap V^{2.10}_\ext$, because a point of~$V^{2.10}_\ext$ in an enlarged ball lies within~$\nf\ell2$ of the sphere of this ball.

As the dilation of~$B_\ell(z_i)$ by the factor~$C_{\eqref{e.perf.poincare}}$ lies in~$B_{5/4}$, Proposition~\ref{p.clearing}(ii) and H\"older's inequality give numbers~$m_i\in\R$ such that
\begin{equation*}
\|v-m_i\|_{L^1(B_\ell(z_i)\setminus K)}\leq C\,\|\nabla v\|_{L^2(B_{5/4}\setminus K)}\,.
\end{equation*}
If~$z_i$ and~$z_j$ are joined, then~$B_\ell(z_i)\cap B_\ell(z_j)$ contains the ball~$B_{\ell/2}(z_i)$, which meets no outer ball of a big label; so at least half of it lies in~$V^{2.10}_\ext$, hence outside~$K$, by Lemma~\ref{l.hierarchy}(c). So~$|m_i-m_j|$, and then every~$|m_i-m_1|$, is bounded by the same right side, and summing over the cover gives~\eqref{e.harnack.poincare} with~$m=m_1$, by~\eqref{e.harnack.sandwich}.
\end{proof}

\subsection{The iteration}
\label{ss.harnack.iteration}

We prove the local estimate of Moser's iteration for the powers~$h^{\pm1/\Theta}$ (Lemma~\ref{l.harnack.sup}) and deduce Theorem~\ref{t.harnack} from it. Here the drift is measured by
\begin{equation}
\label{e.harnack.Theta}
\Theta\coloneqq1+\|\b_\circ\|_{L^{2d}(U\cap V^{2.10}_\ext)}+\lambda^{-\frac{1+\varkappa}4}\,\bigl\|\s_\circ^{-\nf12}\b_\circ\bigr\|_{L^{2d}(U\setminus V^{2.10}_\ext)}\,,
\end{equation}
which is at most~$C(d)$ times the bracket on the right of~\eqref{e.harnack}, by~\eqref{e.harnack.kappa}.

To test the equation with negative powers of~$h$, we first make~$h$ bounded below. For~$\eps>0$,
\begin{equation*}
\a_\circ^t\nabla(h+\eps)+(h+\eps)\,\frac{h}{h+\eps}\,\b_\circ=\a_\circ^t\nabla h+h\,\b_\circ\,.
\end{equation*}
Thus~$h+\eps$ is a solution for the drift~$h(h+\eps)^{-1}\b_\circ$, which is no larger than~$\b_\circ$ in modulus, so~$\Theta$ does not increase. Since~$\log(h+\eps)\to\log h$ almost everywhere as~$\eps\to0$, it suffices to prove the theorem for~$h+\eps$ and this drift, with a constant independent of~$\eps$. So we assume from now on that~$h$ is bounded below by a positive constant.

In the next lemma, the means~$\fint\cdots\,d\mu$ are taken with respect to~$\mu$.

\begin{lemma}[The supremum and the means of small order]
\label{l.harnack.sup}
There exists a constant~$C(d)<\infty$ such that, for~$f=h^{1/\Theta}$ and for~$f=h^{-1/\Theta}$, for all~$\nf12\leq r<r'\leq\nf23$ and for every~$q\in(0,1]$,
\begin{equation}
\label{e.harnack.sup}
\operatorname*{ess\,sup}_{\{\dist_{\mathcal F}(\,\cdot\,,0)<r\}}f\leq\Bigl(\frac{C}{(r'-r)^{3d}}\Bigr)^{\!\nf1q}\Bigl(\fint_{\{\dist_{\mathcal F}(\,\cdot\,,0)<r'\}}f^q\,d\mu\Bigr)^{\!\nf1q}\,.
\end{equation}
\end{lemma}

\begin{proof}
We test the equation with powers of~$h$ and the cutoffs of Lemma~\ref{l.harnack.cutoff}. The heart of the proof is Step~2, where the drift is absorbed with the help of the weighted measure. In the first two steps, $p\in\R\setminus\{0,1\}$ and~$\nf12\leq r<r'\leq\nf23$ are fixed.

\smallskip

\emph{Step 1.} We show that, if~$p<1$, then
\begin{multline}
\label{e.harnack.cacc}
\bigl\|\s_\circ^{\nf12}\nabla\bigl(\xi_{r,r'}h^{\nf p2}\bigr)\bigr\|_{L^2(U)}^2
\leq C\int_Uh^p\,|\nabla\xi_{r,r'}|^2
\\
+C\,p^2(1+p^2)\bigl(1+(p-1)^{-2}\bigr)\int_Uh^p\,\Bigl(|\nabla\xi_{r,r'}|^2+\xi_{r,r'}^2\,\bigl|\s_\circ^{-\nf12}\b_\circ\bigr|^2\Bigr)\,.
\end{multline}
As~$h$ is bounded below, we may test the equation with~$\xi_{r,r'}^2h^{p-1}$. The result is
\begin{multline*}
(p-1)\int_U\xi_{r,r'}^2\,h^{p-2}\,\nabla h\cdot\s_\circ\nabla h
\\
=-2\int_{U\cap V^{2.10}_\ext}\xi_{r,r'}h^{p-1}\,\nabla\xi_{r,r'}\cdot\a_\circ^t\nabla h-(p-1)\int_U\xi_{r,r'}^2h^{p-1}\,\nabla h\cdot\b_\circ-2\int_{U\cap V^{2.10}_\ext}\xi_{r,r'}h^p\,\nabla\xi_{r,r'}\cdot\b_\circ\,.
\end{multline*}
The first and the last integral on the right contain~$\nabla\xi_{r,r'}$, so they are integrals over~$U\cap V^{2.10}_\ext$, where the bounds~\eqref{e.harnack.exterior} hold. We bound the three integrals by the Cauchy--Schwarz inequality, divide by~$|p-1|$ and use Young's inequality; in terms of~$h^{\nf p2}$, the product rule then gives~\eqref{e.harnack.cacc}.

If~$p>1$, we truncate the power as usual, and test with~$\xi_{r,r'}^2h\min\{h,N\}^{p-2}$ for~$N<\infty$. Then~\eqref{e.harnack.cacc} holds for~$h\min\{h,N\}^{(p-2)/2}$ in place of~$h^{\nf p2}$, and its square in place of~$h^p$, with a constant which does not depend on~$N$.

\smallskip

\emph{Step 2.} We show that
\begin{equation}
\label{e.harnack.rec}
\Bigl(\int_{\{\dist_{\mathcal F}(\,\cdot\,,0)<r\}}h^{\varkappa p}\,d\mu\Bigr)^{\!\nf1\varkappa}
\leq\frac{C\,\bigl(1+p^2(1+p^2)\bigl(1+(p-1)^{-2}\bigr)\Theta^2\bigr)^{3}}{(r'-r)^2}\int_{\{\dist_{\mathcal F}(\,\cdot\,,0)<r'\}}h^p\,d\mu\,.
\end{equation}
We may assume that the right side is finite, and we write the proof for~$p<1$; for~$p>1$ it applies to the truncated power of Step~1, with~$N\to\infty$ at the end. As~$|\nabla\xi_{r,r'}|\leq(r'-r)^{-1}$ and~$\nabla\xi_{r,r'}$ vanishes off the part of~$V^{2.10}_\ext$ where~$\dist_{\mathcal F}(\,\cdot\,,0)<r'$, on which~$\mu$ is Lebesgue measure, the integral of~$h^p|\nabla\xi_{r,r'}|^2$ is at most~$(r'-r)^{-2}$ times that on the right of~\eqref{e.harnack.rec}. For the drift we use H\"older's inequality with the exponents~$2d$ and~$2d/(d-1)$ and, by~\eqref{e.harnack.kappa}, the interpolations
\begin{equation*}
\frac{d-1}{2d}=\frac13\cdot\frac12+\frac23\cdot\frac1{2\varkappa}=\frac12\cdot\frac12+\frac12\cdot\frac{d-2}{2d}\,.
\end{equation*}
Off the outer balls, where~$|\s_\circ^{-\nf12}\b_\circ|^2\leq2|\b_\circ|^2$, the first interpolation, \eqref{e.harnack.Theta} and~\eqref{e.harnack.wsob} give
\begin{align*}
\int_{U\cap V^{2.10}_\ext}\xi_{r,r'}^2h^p\,\bigl|\s_\circ^{-\nf12}\b_\circ\bigr|^2
&\leq2\,\|\b_\circ\|_{L^{2d}(U\cap V^{2.10}_\ext)}^2\,\bigl\|\xi_{r,r'}h^{\nf p2}\bigr\|_{L^2(U\cap V^{2.10}_\ext)}^{\nf23}\,\bigl\|\xi_{r,r'}h^{\nf p2}\bigr\|_{L^{2\varkappa}(U\cap V^{2.10}_\ext)}^{\nf43}
\\
&\leq C\,\Theta^2\,\Bigl(\int_{\{\dist_{\mathcal F}(\,\cdot\,,0)<r'\}}h^p\,d\mu\Bigr)^{\!\nf13}\,\bigl\|\s_\circ^{\nf12}\nabla\bigl(\xi_{r,r'}h^{\nf p2}\bigr)\bigr\|_{L^2(U)}^{\nf43}\,.
\end{align*}
On the outer balls we use the second interpolation, the identity~$dx=\lambda^{-\varkappa}\,d\mu$ there, and Sobolev's inequality in~$U$ with~$\s_\circ\geq\lambda\Id$:
\begin{align*}
\int_{U\setminus V^{2.10}_\ext}\xi_{r,r'}^2h^p\,\bigl|\s_\circ^{-\nf12}\b_\circ\bigr|^2
&\leq\bigl\|\s_\circ^{-\nf12}\b_\circ\bigr\|_{L^{2d}(U\setminus V^{2.10}_\ext)}^2\bigl\|\xi_{r,r'}h^{\nf p2}\bigr\|_{L^2(U\setminus V^{2.10}_\ext)}\bigl\|\xi_{r,r'}h^{\nf p2}\bigr\|_{L^{2d/(d-2)}(U)}
\\
&\leq\lambda^{\frac{1+\varkappa}2}\Theta^2\cdot\lambda^{-\frac\varkappa2}\Bigl(\int_{\{\dist_{\mathcal F}(\,\cdot\,,0)<r'\}}h^p\,d\mu\Bigr)^{\!\nf12}\cdot C\lambda^{-\frac12}\bigl\|\s_\circ^{\nf12}\nabla\bigl(\xi_{r,r'}h^{\nf p2}\bigr)\bigr\|_{L^2(U)}\,.
\end{align*}
The powers of~$\lambda$ cancel; this is the origin of the exponent of~$\lambda$ in~\eqref{e.harnack}. We insert the two bounds into~\eqref{e.harnack.cacc}, absorb the powers of its left side, which is finite, by Young's inequality, and apply~\eqref{e.harnack.wsob} to~$\xi_{r,r'}h^{\nf p2}$, which equals~$h^{\nf p2}$ where~$\dist_{\mathcal F}(\,\cdot\,,0)<r$. This gives~\eqref{e.harnack.rec}.

\smallskip

\emph{Step 3.} We choose a starting exponent and iterate~\eqref{e.harnack.rec}. Let~$q_0\in\{q,\varkappa^{-\nf12}q\}$ be such that none of the powers~$\pm q_0\varkappa^j/\Theta$, $j\geq0$, taken with the sign of the exponent of~$f$, lies in the interval~$(\varkappa^{-\nf14},\varkappa^{\nf14})$. For the minus sign~$q_0=q$ will do. For the plus sign the choice is possible because the second value shifts the arithmetic progression of the logarithms of the powers, of step~$\log\varkappa$, by half a step. In both cases~$\nf q2\leq q_0\leq q$. The powers stay away from~$1$ and are at most~$\varkappa^j/\Theta$ in absolute value, so the factor of~\eqref{e.harnack.rec} satisfies
\begin{equation*}
p^2(1+p^2)\bigl(1+(p-1)^{-2}\bigr)\Theta^2\leq C\,\varkappa^{4j}
\qquad\mbox{for }p=\pm\frac{q_0\,\varkappa^j}{\Theta}\,,
\end{equation*}
whatever the size of~$\Theta$. For this power, $h^p=f^{q_0\varkappa^j}$, and the constant in~\eqref{e.harnack.rec}, with the radii~$r+2^{-j-1}(r'-r)<r+2^{-j}(r'-r)$, is at most~$C^{j+1}(r'-r)^{-2}$. The roots of order~$q_0\varkappa^j$ of these constants have a convergent product and, as~$\sum_j\varkappa^{-j}=\nf{2d}3$, Moser's iteration gives
\begin{equation*}
\operatorname*{ess\,sup}_{\{\dist_{\mathcal F}(\,\cdot\,,0)<r\}}f\leq\Bigl(\frac{C}{(r'-r)^{\nf{4d}3}}\Bigr)^{\!\nf1{q_0}}\,\|f\|_{L^{q_0}(\{\dist_{\mathcal F}(\,\cdot\,,0)<r'\},\,\mu)}\,.
\end{equation*}
By H\"older's inequality, the norm on the right is at most the last factor of~\eqref{e.harnack.sup} times the power~$\nf1{q_0}$ of the measure of the larger sublevel set, which is at most~$|B_1|$. As~$\nf1{q_0}\leq\nf2q$ and~$\nf{8d}3\leq3d$, we obtain~\eqref{e.harnack.sup}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t.harnack}]
We first prove the classical estimate for the logarithm, in mean with respect to~$\mu$. The cutoff~$\xi_{5/4,11/8}$ equals one on~$B_{5/4}$ and has the Lipschitz constant~$8$. We test the equation with~$\xi_{5/4,11/8}^2/h$. As in Step~1 of the previous proof, the terms which contain the gradient of the cutoff are integrals over~$U\cap V^{2.10}_\ext$, and the Cauchy--Schwarz inequality gives
\begin{equation}
\label{e.harnack.logenergy}
\int_{B_{5/4}}\nabla\log h\cdot\s_\circ\nabla\log h\leq C\int_{U\cap V^{2.10}_\ext}|\nabla\xi_{5/4,11/8}|^2+C\int_U\bigl|\s_\circ^{-\nf12}\b_\circ\bigr|^2\leq C\,\Theta^2\,.
\end{equation}
The last integral is bounded by H\"older's inequality, by~\eqref{e.harnack.Theta} and because~$\lambda\leq1$. By~\eqref{e.harnack.logenergy}, \eqref{e.harnack.exterior} and Lemma~\ref{l.harnack.sobolev}(ii), there is~$m\in\R$ such that the norm of~$\log h-m$ in~$L^1(B_1\cap V^{2.10}_\ext)$ is at most~$C\Theta$. As~$\s_\circ\geq\lambda\Id$, Poincar\'e's inequality in~$B_1$ bounds the norm in~$L^1(B_1)$ of the difference of~$\log h$ and its mean by~$C\lambda^{-\nf12}\Theta$. The mean differs from~$m$ by at most the same amount, as one sees by comparing the two bounds on~$B_1\cap V^{2.10}_\ext$, whose volume is at least~$c$ by~\eqref{e.harnack.vol}. Hence
\begin{equation}
\label{e.harnack.log}
\begin{split}
\int_{B_1}|\log h-m|\,d\mu
&=\int_{B_1\cap V^{2.10}_\ext}|\log h-m|+\lambda^\varkappa\int_{B_1\setminus V^{2.10}_\ext}|\log h-m|
\\
&\leq C\,\Theta+C\lambda^{\varkappa-\frac12}\,\Theta\leq C\,\Theta\,.
\end{split}
\end{equation}

Lemma~\ref{l.harnack.sup}, with~$q=1$ and the radii~$\nf12<\nf35$, and the first inclusion of~\eqref{e.harnack.V} give
\begin{equation}
\label{e.harnack.cross}
\operatorname*{ess\,sup}_{B_{1/2}}h^{1/\Theta}\cdot\operatorname*{ess\,sup}_{B_{1/2}}h^{-1/\Theta}\leq C\,\fint_{\{\dist_{\mathcal F}(\,\cdot\,,0)<3/5\}}h^{1/\Theta}\,d\mu\cdot\fint_{\{\dist_{\mathcal F}(\,\cdot\,,0)<3/5\}}h^{-1/\Theta}\,d\mu\,.
\end{equation}
We claim that the right side is at most~$C$. The logarithm of~\eqref{e.harnack.cross} then bounds the oscillation of~$\log h$ over~$B_{1/2}$ by~$C\Theta$, which gives~\eqref{e.harnack}.

The claim is the conclusion~(4.6) of~\cite[Theorem~4]{BG}, applied to the function~$h^{1/\Theta}$, the finite measure~$\mu$ and the increasing family of open sets~$\{\dist_{\mathcal F}(\,\cdot\,,0)<r\}$, $\nf35\leq r\leq\nf23$, after an affine change of the parameter. Both~$h^{1/\Theta}\leq1+h$ and~$h^{-1/\Theta}$, which is bounded, are integrable on the largest of these sets. Let~$f$ be one of them, and let~$\nf35\leq r<r'\leq\nf23$ and~$0<q\leq\nf12$. The mean of~$f$ over a set is at most its essential supremum there, and~$\nf1q\leq2(\nf1q-1)$, so~\eqref{e.harnack.sup} gives
\begin{equation*}
\fint_{\{\dist_{\mathcal F}(\,\cdot\,,0)<r\}}f\,d\mu\leq\Bigl(\frac{C}{(r'-r)^{6d}}\Bigr)^{\!\frac1q-1}\Bigl(\fint_{\{\dist_{\mathcal F}(\,\cdot\,,0)<r'\}}f^q\,d\mu\Bigr)^{\!\nf1q}\,,
\end{equation*}
which is the form of the hypotheses~(4.4) and~(4.5) of~\cite{BG}, with the exponent~$1$ on the left. Each set of the family contains~$B_{1/2}$ and lies in~$B_1$, by~\eqref{e.harnack.V}, so its measure is between~$c$ and~$C$, by~\eqref{e.harnack.vol}. So the ratio of the measures of two of these sets, on which the conclusion depends, is bounded, and~\eqref{e.harnack.log}, divided by~$\Theta$, says that~$\log h^{1/\Theta}$ is at bounded distance in mean from a constant on each of them, which is the hypothesis on the logarithm.
\end{proof}

\section{Contraction of the excess}
\label{s.contraction}

This section proves Theorem~\ref{t.contraction} and Propositions~\ref{p.contraction.step} and~\ref{p.stagezero}; the ideas of the proofs are in Subsection~\ref{ss.prop.contraction}. The first two rest on one inequality for the deficits of a random coefficient field on a cube and on the cubes of a tiling, Proposition~\ref{p.contr.ineq}.

\subsection{Deficits}
\label{ss.contr.deficits}

We define the two deficits~\eqref{e.deficit} of a mean coarse-grained matrix, which control its excess (Lemma~\ref{l.deficits}). A \emph{random coefficient field} on a bounded Lipschitz domain~$U$ is a random field~$\mathbf c$ of coefficients which satisfies the conditions of Definition~\ref{d.cg} on every realization and for which~$\bfA(U;\mathbf c)$ is integrable. The \emph{adjoint potential} for~$(U,\mathbf c)$ at a vector~$P\in\R^{2d}$ is the function~$v$ of Lemma~\ref{l.cg}(a). Each~$d\times d$ block of an invariant matrix (Subsection~\ref{ss.ind.cg}) commutes with every signed permutation matrix, and is therefore a multiple of the identity. So an invariant symmetric matrix has the form
\begin{equation*}
\bfA=\begin{pmatrix}\xi_1\Id&\xi_{12}\Id\\ \xi_{12}\Id&\xi_2\Id\end{pmatrix}\,,
\end{equation*}
and, when positive definite, the reference scalar~$\sigma_*(\bfA)=(\xi_1/\xi_2)^{\nf12}$. For~$\sigma>0$, its \emph{deficits} at~$\sigma$ are
\begin{equation}
\label{e.deficit}
D^\pm\coloneqq\frac12\Bigl(\frac{\xi_1}\sigma+\sigma\xi_2\Bigr)-1\pm\xi_{12}\,.
\end{equation}
The matrix~$\mathbf B_\sigma^{-\nf12}\bfA\mathbf B_\sigma^{-\nf12}$ has the blocks~$(\xi_1/\sigma)\Id$, $\xi_{12}\Id$ and~$\sigma\xi_2\Id$. In the orthonormal basis of the vectors~$2^{-\nf12}(e,\pm e)$, with~$e$ a coordinate vector of~$\Rd$, it is the identity plus~$d$ copies of
\begin{equation}
\label{e.deficit.block}
\begin{pmatrix}D^+&\frac12(\xi_1/\sigma-\sigma\xi_2)\\ \frac12(\xi_1/\sigma-\sigma\xi_2)&D^-\end{pmatrix}\,,
\end{equation}
whose off-diagonal entry vanishes exactly when~$\sigma=\sigma_*(\bfA)$, and is the sum of~$D^\pm$ and of~$1-\sigma\xi_2\mp\xi_{12}$.

\begin{lemma}[Deficits]
\label{l.deficits}
Let~$\mathbf c$ be a random coefficient field on~$U$ such that the matrix~$\E[\bfA(U;\mathbf c)]$ is invariant, with the blocks~$\xi_1\Id$, $\xi_{12}\Id$ and~$\xi_2\Id$, and let~$D^\pm$ be its deficits at~$\sigma>0$.
\begin{enumerate}[label=(\roman*)]
\item If~$v$ is the adjoint potential for~$(U,\mathbf c)$ at the vector~$(p,\sigma p)$, where~$p\in\Rd$ is a unit vector, then
\begin{equation}
\label{e.field}
D^+=\frac2\sigma\,\E\Bigl[\fint_U\bigl|\s_{\mathbf c}^{\nf12}\nabla v\bigr|^2\Bigr]
\qand
\E\Bigl[\fint_U\nabla v\Bigr]=\frac12\bigl(1-\sigma\xi_2-\xi_{12}\bigr)\,p\,.
\end{equation}
The same holds for~$D^-$, with~$\mathbf c^t$ in place of~$\mathbf c$ and~$-\xi_{12}$ in place of~$\xi_{12}$. In particular, $D^\pm\geq0$.

\item If~$\sigma$ is the reference scalar of~$\E[\bfA(U;\mathbf c)]$, then~$\mathbf B_\sigma^{-\nf12}\,\E[\bfA(U;\mathbf c)]\,\mathbf B_\sigma^{-\nf12}\geq\mathrm I_{2d}$.

\item If~$\mathbf B_\sigma^{-\nf12}\,\E[\bfA(U;\mathbf c)]\,\mathbf B_\sigma^{-\nf12}\geq(1-z)\,\mathrm I_{2d}$ for some~$z\geq0$, then
\begin{equation*}
\frac14\Bigl(\frac{\xi_1}\sigma-\sigma\xi_2\Bigr)^2\leq\bigl(D^++z\bigr)\bigl(D^-+z\bigr)
\qand
\mathcal E\bigl(\E[\bfA(U;\mathbf c)];\sigma\bigr)\leq D^++D^-+z\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have~$(p,\sigma p)\cdot\E[\bfA(U;\mathbf c)](p,\sigma p)=\xi_1+2\sigma\xi_{12}+\sigma^2\xi_2=2\sigma(1+D^+)$. By Lemma~\ref{l.cg}(a),
\begin{equation*}
(p,\sigma p)\cdot\bfA(U;\mathbf c)(p,\sigma p)=2\sigma+4\fint_U\bigl|\s_{\mathbf c}^{\nf12}\nabla v\bigr|^2\,.
\end{equation*}
Taking the expectation gives the first identity. For the second, let~$X=(\nabla u+\nabla v,\,\mathbf c\nabla u-\mathbf c^t\nabla v)$ be the minimizer at~$(p,\sigma p)$. By the first variation~\eqref{e.cg.firstvar}, $\bfA(U;\mathbf c)(p,\sigma p)=\fint_U\bfA_{\mathbf c}X$, and the second component of~$\bfA_{\mathbf c}X$ is~$\nabla u-\nabla v$, so that~$\E\bigl[\fint_U(\nabla u-\nabla v)\bigr]=(\xi_{12}+\sigma\xi_2)\,p$. As~$\fint_U(\nabla u+\nabla v)=p$, subtracting gives the second identity. Finally, by Lemma~\ref{l.cg}(d), the matrix~$\E[\bfA(U;\mathbf c^t)]$ has the blocks~$\xi_1\Id$, $-\xi_{12}\Id$ and~$\xi_2\Id$, so its deficits are those of~$\E[\bfA(U;\mathbf c)]$ in the other order.

(ii) By the choice of~$\sigma$, the two diagonal blocks of~$\mathbf B_\sigma^{-\nf12}\,\E[\bfA(U;\mathbf c)]\,\mathbf B_\sigma^{-\nf12}$ are equal, so this matrix commutes with the exchange~$(p,q)\mapsto(q,p)$. By the inversion inequality of Lemma~\ref{l.cg}(c) for the mean matrix, it is then at least its own inverse, hence at least~$\mathrm I_{2d}$.

(iii) By hypothesis, the matrix~\eqref{e.deficit.block} plus~$z\,\mathrm I_2$ is nonnegative. So its determinant is nonnegative, which is the first inequality, and its larger eigenvalue is at most its trace, which is the second.
\end{proof}

\subsection{One step of the contraction}
\label{ss.contr.onestep}

The next proposition adapts the renormalization argument of~\cite{AS,AKM} to the coarse-grained matrices of Definition~\ref{d.cg}. It compares the deficits of a random coefficient field on a cube~$W$, the \emph{parent}, with its deficits on the cubes of a tiling of~$W$, the \emph{children}, uniformly in the ratio~$3^k$ of the side lengths, which~\eqref{e.contr.KA} then fixes.

\begin{proposition}[Contraction of the deficits]
\label{p.contr.ineq}
There exists a constant~$C_1(d)\in[1,\infty)$ such that the following holds for every~$k\in\N$ with~$3^k\geq C_1$. Let~$R\geq1$, and let~$W$ be a cube of side length~$3^kR$, tiled by cubes~$Q_i$ of side length~$R$. Let~$\mathbf c$ be a random coefficient field on~$W$ and on each~$Q_i$, let~$\kappa\in(0,2\ceff]$, $\omega\in[0,1]$ and~$\vartheta\geq0$, and assume the following.

\begin{enumerate}[label=(\roman*)]
\item \emph{Law.} The restrictions of~$\mathbf c$ to the cubes~$Q_i$, translated to~$R\cu_0$, have the same law; the restrictions to~$Q_i$ and to~$Q_j$ are independent whenever these cubes are at~$\ell^\infty$ distance at least~$64R$; and the matrices~$\E[\bfA(Q_i;\mathbf c)]$ and~$\E[\bfA(W;\mathbf c)]$ are invariant.

\item \emph{Harmonic approximation.} On every realization there is a fixed obstacle~$K$ (Definition~\ref{d.obstacle}) such that~$\mathbf c$ and~$K$ satisfy the hypotheses of Proposition~\ref{p.harmonic} in the ball of radius~$3^kR/4$ concentric with~$W$, which is the ball~$B_{4s}(x)$ of that proposition, with these~$\kappa$ and~$\omega$.

\item \emph{Fluxes.} On every realization, for every~$i$ and every~$q\in\Rd$, there is a field~$Y\in q+L^2_{\mathrm{sol},0}(Q_i)$ such that
\begin{equation*}
\fint_{Q_i}\bigl|\s_{\mathbf c}^{-\nf12}Y-q\bigr|^2\leq\vartheta\,|q|^2\,.
\end{equation*}
\end{enumerate}
Let~$\sigma\in[\nf12,2]$, let~$\xi_{12}\Id$ and~$\xi_2\Id$ be the off-diagonal and the lower diagonal blocks of the matrix~$\E[\bfA(Q_i;\mathbf c)]$, which is the same for every~$i$, and let~$D_R^\pm$ and~$D_{3^kR}^\pm$ be the deficits at~$\sigma$ of this matrix and of~$\E[\bfA(W;\mathbf c)]$. Then
\begin{equation}
\label{e.contr.pre}
D_R^\pm\leq C_1\bigl(D_R^\pm-D_{3^kR}^\pm\bigr)+C_1\bigl(\kappa^2+\omega^{\min\{\nf12,\nf2d\}}+\vartheta+3^{-2k}\bigr)D_R^\pm+2\bigl(1-\sigma\xi_2\mp\xi_{12}\bigr)^2\,.
\end{equation}
\end{proposition}

\begin{proof}
Replacing~$\mathbf c$ by~$\mathbf c^t$ exchanges the two deficits and changes the sign of~$\xi_{12}$, by Lemma~\ref{l.cg}(d), and it preserves the three hypotheses. So it suffices to prove~\eqref{e.contr.pre} for the upper signs. The heart of the proof is Step~4, which compares two independent children through the parent. The constants~$C$ and~$c$ depend only on~$d$, and not on~$k$; Step~2 uses that~$3^k$ is at least a dimensional constant, and we take~$C_1$ at least this large.

Fix a unit vector~$p$. Let~$v_W$ be the adjoint potential for~$(W,\mathbf c)$ at the vector~$(p,\sigma p)$, and let~$v$ be the function on~$W$ which equals, on each child~$Q_i$, the adjoint potential for~$(Q_i,\mathbf c)$ at the same vector; its gradient~$\nabla v$ is taken in each child. By~(i) and~\eqref{e.field},
\begin{equation}
\label{e.contr.energies}
\E\Bigl[\fint_W\bigl|\s_{\mathbf c}^{\nf12}\nabla v\bigr|^2\Bigr]=\frac\sigma2\,D_R^+
\qand
\E\Bigl[\fint_W\bigl|\s_{\mathbf c}^{\nf12}\nabla v_W\bigr|^2\Bigr]=\frac\sigma2\,D_{3^kR}^+\,.
\end{equation}

\smallskip

\emph{Step 1.} We show that the drop of the deficit is the distance between the children and the parent:
\begin{equation}
\label{e.glue.id}
\frac2\sigma\,\E\Bigl[\fint_W\bigl|\s_{\mathbf c}^{\nf12}\nabla(v-v_W)\bigr|^2\Bigr]=D_R^+-D_{3^kR}^+\,.
\end{equation}
Consider the minimizer for~$(W,\mathbf c)$ at~$(p,\sigma p)$, and the field which equals, on each child~$Q_i$, the minimizer for~$(Q_i,\mathbf c)$ at the same vector. As in the proof of Lemma~\ref{l.cg}(b), the second field is admissible for~$(W,\mathbf c)$ at~$(p,\sigma p)$. So the difference of the two fields is admissible at~$0$, and by the first variation~\eqref{e.cg.firstvar} the energy of the second field is the sum of the energies of the minimizer and of the difference. By~\eqref{e.cg.energy}, these three energies are
\begin{equation*}
2\sigma+4\fint_W\bigl|\s_{\mathbf c}^{\nf12}\nabla v\bigr|^2\,,\qquad2\sigma+4\fint_W\bigl|\s_{\mathbf c}^{\nf12}\nabla v_W\bigr|^2\qand4\fint_W\bigl|\s_{\mathbf c}^{\nf12}\nabla(v-v_W)\bigr|^2\,,
\end{equation*}
and~\eqref{e.contr.energies} gives~\eqref{e.glue.id}.

\smallskip

\emph{Step 2.} We split the deficit of the children into a fluctuation and a mean. In the rest of the proof, balls are concentric with~$W$. Let~$\mathcal J$ be the set of the indices~$i$ with~$Q_i\subseteq B_{3^kR/32}$. As~$3^k$ is at least a dimensional constant, $\mathcal J$ has at least~$c\,3^{kd}$ elements and, for every~$i\in\mathcal J$, the cube~$Q_i+65Re_1$ is a child contained in~$B_{3^kR/16}$, at~$\ell^\infty$ distance~$64R$ from~$Q_i$. We write~$i'$ for the index of this child.

By~(i), the fields~$\s_{\mathbf c}^{\nf12}\nabla v$ on~$Q_i$ and on~$Q_{i'}$ are independent, and their translates to~$R\cu_0$ have the same law. Expanding the square and using~\eqref{e.field} on the two children, we get
\begin{equation}
\label{e.contr.var}
\frac\sigma2\,D_R^+=\frac12\,\E\Bigl[\fint_{Q_i}\!\fint_{Q_{i'}}\bigl|(\s_{\mathbf c}^{\nf12}\nabla v)(x)-(\s_{\mathbf c}^{\nf12}\nabla v)(x')\bigr|^2\,dx'\,dx\Bigr]+\Bigl|\E\Bigl[\fint_{Q_i}\s_{\mathbf c}^{\nf12}\nabla v\Bigr]\Bigr|^2\,.
\end{equation}

\smallskip

\emph{Step 3.} We compute the mean, up to an error controlled by~(iii): for every~$i$,
\begin{equation}
\label{e.contr.mean}
\Bigl|\E\Bigl[\fint_{Q_i}\s_{\mathbf c}^{\nf12}\nabla v\Bigr]-\frac12\bigl(1-\sigma\xi_2-\xi_{12}\bigr)\,p\Bigr|^2\leq\vartheta\,\E\Bigl[\fint_{Q_i}\bigl|\s_{\mathbf c}^{\nf12}\nabla v\bigr|^2\Bigr]=\frac\sigma2\,\vartheta\,D_R^+\,.
\end{equation}
Fix a realization, $i$ and~$q$, and let~$Y$ be as in~(iii). As~$Y-q\in L^2_{\mathrm{sol},0}(Q_i)$ is orthogonal to~$\nabla v$ on~$Q_i$,
\begin{equation*}
q\cdot\fint_{Q_i}\nabla v-q\cdot\fint_{Q_i}\s_{\mathbf c}^{\nf12}\nabla v=\fint_{Q_i}\bigl(\s_{\mathbf c}^{-\nf12}Y-q\bigr)\cdot\s_{\mathbf c}^{\nf12}\nabla v\,.
\end{equation*}
By~(iii), the right side is at most~$\vartheta^{\nf12}|q|\,\|\s_{\mathbf c}^{\nf12}\nabla v\|_{\L^2(Q_i)}$ in absolute value. By~\eqref{e.field}, the mean of~$\nabla v$ over~$Q_i$ has the expectation~$\nf12(1-\sigma\xi_2-\xi_{12})\,p$. Taking the expectation and then the supremum over unit vectors~$q$, we get~\eqref{e.contr.mean}.

\smallskip

\emph{Step 4.} We show that two children differ by little, because the parent is nearly harmonic:
\begin{multline}
\label{e.contr.fluct}
\frac1{|\mathcal J|}\sum_{i\in\mathcal J}\E\Bigl[\fint_{Q_i}\!\fint_{Q_{i'}}\bigl|(\s_{\mathbf c}^{\nf12}\nabla v)(x)-(\s_{\mathbf c}^{\nf12}\nabla v)(x')\bigr|^2\,dx'\,dx\Bigr]
\\
\leq C\sigma\bigl(D_R^+-D_{3^kR}^+\bigr)+C\sigma\bigl(\kappa^2+\omega^{\min\{\nf12,\nf2d\}}+3^{-2k}\bigr)D_R^+\,.
\end{multline}
Fix a realization. The potential~$v_W$ solves~$\nabla\cdot\mathbf c^t\nabla v_W=0$ in~$W$, and~$\mathbf c^t$ satisfies~(ii) with the same obstacle. Off~$K$ and in~$B_{3^kR/4}$, which fills a fixed fraction of~$W$, we have~$|\s_{\mathbf c}^{\nf12}-\Id|\leq\kappa\leq\nf12$, and therefore~$|\nabla v_W|\leq2|\s_{\mathbf c}^{\nf12}\nabla v_W|$. So the square of the norm~$N$ of Proposition~\ref{p.harmonic} is at most the right side of~\eqref{e.contr.lip}, and that proposition gives a harmonic function~$h_\Delta$ in~$B_{3^{k+1}R/32}$ such that
\begin{equation}
\label{e.contr.lip}
\|\nabla h_\Delta\|_{L^\infty(B_{3^{k+1}R/32})}^2\leq C\fint_W\bigl|\s_{\mathbf c}^{\nf12}\nabla v_W\bigr|^2\,.
\end{equation}
Off~$K$ we have~$|\s_{\mathbf c}^{\nf12}\nabla v_W-\nabla h_\Delta|\leq\kappa|\nabla h_\Delta|+2|\nabla(v_W-h_\Delta)|$, and~$K\cap B_{3^kR/16}$ has measure at most~$C\omega|B_{3^kR/16}|$, by~(ii). So the estimate~\eqref{e.harm}, squared, and~\eqref{e.contr.lip} give
\begin{equation}
\label{e.contr.harm}
\fint_{B_{3^kR/16}}\bigl|\s_{\mathbf c}^{\nf12}\nabla v_W-\nabla h_\Delta\bigr|^2\leq C\bigl(\kappa^2+\omega^{\min\{\nf12,\nf2d\}}\bigr)\fint_W\bigl|\s_{\mathbf c}^{\nf12}\nabla v_W\bigr|^2\,.
\end{equation}

As~$h_\Delta$ is harmonic, its second derivatives are bounded in~$B_{3^kR/16}$ by~$C(3^kR)^{-1}$ times the norm of its gradient in~\eqref{e.contr.lip}. Let~$i\in\mathcal J$, $x\in Q_i$ and~$x'\in Q_{i'}$. Both lie in this ball, and~$|x-x'|\leq CR$, so~$|\nabla h_\Delta(x)-\nabla h_\Delta(x')|^2$ is at most~$C3^{-2k}$ times the right side of~\eqref{e.contr.lip}. We write
\begin{align*}
(\s_{\mathbf c}^{\nf12}\nabla v)(x)-(\s_{\mathbf c}^{\nf12}\nabla v)(x')
&=\s_{\mathbf c}^{\nf12}\nabla(v-v_W)(x)+\bigl(\s_{\mathbf c}^{\nf12}\nabla v_W-\nabla h_\Delta\bigr)(x)+\bigl(\nabla h_\Delta(x)-\nabla h_\Delta(x')\bigr)
\\
&\qquad+\bigl(\nabla h_\Delta-\s_{\mathbf c}^{\nf12}\nabla v_W\bigr)(x')+\s_{\mathbf c}^{\nf12}\nabla(v_W-v)(x')\,,
\end{align*}
square, and average over~$x\in Q_i$, over~$x'\in Q_{i'}$ and over~$i\in\mathcal J$. Each child occurs at most twice among the cubes~$Q_i$ and~$Q_{i'}$, $i\in\mathcal J$, which lie in~$B_{3^kR/16}$. So the first and last terms contribute at most~$C$ times the average of~$|\s_{\mathbf c}^{\nf12}\nabla(v-v_W)|^2$ over~$W$, the second and fourth at most~$C$ times the left side of~\eqref{e.contr.harm}, and the third at most~$C3^{-2k}$ times the right side of~\eqref{e.contr.lip}. Inserting~\eqref{e.contr.harm} and taking the expectation, we obtain~\eqref{e.contr.fluct} from~\eqref{e.glue.id}, \eqref{e.contr.energies} and~$D_{3^kR}^+\leq D_R^+$.

\smallskip

\emph{Step 5.} We conclude. We average~\eqref{e.contr.var} over~$i\in\mathcal J$, insert~\eqref{e.contr.mean} and~\eqref{e.contr.fluct}, and divide by~$\sigma/2\geq\nf14$. This gives~\eqref{e.contr.pre}, with a constant~$C_1(d)$ which does not depend on~$k$.
\end{proof}

We now fix the ratio. Let~$k(d)$ be the least integer such that~$3^k\geq2C_1$, and let
\begin{equation}
\label{e.contr.KA}
K_A\coloneqq3^k
\qand
\nu\coloneqq\frac1{4C_1}\,,
\end{equation}
so that Proposition~\ref{p.contr.ineq} applies with this~$k$, and~$C_1K_A^{-2}\leq\nf14$. If its parameters satisfy
\begin{equation}
\label{e.contr.small}
\kappa^2+\omega^{\min\{\nf12,\nf2d\}}+\vartheta\leq\nu\,,
\end{equation}
then the middle term of~\eqref{e.contr.pre} is at most~$\nf12D_R^\pm$, and dividing by~$C_1=1/(4\nu)$ gives
\begin{equation}
\label{e.contr.ineq}
D_{K_AR}^\pm\leq(1-2\nu)\,D_R^\pm+2\bigl(1-\sigma\xi_2\mp\xi_{12}\bigr)^2\,.
\end{equation}
The contraction exponent of Theorem~\ref{t.contraction} is
\begin{equation}
\label{e.contr.gammaA}
\gamma_A\coloneqq\min\Bigl\{\frac1{32}\,,\,\frac{|\log(1-\nu)|}{\log K_A}\Bigr\}\,,
\qquad\mbox{so that}\quad
1-\nu\leq K_A^{-\gamma_A}\,.
\end{equation}
The contrast is small compared with~$C_1^{-1}$: by~\eqref{e.params.contrast},
\begin{equation}
\label{e.contr.thresholds}
96\,C_1\,\ceff^2\leq1
\qand
32\,C_1\,c_0\leq1\,.
\end{equation}

\subsection{The coefficient field: proof of Theorem~\ref{t.contraction}}
\label{ss.contr.field}

\begin{proof}[Proof of Theorem~\ref{t.contraction}]
Fix integers~$0\leq m\leq m'$ and let~$\sigma$ be the reference scalar of~$\E[\bfA(\cu_{m'};\a)]$. For~$0\leq j\leq m'$, the matrix~$\E[\bfA(\cu_j;\a)]$ is invariant, by~\ref{a.symmetry}; we write~$\xi_1\Id$, $\xi_{12}\Id$ and~$\xi_2\Id$ for its blocks, which depend on~$j$, and~$D_j^\pm$ for its deficits at~$\sigma$. We first show that
\begin{equation}
\label{e.contr.sandwich}
\mathbf B_\sigma^{-\nf12}\,\E[\bfA(\cu_j;\a)]\,\mathbf B_\sigma^{-\nf12}\geq\mathrm I_{2d}
\quad\mbox{for every~$0\leq j\leq m'$.}
\end{equation}
By subadditivity (Lemma~\ref{l.cg}(b)) and~\ref{a.stationary}, the matrix on the left of~\eqref{e.contr.sandwich} decreases as~$j$ increases, and for~$j=m'$ it is at least~$\mathrm I_{2d}$, by Lemma~\ref{l.deficits}(ii). Next, constant fields are admissible in~\eqref{e.cg.def}, and the diagonal blocks of~$\bfA_\a$ are~$\s+\k^t\s^{-1}\k\leq(1+c_0)\Id$ and~$\s^{-1}\leq\Id$. Therefore
\begin{equation*}
\xi_1\leq1+c_0
\qand
\xi_2\leq1
\quad\mbox{for every~$0\leq j\leq m'$.}
\end{equation*}
For~$j=m'$, the diagonal blocks~$(\xi_1/\sigma)\Id$ and~$\sigma\xi_2\Id$ in~\eqref{e.contr.sandwich} are at least~$\Id$, so
\begin{equation}
\label{e.contr.sigma}
1\leq\xi_2^{-1}\leq\sigma\leq\xi_1\leq1+c_0\,.
\end{equation}

Now let~$j\leq m'$. By~\eqref{e.contr.sigma} and the bounds for~$\xi_1$ and~$\xi_2$,
\begin{equation*}
D_j^++D_j^-=\frac{\xi_1}\sigma+\sigma\xi_2-2\leq2c_0\,,
\end{equation*}
and Lemma~\ref{l.deficits}(iii), with~$z=0$ by~\eqref{e.contr.sandwich}, bounds the square of the off-diagonal entry of~\eqref{e.deficit.block} by~$D_j^+D_j^-$. So the last term of~\eqref{e.contr.ineq} is a small multiple of the deficit:
\begin{equation}
\label{e.contr.absorb}
\bigl(1-\sigma\xi_2\mp\xi_{12}\bigr)^2\leq2D_j^+D_j^-+2\bigl(D_j^\pm\bigr)^2\leq4c_0\,D_j^\pm\,.
\end{equation}
We apply Proposition~\ref{p.contr.ineq}, with the integer~$k$ of~\eqref{e.contr.KA}, to the field~$\a$ on~$W=\cu_{j+k}$, with~$R=3^j$ and~$j+k\leq m'$. Hypothesis~(i) holds by~\ref{a.stationary}, \ref{a.symmetry} and the unit range of dependence. Hypothesis~(ii) holds with~$K=\varnothing$, $\omega=0$ and~$\kappa=2c_0^{\nf12}$, since~$|\a-\Id|\leq2c_0^{\nf12}\leq\nf14\ceff$, as noted after Definition~\ref{d.induction}. Hypothesis~(iii) holds with~$Y=q$ and~$\vartheta=c_0^2$, since~$\Id\leq\s\leq(1+c_0)\Id$. The left side of~\eqref{e.contr.small} is then at most~$5c_0\leq\nu$, by~\eqref{e.contr.thresholds}, and~\eqref{e.contr.ineq} and~\eqref{e.contr.absorb} give
\begin{equation*}
D_{j+k}^\pm\leq(1-2\nu)\,D_j^\pm+8c_0\,D_j^\pm\leq(1-\nu)\,D_j^\pm\,.
\end{equation*}
We iterate this from the index~$j_0<k$ congruent to~$m$ modulo~$k$. By~\eqref{e.contr.gammaA} and Lemma~\ref{l.deficits}(iii),
\begin{equation*}
\mathcal E\bigl(\E[\bfA(\cu_m;\a)];\sigma\bigr)\leq D_m^++D_m^-\leq2c_0\,(1-\nu)^{(m-j_0)/k}\leq4c_0\,3^{-\gamma_Am}\leq4c_0^{\nf12}\,3^{-\gamma_Am}\,.\qedhere
\end{equation*}
\end{proof}

\subsection{Stage zero: proof of Proposition~\ref{p.stagezero}}
\label{ss.contr.zero}

The proof uses Hoeffding's inequality in the following form, which the contraction step also uses.

\begin{lemma}[Concentration over tiles]
\label{l.contr.conc}
There exist constants~$c(d)>0$ and~$C(d)<\infty$ such that the following holds. Let~$m\in\N_0$, and let a cube be tiled by~$N^d$ cubes~$V$ of the same side length, which is at least~$3^m$, with~$N\geq4$. For each of them, let~$\bfA_V$ be a random symmetric~$2d\times2d$ matrix which is within distance one of a deterministic matrix on every realization, and is determined by~$\omega_m$ at~$\ell^\infty$ distance less than three quarters of the side length from~$V$. Then, for every~$u>0$,
\begin{equation*}
\P\biggl[\,\Bigl|\frac1{N^d}\sum_V\bigl(\bfA_V-\E[\bfA_V]\bigr)\Bigr|>u\biggr]\leq C\exp\bigl(-c\,N^d\,u^2\bigr)\,.
\end{equation*}
\end{lemma}

\begin{proof}
We split the cubes~$V$ into~$4^d$ classes by the residues modulo~$4$ of their positions in the tiling. Two cubes of one class are at~$\ell^\infty$ distance at least three side lengths, so the sets which determine their matrices are at distance at least one and a half side lengths, more than~$3^m$. Hence the matrices of one class are independent, by~\ref{a.scale} and induction on their number. Each class has at least~$cN^d$ cubes. By Hoeffding's inequality~\cite[Theorem~2]{Hoeffding}, a given entry of the average of~$\bfA_V-\E[\bfA_V]$ over a given class exceeds~$u/(2d)$ in absolute value with probability at most~$2\exp(-cN^du^2)$. If none does, every class average has norm at most~$u$, and so has the average over all the cubes.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.stagezero}]
The state at stage zero is deterministic, with an empty hierarchy, $\rho_0=1$ and~$\h_0=0$. So~(\textbf{H2}), (\textbf{H3}), (\textbf{H4})(s) and~(\textbf{H6}) hold trivially, with~$|\sigma_0-1|\leq c_0\leq2\ceff$ by~\eqref{e.contr.sigma} for~$m'=m_0$. The event~$\cG_0(z)$ is determined by~$\omega_{m_0}$ in~$z+4r_0\cu_0$, which gives~(\textbf{H1}), and on it the two bounds of~\eqref{e.state.zero} give~(\textbf{H4})(a) and~(b). It remains to prove~(\textbf{H5}), and we show that each of these two bounds fails with probability at most~$\nf12e^{-m_0^2}$.

For the first, fix~$j\in\{-2,-1,0\}$. Theorem~\ref{t.contraction}, with~$m'=m_0$ and with~$\lfloor m_j/2\rfloor$ in place of~$m$, gives, since~$\gamma_A\geq4\tau$ and for the base scale large,
\begin{equation}
\label{e.zero.mean}
\mathcal E\bigl(\E[\bfA(\cu_{\lfloor m_j/2\rfloor};\a)];\sigma_0\bigr)\leq C3^{-\gamma_A\lfloor m_j/2\rfloor}\leq Cr_j^{-2\tau}\leq\frac14\,\eps_j\,.
\end{equation}
Let~$Q$ be an integer-centered cube of side length~$r_j$. It is tiled by integer-centered cubes~$V$ of side length~$3^{\lfloor m_j/2\rfloor}$, whose matrices~$\bfA(V;\a)$ have the same mean as~$\bfA(\cu_{\lfloor m_j/2\rfloor};\a)$. By~\eqref{e.ellipticity.sk} with~$\Lambda\leq1+c_0$, we have~$\bfA_\a\leq(1+3c_0^{\nf12})\,\mathrm I_{2d}$ almost everywhere, so constant fields in~\eqref{e.cg.def} give
\begin{equation*}
0\leq\bfA(V;\a)\leq\bigl(1+3c_0^{\nf12}\bigr)\,\mathrm I_{2d}\leq2\,\mathrm I_{2d}
\end{equation*}
for every cube~$V$. So the matrices of these cubes are within distance one of~$\mathrm I_{2d}$, and there are at least~$r_j^{\nf d2}$ of them. Lemma~\ref{l.contr.conc}, at the level~$m=0$ and with~$u=\nf18\eps_j$, shows that their average is within~$\nf18\eps_j$ of their mean, except on an event of probability at most
\begin{equation*}
C\exp\bigl(-c\,r_j^{\nf d2}\eps_j^2\bigr)\leq C\exp\bigl(-c\,r_j^{\nf d2-2\tau}\bigr)\leq C\exp\bigl(-r_{-2}\bigr)\,,
\end{equation*}
for the base scale large. Off this event, subadditivity, \eqref{e.zero.mean} and~$\sigma_0\in[1,2]$ give
\begin{equation*}
\bfA(Q;\a)\leq\E[\bfA(\cu_{\lfloor m_j/2\rfloor};\a)]+\frac{\eps_j}8\,\mathrm I_{2d}\leq\Bigl(1+\frac{\eps_j}2\Bigr)\mathbf B_{\sigma_0}\,,
\end{equation*}
so that~$\mathcal E(Q;\a,\sigma_0)\leq\eps_j\leq\eps_{0,j}$. There are at most~$C(d)\,r_0^d$ integer-centered cubes~$Q\subseteq z+4r_0\cu_0$ of the three side lengths. So the first bound of~\eqref{e.state.zero} fails with probability at most~$Cr_0^d\exp(-r_{-2})$, less than~$\nf12e^{-m_0^2}$ for the base scale large, because~$m_0\leq2m_{-2}$ by Lemma~\ref{l.entrance}(a).

For the second, the threshold~$\eta_0$ of Definition~\ref{d.parameters} is so small that
\begin{equation}
\label{e.ded.eta0}
\eta\leq\frac{10^{-4}\eps_0L_0^{-\nf54}}{3C_\b\,r_0\,(m_0^2+1)}\,.
\end{equation}
A cube~$Q'\subseteq z+4r_0\cu_0$ of side length~$r_0$ lies in~$z+\cu_{m_0+2}$, whose volume is~$9^d|Q'|$, so~$\|\b_{m_0}\|_{\L^{2d}(Q')}\leq3\|\b_{m_0}\|_{\L^{2d}(z+\cu_{m_0+2})}$. By Lemma~\ref{l.drift}, the latter norm exceeds~$(m_0^2+1)\,C_\b\eta$ with probability at most~$e^{-(m_0^2+1)}\leq\nf12e^{-m_0^2}$, and otherwise~\eqref{e.ded.eta0} gives the second bound of~\eqref{e.state.zero}.
\end{proof}

\subsection{Cube coefficients}
\label{ss.contr.cube}

We prove the properties of the cube coefficients which the contraction step uses: locality and a bound for their matrices (Lemma~\ref{l.cube}), and the gluing estimate of Lemma~\ref{l.glue}. In the rest of the section, $n\geq0$ is a stage, and~$r=r_n$, $L=L_n$ and~$T=r_{n+1}$, as in Subsection~\ref{ss.prop.step}.

\begin{definition}[Cube coefficients]
\label{d.face}
Let~$\cH$ be a hierarchy and~$Q$ a cube. The \emph{material} of a label~$\beta\in\cH$ is the ball~$B_{4\hat r_\beta}(x_\beta)$, and its \emph{detector} is the ball~$B_{R_{\rm sep}\tilde r_\beta}(x_\beta)$. The label is \emph{cut by~$Q$} if its detector meets~$\partial Q$, and \emph{interior to~$Q$} if its detector lies in~$Q$.

For~$\sigma>0$ and a coefficient field~$\mathbf c$ on~$Q$, the \emph{face modification}~$\mathbf c^{\partial Q}_\sigma$ of~\eqref{e.ind.face} equals~$\sigma\Id$ on the part in~$Q$ of the material of every label cut by~$Q$, and~$\mathbf c$ elsewhere in~$Q$. The \emph{cube coefficient} of~$Q$ at stage~$n$ is that of Subsection~\ref{ss.ind.state}, with the face modification for the hierarchy~$\cH_n$:
\begin{equation*}
\a_n^{\partial Q}=\bigl(\indc_{\Rd\setminus\bigcup\cP_n}\,\a_n+\indc_{\bigcup\cP_n}\,\sigma_n\Id\bigr)^{\partial Q}_{\sigma_n}\,.
\end{equation*}
\end{definition}

A detector is connected and contains the material of its label, since~$R_{\rm sep}\tilde r_\beta\geq24\hat r_\beta$. So a label whose material meets~$Q$ is either cut by~$Q$ or interior to~$Q$. The holes of stage~$n$ are much smaller than~$r$: by Definition~\ref{d.hierarchy}(ii) and Lemma~\ref{l.entrance}(a), for the base scale large, every label~$\beta\in\cH_n$ satisfies
\begin{equation}
\label{e.contr.b}
R_{\rm sep}\,C_{\rm attach}\,\hat r_\beta\leq r^{1-2\tau}\,.
\end{equation}
In particular, a detector has diameter at most~$r^{1-2\tau}$. The next lemma enlarges a closed set so that it does not cut through the neighborhood of a hole, as hypothesis~(S1) of Lemma~\ref{l.S} requires.

\begin{lemma}[Marked closure]
\label{l.mark}
Let~$\cH$ be a hierarchy admissible at stage~$n$ and~$\Sigma\subseteq\Rd$ a closed set. Starting from~$\Sigma_{n+1}=\Sigma$, let, for~$k=n,n-1,\ldots,9$,
\begin{equation}
\label{e.mark}
\Sigma_k\coloneqq\Sigma_{k+1}\cup\bigcup\bigl\{\overline B_{12\hat r_\beta}(x_\beta)\,:\,k_\beta=k,\ \overline B_{24\hat r_\beta}(x_\beta)\cap\Sigma_{k+1}\neq\varnothing\bigr\}\,.
\end{equation}
The labels which enter these unions are \emph{marked}, and the union~$F(\Sigma)$ of these sets, which is the last of them, is the \emph{marked closure} of~$\Sigma$. It is closed, and:
\begin{enumerate}[label=(\roman*)]
\item $F(\Sigma)$ lies within distance~$37\sup_{\beta\in\cH}\hat r_\beta$ of~$\Sigma$;
\item every marked label has~$\overline B_{12\hat r_\beta}(x_\beta)\subseteq F(\Sigma)$, and every other label has~$\dist(x_\beta,F(\Sigma))>23\hat r_\beta$.
\end{enumerate}
Consequently, if~$W$ is an open cube and~$I$ a finite set of labels interior to~$W$, then the set~$F(\Sigma)\cap\overline W$ and the partition of~$I$ into its marked and its unmarked labels satisfy~\textup{(S1)} of Lemma~\ref{l.S}.
\end{lemma}

\begin{proof}
By Lemma~\ref{l.hierarchy}(a), the radius~$\hat r_\beta$ of a label is at most~$g$ times that of every label of a higher generation. Hence, for the largest radii of the generations below that of a label~$\beta$,
\begin{equation}
\label{e.mark.geom}
\sum_{k<k_\beta}\,\sup\bigl\{\hat r_{\beta'}\,:\,k_{\beta'}=k\bigr\}\leq2g\,\hat r_\beta\,,
\end{equation}
where the sum is over the generations with labels. A ball added at generation~$k$ has at most~$12$ times the largest radius of that generation, and its center is within~$24$ times this radius of~$\Sigma_{k+1}$. So~$\Sigma_k$ lies within~$36$ times this radius of~$\Sigma_{k+1}$. By~\eqref{e.mark.geom}, these largest radii sum to at most~$(1+2g)\sup_{\beta\in\cH}\hat r_\beta$, which gives~(i), as~$36(1+2g)\leq37$; and~$F(\Sigma)$ is closed, as~$\cH$ is locally finite.

The first half of~(ii) holds by~\eqref{e.mark}. For the second, let~$\beta$ be an unmarked label of generation~$k$. The point~$x_\beta$ is at distance greater than~$24\hat r_\beta$ from~$\Sigma_{k+1}$, and also from the balls added for the other labels of generation~$k$, by the separation of Definition~\ref{d.hierarchy}(i) and~$R_{\rm sep}\geq24C_{\rm rad}$. So~$\dist(x_\beta,\Sigma_k)>24\hat r_\beta$, and by~\eqref{e.mark.geom} the later sets come closer by at most~$72g\,\hat r_\beta\leq\hat r_\beta$. Finally, (S1) follows from~(ii), since the detector of a label interior to~$W$ lies in~$W$ and contains~$\overline B_{9\hat r_\beta}(x_\beta)$.
\end{proof}

\begin{lemma}[Cube coefficients at stage~$n$]
\label{l.cube}
There exists a constant~$C(d)<\infty$ such that the following holds. Assume~$\cS(n)$. Let~$W$ be a cube which is tiled by cubes~$Q_i$, possibly by~$W$ alone, and let~$\mathbf c$ be the field on~$W$ which equals~$\a_n^{\partial Q_i}$ on each~$Q_i$.

Let~$K_1\subseteq K_2$ be the closures of the obstacles~$K^{(2.05)}$ and~$K^{(2.50)}$ of Proposition~\ref{p.fixed} built on the list~$(x_\beta,\tilde r_\beta)$ of the labels~$\beta\in\cH_n$ interior to one of the cubes~$Q_i$. On every realization:

\begin{enumerate}[label=(\roman*)]
\item the field~$\mathbf c$ is near the identity off~$K_1$ on~$W$ (Definition~\ref{d.obstacle}), and~$K_2$ lies in the union of the balls~$B_{6\hat r_\beta}(x_\beta)$ of these labels;
\item $\bfA(W;\mathbf c)\leq C\,\mathbf B_{\sigma_n}$;
\item for every cube~$V$, the field~$\a_n^{\partial V}$ is determined by~$\omega_{m_n}$ at~$\ell^\infty$ distance less than~$15r$ from~$V$.
\end{enumerate}
\end{lemma}

\begin{proof}
By~(\textbf{H3}), $\rho_n$ and~$\h_n$ are continuous and~$\rho_n$ is positive, so~$\mathbf c$ is bounded and its symmetric part is bounded below on~$W$. At each point of~$Q_i$, the field~$\mathbf c$ equals either~$\sigma_n\Id$, where~$|\sigma_n-1|\leq2\ceff$ by~(\textbf{H3}), or~$\a_n$, and~$|\a_n-\Id|\leq\ceff$ off the removed set~$\cU_n\subseteq B_{1.51}[\cH_n]$, by~\eqref{e.contrast}.

Consider a point of~$Q_i\cap\cU_n$ at which the coefficient has not been replaced. It lies in~$B_{1.51\tilde r_\beta}(x_\beta)$, hence in the material, of a label~$\beta$ not cut by~$Q_i$, hence interior to~$Q_i$. So the point lies in~$K_1$, by Proposition~\ref{p.fixed}(b), which also gives the inclusion for~$K_2$. This proves~(i). The detectors of the labels on which the obstacles are built lie in~$W$, and the pair~$K_1\subseteq K_2$ is admissible (Definition~\ref{d.obstacle}). So~(i) and Proposition~\ref{p.faces}(ii) give~$\bfA(W;\mathbf c)\leq C\,\mathrm I_{2d}$, which is~(ii) because~$\sigma_n\in[\nf12,2]$.

By Definition~\ref{d.face}, the field~$\a_n^{\partial V}$ is determined by~$\a$, $\rho_n$ and~$\h_n$ on~$V$, by the labels whose materials meet~$V$, and by the pending regions which meet~$V$. The centers of these labels are within distance~$r$ of the cube, by~\eqref{e.contr.b}, and a pending region which meets it has its base within distance~$3r$ of it, because the holes of stage~$n$ have radius at most~$r$ (Lemma~\ref{l.holes}(i) and Definition~\ref{d.records}). So the reach~$12r$ of the state in~(\textbf{H1}) gives~(iii).
\end{proof}

\begin{lemma}[Gluing]
\label{l.glue}
Assume~$\cS(n)$. Let~$W$ be a cube tiled by cubes~$Q_i$ of side length~$R\geq r$, and~$\mathbf c$ the field on~$W$ equal to~$\a_n^{\partial Q_i}$ on each~$Q_i$. On every realization and for every~$P\in\R^{2d}$,
\begin{equation}
\label{e.glue.S}
\bigl|P\cdot\bigl(\bfA(W;\a_n^{\partial W})-\bfA(W;\mathbf c)\bigr)P\bigr|\leq r^{-\nf{3\tau}2}\,P\cdot\mathbf B_{\sigma_n}P\,.
\end{equation}
In particular,
\begin{equation}
\label{e.glue}
\bfA(W;\a_n^{\partial W})\leq\sum_i\frac{|Q_i|}{|W|}\,\bfA(Q_i;\a_n^{\partial Q_i})+r^{-\nf{3\tau}2}\,\mathbf B_{\sigma_n}\,.
\end{equation}
\end{lemma}

\begin{proof}
By subadditivity (Lemma~\ref{l.cg}(b)), \eqref{e.glue} follows from~\eqref{e.glue.S}. For~\eqref{e.glue.S}, we apply Lemma~\ref{l.S} on~$W$, at the scalar~$\sigma_n$ and with the trivial gauge~$\chi=1$ and~$\jj=0$, to the fields~$\a_n^{\partial W}$ and~$\mathbf c$. On each~$Q_i$, both are face modifications of one field. If the material of a label meets~$Q_i$ and its detector meets~$\partial W$, then the detector also meets~$\partial Q_i$. So the fields differ only on materials of labels cut by some~$Q_i$, which lie in the closed~$r^{1-2\tau}$-neighborhood~$\Sigma$ of~$\bigcup_i\partial Q_i$, by~\eqref{e.contr.b}.

In Lemma~\ref{l.S} we take~$F=F(\Sigma)\cap\overline W$, with the marked closure of Lemma~\ref{l.mark}, and for~$I$ the set of the labels of~$\cH_n$ interior to~$W$. Then~(S1) holds by Lemma~\ref{l.mark}, and~(S3) holds trivially, since the two fields agree off~$F$, and for the same reason the term of~\eqref{e.lemmaS} which contains their difference vanishes. For~(S2), by Lemma~\ref{l.cube}(i), applied to the tiling by~$W$ alone and to the tiling by the cubes~$Q_i$, both fields are near the identity off obstacles built on labels interior to~$W$, and~(\textbf{H2}) bounds the number of labels as Proposition~\ref{p.faces}(ii) requires; that proposition gives~(S2) with a constant~$M=C(d)$. Finally, by Lemma~\ref{l.mark}(i) and~\eqref{e.contr.b}, the set~$F$ lies within distance~$2r^{1-2\tau}$ of~$\bigcup_i\partial Q_i$, so its volume fraction in~$W$ is at most~$Cr^{1-2\tau}/R\leq Cr^{-2\tau}$. So~\eqref{e.lemmaS} reads
\begin{equation*}
\bigl|P\cdot\bigl(\bfA(W;\a_n^{\partial W})-\bfA(W;\mathbf c)\bigr)P\bigr|\leq C\Lambda_n\bigl(r^{-2\tau}\bigr)^{1-\frac1{2d}}\,P\cdot\mathbf B_{\sigma_n}P\,,
\end{equation*}
which is at most~$r^{-\nf{3\tau}2}\,P\cdot\mathbf B_{\sigma_n}P$ for the base scale large, as~$2(1-\nf1{2d})\geq\nf53$ and~$\Lambda_n\leq r^{\delta_1/10}$.
\end{proof}

\subsection{The contraction step: proof of Proposition~\ref{p.contraction.step}}
\label{ss.contr.step}

We define the contraction test~${\rm Contr}_n(z)$ of~\eqref{e.prop.stagetest}, and prove Proposition~\ref{p.contraction.step} together with a bound for the probability of the test (Lemma~\ref{l.contr.test}). The contraction runs from the side length~$r$ to
\begin{equation*}
3^{\lfloor3(m_{n+1}-m_n)/4\rfloor}\,r\in\bigl[\tfrac13L^{\nf34}r\,,\,L^{\nf34}r\bigr]\,,
\end{equation*}
and a \emph{tile} is an integer-centered cube of this side length. A cube~$y+T\cu_0$ with~$y\in\Zd$ is tiled by at least~$L^{\nf d4}$ tiles, its tiles. We write~$2V$ for the cube with the center of~$V$ and twice its side length.

A tile~$V$ is \emph{stopped} if~$2V$ contains~$N_{n+8}$ points of~$\Zd$, at mutual~$\ell^\infty$ distance at least~$65r$, at each of which the failure event~$F_n$ of Definition~\ref{d.state} occurs. Let
\begin{equation*}
\widetilde\bfA(V;\a_n^{\partial V})\coloneqq
\begin{cases}
\mathbf B_{\sigma_n} & \mbox{if~$V$ is stopped,}\\
\bfA(V;\a_n^{\partial V}) & \mbox{otherwise.}
\end{cases}
\end{equation*}
With~$\sigma_{n+1}$ as in Proposition~\ref{p.contraction.step}, the \emph{contraction test}~${\rm Contr}_n(z)$, $z\in\Zd$, is the event that every cube~$Q=y+T\cu_0\subseteq z+4T\cu_0$ with~$y\in\Zd$ satisfies
\begin{equation}
\label{e.contr.test}
\sum_V\frac{|V|}{|Q|}\,\widetilde\bfA(V;\a_n^{\partial V})\leq\Bigl(1+\frac{\eps_{n+1}}{40}\Bigr)\mathbf B_{\sigma_{n+1}}\,,
\end{equation}
where the sum is over the tiles~$V$ of~$Q$.

\begin{lemma}[The contraction test]
\label{l.contr.test}
Assume~$\cS(n)$. For every~$z\in\Zd$, the event~${\rm Contr}_n(z)$ is determined by the restriction of~$\omega_{m_n}$ to~$z+5T\cu_0$, and
\begin{equation}
\label{e.contr.tail}
\P\bigl[{\rm Contr}_n(z)^c\bigr]\leq\exp\bigl(-\tfrac12r^{2\delta_1}\bigr)\,.
\end{equation}
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{p.contraction.step} and of Lemma~\ref{l.contr.test}]
In this proof, $R$ is a side length with~$r\leq R\leq T$ and~$R/r$ a power of~$3$, and~$V$ is an integer-centered cube of side length~$R$. By~\ref{a.stationary} and~\ref{a.symmetry}, the matrix~$\E[\bfA(V;\a_n^{\partial V})]$ is invariant and depends only on~$R$; it is the \emph{mean matrix at the side length~$R$}. The base scale is so large that~$L^{\nf14}\geq20$. Steps~1 and~2 estimate the mean matrices, and the heart of the proof is the bound~\eqref{e.step.H}; Steps~3 and~4 prove the lemma, and Step~5 proves~(b).

\smallskip

\emph{Step 1.} We prove~(a). Let~$Q$ be an integer-centered cube of side length~$T$. First, for~$R<T$,
\begin{equation}
\label{e.step.means}
\E[\bfA(Q;\a_n^{\partial Q})]-r^{-\nf{3\tau}2}\,\mathbf B_{\sigma_n}\leq\E[\bfA(V;\a_n^{\partial V})]\leq(1+2\eps_n)\,\mathbf B_{\sigma_n}\,,
\end{equation}
and the second inequality also holds for~$R=T$. Let~$R=r$, and let~$w$ be the center of~$V$. On the event~$\cG_n(w)$, (\textbf{H4})(a) gives~$\bfA(V;\a_n^{\partial V})\leq(1+\eps_n)\,\mathbf B_{\sigma_n}$. On its complement, of probability at most~$e^{-m_n^2}$ by~(\textbf{H5}), Lemma~\ref{l.cube}(ii) bounds this matrix by~$C\,\mathbf B_{\sigma_n}$. So the mean matrix at this side length is at most~$(1+\eps_n+Ce^{-m_n^2})\,\mathbf B_{\sigma_n}$. The expectation of~\eqref{e.glue}, for the tilings of~$V$ by cubes of side length~$r$ and of~$Q$ by cubes of side length~$R$, gives~\eqref{e.step.means}, since~$Ce^{-m_n^2}+r^{-\nf{3\tau}2}\leq\eps_n$.

By Lemma~\ref{l.deficits}(ii), since~$\sigma_{n+1}$ is the reference scalar of the mean matrix at the side length~$T$,
\begin{equation}
\label{e.step.lower}
\mathbf B_{\sigma_{n+1}}^{-\nf12}\,\E[\bfA(Q;\a_n^{\partial Q})]\,\mathbf B_{\sigma_{n+1}}^{-\nf12}\geq\mathrm I_{2d}\,,
\end{equation}
and in particular~$\xi_1\geq\sigma_{n+1}$ and~$\xi_2\geq\sigma_{n+1}^{-1}$ for the diagonal blocks~$\xi_1\Id$ and~$\xi_2\Id$ of this matrix. By~\eqref{e.step.means} for~$R=T$, we get~$\sigma_{n+1}\leq\xi_1\leq(1+2\eps_n)\sigma_n$ and~$\sigma_{n+1}^{-1}\leq\xi_2\leq(1+2\eps_n)\sigma_n^{-1}$, so
\begin{equation}
\label{e.step.sigma}
\Bigl|\log\frac{\sigma_{n+1}}{\sigma_n}\Bigr|\leq2\eps_n\,,
\end{equation}
which is more than the first assertion of~(a). If~$\cS(i)$ holds for every~$i\leq n$, then~\eqref{e.step.sigma} holds at every stage~$i\leq n$. Since~$1\leq\sigma_0\leq1+c_0$ by~\eqref{e.contr.sigma} with~$m'=m_0$, and~$\eps_{i+1}\leq\nf14\eps_i$, summing gives~$|\log\sigma_{n+1}|\leq c_0+3\eps_0\leq\nf12\ceff$ for the base scale large, and hence the second assertion of~(a).

\smallskip

\emph{Step 2.} The mean excess contracts from the side length~$r$ to that of the tiles: if~$V$ is a tile, then
\begin{equation}
\label{e.step.H}
\mathcal E\bigl(\E[\bfA(V;\a_n^{\partial V})];\sigma_{n+1}\bigr)\leq CL^{-2\tau}\eps_{n+1}+Cr^{-\nf{3\tau}2}\leq\frac{\eps_{n+1}}{100}\,.
\end{equation}
For~$R<T$, let~$D_R^\pm$ be the deficits at~$\sigma_{n+1}$ of the mean matrix at the side length~$R$, and let~$\xi_{12}\Id$ and~$\xi_2\Id$ be its off-diagonal and its lower diagonal blocks. By~\eqref{e.step.means}, \eqref{e.step.lower} and~\eqref{e.step.sigma},
\begin{equation}
\label{e.step.sandwich}
\bigl(1-2r^{-\nf{3\tau}2}\bigr)\,\mathrm I_{2d}\leq\mathbf B_{\sigma_{n+1}}^{-\nf12}\,\E[\bfA(V;\a_n^{\partial V})]\,\mathbf B_{\sigma_{n+1}}^{-\nf12}\leq(1+C\eps_n)\,\mathrm I_{2d}\,.
\end{equation}
The upper bound gives~$D_R^++D_R^-\leq C\eps_n$, and the lower bound and Lemma~\ref{l.deficits}(iii), with~$z=2r^{-\nf{3\tau}2}\leq\eps_n$, bound the square of the off-diagonal entry of~\eqref{e.deficit.block} by~$C\eps_n^2$. As~$D_R^\pm\geq0$, it follows that, for the base scale large,
\begin{equation}
\label{e.step.second}
\bigl(1-\sigma_{n+1}\xi_2\mp\xi_{12}\bigr)^2\leq C\eps_n^2\leq r^{-\nf{3\tau}2}\,.
\end{equation}

Now let~$K_AR$ be at most the side length of a tile, $W$ an integer-centered cube of side length~$K_AR$, tiled by cubes~$Q_i$ of side length~$R$, and~$\mathbf c$ the field on~$W$ which equals~$\a_n^{\partial Q_i}$ on each~$Q_i$. We apply Proposition~\ref{p.contr.ineq}, with the~$k$ of~\eqref{e.contr.KA}, to~$\mathbf c$ at~$\sigma=\sigma_{n+1}$, and verify its hypotheses.

\begin{enumerate}[label=(\roman*)]
\item The centers of the cubes~$Q_i$ are integer points, so the translates of~$\mathbf c$ from these cubes have the same law, by~\ref{a.stationary}, and the two mean matrices are invariant, by~\ref{a.symmetry}. By Lemma~\ref{l.cube}(iii), the restriction of~$\mathbf c$ to~$Q_i$ is determined by~$\omega_{m_n}$ within distance~$15r$ of~$Q_i$. If~$Q_i$ and~$Q_j$ are at distance at least~$64R$, these neighborhoods are at distance at least~$64R-30r>3^{m_n}$, and the two restrictions are independent by~\ref{a.scale}.

\item We take the obstacle~$K_1$ of Lemma~\ref{l.cube}, off which~$\mathbf c$ is near the identity, and~$\kappa=2\ceff$. By Proposition~\ref{p.fixed}, a ball of this obstacle has radius at most~$C_{\rm attach}\hat r_\beta$, for its label, and its~$1.5$-dilate lies in~$B_{6C_{\rm attach}\hat r_\beta}(x_\beta)$. By~\eqref{e.contr.b}, this radius is at most~$r^{1-2\tau}$, which is less than~$\eta_{\rm ext}K_AR/16$ for the base scale large. By Lemma~\ref{l.hierarchy}(c), the balls~$B_{6C_{\rm attach}\hat r_\beta}(x_\beta)$ of the labels of~$\cH_n$ cover at most the fraction~$f_*$ of any ball of radius at least~$r$, where~$f_*$ is the second sum of~\eqref{e.holes.sums}. So~(ii) holds with~$\omega=f_*$.

\item For a child, consider the obstacles~$K_1\subseteq K_2$ of Lemma~\ref{l.cube} for the tiling of the child by itself, and let~$Y$ be the field~$Y^{\rm a}$ of Proposition~\ref{p.faces}(i) for this pair and the vector~$(0,q)$. It lies in~$q+L^2_{\mathrm{sol},0}(Q_i)$, it is bounded by~$C|q|$, it vanishes on the smaller obstacle, and it equals~$q$ off the balls~$B_{7\hat r_\beta}(x_\beta)$ of the labels interior to the child. Off these balls~$|\s_{\mathbf c}^{-\nf12}-\Id|\leq\kappa$, and on them~$|\s_{\mathbf c}^{-\nf12}Y-q|\leq C|q|$, because~$\s_{\mathbf c}\geq\nf12\Id$ off the smaller obstacle. By Lemma~\ref{l.hierarchy}(c) again, the balls cover at most the fraction~$Cf_*$ of the child. So~(iii) holds with~$\vartheta=\kappa^2+Cf_*$.
\end{enumerate}
By~\eqref{e.contr.thresholds}, and because~$f_*$ is small for the base scale large,
\begin{equation*}
\kappa^2+f_*^{\min\{\nf12,\nf2d\}}+\vartheta\leq8\ceff^2+Cf_*^{\min\{\nf12,\nf2d\}}\leq\nu\,.
\end{equation*}
This is~\eqref{e.contr.small}, so~\eqref{e.contr.ineq} holds for the deficits of~$\E[\bfA(W;\mathbf c)]$. By~\eqref{e.glue.S}, the deficits of the mean matrix at the side length~$K_AR$ are larger by at most~$2r^{-\nf{3\tau}2}$. With~\eqref{e.step.second}, we obtain the recursion
\begin{equation*}
D_{K_AR}^\pm\leq(1-2\nu)\,D_R^\pm+4r^{-\nf{3\tau}2}\,.
\end{equation*}

Let~$i$ be the largest integer such that~$K_A^ir$ is at most the side length of a tile, so that~$K_A^{i+1}>\nf13L^{\nf34}$. We apply the recursion~$i$ times, from the side length of a tile divided by~$K_A^i$, where the deficits are at most~$C\eps_n$, up to that of a tile. Since~$1-2\nu\leq K_A^{-\gamma_A}$ by~\eqref{e.contr.gammaA}, $\gamma_A\geq4\tau$ and~$\eps_nL^{-\tau}=\eps_{n+1}$, this bounds the deficits of the mean matrix of a tile by the middle of~\eqref{e.step.H}, and Lemma~\ref{l.deficits}(iii) and the lower bound in~\eqref{e.step.sandwich} give the first inequality of~\eqref{e.step.H}. The second holds for the base scale large, because~$\eps_{n+1}\geq cr^{-\tau-\tau^2/2}$.

\smallskip

\emph{Step 3.} We bound the matrices of the tiles: for every tile~$V$ and on every realization,
\begin{equation}
\label{e.step.bdd}
\bigl|\mathbf B_{\sigma_{n+1}}^{-\nf12}\,\widetilde\bfA(V;\a_n^{\partial V})\,\mathbf B_{\sigma_{n+1}}^{-\nf12}-\mathrm I_{2d}\bigr|\leq C\eps_n\,,
\end{equation}
and
\begin{equation}
\label{e.step.tilemean}
\E\bigl[\widetilde\bfA(V;\a_n^{\partial V})\bigr]\leq\Bigl(1+\frac{\eps_{n+1}}{80}\Bigr)\mathbf B_{\sigma_{n+1}}\,.
\end{equation}
For a stopped tile, \eqref{e.step.bdd} is~\eqref{e.step.sigma}. Suppose that~$V$ is not stopped. A maximal set of points of~$\Zd\cap2V$, at mutual distance at least~$65r$, at which~$F_n$ occurs has fewer than~$N_{n+8}$ elements, and every point of~$\Zd\cap2V$ at which~$F_n$ occurs is within distance~$65r$ of it. Since~$\cG_n(w)^c\subseteq F_n(w)$, at most~$CN_{n+8}$ of the cubes~$w+r\cu_0$ which tile~$V$ have a center~$w$ at which~$\cG_n(w)$ fails.

For these cubes Lemma~\ref{l.cube}(ii) bounds the matrix of the cube coefficient by~$C\,\mathbf B_{\sigma_n}$, and for the others~(\textbf{H4})(a) bounds it by~$(1+\eps_n)\,\mathbf B_{\sigma_n}$. As at least~$cL^{\nf{3d}4}$ cubes tile~$V$, \eqref{e.glue} gives
\begin{equation*}
\bfA(V;\a_n^{\partial V})\leq\bigl(1+\eps_n+CN_{n+8}L^{-\nf{3d}4}+r^{-\nf{3\tau}2}\bigr)\mathbf B_{\sigma_n}\leq(1+2\eps_n)\,\mathbf B_{\sigma_n}\,,
\end{equation*}
since~$N_{n+8}\leq Cm_n$ and~$d\geq3$. The inversion inequality of Lemma~\ref{l.cg}(c) gives the matching lower bound, and~\eqref{e.step.sigma} passes from~$\sigma_n$ to~$\sigma_{n+1}$.

For~\eqref{e.step.tilemean}, we have~$\widetilde\bfA(V;\a_n^{\partial V})\leq\bfA(V;\a_n^{\partial V})+\indc_{\{V\,\text{stopped}\}}\mathbf B_{\sigma_n}$, and~\eqref{e.step.H} bounds the mean of the first term on the right. By Lemma~\ref{l.separated}(ii) and~(iii), applied to the points of~$\Zd\cap2V$, a tile is stopped with probability at most~$r^{-7\Upsilon\delta_1/8}$, far less than~$\eps_{n+1}$ as the moment order~$\Upsilon$ is large.

\smallskip

\emph{Step 4.} We prove Lemma~\ref{l.contr.test}. The matrix~$\widetilde\bfA(V;\a_n^{\partial V})$ of a tile is determined by~$\omega_{m_n}$ within~$\ell^\infty$ distance three quarters of its side length from~$V$: $\bfA(V;\a_n^{\partial V})$ is determined within distance~$15r$ of~$V$ (Lemma~\ref{l.cube}(iii)); whether~$V$ is stopped depends on the events~$F_n(w)$, $w\in\Zd\cap2V$, each determined by~$\omega_{m_n}$ in~$w+60r\cu_0$ (Lemma~\ref{l.separated}(i)); and a tile has side length at least~$120r$.

Now fix a cube~$Q=y+T\cu_0$ with~$y\in\Zd$, which has at least~$L^{\nf d4}$ tiles. Lemma~\ref{l.contr.conc} applies, at the level~$m_n$, to the matrices of~\eqref{e.step.bdd} for these tiles, divided by the constant~$C\eps_n$ of that bound, with~$u=\eps_{n+1}/(80C\eps_n)$. If the average of the undivided matrices is within~$\nf1{80}\eps_{n+1}$ of its mean, then it is at most~$(1+\nf1{40}\eps_{n+1})\,\mathrm I_{2d}$, by~\eqref{e.step.tilemean}, which is~\eqref{e.contr.test}. As~${\rm Contr}_n(z)$ concerns at most~$CT^d$ cubes~$Q$,
\begin{equation*}
\P\bigl[{\rm Contr}_n(z)^c\bigr]\leq CT^d\exp\Bigl(-cL^{\nf d4}\Bigl(\frac{\eps_{n+1}}{\eps_n}\Bigr)^{\!2}\Bigr)=CT^d\exp\bigl(-cL^{\nf d4-2\tau}\bigr)\leq\exp\bigl(-\tfrac12r^{2\delta_1}\bigr)\,,
\end{equation*}
because~$L\geq r^{\nf\tau2}$, $T\leq r^2$ and~$2\delta_1<\nf\tau4$. Finally, the tiles of these cubes lie in~$z+4T\cu_0$, and three quarters of their side length is at most~$\nf12T$, so~${\rm Contr}_n(z)$ is determined by~$\omega_{m_n}$ in~$z+5T\cu_0$.

\smallskip

\emph{Step 5.} We prove~(b). Let~$z\in\Zd$. By Definition~\ref{d.state} and~\eqref{e.prop.stagetest}, we have~$\cG_{n+1}(z)\subseteq{\rm Contr}_n(z)\cap\mathcal C_{n+1}(z)$. Let~$Q=y+T\cu_0\subseteq z+4T\cu_0$ with~$y\in\Zd$, and let~$V$ be one of its tiles. Then~$2V\subseteq z+59T\cu_0$, and on the cap this cube does not contain~$N_{n+8}$ integer points, at mutual distance at least~$65r$, at all of which~$F_n$ occurs. So~$V$ is not stopped, and~$\widetilde\bfA(V;\a_n^{\partial V})=\bfA(V;\a_n^{\partial V})$. By~\eqref{e.glue} for the tiling of~$Q$, the test~\eqref{e.contr.test} and~\eqref{e.step.sigma}, on~$\cG_{n+1}(z)$,
\begin{equation*}
\bfA(Q;\a_n^{\partial Q})\leq\Bigl(1+\frac{\eps_{n+1}}{40}\Bigr)\mathbf B_{\sigma_{n+1}}+r^{-\nf{3\tau}2}\,\mathbf B_{\sigma_n}\leq\Bigl(1+\frac{\eps_{n+1}}8\Bigr)\mathbf B_{\sigma_{n+1}}\,.\qedhere
\end{equation*}
\end{proof}

\section{The update}
\label{s.update}

This section constructs the update before repair (Definition~\ref{d.update}) and proves Proposition~\ref{p.update}. The model computation is in Subsection~\ref{ss.ideas.gain}. The idea of the proof is in Subsection~\ref{ss.prop.update}, with the three features which the model lacks: the mask, the discarded trials and the old obstacle.

\subsection{Corrections on one hole}
\label{ss.upd.patch}

This subsection proves Lemma~\ref{l.patch}: a field carried by a hole is removed by a change of gauge in a ball about the hole, up to an error off the holes. In this section, $n\geq0$ is a stage, $\cS(i)$ holds for every~$i\leq n$, and~$r$, $L$ and~$T$ are as in Subsection~\ref{ss.prop.step}. The constants~$C$, the depth factor~$\Lambda_n\leq r^{\delta_1/10}$ and the factors~$2^{C(n+10)^2}$ of Section~\ref{s.perforated} are absorbed by the convention of Subsection~\ref{ss.params.base}.

The complement of the old obstacle~$\mathcal K(\cH_n)$ of Definition~\ref{d.bigobstacle} is~$V_\ext$. By Lemma~\ref{l.holes},
\begin{equation}
\label{e.upd.sets}
\cU_n=\cW_0\subseteq\cW_1\subseteq\cdots\subseteq\cW_4\subseteq B_{1.51}[\cH_n]\subseteq\mathcal K(\cH_n)\subseteq\bigcup\mathcal D_n\,,
\end{equation}
where~$\cW_1,\ldots,\cW_4$ are the enlargements of the removed set in Proposition~\ref{p.enlargement}, and every hole~$D$ satisfies~$B_{r_D}(x_D)\subseteq D\subseteq B_{1.01r_D}(x_D)$ and~$r_D\leq r^{1-2\tau}$. A hole which meets the mask lies in it, by~\eqref{e.rep.incident}. The balls~$B_{1.8r_D}(x_D)$ of the holes of one generation are disjoint, and every other hole which meets~$B_{1.8r_D}(x_D)$ has a lower root generation than~$D$ and a radius at most~$gr_D$, with~$g$ as in~\eqref{e.gamma.star} (Lemma~\ref{l.hierarchy}(a) and Definition~\ref{d.attached}).

For a locally finite family~$\mathcal F$ of closed balls, a point~$y\in\Rd$ and radii~$0<a<b$, let
\begin{equation}
\label{e.upd.cutoff}
\zeta^{\mathcal F}_{y;a,b}(x)\coloneqq\min\Bigl\{1,\frac{\bigl(b-\dist_{\mathcal F}(x,y)\bigr)_+}{b-a}\Bigr\}\,,
\end{equation}
where~$\dist_{\mathcal F}$ is the quotient distance of Lemma~\ref{l.quotient}. This is the cutoff between~$B_a(y)$ and~$B_b(y)$ which \emph{collapses}~$\mathcal F$. It equals one on~$B_a(y)$, it is constant on each ball of~$\mathcal F$, and its Lipschitz constant is~$(b-a)^{-1}$. In all our uses, the balls of~$\mathcal F$ which meet~$B_{2b}(y)$ belong to a rescaled list of~$\cH_n$ and have radii at most~$10^{-3}b$, so the cutoff vanishes outside~$B_{1.02b}(y)$, by Lemma~\ref{l.quotient}(b).

\begin{lemma}[Corrections on one hole]
\label{l.patch}
There exists a constant~$C(d)<\infty$ such that the following holds. Let~$D\in\mathcal D_n$, and let~$(U,V,U')$ be~$(\cW_0,\cW_1,\cW_2)$ or~$(\cW_2,\cW_3,\cW_4)$. Let~$\rho>0$ and a skew-symmetric field~$\h$ belong to~$W^{1,2d}_{\rm loc}(\Rd)$, and suppose that the field~$\a_{\rho,\h}=\rho\a-\h$ of Lemma~\ref{l.gauge}, whose symmetric part is~$\rho\,\s$, satisfies
\begin{equation}
\label{e.patch.hyp}
\rho\,\s\geq\tfrac12r^{-\delta_1}\Id\quad\mbox{on }D
\qqand
|\a_{\rho,\h}-\Id|\leq2\ceff\quad\mbox{on }B_{1.8r_D}(x_D)\setminus U\,.
\end{equation}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Additive source.} Let~$\mathbf F\in L^{2d}(D;\Rd)$, and let~$v\in W^{1,2d}(\Rd)$ and~$\xi\in L^{2d}(\Rd;\Rd)$ have compact support in~$D$ and satisfy~$\nabla\cdot(\a_{\rho,\h}^t\nabla v+\xi)=0$ in~$\Rd$. There exist~$w_D\in W^{1,2d}_0(B_{1.65r_D}(x_D))$, a skew-symmetric~$P_D\in W^{1,2d}_0(B_{1.65r_D}(x_D))$ and a field~$\ee_D\in L^{2d}(\Rd;\Rd)$, which depends on~$\mathbf F$ alone, such that
\begin{equation}
\label{e.patch.id}
\a_{\rho,\h}^t\nabla w_D-\nabla\cdot P_D=-\indc_D\mathbf F-\xi+\ee_D\quad\mbox{in }\Rd\,.
\end{equation}
The function~$w_D$ is constant on every hole other than~$D$, the \emph{error field}~$\ee_D$ vanishes on every hole and outside~$B_{1.65r_D}(x_D)$, and
\begin{gather}
\label{e.patch.bounds}
\|w_D-v\|_{L^\infty(\Rd)}\leq Cr^{2\delta_1}r_D^{\nf12}\|\mathbf F\|_{L^{2d}(D)}\,,
\\
\label{e.patch.errbd}
\|\ee_D\|_{L^{2d}(\Rd)}\leq C\Lambda_nr^{2\delta_1}\|\mathbf F\|_{L^{2d}(D)}\,,
\\
\label{e.patch.P}
\sup_{B_{1.65r_D}(x_D)\setminus(D\cap U')}|P_D|\leq2^{C(n+10)^2}r_D^{\nf12}\Bigl(r^{2\delta_1}\|\mathbf F\|_{L^{2d}(D)}+\bigl\|\indc_{\Rd\setminus V}(\a_{\rho,\h}^t\nabla v+\xi)\bigr\|_{L^{2d}(D)}\Bigr)\,.
\end{gather}
\item \emph{Multiplicative source.} Let~$\mathbf G\in L^{2d}(D;\Rd)$ satisfy~$Cr^{2\delta_1}r_D^{\nf12}\|\mathbf G\|_{L^{2d}(D)}\leq\nf14$. There is a unique~$u\in1+H^1_0(B_{1.8r_D}(x_D))$ such that
\begin{equation}
\label{e.patch.u}
\nabla\cdot\bigl(\a_{\rho,\h}^t\nabla u+u\,\indc_D\mathbf G\bigr)=0\quad\mbox{in }B_{1.8r_D}(x_D)\,.
\end{equation}
Let~$(w_D,P_D)$ and~$\ee_D$ be given by~\textup{(a)} for the source~$\mathbf F=u\mathbf G$ and~$(v,\xi)=(0,0)$. Then~$\mathfrak h_D\coloneqq1+w_D$ equals~$u$ on~$D$, so that~\eqref{e.patch.id} holds for~$(\mathfrak h_D,P_D)$ with the source~$\mathfrak h_D\mathbf G$, and the bounds~\eqref{e.patch.bounds}, \eqref{e.patch.errbd} and~\eqref{e.patch.P} hold for~$\mathfrak h_D-1$, $\ee_D$ and~$P_D$ with~$2\|\mathbf G\|_{L^{2d}(D)}$ in place of~$\|\mathbf F\|_{L^{2d}(D)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We solve the adjoint equation with the source~$\mathbf F$, cut the solution off, replace it by a constant near each smaller hole, and restore the divergence of the current by fields which vanish on the holes. Steps~1--3 prove~(a) with a constant~$C'(d)$, and Step~4 proves~(b) with~$C=2C'$.

\smallskip

\emph{Step 1.} For~$\mathbf F\in L^{2d}(D;\Rd)$ let~$d_{\mathbf F}\in H^1_0(B_{1.8r_D}(x_D))$ be the solution of
\begin{equation}
\label{e.patch.dF}
\nabla\cdot\bigl(\a_{\rho,\h}^t\nabla d_{\mathbf F}+\indc_D\mathbf F\bigr)=0\quad\mbox{in }B_{1.8r_D}(x_D)\,.
\end{equation}
We claim that
\begin{gather}
\label{e.patch.grad}
r_D^{-\nf12}\|d_{\mathbf F}\|_{L^\infty(B_{1.8r_D}(x_D))}+\|\indc_{V_\ext}\nabla d_{\mathbf F}\|_{L^{2d}(B_{1.65r_D}(x_D))}\leq C'r^{\delta_1}\|\mathbf F\|_{L^{2d}(D)}\,,
\\
\label{e.patch.gradV}
\|\indc_{\Rd\setminus V}\nabla d_{\mathbf F}\|_{L^{2d}(B_{1.65r_D}(x_D))}\leq2^{C(n+10)^2}r^{\delta_1}\|\mathbf F\|_{L^{2d}(D)}\,.
\end{gather}
Testing~\eqref{e.patch.dF} with~$d_{\mathbf F}$ and using the floor in~\eqref{e.patch.hyp} bounds the energy of~$d_{\mathbf F}$. Lemma~\ref{l.truncation}(i), whose hypothesis is a Sobolev inequality with the gradient taken off the other holes (Proposition~\ref{p.extension}(i)), then bounds the supremum. Theorem~\ref{t.gradient}, on balls of radius comparable to~$r_D$, bounds the gradient: part~(i) for a pair of fixed obstacles which contain~$U$ and lie in~$\mathcal K(\cH_n)$, and part~(ii) for the increasing pair~$(U,V)$. Also~$\nabla d_{\mathbf F}\in L^{2d}_{\rm loc}(B_{1.8r_D}(x_D))$, by Lemma~\ref{l.rough}(ii).

\smallskip

\emph{Step 2.} We construct~$(w_D,P_D)$. Let~$D_i$, $i\in I$, be the holes other than~$D$ which meet~$B_{1.4r_D}(x_D)$, with root balls~$B_{r_i}(x_i)$. For a hole~$D'$, let~$\zeta_{D'}$ be the cutoff~\eqref{e.upd.cutoff} between~$B_{1.21r_{D'}}(x_{D'})$ and~$B_{1.37r_{D'}}(x_{D'})$ which collapses the balls~$\overline B_{1.65r_{D''}}(x_{D''})$ of the holes~$D''$ of lower root generation. It equals one on~$D'$, vanishes outside~$B_{1.4r_{D'}}(x_{D'})$, and is constant on every other hole.

Let~$\Pi$ and~$\omega_i$, $i\in I$, be the partition of unity~\eqref{e.flat.partition} built on the cutoffs~$\zeta_{D_i}$, and let~$A_0$ and~$A_i$ be the smaller annuli of Proposition~\ref{p.clearing}(i) about the root balls of~$D$ and~$D_i$. The gradients~$\nabla\zeta_D$ and~$\nabla\omega_i$ are bounded by~$C/r_D$ and~$C/r_i$ and supported outside the holes, in~$A_0$ and in~$A_i$. Let
\begin{equation}
\label{e.patch}
w_D\coloneqq v+\zeta_D\Pi\,d_{\mathbf F}+\sum_{i\in I}\zeta_D(x_i)\,\omega_i\,(d_{\mathbf F})_{A_i\setminus\bigcup\mathcal D_n}\,,
\end{equation}
in which the last factor is the mean of~$d_{\mathbf F}$ over the part of~$A_i$ outside the holes. As~$\zeta_D$ is constant on the support of each~$\omega_i$, the coefficients~$\zeta_D\Pi$ and~$\zeta_D(x_i)\,\omega_i$ are nonnegative and add up to~$\zeta_D$; the first equals one on~$D$ and vanishes on every other hole, and the others vanish on~$D$ and are constant on every hole. So~$w_D=v+d_{\mathbf F}$ on~$D$, and~$w_D$ is constant on every other hole.

By~\eqref{e.patch.dF} and the hypothesis on~$(v,\xi)$, the field
\begin{equation*}
X\coloneqq\a_{\rho,\h}^t\nabla(d_{\mathbf F}+v)+\indc_D\mathbf F+\xi
\end{equation*}
is divergence-free in~$B_{1.8r_D}(x_D)$, and~$X=\a_{\rho,\h}^t\nabla d_{\mathbf F}$ outside~$D$. So Proposition~\ref{p.clearing}(i), for the closure of~$\bigcup\mathcal D_n$ as the obstacle, gives fields~$\mathbf m_j$, $j\in\{0\}\cup I$, which vanish on the holes and outside the larger annuli of that proposition, which lie in~$B_{1.65r_D}(x_D)$, and which satisfy
\begin{equation*}
\nabla\cdot\mathbf m_0=\nabla\zeta_D\cdot X\,,
\qquad
\nabla\cdot\mathbf m_i=-\zeta_D(x_i)\,\nabla\omega_i\cdot X\,,
\qquad
\|\mathbf m_j\|_{L^{2d}(\Rd)}\leq C\|\indc_{V_\ext}\nabla d_{\mathbf F}\|_{L^{2d}(A_j)}\,.
\end{equation*}
The field~$\zeta_D\Pi\,X-\sum_j\mathbf m_j$ is then divergence-free in~$\Rd$, has compact support in~$B_{1.65r_D}(x_D)$, and vanishes on every hole other than~$D$. Let~$P_D$ be its skew-symmetric potential given by Proposition~\ref{p.sweep} in the ball~$B_{1.65r_D}(x_D)$, in the outward case, for the increasing pair~$(V,U')$ and with the components of~$U'$ contained in~$D$ as the prescribed active family. As~$v$, $\xi$ and~$\indc_D\mathbf F$ are supported in~$D$, where~$\zeta_D\Pi=1$, the product rule in~\eqref{e.patch} gives~\eqref{e.patch.id} with
\begin{equation}
\label{e.patch.err}
\ee_D=d_{\mathbf F}\,\a_{\rho,\h}^t\nabla\zeta_D-\sum_{i\in I}\zeta_D(x_i)\,\bigl(d_{\mathbf F}-(d_{\mathbf F})_{A_i\setminus\bigcup\mathcal D_n}\bigr)\,\a_{\rho,\h}^t\nabla\omega_i+\sum_j\mathbf m_j\,.
\end{equation}
It is supported in the larger annuli, off the holes, where~$X=\a_{\rho,\h}^t\nabla d_{\mathbf F}$; so it depends on~$\mathbf F$ alone.

\smallskip

\emph{Step 3.} We prove the three bounds of~(a). By~\eqref{e.patch}, $\|w_D-v\|_{L^\infty}\leq\|d_{\mathbf F}\|_{L^\infty}$. In~\eqref{e.patch.err}, each term with~$\nabla\omega_i$ is bounded in~$L^{2d}$ by the norm of~$\indc_{V_\ext}\nabla d_{\mathbf F}$ in~$L^{2d}$ of the larger annulus about~$D_i$, by Morrey's inequality for the extension of~$d_{\mathbf F}$ across the holes (Proposition~\ref{p.extension}(ii)). The larger annuli of the holes of one generation are disjoint, and there are at most~$n$ generations, so
\begin{equation*}
\|\ee_D\|_{L^{2d}(\Rd)}\leq Cr_D^{-\nf12}\|d_{\mathbf F}\|_{L^\infty(B_{1.8r_D}(x_D))}+Cn\,\|\indc_{V_\ext}\nabla d_{\mathbf F}\|_{L^{2d}(B_{1.65r_D}(x_D))}\,,
\end{equation*}
and~\eqref{e.patch.grad} gives~\eqref{e.patch.bounds} and~\eqref{e.patch.errbd}. Finally, Proposition~\ref{p.sweep}(iii) gives
\begin{equation*}
\sup_{B_{1.65r_D}(x_D)\setminus(D\cap U')}|P_D|\leq2^{C(n+10)^2}r_D^{\nf12}\,\Bigl\|\indc_{\Rd\setminus V}\Bigl(\zeta_D\Pi\,X-\sum_j\mathbf m_j\Bigr)\Bigr\|_{L^{2d}(\Rd)}\,,
\end{equation*}
and~$|\a_{\rho,\h}|\leq2$ outside~$V$; so~\eqref{e.patch.gradV} and the bound on the lifts give~\eqref{e.patch.P}.

\smallskip

\emph{Step 4.} We prove~(b). By~\eqref{e.patch.grad} and the hypothesis on~$\mathbf G$, the linear map~$\mathbf F\mapsto\mathbf G\,d_{\mathbf F}$ on~$L^{2d}(D;\Rd)$ has norm at most~$\nf18$. So its Neumann series at~$\mathbf G$ converges to a field~$\mathbf F$ with~$\mathbf F=(1+d_{\mathbf F})\,\mathbf G$ and~$\|\mathbf F\|_{L^{2d}(D)}\leq2\|\mathbf G\|_{L^{2d}(D)}$. By~\eqref{e.patch.dF}, $u=1+d_{\mathbf F}$ solves~\eqref{e.patch.u}, and~$u\mathbf G=\mathbf F$.

The solution is unique, because the energy of the difference of two solutions is at most a small multiple of itself, by the Sobolev inequality of Step~1, the floor on~$D$ and the hypothesis on~$\mathbf G$. For the correction of the source~$u\mathbf G$ we have~$w_D=d_{\mathbf F}=u-1$ on~$D$, and~(b) follows from~(a).
\end{proof}

\subsection{The construction of the update}
\label{ss.upd.construction}

The update consists of~$\nsub$ substeps, followed by one round of corrections on the holes, which removes the increment of the drift. The \emph{trial coefficient} is
\begin{equation*}
\a_n^Z\coloneqq\indc_{\cP_n^-}\,\sigma_n\Id+\indc_{\Rd\setminus\cP_n^-}\,\a_n\,.
\end{equation*}
By~(\textbf{H3}) and~\eqref{e.contrast}, $|\a_n^Z-\Id|\leq2\ceff$ outside~$\cU_n$, so~$|\a_n^Z|\leq2$ and the symmetric part of~$\a_n^Z$ is at least~$\nf12\Id$ there. On a selected hole (Subsection~\ref{ss.prop.update}), $\ee_n=0$ and the symmetric part~$\rho_n\s$ of~$\a_n$ is at least~$\rho_n\Id\geq r^{-\delta_1}\Id$, so Lemma~\ref{l.patch} applies to~$(\rho_n,\h_n)$. The substep scales and their ratios are
\begin{equation*}
s_\nu\coloneqq r\,3^{\lfloor\nu(m_{n+1}-m_n)/\nsub\rfloor}\,,\quad0\leq\nu\leq\nsub\,,
\qqand
\ell_\nu\coloneqq\frac{s_{\nu+1}}{s_\nu}\in\bigl[\tfrac13L^{1/\nsub},3L^{1/\nsub}\bigr]\,,
\end{equation*}
so that~$s_0=r$ and~$s_{\nsub}=T$, and~$\ell_\nu\geq1000$ for the base scale large. The substeps start from
\begin{equation*}
\mathbf f_0\coloneqq\indc_{\Rd\setminus(\cP_n^-\cup\bigcup\mathcal D_n)}\,\ee_n\,.
\end{equation*}
For~$\nu<\nsub$, substep~$\nu$ takes a field~$\mathbf f_\nu\in L^{2d}_{\rm loc}(\Rd;\Rd)$ which vanishes on the mask and on the holes, and it produces a change of gauge~$(\Delta\chi_\nu,\Delta\h_\nu)$ and the next field~$\mathbf f_{\nu+1}$, in four operations.

\smallskip

\emph{Trials.} For each~$z\in\Zd$, the \emph{trial}~$\phi^*_z\in H^1_0(B_{6s_{\nu+1}}(z))$ and its current~$\mathbf q^*_z$ are given by
\begin{equation}
\label{e.upd.trial}
-\nabla\cdot\bigl(\a_n^{Z,t}\nabla\phi^*_z\bigr)=\nabla\cdot\mathbf f_\nu\quad\mbox{in }B_{6s_{\nu+1}}(z)\,,
\qquad
\mathbf q^*_z\coloneqq\mathbf f_\nu+\a_n^{Z,t}\nabla\phi^*_z\,.
\end{equation}
There exists~$C(d)<\infty$ such that, on every realization,
\begin{equation}
\label{e.upd.apriori}
\|\phi^*_z\|_{L^\infty(B_{6s_{\nu+1}}(z))}+s_{\nu+1}\|\indc_{V_\ext}\mathbf q^*_z\|_{\L^{2d}(B_{4s_{\nu+1}}(z))}\leq Cs_{\nu+1}\|\mathbf f_\nu\|_{\L^{2d}(B_{6s_{\nu+1}}(z))}\,.
\end{equation}
This is proved as~\eqref{e.patch.grad}: as~$\mathbf f_\nu$ vanishes on the holes, the energy of the trial off~$\cU_n$ is bounded by the norm of~$\mathbf f_\nu$ in~$L^2(B_{6s_{\nu+1}}(z))$. We keep the trials of the expected size: let~$\vartheta_z$ be one if
\begin{equation}
\label{e.upd.cap}
\|\phi^*_z\|_{L^\infty(B_{2s_{\nu+1}}(z))}+s_{\nu+1}\|\indc_{V_\ext}\mathbf q^*_z\|_{\L^{2d}(B_{4s_{\nu+1}}(z))}+s_{\nu+1}\|\mathbf f_\nu\|_{\L^{2d}(B_{6s_{\nu+1}}(z))}\leq C_{\eqref{e.upd.cap}}\,L^{1/\nsub}\eps_nL^{-\nf54}
\end{equation}
and zero otherwise, with~$C_{\eqref{e.upd.cap}}\coloneqq12\,(C_{\eqref{e.upd.apriori}}+1)$; by~\eqref{e.prop.update}, the right side is~$C_{\eqref{e.upd.cap}}\,r^{-\delta_1}M_g$. Let
\begin{equation*}
(\phi_z,\mathbf q_z)\coloneqq\vartheta_z\,(\phi^*_z,\mathbf q^*_z)\,.
\end{equation*}
The current~$\mathbf q_z=\vartheta_z\mathbf f_\nu+\a_n^{Z,t}\nabla\phi_z$ is divergence-free in~$B_{6s_{\nu+1}}(z)$.

\smallskip

\emph{Flattening on the old obstacle.} We index the connected components of~$\mathcal K(\cH_n)$ by~$i$. The component~$i$ has a root ball~$B_{b_i}(p_i)$ and a root generation, and~$\overline B_{1.7b_i}(p_i)$ lies in a hole (Lemma~\ref{l.holes}(ii)). Let~$\zeta_i$ be the cutoff~\eqref{e.upd.cutoff} between~$B_{1.15b_i}(p_i)$ and~$B_{1.37b_i}(p_i)$ which collapses the balls~$\overline B_{1.62b_{i'}}(p_{i'})$ of the components~$i'$ of lower root generation. It equals one on the component~$i$, vanishes outside~$B_{1.4b_i}(p_i)$, and is constant on every other component.

In the rest of the section, $\Pi$ and~$\omega_i$ are the partition of unity~\eqref{e.flat.partition} built on the cutoffs~$\zeta_i$, so that~$\Pi+\sum_i\omega_i=1$, and~$A_i$ is the smaller annulus of Proposition~\ref{p.clearing}(i) about~$B_{b_i}(p_i)$. The function~$\Pi$ vanishes on~$\mathcal K(\cH_n)$, and each~$\nabla\omega_i$ is bounded by~$C/b_i$ and supported in~$A_i$, outside~$\mathcal K(\cH_n)$.

For~$z\in\Zd$ let~$I_z$ be the set of the~$i$ with~$\overline B_{1.62b_i}(p_i)\subseteq B_{4s_{\nu+1}}(z)$. The \emph{flattened trial} is
\begin{equation}
\label{e.upd.flat}
\phi_z^\natural\coloneqq\Pi\,\phi_z+\sum_{i\in I_z}\omega_i\,(\phi_z)_{A_i\cap V_\ext}\,,
\qquad
\mathbf q_z^\natural\coloneqq\Pi\,\mathbf q_z-\sum_{i\in I_z}\mathbf m_{zi}\,,
\end{equation}
where~$(\phi_z)_{A_i\cap V_\ext}$ is the mean of~$\phi_z$ over~$A_i\cap V_\ext$, and~$\mathbf m_{zi}$ is the lift of Proposition~\ref{p.clearing}(i), for the obstacle~$\overline{\mathcal K(\cH_n)}$, with~$-\nabla\cdot\mathbf m_{zi}=\nabla\omega_i\cdot\mathbf q_z$. In the ball~$B_{1.1s_{\nu+1}}(z)$, the potential~$\phi_z^\natural$ is constant on each component of~$\mathcal K(\cH_n)$, and the current~$\mathbf q_z^\natural$ vanishes on~$\mathcal K(\cH_n)$ and is divergence-free. Outside the holes the flattening changes nothing, because~$\omega_i$ and~$\mathbf m_{zi}$ are supported in~$\overline B_{1.7b_i}(p_i)$.

\smallskip

\emph{Gluing.} Let~$\mathcal F$ be the family of the balls~$\overline B_{4\hat r_\beta}(x_\beta)$, $\beta\in\cH_n$, and let~$c(d)\in(\nf13,1]$ be a fixed constant. With the cutoffs~\eqref{e.upd.cutoff} between~$B_{3cs_{\nu+1}/4}(z)$ and~$B_{cs_{\nu+1}}(z)$ which collapse~$\mathcal F$, let
\begin{equation*}
\eta_z\coloneqq\frac{\zeta^{\mathcal F}_{z;\,3cs_{\nu+1}/4,\,cs_{\nu+1}}}{\sum_{z'\in\Zd}\zeta^{\mathcal F}_{z';\,3cs_{\nu+1}/4,\,cs_{\nu+1}}}\,.
\end{equation*}
The~$\eta_z$ form a partition of unity with~$\supp\eta_z\subseteq B_{1.02s_{\nu+1}}(z)$ and~$\eta_z+s_{\nu+1}|\nabla\eta_z|\leq Cs_{\nu+1}^{-d}$, and each of them is constant on every hole. Let~$\Phi_\nu\coloneqq s_{\nu+1}^{-d}\,\Phi(\cdot/s_{\nu+1})$ for a fixed smooth radial function~$\Phi$ supported in~$B_1$ with~$\int\Phi=1$, and let~$K_\nu$ be the fundamental solution of~$-\Delta$ minus its convolution with~$\Phi_\nu$. By the mean value property, $K_\nu$ vanishes outside~$\overline B_{s_{\nu+1}}$, and~$-\Delta K_\nu=\delta_0-\Phi_\nu$. Let
\begin{gather}
\label{e.upd.glue}
\psi_\nu\coloneqq\sum_z\eta_z\,\phi_z^\natural\,,
\qquad
\mathbf J_\nu\coloneqq\sum_z\eta_z\,\mathbf q_z^\natural\,,
\qquad
(\jj_\nu)_{ik}\coloneqq\partial_kK_\nu*(\mathbf J_\nu)_i-\partial_iK_\nu*(\mathbf J_\nu)_k\,,
\\
\label{e.upd.gdef}
\mathbf g_\nu\coloneqq\a_n^{Z,t}\sum_z\phi_z\nabla\eta_z+\Phi_\nu*\mathbf J_\nu-\nabla K_\nu*(\nabla\cdot\mathbf J_\nu)\,.
\end{gather}
The field~$\jj_\nu$ is skew-symmetric, and
\begin{equation}
\label{e.upd.divj}
\nabla\cdot\jj_\nu=\mathbf J_\nu-\Phi_\nu*\mathbf J_\nu+\nabla K_\nu*(\nabla\cdot\mathbf J_\nu)
\qand
\nabla\cdot\mathbf J_\nu=\sum_z\nabla\eta_z\cdot\mathbf q_z^\natural\,.
\end{equation}

\smallskip

\emph{Corrections on the selected holes.} Let~$D$ be a selected hole. On~$D$ each~$\eta_z$ is constant, $\mathbf f_\nu=0$ and~$\a_n^Z=\a_n$. The flattening has changed the glued trials there by a function~$v$ and a field~$\xi$:
\begin{equation}
\label{e.upd.vxi}
\begin{aligned}
v&=\sum_z\eta_z(x_D)\sum_i\omega_i\,\bigl(\phi_z-(\phi_z)_{A_i\cap V_\ext}\bigr)\,,
\\
\xi&=\sum_z\eta_z(x_D)\sum_i\Bigl(\mathbf m_{zi}-\bigl(\phi_z-(\phi_z)_{A_i\cap V_\ext}\bigr)\,\a_n^t\nabla\omega_i\Bigr)\,,
\end{aligned}
\end{equation}
where the inner sums run over the components~$i$ of~$\mathcal K(\cH_n)$ which lie in~$D$; these belong to~$I_z$ whenever~$\eta_z(x_D)\neq0$. Both have compact support in~$D$ and, since~$\a_n^t\nabla\phi_z=\mathbf q_z$ on~$D$,
\begin{equation}
\label{e.upd.shell}
\a_n^t\nabla v+\xi=\sum_z\eta_z(x_D)\sum_i\bigl(\omega_i\,\mathbf q_z+\mathbf m_{zi}\bigr)\,,
\end{equation}
which is divergence-free. Lemma~\ref{l.patch}(a), for~$(\rho_n,\h_n)$, the triple~$(\cW_0,\cW_1,\cW_2)$, the source~$\mathbf g_\nu|_D$ and the pair~\eqref{e.upd.vxi}, gives~$(w_{\nu,D},P_{\nu,D})$ and the error field~$\ee_{\nu,D}$. The substep ends with
\begin{gather}
\notag
\Delta\chi_\nu\coloneqq\psi_\nu+\sum_Dw_{\nu,D}\,,
\qquad
\Delta\h_\nu\coloneqq\jj_\nu+\sum_DP_{\nu,D}\,,
\\
\label{e.upd.fnext}
\mathbf f_{\nu+1}\coloneqq\indc_{\Rd\setminus(\cP_n^-\cup\bigcup\mathcal D_n)}\Bigl[\Bigl(1-\sum_z\eta_z\vartheta_z\Bigr)\mathbf f_\nu+\mathbf g_\nu+\sum_D\ee_{\nu,D}\Bigr]\,,
\end{gather}
where the sums over~$D$ run over the selected holes. All these fields belong to~$L^{2d}_{\rm loc}$, and the potentials to~$W^{1,2d}_{\rm loc}$: the trials by Lemma~\ref{l.rough}(ii), whose hypothesis holds about a point of the closure of the mask with the reference matrix~$\sigma_n\Id$, because the holes not in the mask are at a positive distance from it (Lemma~\ref{l.holes}(i) and Appendix~\ref{app.parameters}); and~$\jj_\nu$ by the Calder\'on--Zygmund estimate.

\begin{lemma}[One substep]
\label{l.upd.onestep}
There exists a constant~$C(d)<\infty$ such that, on every realization and for every~$\nu<\nsub$, the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Almost everywhere off the mask and the holes,
\begin{equation}
\label{e.upd.step}
\a_n^t\nabla\Delta\chi_\nu-\nabla\cdot\Delta\h_\nu=\mathbf f_{\nu+1}-\mathbf f_\nu\,,
\end{equation}
and the left side of~\eqref{e.upd.step} vanishes almost everywhere on the selected holes.
\item We have~$\|\Delta\chi_\nu\|_{L^\infty(\Rd)}+s_{\nu+1}\|\mathbf g_\nu\|_{L^\infty(\Rd)}\leq C(1+n)\,r^{-\delta_1}M_g$ and, with the union taken over the selected holes,
\begin{equation*}
|\Delta\h_\nu|\leq C(1+n)\,r^{-\delta_1}M_g\quad\mbox{on }\ \Rd\setminus\textstyle\bigcup_D(D\cap\cW_2)\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
Off the mask and the holes, the flattening changes nothing and~$\a_n^t\nabla\phi_z=\mathbf q_z-\vartheta_z\mathbf f_\nu$, so that
\begin{equation*}
\a_n^t\nabla\psi_\nu-\nabla\cdot\jj_\nu=\mathbf g_\nu-\sum_z\eta_z\vartheta_z\,\mathbf f_\nu\quad\mbox{off the mask and the holes,}
\end{equation*}
by~\eqref{e.upd.gdef} and~\eqref{e.upd.divj}. On a selected hole~$D$, $\nabla\eta_z=0$, and~$\Pi+\sum_i\omega_i=1$ expresses~$\psi_\nu$ as~$\sum_z\eta_z(x_D)\phi_z-v$ and~$\mathbf J_\nu$ as~$\sum_z\eta_z(x_D)\mathbf q_z$ minus the right side of~\eqref{e.upd.shell}. So~\eqref{e.upd.divj} gives
\begin{equation*}
\a_n^t\nabla\psi_\nu-\nabla\cdot\jj_\nu=\mathbf g_\nu+\xi\quad\mbox{on }D\,.
\end{equation*}
By~\eqref{e.patch.id}, the correction of~$D$ adds~$-\indc_D\mathbf g_\nu-\xi+\ee_{\nu,D}$, where~$\ee_{\nu,D}=0$ on every hole. This gives~(i).

For~(ii), the cap~\eqref{e.upd.cap} bounds by~$Cr^{-\delta_1}M_g$ the trial~$\phi_z$ on~$B_{2s_{\nu+1}}(z)$ and, in the norm of~\eqref{e.upd.cap}, its current off the old obstacle. The flattening keeps these bounds, up to the factor~$C(1+n)$ for the current: $\phi_z^\natural$ is a convex combination of~$\phi_z$ and of its means, and the lifts are bounded by Proposition~\ref{p.clearing}(i) on the annuli~$A_i$, disjoint in each generation. Hence~$|\psi_\nu|\leq Cr^{-\delta_1}M_g$ and
\begin{equation*}
s_{\nu+1}\,\|\mathbf J_\nu\|_{\L^{2d}(B_{s_{\nu+1}}(x))}+s_{\nu+1}^2\,\|\nabla\cdot\mathbf J_\nu\|_{\L^{2d}(B_{s_{\nu+1}}(x))}\leq C(1+n)\,r^{-\delta_1}M_g\quad\mbox{for every }x\in\Rd\,.
\end{equation*}
With~$\|\nabla K_\nu\|_{L^{(2d)'}}+s_{\nu+1}\|\Phi_\nu\|_{L^{(2d)'}}\leq Cs_{\nu+1}^{\nf12}$, H\"older's inequality in~\eqref{e.upd.glue} bounds~$|\jj_\nu|$ everywhere by~$C(1+n)\,r^{-\delta_1}M_g$, and~\eqref{e.upd.gdef} gives the same bound for~$s_{\nu+1}\|\mathbf g_\nu\|_{L^\infty(\Rd)}$.

On a selected hole~$D$, the bound~\eqref{e.patch.bounds} gives~$\|w_{\nu,D}\|_{L^\infty}\leq Cr^{-\delta_1}M_g$. In~\eqref{e.patch.P}, Theorem~\ref{t.gradient}(ii), for the increasing pair~$(\cW_0,\cW_1)$, bounds the currents~$\mathbf q_z$ of~\eqref{e.upd.shell} off~$\cW_1$, and we get
\begin{equation*}
\sup_{B_{1.65r_D}(x_D)\setminus(D\cap\cW_2)}|P_{\nu,D}|\leq2^{C(n+10)^2}\Bigl(\frac{r_D}{s_{\nu+1}}\Bigr)^{\nf12}r^{-\delta_1}M_g\leq r^{-0.9\tau}\,r^{-\delta_1}M_g\,.
\end{equation*}
Within one generation the corrections have disjoint supports; summing over the at most~$n$ generations gives~(ii).
\end{proof}

Let
\begin{equation*}
\chi_{\rm lin}\coloneqq1+\sum_{\nu<\nsub}\Delta\chi_\nu
\qand
\jj_{\rm lin}\coloneqq\sum_{\nu<\nsub}\Delta\h_\nu\,.
\end{equation*}
By Lemma~\ref{l.upd.onestep}(ii), $\chi_{\rm lin}$ is positive. Let~$\ee_{\rm lin}$ be the residual of the \emph{linear pair}~$(\chi_{\rm lin}\rho_n,\chi_{\rm lin}\h_n+\jj_{\rm lin})$ for the drift~$\b_{m_{n+1}}$. As~$\ee_n=0$ on the selected holes, Lemma~\ref{l.gauge}(ii) and~\eqref{e.upd.step} give
\begin{equation}
\label{e.upd.lin}
\ee_{\rm lin}=
\begin{cases}
\mathbf f_{\nsub}+(\chi_{\rm lin}-1)\,\ee_n+\chi_{\rm lin}\rho_n\,(\b_{m_{n+1}}-\b_{m_n}) & \mbox{off the mask and the holes,}
\\
\chi_{\rm lin}\rho_n\,(\b_{m_{n+1}}-\b_{m_n}) & \mbox{on every selected hole.}
\end{cases}
\end{equation}
A selected hole~$D$ \emph{passes} if, for a fixed numerical constant~$c\in(0,1]$,
\begin{equation}
\label{e.upd.pass}
r^{2\delta_1}\,r_D\,\|\rho_n(\b_{m_{n+1}}-\b_{m_n})\|_{\L^{2d}(D)}\leq c\,r^{-1.9\tau}\eps_n\,.
\end{equation}

\begin{definition}[The update before repair]
\label{d.update}
Assume~$\cS(n)$. Starting from the linear pair, we treat the generations of holes in decreasing order: if~$(\rho,\h)$ is the current pair, then on all the passing holes~$D$ of the current generation simultaneously we replace
\begin{equation}
\label{e.upd.nonlin}
(\rho,\h)\quad\mbox{by}\quad\bigl(\mathfrak h_D\,\rho,\ \mathfrak h_D\,\h+P'_D\bigr)\,,
\end{equation}
where~$(\mathfrak h_D,P'_D)$ is given by Lemma~\ref{l.patch}(b) for the pair~$(\rho,\h)$, with the triple~$(\cW_2,\cW_3,\cW_4)$ and the source~$\mathbf G=\rho\,(\b_{m_{n+1}}-\b_{m_n})$; we denote its error field by~$\ee'_D$. The final pair is the \emph{update before repair}~$(\rho'_{n+1},\h'_{n+1})$. Its multiplier and its skew-symmetric field, in the sense of Subsection~\ref{ss.prop.update}, are
\begin{equation*}
\chi_{n+1}=\frac{\rho'_{n+1}}{\rho_n}
\qand
\jj'=\h'_{n+1}-\chi_{n+1}\,\h_n\,.
\end{equation*}
\end{definition}

The corrections of one generation have disjoint supports, and Lemma~\ref{l.patch}(b) applies to them by~\eqref{e.upd.ind} below.

\begin{proof}[Proof of Proposition~\ref{p.update}\textup{(a)} and~\textup{(b)}]
\emph{Step 1.} We prove~(b). Let~$(\rho,\h)$ be the current pair at some moment of the corrections, and~$\ee$ its residual for the drift~$\b_{m_{n+1}}$. We show by induction that
\begin{equation}
\label{e.upd.inv}
\ee=
\begin{cases}
\rho\,(\b_{m_{n+1}}-\b_{m_n}) & \mbox{on the selected holes which are not yet treated,}
\\
0 & \mbox{on the passing holes which have been treated.}
\end{cases}
\end{equation}
For the linear pair this is~\eqref{e.upd.lin}. Let~$D$ be a passing hole of the current generation. By Lemmas~\ref{l.gauge}(ii) and~\ref{l.patch}(b), the correction~\eqref{e.upd.nonlin} changes~$\ee$ into
\begin{equation*}
\mathfrak h_D\,\ee+\a_{\rho,\h}^t\nabla\mathfrak h_D-\nabla\cdot P'_D=\mathfrak h_D\,\ee-\indc_D\,\mathfrak h_D\,\rho\,(\b_{m_{n+1}}-\b_{m_n})+\ee'_D\,.
\end{equation*}
On~$D$ this vanishes, since~$\ee=\rho\,(\b_{m_{n+1}}-\b_{m_n})$ and~$\ee'_D=0$ there. On every other hole, $\ee'_D=0$ and~$\mathfrak h_D$ is constant, so~$\ee$ and~$\rho$ are multiplied by the same constant and~\eqref{e.upd.inv} is preserved. This proves~(b). Off the mask and the holes, the same computation gives, for the final pair,
\begin{equation}
\label{e.upd.final}
\ee'_{n+1}=\mathfrak h_{\rm tot}\,\ee_{\rm lin}+\sum_D\mathfrak h_{>D}\,\ee'_D\,,
\end{equation}
where the sum runs over the passing holes, $\mathfrak h_{\rm tot}$ is the product of all the multipliers~$\mathfrak h_D$, and~$\mathfrak h_{>D}$ is the product of those of the generations below that of~$D$.

\smallskip

\emph{Step 2.} Lemma~\ref{l.patch}(b) applies to each passing hole. Summing Lemma~\ref{l.upd.onestep}(ii) over~$\nu$ gives
\begin{equation}
\label{e.upd.linbd}
\|\chi_{\rm lin}-1\|_{L^\infty(\Rd)}\leq\tfrac14\Lambda_n\,r^{-\delta_1}M_g\,,
\end{equation}
and the same bound for~$|\jj_{\rm lin}|$ on the complement of~$\bigcup_D(D\cap\cW_2)$. We show by induction that, before a passing hole~$D$ is treated, the current pair satisfies
\begin{equation}
\label{e.upd.ind}
\tfrac12\rho_n\leq\rho\leq2\rho_n\ \ \mbox{on }D
\qand
|\rho-\rho_n|+|\h-\h_n|\leq\Lambda_n\,r^{-\delta_1}M_g\ \ \mbox{on }B_{1.8r_D}(x_D)\setminus\cW_2\,.
\end{equation}
For the linear pair this follows from~\eqref{e.upd.linbd} and~(\textbf{H3}). Assume~\eqref{e.upd.ind}. Then the pair~$(\rho,\h)$ satisfies~\eqref{e.patch.hyp} for the triple~$(\cW_2,\cW_3,\cW_4)$: on~$D$ we have~$\rho\,\s\geq\rho\,\Id\geq\nf12r^{-\delta_1}\Id$, because~$D$ is selected, and~$|\a_{\rho,\h}-\Id|\leq|\a_n-\Id|+2\Lambda_n\,r^{-\delta_1}M_g\leq2\ceff$ on~$B_{1.8r_D}(x_D)\setminus\cW_2$, by~\eqref{e.contrast}. For the source~$\mathbf G=\rho\,(\b_{m_{n+1}}-\b_{m_n})$, the pass test~\eqref{e.upd.pass} and~$\rho\leq2\rho_n$ give
\begin{equation*}
Cr^{2\delta_1}r_D^{\nf12}\,\|\rho\,(\b_{m_{n+1}}-\b_{m_n})\|_{L^{2d}(D)}\leq Cr^{-1.9\tau}\eps_n\leq r^{-\tau}\,r^{-\delta_1}M_g\,,
\end{equation*}
the last inequality because~$r^{-\delta_1}M_g\geq\eps_nL^{-\nf54}\geq cr^{-0.63\tau}\eps_n$. So Lemma~\ref{l.patch}(b) applies, and it gives
\begin{equation}
\label{e.upd.nonlinbd}
\|\mathfrak h_D-1\|_{L^\infty(\Rd)}\leq r^{-\tau}\,r^{-\delta_1}M_g\,,
\end{equation}
and the same bound for~$|P'_D|$ on~$B_{1.65r_D}(x_D)\setminus(D\cap\cW_4)$. A hole~$D''$ treated later is smaller than~$D$, and~$B_{1.8r_{D''}}(x_{D''})$ misses~$D$, by Lemma~\ref{l.holes}(i). There the correction at~$D$ is bounded as in~\eqref{e.upd.nonlinbd}; as at most one correction per generation acts at a point, \eqref{e.upd.ind} holds for~$D''$ at its turn.

\smallskip

\emph{Step 3.} We prove the bounds of~(a). By construction, $\chi_{n+1}=\chi_{\rm lin}\,\mathfrak h_{\rm tot}$ and~$\jj'=\mathfrak h_{\rm tot}\,\jj_{\rm lin}+\sum_D\mathfrak h_{>D}P'_D$. By~\eqref{e.upd.linbd}, \eqref{e.upd.nonlinbd} and the same count of the corrections, $\chi_{n+1}$ is positive and
\begin{equation*}
\|\chi_{n+1}-1\|_{L^\infty(\Rd)}\leq\tfrac12\Lambda_n\,r^{-\delta_1}M_g\,,
\end{equation*}
and~$|\jj'|$ satisfies the same bound on~$\Rd\setminus\cW_4$. This is the first bound of~(a), since~$V_\ext\subseteq\Rd\setminus\cW_4$ by~\eqref{e.upd.sets}. On~$\Rd\setminus\cW_4$ we have~$\rho_n\leq2$ and~$|\h_n|\leq\ceff$ by~(\textbf{H3}), hence
\begin{equation*}
|\rho'_{n+1}-\rho_n|+|\h'_{n+1}-\h_n|\leq|\chi_{n+1}-1|\,(\rho_n+|\h_n|)+|\jj'|\leq3\Lambda_n\,r^{-\delta_1}M_g\leq\ceff2^{-(n+4)}\,,
\end{equation*}
because~$2^n\Lambda_n\leq r^{\delta_1}$ and~$r^{-\delta_1}M_g\leq r^{-0.9\tau}$. With~\eqref{e.contrast} and~$|\a|\leq2$, this gives~$|\a'_{n+1}-\Id|\leq2\ceff$ on~$\Rd\setminus\cW_4$. The updated pair is in~$W^{1,2d}_{\rm loc}$, a class stable under products.

\smallskip

\emph{Step 4.} We count the reach. By~(\textbf{H1}) and Definition~\ref{d.records}, the mask, the selected holes and~$\mathbf f_0$ are determined by~$\omega_{m_n}$ within distance~$CN_{n+8}r$. Substep~$\nu$ reads~$\mathbf f_\nu$ within distance~$8.1s_{\nu+1}$: a trial reads the ball~$B_{6s_{\nu+1}}(z)$ and is used where~$|x-z|\leq1.02s_{\nu+1}$, the kernel~$K_\nu$ adds~$s_{\nu+1}$, and the corrections on the holes add less than~$r$. Therefore
\begin{equation}
\label{e.upd.range}
\mathbf f_\nu\ \mbox{is determined by }\omega_{m_n}\mbox{ within distance }\ 8.1\sum_{\mu<\nu}s_{\mu+1}+CN_{n+8}\,r\,,
\end{equation}
which is at most~$8.2T$ for~$\nu=\nsub$, as~$\ell_\mu\geq1000$ for every~$\mu<\nsub$. The potentials~$P_{\nu,D}$ and the nonlinear corrections read in addition the sets~$\cW_i$, which are determined by the labels within distance~$T$ (Proposition~\ref{p.enlargement}(d)), and the increment of the drift in the balls~$B_{1.8r_D}(x_D)$, along chains of such balls of length at most~$Cr$. So the updated pair on an open set is determined by~$\omega_{m_{n+1}}$ within distance~$9T$ of the set, and Lemma~\ref{l.compose} gives the locality in~(a).
\end{proof}

\subsection{Signed means of a forced solution}
\label{ss.upd.means}

We prove the homogenization estimate behind part~(c), in a deterministic form used again for Theorem~\ref{t.dirichlet}: if the excess of~$\mathbf c$ is small on every integer-centered cube of one side length, then on the cubes of a suitable grid the mean flux of a solution~$V$ of~$-\nabla\cdot\mathbf c\nabla V=F$ is close to~$\sigma$ times its mean gradient. As~$\mathbf c$ is not controlled near the labels, $V$ and its flux are first modified there.

Let~$\cH$ be a hierarchy admissible at stage~$N$ and, as in Subsection~\ref{ss.perf.fill} but for all the labels, let
\begin{equation*}
H(a)\coloneqq\bigcup_{\beta\in\cH}B_{a\hat r_\beta}(x_\beta)\,,\qquad a>0\,.
\end{equation*}
Let~$U$ be an open cube, and let~$u_*$ be the largest~$\hat r_\beta$ such that~$B_{10\hat r_\beta}(x_\beta)$ meets~$U$, or zero if there is none. Let~$\mathbf c$ be a coefficient field on~$U$ as in Definition~\ref{d.cg}, and let~$g\in H^1(U)$ and~$F\in L^2(U)$.

The \emph{pieces} are the intersections with~$U$ of the components of~$H(3.6)$. The fills of Proposition~\ref{p.fill}(ii) make a function constant on each ball~$B_{3.2\hat r_\beta}(x_\beta)$ and change it only in~$H(3.6)$. We define in turn:
\begin{itemize}
\item $G$, the restriction to~$U$ of the fill, on the whole components of~$H(3.6)$ which meet~$U$, of the even reflection of~$g$ across the faces of~$U$;

\item $V\in G+H^1_0(U)$, the solution of~$-\nabla\cdot\mathbf c\nabla V=F$ in~$U$;

\item $\widetilde V\coloneqq G+S_{U\cap H(3.6)}(V-G)$, where~$S_{U\cap H(3.6)}$ is the fill, on the pieces, of functions in~$H^1_0(U)$;

\item $\widetilde{\mathbf q}$, the current which Lemma~\ref{l.flattening}(ii) associates with~$(\mathbf c\nabla V,F)$ on each component of~$H(10)$ whose closure lies in~$U$, and which equals~$\mathbf c\nabla V$ elsewhere in~$U$. In Lemma~\ref{l.flattening} we take the sampling balls~$B_{3\hat r_\beta/4}(x_\beta)$, the plateaux~$B_{\hat r_\beta/4}(x_\beta)$, and the cutoffs~\eqref{e.upd.cutoff} between~$B_{\hat r_\beta/4}(x_\beta)$ and~$B_{\hat r_\beta/2}(x_\beta)$ which collapse the closed sampling balls of lower generation.
\end{itemize}
We measure the data by
\begin{equation}
\label{e.const.D0}
D_0\coloneqq\Bigl(\int_U\nabla V\cdot\s_{\mathbf c}\nabla V\Bigr)^{\nf12}+\|\nabla G\|_{L^2(U)}+u_*\|F\|_{L^2(U)}
\end{equation}
and, on a measurable set~$E\subseteq U$, by
\begin{equation*}
D_0(E)\coloneqq\Bigl(\int_E\bigl(\nabla V\cdot\s_{\mathbf c}\nabla V+|\nabla G|^2+u_*^2F^2\bigr)\Bigr)^{\nf12}\,,
\qquad\mbox{so that}\quad
D_0(U)\leq D_0\,.
\end{equation*}
For a cube~$W$ and~$a>0$, the cube~$aW$ has the center of~$W$ and~$a$ times its side length.

\begin{theorem}[Signed means of a forced solution]
\label{t.constitutive}
Let~$U$ be an open cube of side length~$L_U$, and let~$l\in3^{\N}$ with~$8l\leq L_U$, $\sigma\in[\nf12,2]$, $\lambda_*\in(0,1]$ and~$e_*\in[0,1]$. Let~$\cH$ be a hierarchy admissible at stage~$N$ with~$22u_*<l$. Let~$\mathbf c$ be a bounded coefficient field on~$U$, with symmetric part bounded below by a positive constant, such that
\begin{equation*}
|\mathbf c-\Id|\leq2\ceff\quad\mbox{on }\ U\setminus\textstyle\bigcup_{\beta\in\cH}B_{1.60\tilde r_\beta}(x_\beta)\,,
\end{equation*}
and let~$Z\subseteq U$ be relatively closed. Call a cube~$Q=y+l\cu_0$ with~$y\in\Zd$ \emph{admissible} if~$Q\subseteq U$, $Q\cap Z=\varnothing$ and~$\dist(Q,\partial U)\geq2l$, and assume that every admissible cube satisfies
\begin{equation}
\label{e.const.hyp}
\s_{\mathbf c}\geq\lambda_*\Id\quad\mbox{on }Q
\qqand
\mathcal E\bigl(Q;\mathbf c^{\partial Q}_\sigma,\sigma\bigr)\leq e_*\,,
\end{equation}
where~$\mathbf c^{\partial Q}_\sigma$ is the face-modified field~\eqref{e.ind.face} for~$\cH$. Let~$g\in H^1(U)$ and~$F\in L^2(U)$, and let~$G$, $V$, $\widetilde V$, $\widetilde{\mathbf q}$ and~$D_0$ be as above.

\begin{enumerate}[label=\textup{(\alph*)}]
\item There exists~$y_0\in\Zd$ such that the admissible cubes~$Q$ of the grid~$y_0+l\Zd$ satisfy
\begin{equation}
\label{e.const.a}
\Bigl(\sum_Q|Q|\,\Bigl|\fint_Q\bigl(\widetilde{\mathbf q}-\sigma\nabla\widetilde V\bigr)\Bigr|^2\Bigr)^{\nf12}\leq\Lambda_N\Bigl[\Bigl(e_*^{\nf12}+\indc_{\{u_*>0\}}\Bigl(\frac{1+u_*}{\lambda_*l}\Bigr)^{\nf12}\Bigr)D_0+\bigl(l+u_*\lambda_*^{-\nf12}\bigr)\|F\|_{L^2(U)}\Bigr]\,.
\end{equation}
\item Suppose in addition that~$Z=\varnothing$, $F=0$ and~$\s_{\mathbf c}\geq\lambda_*\Id$ on~$U$, that~$U=2W$ for a cube~$W=x_W+H'\cu_0$ with~$x_W\in\Zd$ and~$40l\leq H'$, and that~$g(x)=p\cdot x$ for some~$p\in\Rd$. Then
\begin{equation}
\label{e.const.b}
\|V-p\cdot x\|_{\L^2(\nf74W)}\leq\Lambda_N\Bigl(e_*^{\nf12}+\indc_{\{u_*>0\}}\Bigl(\frac{1+u_*}{\lambda_*l}\Bigr)^{\nf12}+\Bigl(\frac l{H'}\Bigr)^{\nf12}\Bigr)H'|p|
\end{equation}
and, for every~$\mathbf t\in H^1_0(\nf74W;\Rd)$,
\begin{equation}
\label{e.const.b2}
\Bigl|\fint_{\nf74W}\bigl(\widetilde{\mathbf q}-\sigma p\bigr)\cdot\mathbf t\Bigr|\leq\Lambda_N\Bigl(e_*^{\nf12}+\indc_{\{u_*>0\}}\Bigl(\frac{1+u_*}{\lambda_*l}\Bigr)^{\nf12}+\Bigl(\frac l{H'}\Bigr)^{\nf12}\Bigr)H'|p|\,\|\nabla\mathbf t\|_{\L^2(\nf74W)}\,.
\end{equation}
\end{enumerate}
The same holds with~$\mathbf c^t$ in place of~$\mathbf c$.
\end{theorem}

\begin{proof}
On each cube of the grid we test the equation of~$V$ against the minimizer of the coarse-grained matrix, and the equation of the minimizer against~$\widetilde V$. The heart of the proof is Step~2: the excess bounds the defect of the constitutive law of the minimizer, up to a boundary layer, which the choice of the grid makes small. We prove the estimates with~$C(d)^{N+1}$ in place of~$\Lambda_N$.

\smallskip

\emph{Step 1.} We bound the filled solution and its current by the energy. By Lemma~\ref{l.hierarchy}(a), a connected union of balls~$B_{a\hat r_\beta}(x_\beta)$, with~$a\leq10$, has diameter at most~$2.1a$ times the largest~$\hat r_\beta$. Hence the components of~$H(3.6)$ which meet~$U$ have diameter at most~$8u_*$, and the components of~$H(10)$ which meet~$\{x\in U:\dist(x,\partial U)>l\}$ have diameter at most~$21u_*<l$ and closure in~$U$.

Let~$E\subseteq U$ be a measurable set which contains every component of~$H(10)$ that it meets, all of them with closure in~$U$; for instance, the union of~$\{x\in U:\dist(x,\partial U)>l\}$ and of the components of~$H(10)$ which meet it. We claim that
\begin{equation}
\label{e.const.fill}
\|\widetilde{\mathbf q}\|_{L^2(E)}+\|\nabla\widetilde V\|_{L^2(E)}\leq C^{N+1}D_0(E)\,,
\end{equation}
that the bound on~$\nabla\widetilde V$ also holds for~$E=U$, that~$\nabla\widetilde V=0$ on~$H(3.2)\cap U$, and that
\begin{equation}
\label{e.const.div}
\int_U\widetilde{\mathbf q}\cdot\nabla\varphi=\int_UF\varphi\quad\mbox{for every }\varphi\in H^1_0(U)\,.
\end{equation}
Indeed, outside the plateaux and~$H(3.2)$, which contain the balls~$B_{1.60\tilde r_\beta}(x_\beta)$, we have~$|\mathbf c|\leq2$ and~$\s_{\mathbf c}\geq\nf12\Id$. So~\eqref{e.const.fill} is Lemma~\ref{l.flattening}(ii) on each component of~$H(10)$ in~$E$, where the weight~$\sum_\alpha s_\alpha\omega_\alpha$ of~\eqref{e.flat.q} is at most~$u_*$, and Proposition~\ref{p.fill}(ii)(a),(b) on each piece; and~\eqref{e.const.div} holds because~$\widetilde{\mathbf q}-\mathbf c\nabla V$ is a sum of fields which annihilate the gradients on their sampling balls.

\smallskip

\emph{Step 2.} We prove the estimate on one cube. The admissible cubes of a grid~$y_0+l\Zd$ are called \emph{retained}. Fix a retained cube~$Q$ and a coordinate vector~$e$. Let~$(\nabla w,J)$ be the minimizer of Lemma~\ref{l.cg}(a) for the transpose of~$\mathbf c^{\partial Q}_\sigma$ on~$Q$ and the vector~$(e,\sigma e)$; thus~$w-e\cdot x\in H^1_0(Q)$, and~$J-\sigma e$ is orthogonal to the gradients of~$H^1(Q)$. By Lemma~\ref{l.cg}(d), the excess of the transposed field equals that of~$\mathbf c^{\partial Q}_\sigma$, and the identity of Lemma~\ref{l.cg}(a) gives
\begin{gather}
\label{e.const.min}
\fint_Q\bigl|\s_Q^{-\nf12}\bigl((\mathbf c^{\partial Q}_\sigma)^t\nabla w-J\bigr)\bigr|^2\leq4e_*\,,
\\
\label{e.const.min2}
\fint_Q\Bigl(\bigl|\s_Q^{\nf12}\nabla w\bigr|^2+\bigl|\s_Q^{-\nf12}(J+\k_Q\nabla w)\bigr|^2\Bigr)\leq8\,,
\end{gather}
where~$\s_Q$ and~$\k_Q$ are the symmetric and the skew-symmetric parts of~$\mathbf c^{\partial Q}_\sigma$. As~$\s_Q\geq\nf12\lambda_*\Id$ on~$Q$, by~\eqref{e.const.hyp}, the bound~\eqref{e.const.min2} gives~$\|\nabla w\|_{L^2(Q)}\leq4\lambda_*^{-\nf12}|Q|^{\nf12}$. Testing~\eqref{e.const.div} with~$w-e\cdot x$, and using the orthogonality of~$J-\sigma e$ to~$\nabla\widetilde V$, we get
\begin{equation}
\label{e.const.pair}
\int_Qe\cdot\bigl(\widetilde{\mathbf q}-\sigma\nabla\widetilde V\bigr)=\int_Q\bigl(\widetilde{\mathbf q}\cdot\nabla w-J\cdot\nabla\widetilde V\bigr)-\int_QF\,(w-e\cdot x)\,.
\end{equation}

By~\eqref{e.ind.face}, the fields~$\mathbf c^{\partial Q}_\sigma$ and~$\mathbf c$ differ only in balls~$B_{4\hat r_\beta}(x_\beta)$ within distance~$(R_{\rm sep}+4)u_*$ of~$\partial Q$, where the former is~$\sigma\Id$. Let~$M_Q$ be the set of the points of~$Q$ which lie within this distance of~$\partial Q$, or in a component of~$H(10)$ which comes within this distance of~$\partial Q$. Then
\begin{equation}
\label{e.const.MQ}
M_Q\subseteq\bigl\{x\in U:\dist(x,\partial Q)<(R_{\rm sep}+25)u_*\bigr\}\,,
\end{equation}
and a component of~$H(10)$ which meets~$Q\setminus M_Q$ lies in~$Q\setminus M_Q$. So on~$Q\setminus M_Q$ the two fields agree, the fields which make up~$\widetilde{\mathbf q}-\mathbf c\nabla V$ annihilate~$\nabla w$, and~$\widetilde V-V$ is a sum of functions in~$H^1_0$ of pieces, whose gradients~$J$ annihilates. Therefore
\begin{equation*}
\int_Q\bigl(\widetilde{\mathbf q}\cdot\nabla w-J\cdot\nabla\widetilde V\bigr)=\int_{Q\setminus M_Q}\nabla V\cdot(\mathbf c^t\nabla w-J)+\int_{M_Q}\bigl(\widetilde{\mathbf q}\cdot\nabla w-J\cdot\nabla\widetilde V\bigr)\,.
\end{equation*}
By~\eqref{e.const.min}, the first integral on the right is at most~$2e_*^{\nf12}|Q|^{\nf12}D_0(Q)$. In the second, $\nabla\widetilde V$ vanishes on~$H(3.2)$, off which~$\mathbf c^{\partial Q}_\sigma$ is~$\sigma\Id$ or within~$2\ceff$ of~$\Id$, so~$|J|^2$ is at most~$C$ times the integrand of~\eqref{e.const.min2}; and~\eqref{e.const.fill} bounds~$\widetilde{\mathbf q}$ and~$\nabla\widetilde V$ on~$M_Q$ by~$C^{N+1}$ times~$D_0$ of the right side of~\eqref{e.const.MQ}.

For the last term of~\eqref{e.const.pair}, we fill~$w-e\cdot x$ on the pieces in~$Q$ and apply Poincar\'e's inequality, on~$Q$ to the fill, whose gradient is controlled by Proposition~\ref{p.fill}(ii)(a) and~\eqref{e.const.min2}, and on the pieces, of diameter at most~$8u_*$, to the difference. Altogether,
\begin{multline}
\label{e.const.onecube}
|Q|^{\nf12}\Bigl|\fint_Q\bigl(\widetilde{\mathbf q}-\sigma\nabla\widetilde V\bigr)\Bigr|
\leq Ce_*^{\nf12}D_0(Q)+C^{N+1}\bigl(l+u_*\lambda_*^{-\nf12}\bigr)\|F\|_{L^2(Q)}
\\
+C^{N+1}\lambda_*^{-\nf12}D_0\bigl(\bigl\{x\in U:\dist(x,\partial Q)<(R_{\rm sep}+25)u_*\bigr\}\bigr)\,.
\end{multline}

\smallskip

\emph{Step 3.} We choose the position of the grid. We square~\eqref{e.const.onecube} and sum over the retained cubes. Since~$D_0(\cdot)^2$ is additive, \eqref{e.const.a} follows if~$y_0$ is such that
\begin{equation*}
\sum_QD_0\bigl(\bigl\{x\in U:\dist(x,\partial Q)<(R_{\rm sep}+25)u_*\bigr\}\bigr)^2\leq C\,\indc_{\{u_*>0\}}\,\frac{1+u_*}l\,D_0(U)^2\,.
\end{equation*}
If~$u_*=0$, the sets on the left are empty. Otherwise each point of~$U$ lies in at most~$C$ of them, and a point~$x$ lies in one of them only if some coordinate~$x_i$ is within~$(R_{\rm sep}+25)u_*$ of~$y_{0,i}+\nf l2+l\Z$, which holds for at most~$2(R_{\rm sep}+25)u_*+1$ of the~$l$ values~$y_{0,i}\in\{0,\ldots,l-1\}$. So the average of the left side over~$y_0\in\{0,\ldots,l-1\}^d$ is at most the right side.

\smallskip

\emph{Step 4.} We prove~(b), by duality. By Proposition~\ref{p.fill}(ii)(c) and the maximum principle, the function~$G$ and the harmonic function~$V_\Delta\in G+H^1_0(U)$ are within~$8u_*|p|$ of~$p\cdot x$, and~$|\nabla G|\leq C|p|$; testing the equation of~$V$ with~$V-G$ then gives~$D_0\leq C|p|\,|U|^{\nf12}$. Below, $\bigcup Q$ is the union of the retained cubes. For a vector field~$Y$ which belongs to~$H^1$ of each retained cube, we use~(a) for the means of~$Y$ over these cubes, and Poincar\'e's inequality with~\eqref{e.const.fill} for its oscillations:
\begin{equation}
\label{e.const.grid}
\Bigl|\int_{\bigcup Q}\bigl(\widetilde{\mathbf q}-\sigma\nabla\widetilde V\bigr)\cdot Y\Bigr|\leq C^{N+1}D_0\Bigl[\Bigl(e_*^{\nf12}+\indc_{\{u_*>0\}}\Bigl(\frac{1+u_*}{\lambda_*l}\Bigr)^{\nf12}\Bigr)\|Y\|_{L^2(\bigcup Q)}+l\,\|\nabla Y\|_{L^2(\bigcup Q)}\Bigr]\,.
\end{equation}

For~$h\in L^2(U)$ let~$\phi\in H^1_0(U)$ solve~$-\sigma\Delta\phi=h$, and let~$\zeta$ be the cutoff~$\min\{1,(\dist(\cdot,\partial U)/l-1)_+\}$, which vanishes within distance~$l$ of~$\partial U$ and equals one on~$\bigcup Q$. As~$\widetilde V-V_\Delta\in H^1_0(U)$, as~$V_\Delta$ is harmonic, and as~$\int_U\widetilde{\mathbf q}\cdot\nabla(\zeta\phi)=0$ by~\eqref{e.const.div},
\begin{multline*}
\int_U(\widetilde V-V_\Delta)\,h=\sigma\int_U\nabla\widetilde V\cdot\nabla\phi=-\int_{\bigcup Q}\bigl(\widetilde{\mathbf q}-\sigma\nabla\widetilde V\bigr)\cdot\nabla\phi
\\
-\int_{U\setminus\bigcup Q}\bigl(\widetilde{\mathbf q}-\sigma\nabla\widetilde V\bigr)\cdot\nabla(\zeta\phi)+\sigma\int_{U\setminus\bigcup Q}\nabla\widetilde V\cdot\nabla\bigl((1-\zeta)\phi\bigr)\,.
\end{multline*}
The sine series bounds~$\nabla^2\phi$ and~$H'^{-1}\nabla\phi$ in~$L^2(U)$ by~$C\|h\|_{L^2(U)}$, and~\eqref{e.const.grid} the first term. The other two live within distance~$3l$ of~$\partial U$, where integration along the normals to the faces gives
\begin{equation}
\label{e.const.layer}
\|\nabla\phi\|_{L^2(\{\dist(\cdot,\partial U)\leq3l\})}+l^{-1}\|\phi\|_{L^2(\{\dist(\cdot,\partial U)\leq3l\})}\leq C(lH')^{\nf12}\|h\|_{L^2(U)}\,;
\end{equation}
we bound them by~\eqref{e.const.fill}, on the example~$E$ of Step~1 and on~$U$. As~$l\leq(lH')^{\nf12}$, this gives
\begin{equation*}
\|\widetilde V-V_\Delta\|_{L^2(U)}\leq C^{N+1}\Bigl(e_*^{\nf12}+\indc_{\{u_*>0\}}\Bigl(\frac{1+u_*}{\lambda_*l}\Bigr)^{\nf12}+\Bigl(\frac l{H'}\Bigr)^{\nf12}\Bigr)H'D_0\,.
\end{equation*}

Poincar\'e's inequality on the pieces, the floor on~$U$ and~\eqref{e.const.fill} bound~$V-\widetilde V$ in~$L^2(U)$ by~$C^{N+1}u_*\lambda_*^{-\nf12}D_0$, which is at most the second term of the last display, because~$u_*<l\leq H'$. This gives~\eqref{e.const.b}, and the same estimate for~$\widetilde V-p\cdot x$ on~$U$. For~\eqref{e.const.b2}, a field~$\mathbf t\in H^1_0(\nf74W;\Rd)$, extended by zero, is supported in~$\bigcup Q$, because~$\nf18H'-l\geq4l$, and
\begin{equation*}
\int_{\nf74W}\bigl(\widetilde{\mathbf q}-\sigma p\bigr)\cdot\mathbf t=\int_{\bigcup Q}\bigl(\widetilde{\mathbf q}-\sigma\nabla\widetilde V\bigr)\cdot\mathbf t-\sigma\int_{\nf74W}(\widetilde V-p\cdot x)\,\nabla\cdot\mathbf t\,;
\end{equation*}
we conclude by~\eqref{e.const.grid} and Poincar\'e's inequality for~$\mathbf t$. Finally, the hypotheses are invariant under transposition of~$\mathbf c$, because~$(\mathbf c^t)^{\partial Q}_\sigma=(\mathbf c^{\partial Q}_\sigma)^t$ and by Lemma~\ref{l.cg}(d).
\end{proof}

\subsection{Cell masses and the substep tests}
\label{ss.upd.masses}

Fix~$z\in\Zd$ and~$\nu<\nsub$. The \emph{cells} are the cubes
\begin{equation*}
W=x_W+r_{n-1}\cu_0\,,\qquad x_W\in z+r_{n-1}\Zd\,.
\end{equation*}
Let~$\pi_W\coloneqq\pi((\cdot-x_W)/r_{n-1})$ for a fixed smooth function~$\pi$, invariant under signed permutations, with~$\supp\pi\subseteq1.4\,\cu_0$ and~$\sum_{k\in\Zd}\pi(\cdot-k)=1$. A cell~$W$ is \emph{clean} if~$2W$ misses the mask; then, for~$p\in\Rd$, the \emph{cell solution}~$u_{W,p}$ and its current~$\widetilde{\mathbf q}_{W,p}$ are~$V$ and~$\widetilde{\mathbf q}$ of Subsection~\ref{ss.upd.means} for
\begin{equation*}
U=2W\,,\qquad\cH=\cH_n\,,\qquad\mathbf c=\a_n\,,\qquad F=0\,,\qquad g(x)=p\cdot x\,.
\end{equation*}
They are linear in~$p$. A Caccioppoli estimate, with cutoffs of the form~\eqref{e.upd.cutoff} and with~$u_{W,p}-G$ bounded by the maximum principle, gives on every realization
\begin{equation}
\label{e.upd.energy}
\|\indc_{V_\ext}\nabla u_{W,p}\|_{L^2(\nf32W)}\leq C|p|\,|W|^{\nf12}\,.
\end{equation}
The size which we expect for~$\mathbf f_\nu$, in the unit~$s_\nu$, is
\begin{equation}
\label{e.upd.tol}
\varpi_\nu\coloneqq2\,r^{4\nu\delta_1}\Bigl(\frac r{s_\nu}\Bigr)^{\nf12}\eps_nL^{-\nf54}\,,\qquad0\leq\nu\leq\nsub\,,
\end{equation}
so that~$\varpi_0=2\,\eps_nL^{-\nf54}$ and~$\varpi_{\nu+1}=r^{4\delta_1}\,\ell_\nu^{-\nf12}\,\varpi_\nu$. A clean cell~$W$ passes its \emph{cell test} if
\begin{equation*}
s_\nu\,\|\mathbf f_\nu\|_{\L^{2d}(B_{3s_\nu}(x_W))}\leq7^d\,\varpi_\nu\,,
\end{equation*}
where~$7^d$ cubes of side length~$s_\nu$ cover~$B_{3s_\nu}(x_W)$. The \emph{cell mass} of~$W$ is the vector~$Y_W\in\Rd$ with the components
\begin{equation*}
(Y_W)_k\coloneqq\int\pi_W\,\nabla u_{W,e_k}\cdot\mathbf f_\nu
\end{equation*}
if~$W$ is clean and passes its cell test, and zero otherwise; the test bounds it on every realization.

For~$z'\in\Zd$, let~$\mathcal S_{z'}$ be the set of the cells~$W$ with~$2W\subseteq B_{6s_{\nu+1}-4r_{n-1}}(z')$, and for a field~$\mathbf F\in L^1(B_{6s_{\nu+1}}(z');\Rd)$ let
\begin{equation*}
\langle\mathbf F,Y\rangle_{z'}\coloneqq\sum_{W\in\mathcal S_{z'}}\Bigl(\fint_{\nf32W}\mathbf F\Bigr)\cdot Y_W\,.
\end{equation*}
The tests concern two families of fields. The first consists of the gradients~$\nabla G_{z'}(\cdot,x)$ of the Green function~$G_{z'}$ of~$-\Delta$ in~$B_{6s_{\nu+1}}(z')$ with zero boundary values. The second consists of the fields
\begin{equation}
\label{e.upd.Fxi}
\mathbf F_{z',x,i}\coloneqq s_{\nu+1}\,\Phi_\nu(x-\cdot)\,e_i+\nabla\Psi\,,
\end{equation}
where~$\Psi\in H^1_0(B_{6s_{\nu+1}}(z'))$ solves~$-\Delta\Psi=s_{\nu+1}\,\partial_i\bigl(\Phi_\nu(x-\cdot)\bigr)$, for~$x\in B_{2s_{\nu+1}}(z')$ and~$i\leq d$. The poles~$x$ lie on lattices of mesh~$(2\lceil\ell_\nu^2\rceil+1)^{-1}s_{\nu+1}$, in cubes centered at~$z$ with the side lengths
\begin{equation}
\label{e.upd.windows}
R_{\nsub-1}\coloneqq34T\,,
\qquad
R_{\nsub-2}\coloneqq53T\,,
\qquad
R_{\nu-1}\coloneqq R_\nu+20\,s_{\nu+1}\quad\mbox{for }0\leq\nu\leq\nsub-2\,.
\end{equation}
Then~$R_{\nu-1}\geq R_\nu+19\,s_{\nu+1}$ for every~$\nu<\nsub$, and~$R_{-1}\leq54T$ because~$\ell_\nu\geq1000$.

\begin{definition}[Substep tests]
\label{d.upd.tests}
The \emph{substep test}~$\cT^{\rm sub}_{n,\nu}(z)$ is the event that
\begin{gather}
\label{e.substep.tests}
\bigl|\langle\nabla G_{z'}(\cdot,x),Y\rangle_{z'}-\langle\nabla G_{z_0}(\cdot,x),Y\rangle_{z_0}\bigr|\leq r^{0.99\delta_1}\,\ell_\nu^{-\nf12}\,\varpi_\nu\,,
\\
\label{e.substep.tests2}
\bigl|\langle\mathbf F_{z_0,x',i},Y\rangle_{z_0}\bigr|\leq r^{0.99\delta_1}\,\ell_\nu^{-\nf12}\,\varpi_\nu
\end{gather}
for the following arguments. In~\eqref{e.substep.tests}, $z_0\in\Zd\cap(z+(R_\nu+1.2s_{\nu+1})\cu_0)$, $z'\in\Zd$ with~$|z'-z_0|\leq2.1s_{\nu+1}$, and~$x$ is a point of~$B_{2s_{\nu+1}}(z_0)$ on the lattice~$z_0+(2\lceil\ell_\nu^2\rceil+1)^{-1}s_{\nu+1}\Zd$.

In~\eqref{e.substep.tests2}, $i\leq d$, the point~$x'$ lies in~$z+(R_\nu+2s_{\nu+1})\cu_0$ and on the lattice~$z+(2\lceil\ell_\nu^2\rceil+1)^{-1}s_{\nu+1}\Zd$, and~$z_0$ is the unique integer point nearest to~$x'$.
\end{definition}

\begin{lemma}[The cell masses concentrate]
\label{l.upd.masses}
There exists a constant~$C(d)<\infty$ such that the following holds. Assume~$\cS(i)$ for every~$i\leq n$, and let~$z\in\Zd$ and~$\nu<\nsub$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On every realization, every cube~$Q'$ of side length~$a\geq s_\nu$ satisfies
\begin{equation}
\label{e.upd.mass}
\sum_{W:\,x_W\in Q'}|Y_W|\leq C\,a^d\,\frac{\varpi_\nu}{s_\nu}\,.
\end{equation}
\item The event~$\cT^{\rm sub}_{n,\nu}(z)$ is determined by~$\omega_{m_n}$ in~$z+58T\cu_0$, and
\begin{equation}
\label{e.upd.testprob}
\P\bigl[\cT^{\rm sub}_{n,\nu}(z)^c\bigr]\leq\exp\bigl(-r^{1.9\delta_1}\bigr)\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1.} We prove~\eqref{e.upd.mass}. Cover~$Q'$ by at most~$C(a/s_\nu)^d$ balls of radius~$s_\nu/4$, and consider the cells centered in one of them. If one of these cells, $W_0$ say, passes its cell test, then every such cell~$W$ has~$\nf32W\subseteq B_{3s_\nu}(x_{W_0})$. As~$\mathbf f_\nu$ vanishes on~$\mathcal K(\cH_n)$, the Cauchy--Schwarz inequality, \eqref{e.upd.energy}, the bounded overlap of the cubes~$\nf32W$ and the cell test of~$W_0$ give, for these cells,
\begin{equation*}
\sum_W|Y_W|\leq Cs_\nu^{\nf d2}\,\|\mathbf f_\nu\|_{L^2(B_{3s_\nu}(x_{W_0}))}\leq Cs_\nu^{d-1}\varpi_\nu\,.
\end{equation*}

\smallskip

\emph{Step 2.} The masses are centered, and independent at a distance. The inversion~$y\mapsto2x_W-y$ about the center of a cell preserves the law of the environment, by~\ref{a.stationary} and~\ref{a.symmetry}. By the covariance of the construction (Subsection~\ref{ss.prelim.notation}), it maps~$\mathbf f_\nu$ to~$-\mathbf f_\nu(2x_W-\cdot)$ and~$u_{W,e_k}$ to~$2(x_W)_k-u_{W,e_k}(2x_W-\cdot)$, and fixes~$\pi_W$ and the cell test. So it maps~$Y_W$ to~$-Y_W$, and the law of~$Y_W$ is symmetric.

We tile the space by cubes~$Q'$ of side length~$65s_\nu$ if~$\nu\geq1$, and~$CN_{n+8}r$, for a suitable~$C(d)$, if~$\nu=0$. By~\eqref{e.upd.range}, by~(\textbf{H1}) for the cell solutions and by the locality of the mask, $Y_W$ is determined by~$\omega_{m_n}$ in the cube centered at~$x_W$ of side length~$0.4$ times that of the tiles. We color the tiles with~$3^d$ colors so that two tiles of one color are at distance at least two side lengths. The cubes which determine the masses of two such tiles are then at distance at least~$1.6$ side lengths, which is more than~$r$, so by~\ref{a.scale} the families~$(Y_W)_{x_W\in Q'}$ of the tiles of one color are independent.

\smallskip

\emph{Step 3.} We apply Hoeffding's inequality. Let~$(p_W)$ be finitely many deterministic vectors. By Steps~1 and~2, the tile sums~$\sum_{x_W\in Q'}p_W\cdot Y_W$ of one color are independent and centered, and the sum of the tile~$Q'$ is bounded by~$C|Q'|\varpi_\nu/s_\nu$ times the largest~$|p_W|$ with~$x_W\in Q'$. Hoeffding's inequality~\cite[Theorem~2]{Hoeffding}, applied to each color, gives for every~$\lambda>0$
\begin{equation}
\label{e.upd.hoeff}
\P\Bigl[\Bigl|\sum_Wp_W\cdot Y_W\Bigr|>\lambda\Bigr]\leq2\cdot3^d\exp\Bigl(-\frac{c\,\lambda^2}{(\varpi_\nu/s_\nu)^2\sum_{Q'}|Q'|^2\max_{x_W\in Q'}|p_W|^2}\Bigr)\,.
\end{equation}
Each inequality of the substep test bounds a sum of this kind, whose weights~$p_W=p_W(x)$ vanish unless~$W$ lies in a ball of radius~$9s_{\nu+1}$, and satisfy
\begin{equation}
\label{e.upd.weights}
|p_W|\leq Cs_{\nu+1}^{1-d}
\qand
|\nabla_xp_W|\leq Cs_{\nu+1}^{-d}\,.
\end{equation}
For the fields~$\mathbf F_{z_0,x,i}$ this is the Schauder estimate. For the Green functions, the singularities at~$x$ cancel in the difference on the cells of~$\mathcal S_{z'}\cap\mathcal S_{z_0}$, the point~$x$ is at distance at least~$1.9s_{\nu+1}$ from both spheres, and a cell of only one of the two families is at distance at least~$s_{\nu+1}$ from~$x$.

The tiles which carry the weights have total volume at most~$Cs_{\nu+1}^d$, so the denominator in~\eqref{e.upd.hoeff} is at most~$C(|Q'|/s_\nu^d)\,\ell_\nu^{2-d}\varpi_\nu^2$. We take for~$\lambda$ the right side of~\eqref{e.substep.tests}. Since~$d\geq3$ and~$|Q'|/s_\nu^d\leq CN_{n+8}^d\leq r^{0.06\delta_1}$, each inequality fails with probability at most~$2\cdot3^d\exp(-cr^{1.92\delta_1})$; there are at most~$T^{3d}$ of them, and~\eqref{e.upd.testprob} follows.

The cells which enter the tests lie within~$\ell^\infty$ distance~$\nf12R_\nu+9s_{\nu+1}$ of~$z$. By Step~2, each of their masses is determined by~$\omega_{m_n}$ within~$\ell^\infty$ distance~$s_{\nu+1}$ of the center of its cell, and~$\nf12R_\nu+10s_{\nu+1}\leq29T$ by~\eqref{e.upd.windows}; so the test is determined by~$\omega_{m_n}$ in~$z+58T\cu_0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.update}\textup{(d)}]
The contraction test in~\eqref{e.prop.stagetest} is determined by~$\omega_{m_n}$ in~$z+50T\cu_0$, and it fails with probability at most~$\exp(-r^{2\delta_1}/2)$, by~\eqref{e.contr.tail}. With Lemma~\ref{l.upd.masses}(ii), the event~$\cT_n(z)$ is determined by~$\omega_{m_n}$ in~$z+58T\cu_0$, which includes the Borel dependence and the covariance in~(d), by the convention of Subsection~\ref{ss.prelim.notation}, and
\begin{equation*}
\P\bigl[\cT_n(z)^c\bigr]\leq\exp\bigl(-\tfrac12r^{2\delta_1}\bigr)+\nsub\exp\bigl(-r^{1.9\delta_1}\bigr)\leq\exp\bigl(-r^{1.8\delta_1}\bigr)\,.\qedhere
\end{equation*}
\end{proof}

\subsection{The gain of a substep}
\label{ss.upd.gain}

Near a good site, all that went wrong at stage~$n$ lies in the mask. The next lemma says this in the terms of Definitions~\ref{d.records} and~\ref{d.admission}, with~$b_h=66\sqrt d\,r_h$ and~$A_h=262\sqrt d\,N_{h+8}\,r_h$; its first item is stated also for the stage~$n+1$, for the proof of Proposition~\ref{p.records}.

\begin{lemma}[Records near a good site]
\label{l.upd.records}
Assume~$\cS(n)$ and let~$z\in\Zd$. On every realization:
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item\label{i.upd.pending} for~$j\in\{n,n+1\}$, the base of every pending record of~$\cP_j$ lies in~$B_q(j+1)$, where~$q$ is its owner, and~$q$ is active at stage~$j$; consequently, $\bigcup\cP_j\subseteq\cP_j^-$;

\item\label{i.upd.witness} every failure site~$x$ of a date~$h\leq n$ has a \emph{witness}, a point~$w\in\Zd$ with~$|w-x|_\infty\leq\nf12$ at which~$F_h$ occurs, and witnesses of sites in distinct raw clusters of date~$h$ are at~$\ell^\infty$ distance at least~$131\,r_h$.
\end{enumerate}

On the cap event~$\mathcal C_{n+1}(z)$, which contains~$\cG_{n+1}(z)$:
\begin{enumerate}[label=\textup{(R\arabic*)},resume]
\item\label{i.upd.clusters} for every date~$h$ with~$\max(0,n-8)\leq h\leq n$, fewer than~$N_{h+8}$ raw clusters of date~$h$ meet~$z+58T\cu_0$, and each of them has diameter less than~$A_h$;

\item\label{i.upd.sites} every failure site~$x$ of date~$n$ in~$z+58T\cu_0$ has~$B_{b_n}(x)\subseteq\cP_n^-$; hence~$\cG_n(w)$ holds for every~$w\in\Zd\cap(z+57T\cu_0)$ with~$B_{b_n}(w)\not\subseteq\cP_n^-$;

\item\label{i.upd.bases} the mask meets~$z+54T\cu_0$ in fewer than~$9N_{n+8}$ sets~$I_n(B)$, where each base~$B$ is a ball of radius at most~$2.2A_n\leq s_1$, and~$I_n(B)$ lies within distance~$r^{1-\tau}$ of~$B$;

\item\label{i.upd.selected} every hole which meets~$z+56T\cu_0$ and misses~$\cP_n^-$ is selected.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{i.upd.pending} A continuing record of~$\cP_j$ with owner~$q$ has the base~$B_q(j)\subseteq B_q(j+1)$, and~$q$ is active at stage~$j$. An omission of~$\cP_j$ has the base~$B=B_{6\hat r_\alpha}(x_\alpha)$ of a candidate~$\alpha$ which its owner~$q$ vetoed at this stage; then~$h_q\geq j-4$, so the owner is in no ancestry and is active at this stage. By the definition of a veto, $B$ meets~$B_q(j)$, or both meet the ball~$B_{1.85r_D}(x_D)$ of a hole~$D\in\mathcal D_{j-1}$.

Hence the base lies within distance~$12\hat r_\alpha+3.7\,r_D$ of~$B_q(j)$. This is less than~$0.01\,r'_q$, the growth of the radius of the base in one stage: indeed~$r'_q\geq b_{j-4}\geq r_{j-1}^{1-1.6\tau}$, while~$r_D\leq3r_{j-2}^{-2.25\tau}r_{j-1}$ by Definition~\ref{d.hierarchy}(ii), and~$\tilde r_\alpha\leq r_{j-1}^{1-1.76\tau}$ by~\eqref{e.rep.sizes}. The last two bounds rest on~(\textbf{H2}) at stage~$j-1$, which~$\cS(n)$ contains: for~$j=n$ because~$\cH_{n-1}$ consists of the labels of~$\cH_n$ of generation less than~$n$. So~$B\subseteq B_q(j+1)$, and in both cases the region of the pending record lies in~$I_j(B_q(j+1))\subseteq\cP_j^-$.

\smallskip

\ref{i.upd.witness} A bad site is its own witness, and the root~$x_D$ of a hole~$D\in\mathcal D_h$ on which~$\rho_h\vee\rho_h^{-1}$ exceeds~$r_h^{\delta_1}$ somewhere has as a witness an integer point~$w$ nearest to it, because~$D\subseteq B_{1.01r_D}(x_D)\subseteq w+2r_h\cu_0$. Sites in distinct raw clusters are at distance at least~$2b_h$.

\smallskip

\ref{i.upd.clusters} On~$\mathcal C_{n+1}(z)$, a maximal set of witnesses in~$z+59T\cu_0$ at mutual~$\ell^\infty$ distance at least~$65\,r_h$ has fewer than~$N_{h+8}$ points. So the balls~$B_{b_h}(x)$ of the sites~$x$ with a witness there lie in fewer than~$N_{h+8}$ balls of radius~$(131\,r_h+\nf12)\sqrt d$, a connected union of which has diameter less than~$A_h$.

Along a chain of overlapping balls~$B_{b_h}(x)$ of a raw cluster starting in~$z+58T\cu_0$, the first site with no witness in~$z+59T\cu_0$ would have its witness within distance~$A_h+3b_h<T/2$ of~$z+58T\cu_0$, which is impossible. So all its sites have witnesses in~$z+59T\cu_0$, and we conclude by~\ref{i.upd.witness}.

\smallskip

\ref{i.upd.sites} By~\ref{i.upd.clusters}, the raw cluster which contains~$B_{b_n}(x)$ is a record~$q$ of date~$n$, which is active at stage~$n$ and lies in its base~$B_q(n+1)$; and a point of~$\Zd$ at which~$\cG_n$ fails is a failure site.

\smallskip

\ref{i.upd.bases} The mask is the union of the sets~$I_n(B_q(n+1))$ over the records~$q$ of dates~$n-8\leq h_q\leq n$ active at stage~$n$. A base lies within distance~$3.2A_{h_q}$ of its raw cluster and has radius at most~$2.2A_n$, so~\ref{i.upd.clusters} bounds their number; a hole~$D$ incident to a base lies within distance~$2.86\,r_D\leq r^{1-\tau}$ of it.

\smallskip

\ref{i.upd.selected} Such a hole~$D$ misses~$\bigcup\cP_n$, by~\ref{i.upd.pending}. Its root~$x_D$ is not in the mask, so it is not a failure site, by~\ref{i.upd.sites}, which means that~$r^{-\delta_1}\leq\rho_n\leq r^{\delta_1}$ on~$D$; and~$\cG_n(w)$ holds at an integer point~$w$ nearest to~$x_D$, by~\ref{i.upd.sites}, so that~(\textbf{H4})(s) gives~$\ee_n=0$ a.e.\ on~$D$.
\end{proof}

\begin{lemma}[Clean cells homogenize]
\label{l.upd.clean}
Assume~$\cG_{n+1}(z)$, and let~$W$ be a clean cell with~$2W\subseteq z+56T\cu_0$. Then, for all~$p\in\Rd$ and~$\mathbf t\in H^1_0(\nf74W;\Rd)$,
\begin{gather}
\notag
\|u_{W,p}-p\cdot x\|_{\L^2(\nf74W)}\leq r^{-\tau/5}\,r_{n-1}|p|\,,
\\
\label{e.upd.H2}
\Bigl|\fint_{\nf74W}\bigl(\widetilde{\mathbf q}_{W,p}-\sigma_np\bigr)\cdot\mathbf t\Bigr|\leq r^{-\tau/5}\,r_{n-1}|p|\,\|\nabla\mathbf t\|_{\L^2(\nf74W)}\,.
\end{gather}
\end{lemma}

\begin{proof}
This is Theorem~\ref{t.constitutive}(b) for~$U=2W$, with~$\cH=\cH_n$, $\mathbf c=\a_n$, $\sigma=\sigma_n$, $H'=r_{n-1}$ and
\begin{equation*}
l=r_{n-2}\,,\qquad\lambda_*=r^{-\delta_1}\,,\qquad e_*=14\,\eps_{n-2}\,.
\end{equation*}
The conditions on the scales hold because~$L_{n-2}\geq60$ and~$22u_*\leq22\,r^{1-2\tau}<r_{n-2}$, and~$|\a_n-\Id|\leq\ceff$ outside~$\cU_n\subseteq B_{1.60}[\cH_n]$, by~\eqref{e.contrast}. For the floor, a hole which meets~$2W$ misses the mask, as~$W$ is clean, so~$\rho_n\geq r^{-\delta_1}$ on it by~\ref{i.upd.selected}; and~$\rho_n\geq\nf12$ outside the holes, by~(\textbf{H3}).

For the excess, $\cG_n(w)$ holds at an integer point~$w$ nearest to~$x_W$, by~\ref{i.upd.sites}. An integer-centered cube~$Q\subseteq2W$ of side length~$r_{n-2}$ lies in~$w+4r\cu_0$ and misses the pending material, by~\ref{i.upd.pending}; so its cube coefficient is~$(\a_n)^{\partial Q}_{\sigma_n}$, and~(\textbf{H4})(a) at~$w$, with~$j=n-2$, bounds its excess by~$14\,\eps_{n-2}$. Finally, the three terms of the factor in~\eqref{e.const.b} are each at most~$r^{-0.23\tau}$, so the factor is at most~$r^{-\tau/5}$.
\end{proof}

\paragraph{Homogenization of the trials.}
Fix~$\nu<\nsub$. The \emph{incoming bound} of substep~$\nu$ is
\begin{equation}
\label{e.upd.incoming}
s_\nu\,\|\mathbf f_\nu\|_{\L^{2d}(Q)}\leq\varpi_\nu\quad\mbox{for every cube }Q\subseteq z+R_{\nu-1}\cu_0\mbox{ of side length }s_\nu\,.
\end{equation}
Let~$z_0\in\Zd$ be such that the \emph{trial ball}~$B_{6s_{\nu+1}}(z_0)$ lies in~$z+R_{\nu-1}\cu_0$, at distance at least~$s_{\nu+1}/2$ from its boundary, and let~$H(a)$ be as in Subsection~\ref{ss.upd.means}, for~$\cH_n$. A \emph{test pair} for~$z_0$ consists of a function~$\mu\in L^{2d}(B_{6s_{\nu+1}}(z_0))$ which vanishes on~$H(3.6)$ and of a field~$\mathbf V\in C^1_c(B_{2s_{\nu+1}}(z_0);\Rd)$ such that the solution~$\Psi_{\sigma_n}\in H^1_0(B_{6s_{\nu+1}}(z_0))$ of
\begin{equation*}
-\sigma_n\Delta\Psi_{\sigma_n}=\mu+\sigma_n\nabla\cdot\mathbf V\quad\mbox{in }B_{6s_{\nu+1}}(z_0)
\end{equation*}
and the field~$\mathbf F\coloneqq\mathbf V+\nabla\Psi_{\sigma_n}$ of the pair satisfy
\begin{equation}
\label{e.upd.testpair}
|\mathbf F|+s_{\nu+1}^{\nf12}\,[\mathbf F]_{C^{0,\nf12}(B_{6s_{\nu+1}}(z_0))}+s_{\nu+1}\,|\nabla\mathbf V|\leq C_{\eqref{e.upd.testpair}}\,s_{\nu+1}^{1-d}\quad\mbox{in }B_{6s_{\nu+1}}(z_0)\,.
\end{equation}
Thus~$-\sigma_n\nabla\cdot\mathbf F=\mu$, and~$\mathbf F$ has the size and the regularity of the gradient of a Green function at distance~$s_{\nu+1}$ from its pole. We fix the constant~$C_{\eqref{e.upd.testpair}}(d)$ so large that the pairs of the following two kinds are test pairs.

The first kind consists of the pairs~$(\varphi/|B_{2s_{\nu+1}}|,0)$, where~$\varphi$ vanishes on~$H(3.6)$ and outside a ball~$B_{2s_{\nu+1}}(y)$ with~$|y-z_0|\leq2.1s_{\nu+1}$, and has norm at most one in~$\L^{2d}$ of this ball. By the~$W^{2,2d}$ estimate and Morrey's inequality, these satisfy~\eqref{e.upd.testpair}, and their field is~$\sigma_n^{-1}\fint_{B_{2s_{\nu+1}}(y)}\varphi(x)\nabla G_{z_0}(\cdot,x)\,dx$. The second kind consists of the pairs~$(0,s_{\nu+1}\Phi_\nu(x-\cdot)\,e_i)$ with~$i\leq d$ and~$|x-z_0|\leq s_{\nu+1}/2$. By the Schauder estimate, these satisfy~\eqref{e.upd.testpair}, and their field is~$\mathbf F_{z_0,x,i}$, defined in~\eqref{e.upd.Fxi}.

We flatten a test pair as in~\eqref{e.upd.flat}: for~$w\in H^1_0(B_{6s_{\nu+1}}(z_0))$, extended by zero, and for~$\mathbf V$, let
\begin{equation*}
w^\natural\coloneqq\Pi\,w+\sum_i\omega_i\,(w)_{A_i\cap V_\ext}
\qand
\mathbf V^\natural\coloneqq\Pi\,\mathbf V-\sum_i\bigl(\mathbf V(p_i)\cdot(y-(y)_{A_i\cap V_\ext})\bigr)\nabla\omega_i\,,
\end{equation*}
where~$(y)_{A_i\cap V_\ext}$ is the mean of the identity map over~$A_i\cap V_\ext$. The field~$\mathbf V^\natural$ vanishes on~$\mathcal K(\cH_n)$, and for a constant field~$\mathbf V=p$ it is the gradient of~$(p\cdot y)^\natural$. Let~$\Psi\in H^1_0(B_{6s_{\nu+1}}(z_0))$ solve
\begin{equation}
\label{e.upd.Psi}
-\nabla\cdot\a_n^Z\bigl(\mathbf V^\natural+\nabla\Psi\bigr)=\mu\quad\mbox{in }B_{6s_{\nu+1}}(z_0)\,.
\end{equation}

\begin{lemma}[Homogenization of the trials]
\label{l.upd.homog}
Assume~$\cG_{n+1}(z)$ and the incoming bound~\eqref{e.upd.incoming}, and let~$z_0$ be as above. For every test pair~$(\mu,\mathbf V)$ for~$z_0$, with the field~$\mathbf F$,
\begin{equation}
\label{e.upd.compare}
\Bigl|\int\mathbf V\cdot\mathbf q_{z_0}^{*\natural}-\int\mu\,\phi^*_{z_0}-\langle\mathbf F,Y\rangle_{z_0}\Bigr|\leq r^{-\tau/6}\,\ell_\nu\,\varpi_\nu\,,
\end{equation}
where~$\mathbf q_{z_0}^{*\natural}$ is the flattening~\eqref{e.upd.flat} of the current~$\mathbf q^*_{z_0}$.
\end{lemma}

\begin{proof}
A duality identity expresses the first two terms of~\eqref{e.upd.compare} by the pairing of~$\mathbf f_\nu$ with~$\mathbf V^\natural+\nabla\Psi$, and an energy estimate, the heart of the proof (Step~4), compares~$\Psi$ with a two-scale expansion built on the cell solutions. Integrals without a domain are over the trial ball. We use that~$\mathbf F$ has norm at most~$Cs_{\nu+1}^{1-\nf d2}$ in~$L^2$ of the trial ball, that~$b_i\leq r^{1-2\tau}$ for every~$i$ and that, by~\eqref{e.upd.incoming},
\begin{equation}
\label{e.upd.trivial}
s_{\nu+1}^{1-\nf d2}\,\|\mathbf f_\nu\|_{L^2(B_{6s_{\nu+1}}(z_0))}\leq C\ell_\nu\varpi_\nu\,.
\end{equation}

\smallskip

\emph{Step 1.} We prove the duality identity. Let~$\mathbf m^*_i$, $i\in I_{z_0}$, be the lifts in the flattening of~$\mathbf q^*_{z_0}$, so that~$-\nabla\cdot\mathbf m^*_i=\nabla\omega_i\cdot\mathbf q^*_{z_0}$; for the other components~$\mathbf V(p_i)=0$, because~$\mathbf V$ is supported in~$B_{2s_{\nu+1}}(z_0)$. We test~\eqref{e.upd.Psi} with~$\phi^*_{z_0}$ and~\eqref{e.upd.trial} with~$\Psi$, and we integrate the equations of the lifts against the affine functions~$\mathbf V(p_i)\cdot(y-(y)_{A_i\cap V_\ext})$. This gives
\begin{equation*}
\int\mathbf V\cdot\mathbf q_{z_0}^{*\natural}-\int\mu\,\phi^*_{z_0}=\int\mathbf f_\nu\cdot\bigl(\mathbf V^\natural+\nabla\Psi\bigr)-\sum_{i\in I_{z_0}}\int\bigl(\mathbf V-\mathbf V(p_i)\bigr)\cdot\mathbf m^*_i\,.
\end{equation*}
Here~$|\mathbf V-\mathbf V(p_i)|\leq Cr^{1-2\tau}s_{\nu+1}^{-d}$ on~$\supp\mathbf m^*_i$, by~\eqref{e.upd.testpair}, and~$\sum_i\|\mathbf m^*_i\|_{L^1}\leq C(1+n)s_{\nu+1}^{d-1}\ell_\nu\varpi_\nu$ by Proposition~\ref{p.clearing}(i), \eqref{e.upd.apriori} and~\eqref{e.upd.incoming}. So the sum is at most~$r^{-\tau}\ell_\nu\varpi_\nu$, and it remains to prove
\begin{equation}
\label{e.upd.compare2}
\Bigl|\int\mathbf f_\nu\cdot\bigl(\mathbf V^\natural+\nabla\Psi\bigr)-\langle\mathbf F,Y\rangle_{z_0}\Bigr|\leq\tfrac12r^{-\tau/6}\,\ell_\nu\,\varpi_\nu\,.
\end{equation}

\smallskip

\emph{Step 2.} We define the two-scale expansion. Let~$p_W\coloneqq\fint_{\nf32W}\mathbf F$, and let~$\mathcal S'$ be the set of the cells of~$\mathcal S_{z_0}$ which are clean or satisfy~$2W\subseteq\cP_n^-$. For the latter we take~$p\cdot y$ as the cell solution~$u_{W,p}$ and~$\sigma_np$ as its current~$\widetilde{\mathbf q}_{W,p}$; these solve the equation of~$\a_n^Z$, which is~$\sigma_n\Id$ on the mask, and the estimates of Lemma~\ref{l.upd.clean} hold for them trivially.

The \emph{strip} is the set of the points of the trial ball within distance~$6\sqrt d\,r_{n-1}$ of its boundary or of~$\partial\cP_n^-$. A cell~$W$ for which~$\nf32W$ meets the trial ball off the strip belongs to~$\mathcal S'$, so~$\sum_{W\in\mathcal S'}\pi_W=1$ there. The \emph{wide strip} is defined likewise with the distance~$10\sqrt d\,r_{n-1}$, and by~\ref{i.upd.bases}
\begin{equation}
\label{e.upd.strip}
\bigl|\bigl\{x\in B_{6s_{\nu+1}}(z_0)\,:\,\dist\bigl(x,\partial B_{6s_{\nu+1}}(z_0)\cup\partial\cP_n^-\bigr)<10\sqrt d\,r_{n-1}\bigr\}\bigr|\leq CN_{n+8}\,r_{n-1}\,s_{\nu+1}^{d-1}\,.
\end{equation}
Let~$\zeta$ be a cutoff between~$B_{6s_{\nu+1}-4r_{n-1}}(z_0)$ and~$B_{6s_{\nu+1}-2r_{n-1}}(z_0)$ with~$|\nabla\zeta|\leq C/r_{n-1}$. Let
\begin{equation*}
\Psi^0\coloneqq(\zeta\,\Psi_{\sigma_n})^\natural+\sum_{W\in\mathcal S'}\pi_W\,\bigl(u_{W,p_W}-(p_W\cdot y)^\natural\bigr)\,.
\end{equation*}
This expansion belongs to~$H^1_0$ of the trial ball, and we define the remainder~$R_{\Psi^0}$ by
\begin{equation}
\label{e.upd.expand}
\mathbf V^\natural+\nabla\Psi^0=\mathbf F+\sum_{W\in\mathcal S'}\Bigl[\pi_W\bigl(\nabla u_{W,p_W}-p_W\bigr)+\bigl(u_{W,p_W}-(p_W\cdot y)^\natural\bigr)\nabla\pi_W\Bigr]+R_{\Psi^0}\,.
\end{equation}
Off the strip, where~$\zeta=1$ and the~$\pi_W$ sum to one, the identity~$\Pi+\sum_i\omega_i=1$ gives
\begin{multline*}
R_{\Psi^0}=(1-\Pi)\Bigl(\sum_W\pi_Wp_W-\mathbf F\Bigr)
\\
-\sum_i\Bigl[\Psi_{\sigma_n}-(\Psi_{\sigma_n})_{A_i\cap V_\ext}+\Bigl(\mathbf V(p_i)-\sum_W\pi_Wp_W\Bigr)\cdot\bigl(y-(y)_{A_i\cap V_\ext}\bigr)\Bigr]\nabla\omega_i\,.
\end{multline*}
Both terms are small because~$\mathbf F$ is H\"older continuous: by~\eqref{e.upd.testpair}, over a cell it varies by at most~$C(r_{n-1}/s_{\nu+1})^{\nf12}s_{\nu+1}^{1-d}$, and on~$A_i$ the function~$\Psi_{\sigma_n}$, whose gradient is~$\mathbf F-\mathbf V$, differs from an affine function with the slope~$\mathbf F(p_i)-\mathbf V(p_i)$ by at most~$C(b_i/s_{\nu+1})^{\nf12}s_{\nu+1}^{1-d}b_i$. Therefore
\begin{equation}
\label{e.upd.R0}
|R_{\Psi^0}|\leq C\Bigl(\frac{r_{n-1}}{s_{\nu+1}}\Bigr)^{\nf12}s_{\nu+1}^{1-d}\leq Cr^{-\tau/5}s_{\nu+1}^{1-d}\quad\mbox{off the strip,}
\end{equation}
while~$|R_{\Psi^0}|\leq C(1+n)s_{\nu+1}^{1-d}$ everywhere in the trial ball.

\smallskip

\emph{Step 3.} We make the expansion a solution inside the pieces. Let~$\Omega_j$ be the pieces of the trial ball, that is, its intersections with the components of~$H(3.6)$. They have diameter at most~$Cr^{1-2\tau}$, and~$\mu$ vanishes on them. We replace~$\Psi^0$ by a function~$\Psi^1$ such that, for every piece,
\begin{equation}
\label{e.upd.piece}
\Psi^1-\Psi^0\in H^1_0(\Omega_j)
\qqand
\nabla\cdot\a_n^Z\bigl(\mathbf V^\natural+\nabla\Psi^1\bigr)=0\quad\mbox{in }\Omega_j\,,
\end{equation}
and such that
\begin{equation}
\label{e.upd.local}
\bigl\|\indc_{\Rd\setminus\bigcup\mathcal D_n}\nabla(\Psi^1-\Psi^0)\bigr\|_{L^2(B_{6s_{\nu+1}}(z_0))}\leq C\Lambda_n^2\,r^{-\tau/5}\,s_{\nu+1}^{1-\nf d2}\,.
\end{equation}
Consider a piece~$\Omega_j$, and let~$x_j$ be the center of its largest ball. If~$\Omega_j$ does not meet the strip, then~$\Omega_j\subseteq\nf32W$ for every cell~$W$ such that~$\pi_W$ does not vanish on~$\Omega_j$, and these cells belong to~$\mathcal S'$. We freeze the partition and the field~$\mathbf V$ at~$x_j$: with the sums taken over these cells, let
\begin{gather*}
d_j\coloneqq\Psi^0-\sum_W\pi_W(x_j)\Bigl(u_{W,p_W}-\Bigl(y\cdot\fint_{\nf32W}\mathbf V\Bigr)^\natural\Bigr)\,,
\\
k_j\coloneqq\mathbf V^\natural-\sum_W\pi_W(x_j)\,\nabla\Bigl(y\cdot\fint_{\nf32W}\mathbf V\Bigr)^\natural
\end{gather*}
on~$\Omega_j$. If~$\Omega_j$ meets the strip, the sums over~$W$ are omitted, here and in~\eqref{e.upd.frozen}. In both cases
\begin{equation}
\label{e.upd.frozen}
\mathbf V^\natural+\nabla\Psi^0=k_j+\nabla d_j+\sum_W\pi_W(x_j)\,\nabla u_{W,p_W}\quad\mbox{on }\Omega_j\,,
\end{equation}
and~$\a_n^Z$ maps the last sum to a field which is divergence-free in~$\Omega_j$. The field~$k_j$ vanishes on~$\mathcal K(\cH_n)$, and it is bounded by~$C(1+n)(r_{n-1}/s_{\nu+1})s_{\nu+1}^{1-d}$ if~$\Omega_j$ does not meet the strip. Let~$\widetilde d_j$ be the fill of~$d_j$ on the piece (Proposition~\ref{p.fill}(ii)), let~$m_j\in H^1_0(\Omega_j)$ be the solution of
\begin{equation*}
-\nabla\cdot\a_n^Z\nabla m_j=\nabla\cdot\a_n^Z\bigl(k_j+\nabla\widetilde d_j\bigr)\quad\mbox{in }\Omega_j\,,
\end{equation*}
and let~$\Psi^1\coloneqq\Psi^0+\widetilde d_j-d_j+m_j$ on~$\Omega_j$. Then~\eqref{e.upd.frozen} gives~\eqref{e.upd.piece}. As~$k_j$ and~$\nabla\widetilde d_j$ vanish where~$\a_n^Z$ is not controlled, testing the equation of~$m_j$ with~$m_j$ and Proposition~\ref{p.fill}(ii)(a) for~$\widetilde d_j$ give
\begin{equation*}
\bigl\|\indc_{\Rd\setminus\bigcup\mathcal D_n}\nabla(\Psi^1-\Psi^0)\bigr\|_{L^2(\Omega_j)}\leq C\Lambda_n\Bigl(\|\indc_{V_\ext}\nabla d_j\|_{L^2(\Omega_j)}+\|k_j\|_{L^2(\Omega_j)}\Bigr)\,.
\end{equation*}

On a piece which does not meet the strip, \eqref{e.upd.expand} and~\eqref{e.upd.frozen} give
\begin{equation*}
\nabla d_j+k_j=\Bigl(\mathbf F-\sum_W\pi_Wp_W\Bigr)+\sum_W\bigl(\pi_W-\pi_W(x_j)\bigr)\nabla u_{W,p_W}+\sum_W\bigl(u_{W,p_W}-(p_W\cdot y)^\natural\bigr)\nabla\pi_W+R_{\Psi^0}\,.
\end{equation*}
The first term is the oscillation of~$\mathbf F$ over a cell, at most~$C(r_{n-1}/s_{\nu+1})^{\nf12}s_{\nu+1}^{1-d}$. In the second, the weights~$\pi_W-\pi_W(x_j)$ are at most~$Cr^{1-2\tau}/r_{n-1}$ on~$\Omega_j$, and the energy bound~\eqref{e.upd.energy} applies to the gradients. The third is bounded by Lemma~\ref{l.upd.clean}, with the factor~$r^{-\tau/5}+r^{1-2\tau}/r_{n-1}$, whose second term accounts for the difference between~$(p\cdot y)^\natural$ and~$p\cdot y$. The fourth is bounded by~\eqref{e.upd.R0}. Since~$\sum_W|W|\,|p_W|^2\leq Cs_{\nu+1}^{2-d}$, we obtain, for the pieces which do not meet the strip,
\begin{equation*}
\sum_j\Bigl(\|\indc_{V_\ext}\nabla d_j\|_{L^2(\Omega_j)}^2+\|k_j\|_{L^2(\Omega_j)}^2\Bigr)\leq\bigl(Cr^{-\tau/5}\,s_{\nu+1}^{1-\nf d2}\bigr)^2\,.
\end{equation*}
On the pieces which meet the strip, the same terms are bounded with~$C(1+n)s_{\nu+1}^{1-d}$ in place of the small factors. These pieces lie in the wide strip, so by~\eqref{e.upd.strip} their contribution is at most~$C(1+n)(N_{n+8}r_{n-1}/s_{\nu+1})^{\nf12}s_{\nu+1}^{1-\nf d2}\leq Cr^{-\tau/5}s_{\nu+1}^{1-\nf d2}$. This proves~\eqref{e.upd.local}.

\smallskip

\emph{Step 4.} We prove the energy estimate. Let~$v\coloneqq\Psi-\Psi^1$, in~$H^1_0$ of the trial ball, and let~$\widetilde v$ be its fill on all the pieces. Then~$\widetilde v$ belongs to the same space, $v-\widetilde v$ belongs to~$H^1_0$ of the pieces, $\nabla\widetilde v=0$ on~$H(3.2)$, and~$\int|\nabla\widetilde v|^2\leq C\Lambda_n^2\int\nabla v\cdot\a_n^Z\nabla v$. By~\eqref{e.upd.Psi} and~\eqref{e.upd.piece}, $\nabla\cdot\a_n^Z\nabla v=0$ in the pieces, so we may test the equation of~$v$ with~$\widetilde v$ instead. Using also~$-\sigma_n\nabla\cdot\mathbf F=\mu$, we get
\begin{equation*}
\int\nabla v\cdot\a_n^Z\nabla v=\int\mu\,\widetilde v-\int\a_n^Z\bigl(\mathbf V^\natural+\nabla\Psi^1\bigr)\cdot\nabla\widetilde v=-\int_{B_{6s_{\nu+1}}(z_0)\setminus H(3.2)}\Bigl(\a_n^Z\bigl(\mathbf V^\natural+\nabla\Psi^1\bigr)-\sigma_n\mathbf F\Bigr)\cdot\nabla\widetilde v\,.
\end{equation*}
By~\eqref{e.upd.expand}, the field in the last integral is
\begin{multline*}
\sum_W\pi_W\bigl(\a_n^Z\nabla u_{W,p_W}-\sigma_np_W\bigr)+\bigl(\a_n^Z-\sigma_n\Id\bigr)\Bigl(\mathbf F-\sum_W\pi_Wp_W\Bigr)
\\
+\a_n^Z\Bigl(\sum_W\bigl(u_{W,p_W}-(p_W\cdot y)^\natural\bigr)\nabla\pi_W+R_{\Psi^0}+\nabla(\Psi^1-\Psi^0)\Bigr)\,.
\end{multline*}
The second and the third terms are bounded in~$L^2$ of the trial ball, off~$H(3.2)$, by~$C\Lambda_n^2r^{-\tau/5}s_{\nu+1}^{1-\nf d2}$, as in Step~3 and by~\eqref{e.upd.local}; the second vanishes on the mask.

In the first term we write~$\pi_W\nabla\widetilde v=\nabla(\pi_W(\widetilde v-(\widetilde v)_{\nf74W}))-(\widetilde v-(\widetilde v)_{\nf74W})\nabla\pi_W$, with the mean of~$\widetilde v$ over~$\nf74W$. The first part contributes nothing, as~$\a_n^Z\nabla u_{W,p_W}-\sigma_np_W$ is divergence-free in~$2W$. In the second we replace~$\a_n^Z\nabla u_{W,p_W}$ by the current~$\widetilde{\mathbf q}_{W,p_W}$, by Lemma~\ref{l.flattening}(ii), as~$\widetilde v$ is constant on each sampling ball (Proposition~\ref{p.fill}(ii)(b)). Then~\eqref{e.upd.H2}, for the field~$(\widetilde v-(\widetilde v)_{\nf74W})\nabla\pi_W$, and Poincar\'e's inequality on~$\nf74W$ bound it by~$Cr^{-\tau/5}|p_W|\,|W|^{\nf12}\|\nabla\widetilde v\|_{L^2(\nf74W)}$. Summing over~$W$ gives
\begin{equation}
\label{e.upd.energyv}
\int\nabla v\cdot\a_n^Z\nabla v\leq\bigl(\Lambda_n^4\,r^{-\tau/5}\,s_{\nu+1}^{1-\nf d2}\bigr)^2\,.
\end{equation}

\smallskip

\emph{Step 5.} We pair with~$\mathbf f_\nu$. This field vanishes on the holes, and outside the holes~$|\nabla v|^2\leq2\,\nabla v\cdot\a_n^Z\nabla v$. So~\eqref{e.upd.local}, \eqref{e.upd.energyv} and~\eqref{e.upd.trivial} give
\begin{equation*}
\Bigl|\int\mathbf f_\nu\cdot\bigl(\mathbf V^\natural+\nabla\Psi\bigr)-\int\mathbf f_\nu\cdot\bigl(\mathbf V^\natural+\nabla\Psi^0\bigr)\Bigr|\leq C\Lambda_n^4\,r^{-\tau/5}\,\ell_\nu\,\varpi_\nu\,.
\end{equation*}
In the second integral we insert~\eqref{e.upd.expand}. By the bounds of Step~3, all its terms except~$\sum_{W\in\mathcal S'}\int\pi_W\mathbf f_\nu\cdot\nabla u_{W,p_W}$ contribute at most~$Cr^{-\tau/5}\ell_\nu\varpi_\nu$. In this sum, $\mathbf f_\nu$ vanishes on the cells in the mask, every clean cell of~$\mathcal S_{z_0}$ passes its cell test, by~\eqref{e.upd.incoming}, so that its term is~$p_W\cdot Y_W$, and the masses of the other cells vanish. So the sum is~$\langle\mathbf F,Y\rangle_{z_0}$, and~\eqref{e.upd.compare2} follows, because~$C\Lambda_n^4r^{-\tau/5}\leq\nf12r^{-\tau/6}$.
\end{proof}

\begin{lemma}[The gain of a substep]
\label{l.upd.substep}
Assume~$\cG_{n+1}(z)$, let~$\nu<\nsub$, and assume the incoming bound~\eqref{e.upd.incoming}. Then no trial~$\phi^*_{z'}$ with~$|z'-z|_\infty\leq\nf12R_\nu+2.7s_{\nu+1}$ is discarded, and
\begin{equation*}
s_{\nu+1}\,\|\mathbf f_{\nu+1}\|_{\L^{2d}(Q)}\leq\varpi_{\nu+1}\quad\mbox{for every cube }Q\subseteq z+R_\nu\cu_0\mbox{ of side length }s_{\nu+1}\,.
\end{equation*}
\end{lemma}

\begin{proof}
The field~$\mathbf g_\nu$ is made of differences of trials and of one averaged current. Lemma~\ref{l.upd.homog} expresses both through cell masses, which the substep test bounds; the heart of the proof is Step~2. All the centers~$z'$ below satisfy~$|z'-z|_\infty\leq\nf12R_\nu+2.7s_{\nu+1}$. By~\eqref{e.upd.windows}, the trial ball~$B_{6s_{\nu+1}}(z')$ then lies in~$z+R_{\nu-1}\cu_0$ at distance at least~$s_{\nu+1}/2$ from its boundary, so Lemma~\ref{l.upd.homog} applies at~$z'$.

\smallskip

\emph{Step 1.} No trial is discarded: $\vartheta_{z'}=1$. By~\eqref{e.upd.incoming}, $s_{\nu+1}\|\mathbf f_\nu\|_{\L^{2d}(B_{6s_{\nu+1}}(z'))}\leq2\ell_\nu\varpi_\nu$. By~\eqref{e.upd.apriori}, the left side of~\eqref{e.upd.cap} is at most~$2(C_{\eqref{e.upd.apriori}}+1)\ell_\nu\varpi_\nu\leq C_{\eqref{e.upd.cap}}L^{1/\nsub}\eps_nL^{-\nf54}$, as~$\varpi_\nu\leq\varpi_0=2\eps_nL^{-\nf54}$ and~$\ell_\nu\leq3L^{1/\nsub}$.

\smallskip

\emph{Step 2.} Differences of trials are small. Let~$z_0\in\Zd\cap(z+(R_\nu+1.2s_{\nu+1})\cu_0)$ and~$z'\in\Zd$ with~$|z'-z_0|\leq2.1s_{\nu+1}$, and~$u\coloneqq\phi_{z'}-\phi_{z_0}$. By Step~1, $\nabla\cdot(\a_n^{Z,t}\nabla u)=0$ in~$B_{3s_{\nu+1}}(z_0)$. We show
\begin{equation}
\label{e.upd.overlap}
\|u\|_{L^\infty(B_{1.5s_{\nu+1}}(z_0))}+s_{\nu+1}\,\|\indc_{V_\ext}\nabla u\|_{\L^{4d}(B_{1.5s_{\nu+1}}(z_0))}\leq Cr^{0.99\delta_1}\,\ell_\nu^{-\nf12}\,\varpi_\nu\,.
\end{equation}

We first bound~$u$ in a weak norm, by duality. Let~$\varphi$ vanish on~$H(3.6)$, with norm at most one in~$\L^{2d}(B_{2s_{\nu+1}}(z_0))$. The pair~$(\varphi/|B_{2s_{\nu+1}}|,0)$ is of the first kind for~$z_0$ and~$z'$, so Lemma~\ref{l.upd.homog} gives
\begin{equation*}
\Bigl|\fint_{B_{2s_{\nu+1}}(z_0)}\varphi\,u+\sigma_n^{-1}\fint_{B_{2s_{\nu+1}}(z_0)}\varphi(x)\Bigl[\langle\nabla G_{z'}(\cdot,x),Y\rangle_{z'}-\langle\nabla G_{z_0}(\cdot,x),Y\rangle_{z_0}\Bigr]dx\Bigr|\leq2r^{-\tau/6}\,\ell_\nu\,\varpi_\nu\,.
\end{equation*}
For~$x$ on the lattice of the test~\eqref{e.substep.tests}, the bracket is at most the right side of~\eqref{e.substep.tests} in absolute value, by the substep test, which holds on~$\cG_{n+1}(z)$. Every~$x\in B_{2s_{\nu+1}}(z_0)$ is within distance~$Cs_{\nu+1}/\ell_\nu^2$ of such a point, and by~\eqref{e.upd.weights} and~\eqref{e.upd.mass} the bracket changes between the two by at most~$Cs_{\nu+1}^{-d}\cdot(s_{\nu+1}/\ell_\nu^2)\cdot s_{\nu+1}^d\varpi_\nu/s_\nu=C\ell_\nu^{-1}\varpi_\nu$. As~$r^{-\tau/6}\ell_\nu^{\nf32}\leq1$, we conclude that
\begin{equation}
\label{e.upd.weak}
\bigl\|\indc_{B_{2s_{\nu+1}}(z_0)\setminus H(3.6)}\,u\bigr\|_{\L^{(2d)'}(B_{2s_{\nu+1}}(z_0))}\leq Cr^{0.99\delta_1}\,\ell_\nu^{-\nf12}\,\varpi_\nu\,.
\end{equation}

We pass from this weak norm to the supremum by an interior estimate. Let~$B_a(y)\subseteq B_{2s_{\nu+1}}(z_0)$ with~$a\geq s_\nu$. Testing the equation of~$u$ with~$\zeta^2u$, for a cutoff~$\zeta$ of the form~\eqref{e.upd.cutoff} which collapses the balls~$\overline B_{4\hat r_\beta}(x_\beta)$, bounds the energy of~$u$ in~$B_{a/4}(y)$ outside the removed set. Then Theorem~\ref{t.gradient}(i), the extension of Proposition~\ref{p.extension}(ii) and Morrey's inequality give
\begin{equation*}
\sup_{B_{a/9}(y)\setminus\mathcal K(\cH_n)}|u|\leq C\,\bigl\|\indc_{B_{2s_{\nu+1}}(z_0)\setminus H(3.6)}\,u\bigr\|_{\L^2(B_a(y))}\,,
\end{equation*}
and the maximum principle extends it to the components of~$\mathcal K(\cH_n)$, much smaller than~$a$. Interpolating~$L^2$ between~$L^{(2d)'}$ and~$L^\infty$ and using~\eqref{e.upd.weak}, we get, for~$1.6\leq\varrho<\varrho'\leq2$ with~$(\varrho'-\varrho)s_{\nu+1}\geq2s_\nu$,
\begin{equation*}
\sup_{B_{\varrho s_{\nu+1}}(z_0)}|u|\leq\tfrac12\sup_{B_{\varrho's_{\nu+1}}(z_0)}|u|+C(\varrho'-\varrho)^{\nf12-d}\,r^{0.99\delta_1}\,\ell_\nu^{-\nf12}\,\varpi_\nu\,.
\end{equation*}
We iterate along radii increasing from~$1.6$ to~$2$, with increments in geometric progression. The restriction on~$\varrho'-\varrho$ allows~$2\log_2(1+\ell_\nu)$ steps, after which the factor in front of the supremum of~$|u|$ over~$B_{2s_{\nu+1}}(z_0)$, which is at most~$C\ell_\nu\varpi_\nu$, is at most~$\ell_\nu^{-2}$. This bounds~$u$ on~$B_{1.6s_{\nu+1}}(z_0)$ by the right side of~\eqref{e.upd.overlap}, and the bound on~$\nabla u$ follows from the same estimate at the scale~$a=s_{\nu+1}/10$.

\smallskip

\emph{Step 3.} Differences of currents are small. Let~$z''\in\Zd$ with~$|z''-z_0|\leq2.1s_{\nu+1}$; by Step~2, $\phi_{z''}-\phi_{z_0}$ satisfies~\eqref{e.upd.overlap}. Every component of~$\mathcal K(\cH_n)$ whose annulus meets~$B_{1.1s_{\nu+1}}(z_0)$ belongs to~$I_{z''}\cap I_{z_0}$. So on this ball, by~\eqref{e.upd.flat}, $\mathbf q_{z''}^\natural-\mathbf q_{z_0}^\natural$ is~$\Pi\,\a_n^{Z,t}\nabla(\phi_{z''}-\phi_{z_0})$ minus the lifts of~$\nabla\omega_i\cdot\a_n^{Z,t}\nabla(\phi_{z''}-\phi_{z_0})$. By Proposition~\ref{p.clearing}(i), summed over the disjoint annuli of each generation, and~\eqref{e.upd.overlap},
\begin{equation}
\label{e.upd.currents}
s_{\nu+1}\,\|\mathbf q_{z''}^\natural-\mathbf q_{z_0}^\natural\|_{\L^{4d}(B_{1.1s_{\nu+1}}(z_0))}\leq C(1+n)\,r^{0.99\delta_1}\,\ell_\nu^{-\nf12}\,\varpi_\nu\,.
\end{equation}

\smallskip

\emph{Step 4.} We bound the glued field~$\mathbf g_\nu$. Let~$x\in z+(R_\nu+s_{\nu+1})\cu_0$, let~$x'$ be the point nearest to~$x$ on the lattice of the test~\eqref{e.substep.tests2}, and let~$z_0$ be the integer point nearest to~$x'$. Then~$z_0\in z+(R_\nu+1.2s_{\nu+1})\cu_0$ and~$B_{s_{\nu+1}}(x)\subseteq B_{1.1s_{\nu+1}}(z_0)$, and every~$z''$ for which~$\eta_{z''}$ does not vanish on~$B_{s_{\nu+1}}(x)$ satisfies~$|z''-z_0|\leq2.1s_{\nu+1}$.

Since~$\sum_{z''}\nabla\eta_{z''}=0$ and the currents are divergence-free, we may subtract~$\phi_{z_0}$ from the trials and~$\mathbf q_{z_0}^\natural$ from the currents in the three terms of the definition~\eqref{e.upd.gdef} of~$\mathbf g_\nu$ on~$B_{s_{\nu+1}}(x)$, as in Subsection~\ref{ss.ideas.gain}, except for one term~$\Phi_\nu*\mathbf q_{z_0}^\natural$. By~\eqref{e.upd.overlap}, \eqref{e.upd.currents} and the kernel bounds~$s_{\nu+1}\|\Phi_\nu\|_{L^{(4d)'}}+\|\nabla K_\nu\|_{L^{(4d)'}}\leq Cs_{\nu+1}^{\nf34}$, the terms with differences are bounded at~$x$ by~$C(1+n)r^{0.99\delta_1}\ell_\nu^{-\nf12}\varpi_\nu/s_{\nu+1}$.

The remaining term pairs with a test pair of the second kind: for~$i\leq d$, the number~$s_{\nu+1}\,e_i\cdot(\Phi_\nu*\mathbf q_{z_0}^\natural)(x)$ is the integral of~$\mathbf V\cdot\mathbf q_{z_0}^\natural$ for the pair~$(0,\mathbf V)$ with~$\mathbf V=s_{\nu+1}\Phi_\nu(x-\cdot)\,e_i$, whose field is~$\mathbf F_{z_0,x,i}$. Lemma~\ref{l.upd.homog}, then~\eqref{e.upd.weights} and~\eqref{e.upd.mass} to pass from~$x$ to~$x'$, and the test at~$x'$ give
\begin{equation*}
s_{\nu+1}\,\bigl|e_i\cdot\bigl(\Phi_\nu*\mathbf q_{z_0}^\natural\bigr)(x)\bigr|\leq\bigl|\langle\mathbf F_{z_0,x',i},Y\rangle_{z_0}\bigr|+C\ell_\nu^{-1}\varpi_\nu+r^{-\tau/6}\,\ell_\nu\,\varpi_\nu\leq Cr^{0.99\delta_1}\,\ell_\nu^{-\nf12}\,\varpi_\nu\,.
\end{equation*}
Hence
\begin{equation}
\label{e.upd.g}
s_{\nu+1}\,\|\mathbf g_\nu\|_{L^\infty(z+(R_\nu+s_{\nu+1})\cu_0)}\leq C(1+n)\,r^{0.99\delta_1}\,\ell_\nu^{-\nf12}\,\varpi_\nu\,.
\end{equation}

\smallskip

\emph{Step 5.} We bound the new field~$\mathbf f_{\nu+1}$. By Step~1, $\sum_{z''}\eta_{z''}\vartheta_{z''}=1$ on~$z+(R_\nu+s_{\nu+1})\cu_0$, so~\eqref{e.upd.fnext} reduces there to~$\mathbf g_\nu+\sum_D\ee_{\nu,D}$ off the mask and the holes. Let~$Q\subseteq z+R_\nu\cu_0$ be a cube of side length~$s_{\nu+1}$. The error fields~$\ee_{\nu,D}$ which do not vanish on~$Q$ belong to holes in~$2Q$. By~\eqref{e.patch.errbd} and the disjointness of the balls~$B_{1.65r_D}(x_D)$ in each generation,
\begin{equation*}
\Bigl\|\sum_D\ee_{\nu,D}\Bigr\|_{L^{2d}(Q)}\leq Cn\Lambda_n\,r^{2\delta_1}\,\|\mathbf g_\nu\|_{L^{2d}(2Q)}\,.
\end{equation*}
With~\eqref{e.upd.g}, we get~$s_{\nu+1}\|\mathbf f_{\nu+1}\|_{\L^{2d}(Q)}\leq C(1+n)^2\Lambda_n\,r^{2.99\delta_1}\,\ell_\nu^{-\nf12}\varpi_\nu\leq\varpi_{\nu+1}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.update}\textup{(c)}]
Assume~$\cG_{n+1}(z)$.
\emph{Step 1.} We bound the residual which the substeps leave. The incoming bound~\eqref{e.upd.incoming} holds for~$\nu=0$. Indeed, let~$Q\subseteq z+R_{-1}\cu_0$ be a cube of side length~$r$, and let~$w$ be an integer point nearest to its center. If~$\cG_n(w)$ holds, then~$Q\subseteq w+4r\cu_0$ and~(\textbf{H4})(b) gives~$r\|\mathbf f_0\|_{\L^{2d}(Q)}\leq\eps_nL^{-\nf54}$, because the complement of the mask and the holes does not meet the pending material, by~\ref{i.upd.pending}. Otherwise~$Q\subseteq B_{b_n}(w)\subseteq\cP_n^-$ by~\ref{i.upd.sites}, and~$\mathbf f_0=0$ on~$Q$. So~$\nsub$ applications of Lemma~\ref{l.upd.substep} give, for every cube~$W\subseteq z+34T\cu_0$ of side length~$T$,
\begin{equation}
\label{e.upd.fnsub}
T\,\|\mathbf f_{\nsub}\|_{\L^{2d}(W)}\leq\varpi_{\nsub}=2\,r^{4\nsub\delta_1}L^{-\nf12}\,\eps_nL^{-\nf54}\leq2\,\eps_nL^{-1.7}\,,
\end{equation}
by~\eqref{e.upd.tol} and because~$r^{4\nsub\delta_1}=r^{\tau/50}\leq L^{0.04}$ by the choice of~$\delta_1$.

\smallskip

\emph{Step 2.} We treat the holes. Let~$D$ be a hole which meets~$z+34T\cu_0$ and misses the mask. It is selected, by~\ref{i.upd.selected}. It also passes. Indeed, $D$ meets at most~$2^d$ cubes~$Q$ of side length~$r$ of the grid~$z+r\Zd$, and~$|D|\geq cr_D^d$, so the increment event~$\mathcal I_n(z)$ and the bound~$\rho_n\leq r^{\delta_1}$ on~$D$ give
\begin{equation*}
r^{2\delta_1}\,r_D\,\|\rho_n(\b_{m_{n+1}}-\b_{m_n})\|_{\L^{2d}(D)}\leq Cr^{3\delta_1}\,r_D\Bigl(\frac r{r_D}\Bigr)^{\nf12}\max_Q\|\b_{m_{n+1}}-\b_{m_n}\|_{\L^{2d}(Q)}\leq C\eta\,r^{1-\alpha+5\delta_1}\,,
\end{equation*}
which is less than the right side of~\eqref{e.upd.pass}, as~$\alpha-1\geq16\tau$. By~(b), $\ee'_{n+1}=0$ a.e.\ on~$D$. As a hole which meets the mask lies in it, $\indc_{\Rd\setminus\cP_n^-}\ee'_{n+1}$ vanishes a.e.\ on every hole which meets~$z+34T\cu_0$.

\smallskip

\emph{Step 3.} We bound the residual off the mask and the holes. Let~$W\subseteq z+34T\cu_0$ be a cube of side length~$T$. By~\eqref{e.upd.final} and~\eqref{e.upd.lin}, off the mask and the holes~$\ee'_{n+1}$ is~$\mathfrak h_{\rm tot}$ times the three terms of~\eqref{e.upd.lin}, plus the errors~$\mathfrak h_{>D}\,\ee'_D$ of the passing holes; and~$\mathfrak h_{\rm tot}$, $\chi_{\rm lin}$, $\rho_n$ are at most~$2$ there.

The first term is bounded by~\eqref{e.upd.fnsub}. For the second, the bound of Step~1 on the cubes of side length~$r$ gives~$T\|\mathbf f_0\|_{\L^{2d}(W)}\leq2\eps_nL^{-\nf14}$, and~$|\chi_{\rm lin}-1|\leq\Lambda_nr^{-\delta_1}M_g$ by~\eqref{e.upd.linbd}. For the third, the increment event gives~$T\|\b_{m_{n+1}}-\b_{m_n}\|_{\L^{2d}(W+B_{2r})}\leq C\eta\,Lr^{1-\alpha+2\delta_1}$ on the~$2r$-neighborhood~$W+B_{2r}$ of~$W$. It contains the passing holes whose errors do not vanish on~$W$, and Lemma~\ref{l.patch}(b), with~$\rho\leq2r^{\delta_1}$ on these holes and the disjointness of the balls~$B_{1.65r_D}(x_D)$ in each generation, gives
\begin{equation*}
T\,\Bigl\|\sum_D\mathfrak h_{>D}\,\ee'_D\Bigr\|_{\L^{2d}(W)}\leq Cn\Lambda_n\,r^{3\delta_1}\,T\,\|\b_{m_{n+1}}-\b_{m_n}\|_{\L^{2d}(W+B_{2r})}\,.
\end{equation*}
Altogether, the norm of~$T\,\ee'_{n+1}$ in~$\L^{2d}(W)$, off the mask and the holes, is at most
\begin{equation*}
C\eps_nL^{-1.7}+C\Lambda_n\,r^{-\delta_1}M_g\,\eps_nL^{-\nf14}+C\Lambda_n^2\,\eta\,Lr^{1-\alpha+5\delta_1}\leq\tfrac18\,\eps_nL^{-\nf54-1.7\tau}\,,
\end{equation*}
where the second term is small as~$r^{-\delta_1}M_g\leq L^{-2}$, and the third as~$\alpha-1\geq16\tau$. As~$\eps_{n+1}=\eps_nL^{-\tau}$ and~$L_{n+1}\leq3L^{1+\tau/2}$, the right side is at most~$\nf12\eps_{n+1}L_{n+1}^{-\nf54}$. With Step~2, this is~(c).
\end{proof}

\section{Gauge sensitivity and the excess at the next stage}
\label{s.energy}

This section proves Proposition~\ref{p.energy}, which is clause~(\textbf{H4})(a) of the induction hypothesis at stage~$n+1$; the idea of the proof is explained in Subsection~\ref{ss.prop.energy}. The proof rests on Lemma~\ref{l.S}, which bounds the difference of the coarse-grained matrices of two coefficient fields on a cube which are related by a change of gauge off a closed set~$F$, in terms of the volume fraction of~$F$, of the difference of the two fields away from~$F$ and from the holes, and of the residual of the change of gauge.

\subsection{Gauge sensitivity of the cube energy}
\label{ss.en.S}

\begin{lemma}[Gauge sensitivity of the cube energy]
\label{l.S}
Let~$Q$ be an open cube, $\sigma>0$, and let~$\a_+$ and~$\a_-$ be coefficient fields on~$Q$ as in Definition~\ref{d.cg}. Let~$F\subseteq\overline Q$ be a closed set, with the volume fraction
\begin{equation*}
\omega_F\coloneqq\frac{|F|}{|Q|}\,.
\end{equation*}
Let~$I$ be a finite set of labels of a hierarchy which is admissible at stage~$n$, divided into a set~$I_{\rm m}$ of \emph{marked} labels and a set~$I_{\rm u}$ of \emph{unmarked} labels. Assume the following.
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item \emph{Marked and unmarked labels.} For every label~$\beta\in I$, the ball~$\overline B_{9\hat r_\beta}(x_\beta)$ lies in~$F\cap Q$ if~$\beta$ is marked, and in~$Q\setminus F$ if~$\beta$ is unmarked.

\item \emph{Bounds off the holes.} There are a constant~$M\geq1$ and closed sets~$K_\pm\subseteq\bigcup_{\beta\in I}\overline B_{6\hat r_\beta}(x_\beta)$ such that~$|\a_\pm|\leq2$ on~$Q\setminus K_\pm$, $\bfA(Q;\a_\pm)\leq M\,\mathbf B_\sigma$ and, for every~$P\in\R^{2d}$, the potentials~$u_\pm$ and~$v_\pm$ which Lemma~\ref{l.cg}(a) gives for the minimizer for~$(Q,\a_\pm)$ at~$P$ satisfy
\begin{equation*}
\bigl\|\indc_{Q\setminus K_\pm}\bigl(|\nabla u_\pm|+|\nabla v_\pm|\bigr)\bigr\|_{\L^{4d}(Q)}\leq M\,\bigl(P\cdot\mathbf B_\sigma P\bigr)^{\nf12}\,.
\end{equation*}

\item \emph{A change of gauge off~$F$.} The symmetric parts of~$\a_+$ and of~$\a_-$ are at least~$\lambda_*\Id$ on~$Q\setminus F$, for some~$\lambda_*\in(0,1]$. There are a positive function~$\chi$ and a skew-symmetric field~$\jj$ in~$W^{1,2d}_{\rm loc}(Q\setminus F)$ such that
\begin{equation*}
\a_+=\chi\a_--\jj\quad\mbox{on }Q\setminus F\,,
\end{equation*}
and the fields~$G\coloneqq\a_-^t\nabla\chi-\nabla\cdot\jj$ and~$G/\chi$ belong to~$L^d(Q\setminus F)$.
\end{enumerate}
Then, for every~$P\in\R^{2d}$,
\begin{multline}
\label{e.lemmaS}
\bigl|P\cdot\bigl(\bfA(Q;\a_+)-\bfA(Q;\a_-)\bigr)P\bigr|
\leq\Lambda_nM^2\Bigl[\omega_F^{1-\frac1{2d}}+\bigl\|\indc_{Q\setminus(F\cup\bigcup_{\beta\in I_{\rm u}}\overline B_{6\hat r_\beta}(x_\beta))}(\a_+-\a_-)\bigr\|_{\L^{\frac{2d}{2d-1}}(Q)}
\\
+\lambda_*^{-1}\bigl(\|G\|_{L^d(Q\setminus F)}+\|G/\chi\|_{L^d(Q\setminus F)}\bigr)\Bigr]\,P\cdot\mathbf B_\sigma P\,.
\end{multline}
\end{lemma}

\begin{proof}
We test each minimizer with a modification of the other one which vanishes near the marked labels, and off~$F$ we split each adjoint potential into a part which is constant near each unmarked label and a part which is supported near these labels. The heart of the proof is Step~5: the second part sees the difference~$\a_+-\a_-$ only through the residuals~$G$ and~$G/\chi$.

By homogeneity we may assume that~$P\cdot\mathbf B_\sigma P=1$. Let~$Z^\pm$ be the minimizers for~$(Q,\a_\pm)$ at~$P=(p,q)$, with the potentials~$u_\pm$ and~$v_\pm$. For a field~$\mathbf c$ as in Definition~\ref{d.cg}, the minimizer~$Z$, written in terms of its potentials~$u$ and~$v$ as in~\eqref{e.cg.minimizer}, satisfies
\begin{equation}
\label{e.S.AZ}
\bfA_{\mathbf c}Z=\bigl(\mathbf c\nabla u+\mathbf c^t\nabla v,\ \nabla u-\nabla v\bigr)\,,
\end{equation}
by the block form~\eqref{e.cg.block}, and hence
\begin{equation}
\label{e.S.ZAZ}
Z\cdot\bfA_{\mathbf c}Z=2\,\nabla u\cdot\s_{\mathbf c}\nabla u+2\,\nabla v\cdot\s_{\mathbf c}\nabla v\,.
\end{equation}
The sets~$K_\pm$ of~(S2) lie in the balls~$\overline B_{6\hat r_\beta}(x_\beta)$ of the labels of~$I$. Off these balls, therefore, $|\a_\pm|\leq2$ and
\begin{equation}
\label{e.S.ext}
\bigl\|\indc_{Q\setminus\bigcup_{\beta\in I}\overline B_{6\hat r_\beta}(x_\beta)}\bigl(|\nabla u_\pm|+|\nabla v_\pm|\bigr)\bigr\|_{\L^{4d}(Q)}\leq M\,.
\end{equation}
By~(S1), the balls of the marked labels lie in~$F$ and those of the unmarked labels lie in~$Q\setminus F$. Moreover, $P\cdot\bfA(Q;\a_\pm)P\leq M$ by~(S2). With~\eqref{e.S.ZAZ} and the lower bound of~(S3) for the symmetric parts, this gives
\begin{equation}
\label{e.S.energy}
\|\nabla u_\pm\|_{L^2(Q\setminus F)}+\|\nabla v_\pm\|_{L^2(Q\setminus F)}\leq\Bigl(\frac M{\lambda_*}\Bigr)^{\!\nf12}|Q|^{\nf12}\,.
\end{equation}

\smallskip

\emph{Step 1.} We show that, for all fields~$X^+$ and~$X^-$ which are admissible at~$P$,
\begin{equation}
\label{e.S.diff}
P\cdot\bigl(\bfA(Q;\a_+)-\bfA(Q;\a_-)\bigr)P=\fint_Q\bigl(\bfA_{\a_+}Z^+\cdot X^--\bfA_{\a_-}Z^-\cdot X^+\bigr)\,,
\end{equation}
and that, almost everywhere in~$Q$,
\begin{equation}
\label{e.S.mixed}
\bfA_{\a_+}Z^+\cdot Z^--\bfA_{\a_-}Z^-\cdot Z^+=2\,\nabla v_-\cdot(\a_+-\a_-)\nabla u_++2\,\nabla v_+\cdot(\a_+-\a_-)\nabla u_-\,.
\end{equation}
Indeed, the first variation~\eqref{e.cg.firstvar} of the energy at~$Z^+$ vanishes in the direction~$X^--Z^+$; exchanging the signs and subtracting, we get~\eqref{e.S.diff}. For~\eqref{e.S.mixed} we insert~\eqref{e.S.AZ}. The terms with two of the gradients~$\nabla u_\pm$, and those with two of the gradients~$\nabla v_\pm$, are symmetric under the exchange of the signs and cancel, and the mixed terms remain.

\smallskip

\emph{Step 2.} We localize the fills of Proposition~\ref{p.fill}(i). Let~$\mathcal J$ be one of the sets~$I_{\rm m}$ and~$I_{\rm u}$, and let~$E\subseteq Q$ be a set which contains the balls~$\overline B_{9\hat r_\beta}(x_\beta)$ of the labels of~$\mathcal J$. Then the proposition applies in the cube~$Q$ to these labels, and we show that its maps~$L_{\mathcal J}$ and~$L_{\mathcal J}^*$ satisfy~$L_{\mathcal J}Y=L_{\mathcal J}^*Y=Y$ on~$Q\setminus E$ and
\begin{equation}
\label{e.S.fill}
\bigl\|\indc_EL_{\mathcal J}Y\bigr\|_{\L^{4d}(Q)}+\bigl\|\indc_EL_{\mathcal J}^*Y\bigr\|_{\L^{4d}(Q)}\leq C^{n+1}\bigl\|\indc_{E\setminus\bigcup_{\beta\in\mathcal J}B_{6\hat r_\beta}(x_\beta)}Y\bigr\|_{\L^{4d}(Q)}
\end{equation}
for every~$Y\in L^{4d}(Q;\Rd)$. Indeed, the two maps act separately on each connected component of the union of the balls~$B_{9\hat r_\beta}(x_\beta)$. So, by Proposition~\ref{p.fill}(i)(b), and by duality for~$L_{\mathcal J}^*$, they fix every field which vanishes on these balls, and they annihilate every field which vanishes outside the balls~$B_{6\hat r_\beta}(x_\beta)$. Consequently the first assertion holds, and on~$E$ both fields depend on~$Y$ only through its restriction to~$E$ off the smaller balls; the bound~\eqref{e.S.fill} then follows from Proposition~\ref{p.fill}(i)(c).

\smallskip

\emph{Step 3.} We choose the test fields and bound the part over~$F$. With the maps of Step~2 for the marked labels, let
\begin{equation*}
\widetilde Z^\pm\coloneqq\bigl(L_{I_{\rm m}}Z^\pm_1,\ L_{I_{\rm m}}^*Z^\pm_2\bigr)\,.
\end{equation*}
These fields are admissible at~$P$, by Proposition~\ref{p.fill}(i)(a) for the first component, which is a gradient, and by~(d) for the second. They vanish on the balls~$B_{6\hat r_\beta}(x_\beta)$ of the marked labels, by~(b), and they are equal to~$Z^\pm$ on~$Q\setminus F$, by Step~2 with~$E=F\cap Q$. We insert them in~\eqref{e.S.diff} and use~\eqref{e.S.mixed} on~$Q\setminus F$. The result is
\begin{multline}
\label{e.S.split}
P\cdot\bigl(\bfA(Q;\a_+)-\bfA(Q;\a_-)\bigr)P
=\frac1{|Q|}\int_F\bigl(\bfA_{\a_+}Z^+\cdot\widetilde Z^--\bfA_{\a_-}Z^-\cdot\widetilde Z^+\bigr)
\\
+\frac2{|Q|}\int_{Q\setminus F}\Bigl(\nabla v_-\cdot(\a_+-\a_-)\nabla u_++\nabla v_+\cdot(\a_+-\a_-)\nabla u_-\Bigr)\,.
\end{multline}
Where~$|\a_\pm|\leq2$, both~$|Z^\pm|$ and~$|\bfA_{\a_\pm}Z^\pm|$ are at most~$3(|\nabla u_\pm|+|\nabla v_\pm|)$, by~\eqref{e.cg.minimizer} and~\eqref{e.S.AZ}. So H\"older's inequality with the exponents~$\nf{2d}{(2d-1)}$, $4d$ and~$4d$ on the part of~$F$ off the balls of the marked labels, then~\eqref{e.S.fill} for~$\widetilde Z^\mp$ and~\eqref{e.S.ext}, give
\begin{multline*}
\frac1{|Q|}\int_F\bigl|\bfA_{\a_\pm}Z^\pm\bigr|\,\bigl|\widetilde Z^\mp\bigr|
\leq\omega_F^{1-\frac1{2d}}\,\bigl\|\indc_{F\setminus\bigcup_{\beta\in I_{\rm m}}B_{6\hat r_\beta}(x_\beta)}\bfA_{\a_\pm}Z^\pm\bigr\|_{\L^{4d}(Q)}\bigl\|\indc_F\widetilde Z^\mp\bigr\|_{\L^{4d}(Q)}
\\
\leq C^{n+1}M^2\,\omega_F^{1-\frac1{2d}}\,.
\end{multline*}

\smallskip

\emph{Step 4.} We split the adjoint potentials near the unmarked labels. Let~$S_{\rm u}$ be the map~$S_{\mathcal J}$ of Proposition~\ref{p.fill}(i) for these labels. By part~(a) of that proposition, the function~$v_\pm-S_{\rm u}v_\pm$ belongs to~$H^1_0(Q)$ and vanishes outside the balls~$\overline B_{8\hat r_\beta}(x_\beta)$ of the unmarked labels, whose union is a compact subset of~$Q\setminus F$. The gradient~$\nabla S_{\rm u}v_\pm=L_{I_{\rm u}}\nabla v_\pm$ vanishes on the balls~$B_{6\hat r_\beta}(x_\beta)$ of these labels and, by~\eqref{e.S.fill} with~$E=Q\setminus F$ and~\eqref{e.S.ext},
\begin{equation}
\label{e.S.V}
\bigl\|\indc_{Q\setminus F}\nabla S_{\rm u}v_\pm\bigr\|_{\L^{4d}(Q)}\leq C^{n+1}M\,.
\end{equation}
Sobolev's inequality in~$H^1_0(Q)$, the energy bound~\eqref{e.S.energy} and~\eqref{e.S.V} therefore give
\begin{equation}
\label{e.S.w}
\|v_\pm-S_{\rm u}v_\pm\|_{L^{\frac{2d}{d-2}}(Q)}\leq C\,\|\nabla v_\pm-\nabla S_{\rm u}v_\pm\|_{L^2(Q\setminus F)}\leq C^{n+1}M\,\lambda_*^{-\nf12}\,|Q|^{\nf12}\,.
\end{equation}

\smallskip

\emph{Step 5.} We show that, for every~$w\in H^1_0(Q)$ which vanishes outside a compact subset of~$Q\setminus F$,
\begin{equation}
\label{e.S.gauge}
\int_{Q\setminus F}\nabla w\cdot(\a_+-\a_-)\nabla u_-=-\int_{Q\setminus F}w\,G\cdot\nabla u_-
\end{equation}
and
\begin{equation}
\label{e.S.gauge.inv}
\int_{Q\setminus F}\nabla w\cdot(\a_+-\a_-)\nabla u_+=-\int_{Q\setminus F}w\,\frac G\chi\cdot\nabla u_+\,.
\end{equation}
By Lemma~\ref{l.gauge}(i) in the open set~$Q\setminus F$, for the field~$\a_-$, the pair~$(\chi,\jj)$ and no drift, and by the equation of~$u_-$ in~$Q$, we have~$\nabla\cdot\bigl((\a_+-\a_-)\nabla u_-\bigr)=G\cdot\nabla u_-$ in~$Q\setminus F$, which is~\eqref{e.S.gauge} for~$w\in C^\infty_c(Q\setminus F)$. For~\eqref{e.S.gauge.inv} we exchange the roles of the two fields. Since~$\chi$ is continuous and positive, $\a_-=\chi^{-1}\a_++\chi^{-1}\jj$ is a change of gauge with the pair~$(\chi^{-1},-\chi^{-1}\jj)$, and by Lemma~\ref{l.gauge}(ii) its residual is
\begin{equation*}
\a_+^t\nabla\chi^{-1}+\nabla\cdot\bigl(\chi^{-1}\jj\bigr)=-\frac G\chi\,.
\end{equation*}
The same argument, with~$u_+$ in place of~$u_-$, gives~\eqref{e.S.gauge.inv} for~$w\in C^\infty_c(Q\setminus F)$; the residual and the difference of the two fields have both changed their signs. The two identities extend to the functions~$w$ of the claim by density, because~$\a_+-\a_-$ is bounded, $G$ and~$G/\chi$ belong to~$L^d(Q\setminus F)$ and~$\nabla u_\pm\in L^2(Q)$.

\smallskip

\emph{Step 6.} We bound the part of~\eqref{e.S.split} over~$Q\setminus F$ and conclude. On~$Q\setminus F$ we write~$\nabla v_-$ as the sum of~$\nabla S_{\rm u}v_-$ and of the gradient of~$v_--S_{\rm u}v_-$, to which~\eqref{e.S.gauge.inv} applies, by Step~4:
\begin{equation*}
\int_{Q\setminus F}\nabla v_-\cdot(\a_+-\a_-)\nabla u_+
=\int_{Q\setminus F}\nabla S_{\rm u}v_-\cdot(\a_+-\a_-)\nabla u_+-\int_{Q\setminus F}\bigl(v_--S_{\rm u}v_-\bigr)\,\frac G\chi\cdot\nabla u_+\,.
\end{equation*}
The gradient~$\nabla S_{\rm u}v_-$ vanishes on the balls~$B_{6\hat r_\beta}(x_\beta)$ of the unmarked labels. So, by H\"older's inequality with the exponents~$4d$, $\nf{2d}{(2d-1)}$ and~$4d$, \eqref{e.S.V} and~\eqref{e.S.ext},
\begin{equation*}
\frac1{|Q|}\Bigl|\int_{Q\setminus F}\nabla S_{\rm u}v_-\cdot(\a_+-\a_-)\nabla u_+\Bigr|\leq C^{n+1}M^2\,\bigl\|\indc_{Q\setminus(F\cup\bigcup_{\beta\in I_{\rm u}}\overline B_{6\hat r_\beta}(x_\beta))}(\a_+-\a_-)\bigr\|_{\L^{\frac{2d}{2d-1}}(Q)}\,,
\end{equation*}
and by H\"older's inequality with the exponents~$\nf{2d}{(d-2)}$, $d$ and~$2$, \eqref{e.S.w} and~\eqref{e.S.energy},
\begin{multline*}
\frac1{|Q|}\Bigl|\int_{Q\setminus F}\bigl(v_--S_{\rm u}v_-\bigr)\,\frac G\chi\cdot\nabla u_+\Bigr|
\leq\frac1{|Q|}\,\|v_--S_{\rm u}v_-\|_{L^{\frac{2d}{d-2}}(Q)}\,\Bigl\|\frac G\chi\Bigr\|_{L^d(Q\setminus F)}\|\nabla u_+\|_{L^2(Q\setminus F)}
\\
\leq C^{n+1}M^2\,\lambda_*^{-1}\,\Bigl\|\frac G\chi\Bigr\|_{L^d(Q\setminus F)}\,.
\end{multline*}
The other term of the integral over~$Q\setminus F$ in~\eqref{e.S.split} is bounded in the same way, by~\eqref{e.S.gauge} and with~$G$ in place of~$G/\chi$. With Step~3, this proves~\eqref{e.lemmaS}, because the base~$C_d$ of the depth factor~$\Lambda_n=C_d^{\,n+1}$ is larger than the constant~$C(d)$.
\end{proof}

\subsection{The excess at the next stage: proof of Proposition~\ref{p.energy}}
\label{ss.en.F}

We prove Proposition~\ref{p.energy}, by applying Lemma~\ref{l.S} to the cube coefficients of the stages~$n$ and~$n+1$ on the cube of the proposition (Lemma~\ref{l.en.three}). Throughout this subsection we assume~$\cS(i)$ for every~$i\leq n$, we fix~$z\in\Zd$, and we assume that the event~$\cG_{n+1}(z)$ occurs; $r$, $L$ and~$T$ are as in Subsection~\ref{ss.prop.step}.

The hierarchy~$\cH_{n+1}$ consists of~$\cH_n$ and of the labels of generation~$n+1$, the \emph{new labels}. It is admissible at stage~$n+1$, with the count~\eqref{e.ind.count}, by~(\textbf{H2}) and Proposition~\ref{p.records}(iv). If~$n+1\leq8$, then there are no labels and no repair, and what is said below about them is void. We use the largeness of the base scale (Subsection~\ref{ss.params.base}) in the following form: the constants~$C(d)$ of this subsection satisfy
\begin{equation}
\label{e.en.base}
C\,2^{C(n+10)^2}\Lambda_{n+1}\,N_{n+8}^{d+1}\,\log r\leq r^{0.001\tau}\,.
\end{equation}
By Lemma~\ref{l.entrance}(a),
\begin{equation}
\label{e.en.scales}
r^{\nf\tau2}\leq L\leq3r^{\nf\tau2}\,,
\qquad
r_{n-1}\geq\tfrac13\,r^{1-\nf\tau2}
\qand
r_{n-2}\geq\tfrac19\,r^{1-\tau}\,,
\end{equation}
and hence~$\eps_{n+1}=L^{-\tau}\eps_n\geq r^{-\tau^2}\eps_n$. By Definition~\ref{d.hierarchy}(ii), every label~$\beta\in\cH_{n+1}$ satisfies
\begin{equation}
\label{e.en.rbar}
\hat r_\beta\leq r^{-2.25\tau}\,T\leq3\,r^{1-1.75\tau}\,,
\qquad\mbox{and hence}\quad
100R_{\rm sep}\,\hat r_\beta\leq r^{1-1.74\tau}\,,
\end{equation}
and by~\eqref{e.rep.sizes} the same holds for the radius~$\hat r_\alpha$ of every candidate of stage~$n+1$, vetoed or not. A hole of~$\mathcal D_i$, $i\in\{n,n+1\}$, has a root ball of radius~$r_D=3\hat r_\beta$, for a label~$\beta\in\cH_i$, and lies in~$B_{1.01r_D}(x_D)$ (Lemma~\ref{l.holes}(i)). So the regions of Definition~\ref{d.records} satisfy, for every open set~$B$,
\begin{equation}
\label{e.en.region}
I_i(B)\subseteq B+B_{r^{1-1.74\tau}}\,.
\end{equation}

\paragraph{Pending regions.}
We use the records, their bases and the pending families of Definition~\ref{d.records}. A record~$q$ of date~$h=h_q$ is a raw cluster which contains a ball of radius~$b_h$ and lies in the ball~$\overline B_{r'_q}(y_q)$, where
\begin{equation*}
b_h\leq r'_q\leq A_h\,,
\qquad
b_h=66\sqrt d\,r_h
\qand
A_h=262\sqrt d\,N_{h+8}\,r_h\,.
\end{equation*}
Besides Lemma~\ref{l.upd.records}, we use three facts about them.
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item\label{i.en.cont} Every record~$q$ of date~$n-1$ or~$n$ owns a continuing record of~$\cP_{n+1}$, so that~$B_q(n+1)\subseteq\bigcup\cP_{n+1}$. Indeed, at stage~$n+1$ the age of~$q$ is at most two, and the ancestries at a stage~$k$ consist of records of dates at most~$k-5$ (Definition~\ref{d.admission}(i)); so~$q$ is active at stage~$n+1$.

\item\label{i.en.sites} For every failure site~$x$ of date~$n$ in~$z+8T\cu_0$, there is a record~$q$ of date~$n$ such that~$B_{b_n}(x)\subseteq B_q(n+1)$. Indeed, by~\ref{i.upd.clusters}, the raw cluster which contains~$B_{b_n}(x)$ has diameter less than~$A_n$; so it is a record~$q$ of date~$n$, and it lies in~$\overline B_{r'_q}(y_q)\subseteq B_q(n+1)$.

\item\label{i.en.count} For~$i\in\{n,n+1\}$, every region of~$\cP_i$ lies in the ball about~$y_q$ of radius~$2.2A_{h_q}+r^{1-1.74\tau}$, where~$q$ is its owner, and the regions of~$\cP_n$ and of~$\cP_{n+1}$ which meet~$z+5T\cu_0$ have fewer than~$9N_{n+8}$ owners.

Indeed, by~\ref{i.upd.pending} the base of a pending record of~$\cP_i$ lies in~$B_q(i+1)$, whose radius is less than~$2.2\,r'_q$, and its region lies within distance~$r^{1-1.74\tau}$ of the base, by~\eqref{e.en.region}. So the raw cluster of an owner lies within distance~$CN_{n+8}\,r\leq T$ of its regions, and it meets~$z+58T\cu_0$ if one of them meets~$z+5T\cu_0$. The dates of the owners lie between~$n-8$ and~$n$, and by~\ref{i.upd.clusters} fewer than~$N_{n+8}$ raw clusters of each of these dates meet~$z+58T\cu_0$.
\end{enumerate}

\paragraph{The seed and its marked closure.}
Fix a cube~$Q=y+\ell\cu_0\subseteq z+4T\cu_0$ with~$y\in\Zd$ and~$\ell\in\{r_{n-1},r,T\}$. The \emph{seed} is the set
\begin{equation}
\label{e.en.seed}
\Sigma\coloneqq\bigl\{x\in\overline Q\,:\,\dist(x,\partial Q)\leq r^{1-1.74\tau}\bigr\}\,\cup\,\bigcup_R\overline R\,\cup\,\bigcup_\alpha\overline B_{12\hat r_\alpha}(x_\alpha)\,,
\end{equation}
where~$R$ runs over the regions of~$\cP_n$ and of~$\cP_{n+1}$ which meet~$\overline Q$, and~$\alpha$ runs over the new labels. It is a locally finite union of closed sets, hence closed. Its first part, the \emph{strip}, contains the part in~$\overline Q$ of the material of every label of~$\cH_{n+1}$ which is cut by~$Q$, by~\eqref{e.en.rbar}, because the detector of such a label meets~$\partial Q$ and contains the material. Let~$F(\Sigma)$ be the marked closure of the seed for the hierarchy~$\cH_{n+1}$ (Lemma~\ref{l.mark}), and let
\begin{equation}
\label{e.en.F}
F\coloneqq F(\Sigma)\cap\overline Q\,.
\end{equation}
Let~$I_{\rm u}$ be the set of the unmarked labels of~$\cH_{n+1}$ which are interior to~$Q$.

\begin{lemma}[Comparison of the two cube coefficients]
\label{l.en.three}
Assume~$\cS(i)$ for every~$i\leq n$ and~$\cG_{n+1}(z)$, and let~$Q$, $F$ and~$I_{\rm u}$ be as above.
\begin{enumerate}[label=(\roman*)]
\item Every point of~$F$ is within distance~$r^{1-1.74\tau}$ of the seed. The set~$Q\setminus F$ meets neither the pending material of stage~$n$ or of stage~$n+1$ nor the material of a new label, and its part off the balls~$\overline B_{6\hat r_\beta}(x_\beta)$, $\beta\in I_{\rm u}$, does not meet~$\mathcal K(\cH_n)\cup\cU_{n+1}$.

\item For~$\sigma\in\{\sigma_n,\sigma_{n+1}\}$ and every~$P\in\R^{2d}$, with the volume fraction~$\omega_F$ of~$F$ in~$Q$,
\begin{multline}
\label{e.en.three}
\bigl|P\cdot\bigl(\bfA(Q;\a_{n+1}^{\partial Q})-\bfA(Q;\a_n^{\partial Q})\bigr)P\bigr|
\\
\leq r^{\tau/100}\Bigl[\omega_F^{1-\frac1{2d}}+\bigl\|\indc_{Q\setminus(F\cup\bigcup_{\beta\in I_{\rm u}}\overline B_{6\hat r_\beta}(x_\beta))}\bigl(|g_{\rm all}-1|+|\h^{\rm add}_{\rm all}|\bigr)\bigr\|_{\L^{\frac{2d}{2d-1}}(Q)}
\\
+r^{\delta_1}\,\|\indc_{Q\setminus F}\,\ee_n\|_{L^d(Q)}+r^{-\nf\tau2}\eps_n\Bigr]\,P\cdot\mathbf B_\sigma P\,.
\end{multline}
\end{enumerate}
\end{lemma}

\begin{proof}
We apply Lemma~\ref{l.S} at stage~$n+1$ to the fields~$\a_-=\a_n^{\partial Q}$ and~$\a_+=\a_{n+1}^{\partial Q}$, to the set~$F$ of~\eqref{e.en.F}, and to the set~$I$ of the labels of~$\cH_{n+1}$ which are interior to~$Q$, with its marked and its unmarked labels (Lemma~\ref{l.mark}). Both scalars satisfy~$|\sigma-1|\leq2\ceff$, by~(\textbf{H3}) and Proposition~\ref{p.contraction.step}(a), so that~$|P|^2\leq2\,P\cdot\mathbf B_\sigma P$ for every~$P\in\R^{2d}$.

\smallskip

\emph{Step 1.} We prove~(i) and~\textup{(S1)}. Hypothesis~(S1) and the first assertion of~(i) are Lemma~\ref{l.mark}, applied at stage~$n+1$, and~\eqref{e.en.rbar}. The parts in~$\overline Q$ of the pending material of both stages, of the materials of the labels cut by~$Q$ and of the materials of the new labels lie in~$\Sigma$, hence in~$F$. This gives the second assertion of~(i) and, by Definition~\ref{d.face}, that~$\a_n^{\partial Q}=\a_n$ and~$\a_{n+1}^{\partial Q}=\a_{n+1}$ on~$Q\setminus F$. For the third assertion, we use that, by Lemma~\ref{l.holes}(ii) and Proposition~\ref{p.enlargement}(c),
\begin{equation*}
\mathcal K(\cH_n)\cup\cU_{n+1}\subseteq\bigcup_{\beta\in\cH_{n+1}}B_{4\hat r_\beta}(x_\beta)\,.
\end{equation*}
A label~$\beta$ whose material meets~$Q$ is cut by the cube or interior to it. In the first case the part of the material in~$\overline Q$ lies in~$F$, and in the second, by~(S1), the ball~$\overline B_{6\hat r_\beta}(x_\beta)$ lies in~$F$ if~$\beta$ is marked, and~$\beta\in I_{\rm u}$ otherwise.

\smallskip

\emph{Step 2.} Both fields satisfy~\textup{(S2)}, with a constant~$M=C(d)$. For~$\a_-$ we argue as in the proof of Lemma~\ref{l.glue}. By Lemma~\ref{l.cube}(i), for the tiling of~$Q$ by itself, the field~$\a_-$ is near the identity off the smaller obstacle of an admissible pair built on the labels of~$\cH_n$ interior to~$Q$, and the larger obstacle, which we take as~$K_-$, lies in the balls~$B_{6\hat r_\beta}(x_\beta)$ of these labels. Proposition~\ref{p.faces}(ii), whose premise on the number of labels is the count~\eqref{e.ind.count}, then gives~(S2).

For~$\a_+$ the argument is the same, with~$\cH_{n+1}$ in place of~$\cH_n$: the proof of Lemma~\ref{l.cube}(i) uses of~$\cS(n)$ only the clauses~(\textbf{H2}) and~(\textbf{H3}), and at stage~$n+1$ these follow from Propositions~\ref{p.contraction.step}(a), \ref{p.update}(a), \ref{p.install}(i),(ii) and~\ref{p.records}(iv), as shown in Subsection~\ref{ss.ded.induction}.

\smallskip

\emph{Step 3.} We verify~\textup{(S3)} and bound the residuals. First,
\begin{equation}
\label{e.en.rho}
r^{-\delta_1}\leq\rho_n\leq r^{\delta_1}
\qand
\frac12\leq\frac{\rho_{n+1}}{\rho_n}\leq2
\quad\mbox{on }Q\setminus F\,.
\end{equation}
Indeed, off the holes of~$\mathcal D_n$ we have~$|\rho_n-1|\leq\nf12\ceff$, by~(\textbf{H3}). Let~$D\in\mathcal D_n$ be a hole which meets~$Q\setminus F$. By~(i) and~\eqref{e.rep.incident}, it does not meet the pending material of stage~$n$. If~$\rho_n\vee\rho_n^{-1}$ exceeded~$r^{\delta_1}$ somewhere on~$D$, then the root~$x_D$, which lies in~$z+8T\cu_0$, would be a failure site of date~$n$ (Definition~\ref{d.records}(i)). By~\ref{i.en.sites} and~\ref{i.en.cont}, the hole~$D\subseteq B_{b_n}(x_D)$ would then lie in the pending material of stage~$n+1$, in contradiction with~(i).

For the quotient of the two densities, we have
\begin{equation*}
\frac{\rho_{n+1}}{\rho_n}=g_{\rm all}\,\frac{\rho'_{n+1}}{\rho_n}
\qand
\Bigl|\frac{\rho'_{n+1}}{\rho_n}-1\Bigr|\leq\Lambda_nM_g\leq r^{-\nf\tau2}\,,
\end{equation*}
the second by Proposition~\ref{p.update}(a). Outside the repair balls~$g_{\rm all}=1$. In the repair ball of a group~$\gamma$ we have~$g_{\rm all}=1+\zeta_\gamma(u_\gamma-1)$ with~$0\leq\zeta_\gamma\leq1$, and Lemma~\ref{l.unit}(ii) gives~$|u_\gamma-1|\leq Cr^{-0.19\tau}$ outside the balls~$B_{1.01\tilde r_\alpha}(x_\alpha)$ of the new labels~$\alpha$ of the group, which do not meet~$Q\setminus F$. Hence~$|g_{\rm all}-1|\leq Cr^{-0.19\tau}$ on~$Q\setminus F$.

By Step~1, on~$Q\setminus F$ the two fields are~$\a_n$ and~$\a_{n+1}$. Their symmetric parts are~$\rho_n\s$ and~$\rho_{n+1}\s$, and~$\s\geq\Id$, so by~\eqref{e.en.rho} they are at least~$\lambda_*\Id$ with~$\lambda_*=\nf12r^{-\delta_1}$. By Lemma~\ref{l.gauge}(ii), applied on~$Q\setminus F$ to the pairs~$(\rho_n,\h_n)$ and~$(\rho_{n+1},\h_{n+1})$ with the drifts~$\b_{m_n}$ and~$\b_{m_{n+1}}$,
\begin{equation*}
\a_{n+1}=\chi\a_n-\jj\,,
\qquad\mbox{where}\quad
\chi=\frac{\rho_{n+1}}{\rho_n}
\qand
\jj=\h_{n+1}-\chi\h_n\,,
\end{equation*}
and the residual of this change of gauge is
\begin{equation}
\label{e.en.G}
G=\a_n^t\nabla\chi-\nabla\cdot\jj=\ee_{n+1}-\chi\,\ee_n-\rho_{n+1}\bigl(\b_{m_{n+1}}-\b_{m_n}\bigr)\,.
\end{equation}
By~\eqref{e.en.rho}, on~$Q\setminus F$ we have~$\chi^{\pm1}\leq2$, $\rho_{n+1}\leq2r^{\delta_1}$ and~$\rho_{n+1}/\chi=\rho_n\leq r^{\delta_1}$. So~$G$ and~$G/\chi$ belong to~$L^d(Q\setminus F)$, which completes~(S3), and it remains to bound the first and the last term of~\eqref{e.en.G} in~$L^d(Q\setminus F)$.

The set~$Q\setminus F$ does not meet the pending material of stage~$n+1$, and~$Q$ lies in a cube of side length~$T$ in~$z+4T\cu_0$. So~(\textbf{H4})(b) at stage~$n+1$, which holds at~$z$ by Proposition~\ref{p.records}(iii), and H\"older's inequality give
\begin{equation*}
\|\indc_{Q\setminus F}\,\ee_{n+1}\|_{L^d(Q)}\leq\eps_{n+1}L_{n+1}^{-\nf54}\leq\eps_nL^{-\nf54}\,.
\end{equation*}
The increment event~$\mathcal I_n(z)$, which is part of~$\cG_{n+1}(z)$ (Definition~\ref{d.state}), bounds the norm of~$\b_{m_{n+1}}-\b_{m_n}$ in~$\L^{2d}$ by~$C_\b\,\eta\,r^{-\alpha+2\delta_1}$ on the cubes of the grid~$z+r\Zd$ near~$z$. At most~$(L+1)^d$ of them cover~$Q$, so~$\|\b_{m_{n+1}}-\b_{m_n}\|_{L^d(Q)}\leq CT\,r^{-\alpha+2\delta_1}\leq r^{-15\tau}$, because~$\alpha-1\geq16\tau$; this is much smaller than~$\eps_nL^{-\nf54}$. Therefore
\begin{equation}
\label{e.en.resid}
\lambda_*^{-1}\Bigl(\|G\|_{L^d(Q\setminus F)}+\Bigl\|\frac G\chi\Bigr\|_{L^d(Q\setminus F)}\Bigr)\leq Cr^{\delta_1}\Bigl(\|\indc_{Q\setminus F}\,\ee_n\|_{L^d(Q)}+\eps_nL^{-\nf54}\Bigr)\,.
\end{equation}

\smallskip

\emph{Step 4.} We bound the change of the coefficient. By the definition of the repair, $\a_{n+1}=g_{\rm all}\,\a'_{n+1}-\h^{\rm add}_{\rm all}$, so that, with the skew-symmetric field~$\jj'$ of Proposition~\ref{p.update},
\begin{equation*}
\a_{n+1}-\a_n=(g_{\rm all}-1)\,\a'_{n+1}-\h^{\rm add}_{\rm all}+\Bigl(\frac{\rho'_{n+1}}{\rho_n}-1\Bigr)\a_n-\jj'\,.
\end{equation*}
By~(i), the set in the second term of~\eqref{e.lemmaS} lies off the old obstacle~$\mathcal K(\cH_n)$ and off~$\cU_{n+1}$. There~$|\a_n|\leq2$ and~$|\a'_{n+1}|\leq2$, by~\eqref{e.contrast} and Proposition~\ref{p.update}(a), and the same proposition bounds the last two terms of the identity by~$3\Lambda_nM_g\leq r^{-\nf\tau2}\eps_n$. Hence the second term in the bracket of~\eqref{e.lemmaS} is at most
\begin{equation}
\label{e.en.value}
2\,\bigl\|\indc_{Q\setminus(F\cup\bigcup_{\beta\in I_{\rm u}}\overline B_{6\hat r_\beta}(x_\beta))}\bigl(|g_{\rm all}-1|+|\h^{\rm add}_{\rm all}|\bigr)\bigr\|_{\L^{\frac{2d}{2d-1}}(Q)}+r^{-\nf\tau2}\eps_n\,.
\end{equation}
We insert~\eqref{e.en.resid} and~\eqref{e.en.value} in the conclusion~\eqref{e.lemmaS} of Lemma~\ref{l.S}, in which~$M=C$ and the depth factor is~$\Lambda_{n+1}$. Since~$C\Lambda_{n+1}\leq r^{\tau/100}$, by~\eqref{e.en.base}, and~$Cr^{\delta_1}L^{-\nf54}\leq r^{-\nf\tau2}$, the result is~\eqref{e.en.three}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.energy}]
In both parts we apply Lemma~\ref{l.en.three} to the cube~$Q$ of the statement, of side length~$\ell$. By the definition~\eqref{e.ind.excess} of the excess, \eqref{e.en.three} gives
\begin{equation}
\label{e.en.shift}
\mathcal E\bigl(Q;\a_{n+1}^{\partial Q},\sigma\bigr)\leq\mathcal E\bigl(Q;\a_n^{\partial Q},\sigma\bigr)+r^{\tau/100}\Bigl[\omega_F^{1-\frac1{2d}}+\cdots+r^{-\nf\tau2}\eps_n\Bigr]\,,
\end{equation}
with the bracket of~\eqref{e.en.three}, whose four terms we bound. For the volume fraction of~$F$ we use that, by Lemma~\ref{l.en.three}(i), every point of~$F$ lies in~$\overline Q$ and within distance~$r^{1-1.74\tau}$ of one of the three parts of the seed~\eqref{e.en.seed}. The points near the strip are within distance~$2r^{1-1.74\tau}$ of~$\partial Q$, and they fill at most the fraction~$Cr^{1-1.74\tau}/\ell$ of the cube. The points near the balls of the new labels lie in balls of radius~$2r^{1-1.74\tau}$ about the centers of these labels; by the count~\eqref{e.ind.count} at most~$CN_{n+8}$ of them meet the cube, and they fill at most the fraction~$CN_{n+8}(r^{1-1.74\tau}/\ell)^d$ of it.

\smallskip

\emph{Part~\textup{(i)}.} Here~$\ell=T$, and we take~$\sigma=\sigma_{n+1}$. By Proposition~\ref{p.contraction.step}(b), $\mathcal E(Q;\a_n^{\partial Q},\sigma_{n+1})\leq\nf18\eps_{n+1}$. So it suffices to show that the last term of~\eqref{e.en.shift} is at most~$\nf12\eps_{n+1}$.

By~\ref{i.en.count}, the regions which meet~$\overline Q$ have fewer than~$9N_{n+8}$ owners, and the points of~$F$ near the regions of one owner lie in a ball of radius~$2.2A_n+2r^{1-1.74\tau}\leq CN_{n+8}\,r$. Since~$r^{1-1.74\tau}/T\leq r^{-2.24\tau}$, $L\geq r^{\nf\tau2}$ and~$d\geq3$, we get, with~\eqref{e.en.base},
\begin{equation*}
\omega_F^{1-\frac1{2d}}\leq\omega_F^{\nf56}\leq\Bigl(Cr^{-2.24\tau}+CN_{n+8}^{d+1}L^{-d}\Bigr)^{\nf56}\leq r^{-1.2\tau}\,.
\end{equation*}
By Lemma~\ref{l.en.three}(i), the set in the second term of the bracket lies in~$Q_0\setminus\cU_{n+1}$, where~$Q_0\subseteq Q$ is the set of Proposition~\ref{p.install}(iv), and that proposition bounds this term by~$Cr^{-2.55\tau}$.

For the residual of stage~$n$ we use that, since~$L$ is a power of three, the cube~$Q$ is tiled, up to a null set, by~$L^d$ cubes~$v+r\cu_0$ with~$v\in\Zd$. On each of them,
\begin{equation*}
\|\indc_{Q\setminus F}\,\ee_n\|_{L^d(v+r\cu_0)}\leq\eps_nL^{-\nf54}\,.
\end{equation*}
Indeed, if~$\cG_n(v)$ holds, then this is~(\textbf{H4})(b) at stage~$n$, because~$Q\setminus F$ does not meet the pending material of stage~$n$. Otherwise~$v$ is a failure site of date~$n$, and by~\ref{i.en.sites} and~\ref{i.en.cont} the tile, which lies in~$B_{b_n}(v)$, lies in the pending material of stage~$n+1$, which~$Q\setminus F$ does not meet. Summing the~$d$-th powers over the tiles, we obtain
\begin{equation*}
\|\indc_{Q\setminus F}\,\ee_n\|_{L^d(Q)}\leq L\cdot\eps_nL^{-\nf54}=\eps_nL^{-\nf14}\,.
\end{equation*}
Altogether, the last term of~\eqref{e.en.shift} is at most
\begin{equation*}
r^{\tau/100}\Bigl(r^{-1.2\tau}+Cr^{-2.55\tau}+r^{\delta_1}L^{-\nf14}\eps_n+r^{-\nf\tau2}\eps_n\Bigr)\leq\frac12\,\eps_{n+1}\,,
\end{equation*}
because~$L^{-\nf14}\leq r^{-\tau/8}$ and, by~\eqref{e.en.scales}, $\eps_{n+1}\geq r^{-\tau^2}\eps_n\geq r^{-1.01\tau}$.

\smallskip

\emph{Part~\textup{(ii)}.} Let~$j\in\{n-1,n\}$, and let~$Q$ be as in the statement. Here~$\ell=r_j$, and we take~$\sigma=\sigma_n$. By~\ref{i.en.cont}, every record of date~$n-1$ or~$n$ owns a continuing record of~$\cP_{n+1}$, whose region contains its base. So the condition on~$Q$ implies that
\begin{equation}
\label{e.en.proviso}
Q\cap B_q(n+1)=\varnothing\quad\mbox{for every record~$q$ of date~$j\leq h_q\leq n$.}
\end{equation}
We first show that
\begin{equation}
\label{e.en.input}
\mathcal E(Q;\a_n^{\partial Q},\sigma_n)\leq\eps_{n,j}\,.
\end{equation}
This is~(\textbf{H4})(a) at stage~$n$ and at the site~$y$, and we check its two conditions. First, $\cG_n(y)$ holds: otherwise~$y$ would be a failure site of date~$n$, and by~\ref{i.en.sites} the cube~$Q\subseteq B_{b_n}(y)$ would lie in~$B_q(n+1)$ for a record~$q$ of date~$n$, against~\eqref{e.en.proviso}.

Second, if~$j=n-1$, then~$Q$ does not meet the region~$I_n(B_q(n))$ of a continuing record of~$\cP_n$ whose owner~$q$ has the date~$n-1$. Indeed, by~\eqref{e.en.region} this region lies within distance~$r^{1-1.74\tau}$ of~$B_q(n)$, hence in~$B_q(n+1)$, whose radius is larger by~$0.01\,r'_q\geq0.01\,b_{n-1}$; and~$Q$ does not meet this ball.

Next we bound the volume fraction of~$F$. Let~$q$ be the owner of a region~$R$ of~$\cP_n$ or of~$\cP_{n+1}$ which meets~$\overline Q$. Suppose first that~$h_q\geq j$. Then
\begin{equation*}
R\subseteq B_q(n+1)+B_{4r^{1-1.74\tau}}\,.
\end{equation*}
For a region of~$\cP_n$ this follows from~\ref{i.upd.pending} and~\eqref{e.en.region}, and for a continuing record of~$\cP_{n+1}$ from~\eqref{e.en.region}. For an omission of~$\cP_{n+1}$, the region is~$I_{n+1}(B)$, where~$B=B_{6\hat r_\alpha}(x_\alpha)$ is the ball of a candidate which~$q$ vetoes; then~$I_n(B)$ meets~$I_n(B_q(n+1))$, by Definition~\ref{d.admission}(iii), and we apply~\eqref{e.en.region} three times and~\eqref{e.en.rbar}. By~\eqref{e.en.proviso}, the points of~$F$ near~$R$ are therefore within distance~$5r^{1-1.74\tau}$ of~$\partial Q$, like those near the strip.

Suppose now that~$h_q<j$. By~\ref{i.en.count}, the points of~$F$ near the regions of~$q$ lie in a ball of radius~$2.2A_{j-1}+2r^{1-1.74\tau}\leq CN_{n+8}\,r_{j-1}$, and there are fewer than~$9N_{n+8}$ such owners. By~\eqref{e.en.scales}, $r^{1-1.74\tau}/r_j\leq3r^{-1.24\tau}$ and~$L_{j-1}\geq r_{n-2}^{\nf\tau2}\geq r^{0.45\tau}$. As~$d\geq3$, we get, with~\eqref{e.en.base},
\begin{equation*}
\omega_F^{1-\frac1{2d}}\leq\omega_F^{\nf56}\leq\Bigl(C\,\frac{r^{1-1.74\tau}}{r_j}+CN_{n+8}^{d+1}L_{j-1}^{-d}\Bigr)^{\nf56}\leq r^{-1.03\tau}\,.
\end{equation*}

For the term of the repair, we note that~$Q$ meets at most one repair ball: by Definition~\ref{d.admission}(iii) the groups are the outputs of a merge at separation~$4$ of balls of radius~$2L^{-\nf14}T$, so the repair balls~$B_{2R_{\rm rep}}(x_\gamma)$ of two groups are at distance at least~$8L^{-\nf14}T$, which exceeds the diameter of~$Q$. Let~$\gamma$ be the group whose repair ball meets~$Q$, if there is one. By Lemma~\ref{l.en.three}(i), the set in the second term of the bracket of~\eqref{e.en.three} lies off~$\cU_{n+1}$, where Proposition~\ref{p.install}(ii) bounds~$|g_{\rm all}-1|+|\h^{\rm add}_{\rm all}|$ by a multiple of the profile~\eqref{e.rep.P},
\begin{equation*}
\mathcal P_\gamma(x)=H_0^{N^{\rm core}_\gamma}\sum_i\Bigl(\frac{r_{{\rm core},i}}{|x-y_i|}\Bigr)^{d-2}+r^{-2.05\tau}\sum_{\alpha\in\gamma}\min\Bigl\{1,\frac{4\hat r_\alpha}{|x-x_\alpha|}\Bigr\}^{d-2}\,,
\end{equation*}
with a factor which is at most~$r^{0.001\tau}$, by~\eqref{e.en.base}. The sums are over the cores and over the candidates of the group. By Lemma~\ref{l.rep.geometry}(c), each has at most~$W_0=5(20+N_{n+4})\leq CN_{n+8}$ terms, and~$H_0^{W_0}\leq r^{0.0005\tau}$ by~\eqref{e.rep.caps}. In the second sum we bound the minima by one. For the first, we use that~$(d-2)\,\nf{2d}{(2d-1)}<d$. By~\eqref{e.rep.sizes} and~\eqref{e.en.scales}, and by integration in polar coordinates,
\begin{equation*}
r_{{\rm core},i}\leq r^{1-1.97\tau}\leq3r^{-1.47\tau}\,r_j
\qand
\bigl\||\cdot-x|^{2-d}\bigr\|_{\L^{\frac{2d}{2d-1}}(Q)}\leq Cr_j^{2-d}\quad\mbox{for every }x\in\Rd\,.
\end{equation*}
As~$d\geq3$, we obtain
\begin{equation*}
\bigl\|\indc_{Q\setminus\cU_{n+1}}\bigl(|g_{\rm all}-1|+|\h^{\rm add}_{\rm all}|\bigr)\bigr\|_{\L^{\frac{2d}{2d-1}}(Q)}
\leq r^{0.01\tau}\Bigl(\bigl(r^{-1.47\tau}\bigr)^{d-2}+r^{-2.05\tau}\Bigr)\leq r^{-1.4\tau}\,,
\end{equation*}
which bounds the second term of the bracket. Finally, the cube~$Q$ lies in~$y+r\cu_0$ and~$\cG_n(y)$ holds, so~(\textbf{H4})(b) at stage~$n$ gives~$\|\indc_{Q\setminus F}\,\ee_n\|_{L^d(Q)}\leq\eps_nL^{-\nf54}$. Altogether, the last term of~\eqref{e.en.shift} is at most
\begin{equation*}
r^{\tau/100}\Bigl(r^{-1.03\tau}+r^{-1.4\tau}+r^{\delta_1}L^{-\nf54}\eps_n+r^{-\nf\tau2}\eps_n\Bigr)\leq\frac12\,\eps_n\,,
\end{equation*}
since~$\eps_n=10^{-4}r^{-\tau}$. By~\eqref{e.en.shift} and~\eqref{e.en.input}, $\mathcal E(Q;\a_{n+1}^{\partial Q},\sigma_n)\leq\eps_{n,j}+\nf12\eps_n$. It remains to change the reference scalar. By Proposition~\ref{p.contraction.step}(a), $|\log(\sigma_{n+1}/\sigma_n)|\leq4\eps_n$, so that~$\mathbf B_{\sigma_n}\leq e^{4\eps_n}\,\mathbf B_{\sigma_{n+1}}$, and the definition of the excess gives
\begin{equation*}
1+\mathcal E(Q;\a_{n+1}^{\partial Q},\sigma_{n+1})\leq e^{4\eps_n}\bigl(1+\eps_{n,j}+\tfrac12\eps_n\bigr)\leq1+\eps_{n,j}+5\eps_n\,.
\end{equation*}
The right side is at most~$1+\eps_{n+1,j}$, by the definition of the tolerances in Subsection~\ref{ss.ind.parameters}.
\end{proof}

\section{Repair}
\label{s.repair}

This section constructs the repair of step~$n$ (Definitions~\ref{d.records}, \ref{d.admission} and~\ref{d.install}) and proves Propositions~\ref{p.install} and~\ref{p.records}. The candidates of the admitted groups become the new labels, on whose holes the residual of stage~$n+1$ vanishes, and the vetoed candidates are pending; this gives the seal~(\textbf{H4})(s). The heuristics are in Subsections~\ref{ss.ideas.holes} and~\ref{ss.ideas.pending}, and the ideas of the two proofs in Subsection~\ref{ss.prop.repair}.

\subsection{Records, the mask and the pending family}
\label{ss.rep.records}

We define the records, the mask of step~$n$ and the pending family of stage~$n+1$. Throughout the section, $n\geq0$ is a stage, and~$r$, $L$ and~$T$ are as in Subsection~\ref{ss.prop.step}. The old obstacle is~$\mathcal K_n=\mathcal K(\cH_n)$ (Definition~\ref{d.bigobstacle}), and we call the labels and the holes of~$\cH_n$ \emph{old}. We assume~$\cS(i)$ for every~$i\leq n$. The constants~$C$, the factors~$2^{C(n+10)^2}$ and the powers of~$\log r$ are absorbed by the convention of Subsection~\ref{ss.params.base}, and the scales of different stages are compared by Lemma~\ref{l.entrance}(a).

\begin{definition}[Records and the pending family]
\label{d.records}
For a date~$j\geq0$ let
\begin{equation*}
b_j\coloneqq66\sqrt d\,r_j
\qand
A_j\coloneqq262\sqrt d\,N_{j+8}\,r_j\,.
\end{equation*}
Let~$i\geq0$ be a stage. A hole~$D\in\mathcal D_i$ is \emph{incident} to an open set~$B$ if the ball~$B_{1.85r_D}(x_D)$ meets~$B$, and the \emph{region} of~$B$ at stage~$i$ is
\begin{equation*}
I_i(B)\coloneqq B\cup\bigcup\bigl\{D\in\mathcal D_i\,:\,D\mbox{ is incident to }B\bigr\}\,.
\end{equation*}
\begin{enumerate}[label=(\roman*)]
\item \emph{Records.} A point~$w\in\Zd$ is a \emph{bad site} of date~$j$ if~$\cG_j(w)$ fails. A \emph{failure site} of date~$j$ is a bad site of date~$j$, or the center~$x_D$ of the root ball of a hole~$D\in\mathcal D_j$ which does not meet~$\bigcup\cP_j$ and satisfies~$\sup_D(\rho_j\vee\rho_j^{-1})>r_j^{\delta_1}$. The \emph{raw clusters} of date~$j$ are the connected components of the union of the balls~$B_{b_j}(x)$ over the failure sites~$x$ of date~$j$.

A raw cluster of date~$j$ whose diameter is at most~$A_j$ is a \emph{record}. We denote a record by~$q$, its \emph{date} by~$h_q$, and by~$\overline B_{r'_q}(y_q)$ the closed ball of least radius which contains its raw cluster. The \emph{base} of~$q$ at a stage~$i\geq h_q$, at which~$q$ has the \emph{age}~$i-h_q$, is
\begin{equation*}
B_q(i)\coloneqq B_{(2.1+0.01(i-h_q))\,r'_q}(y_q)\,.
\end{equation*}

\item \emph{Activity.} A record~$q$ is \emph{active} at a stage~$i\geq h_q$ if~$i<h_q+9$ and~$q$ belongs to the ancestry of no group admitted (Definition~\ref{d.admission}) at a stage~$k$ with~$h_q<k\leq i$.

\item \emph{Mask and pending family.} The \emph{mask} of step~$n$ is
\begin{equation*}
\cP_n^-\coloneqq\bigcup_qI_n\bigl(B_q(n+1)\bigr)\,,
\end{equation*}
where the union is over the records~$q$ with~$h_q\leq n$ which are active at stage~$n$; we call~$I_n(B_q(n+1))$ the \emph{masked region} of~$q$. The \emph{pending family}~$\cP_{n+1}$ consists of the \emph{pending records}~$(\mathrm{kind},q,B,I_{n+1}(B))$, with \emph{owner}~$q$, \emph{base}~$B$ and \emph{region}~$I_{n+1}(B)$, of two kinds:
\begin{itemize}
\item a \emph{continuing record}~$(\mathrm{cont},q,B_q(n+1),I_{n+1}(B_q(n+1)))$ for every record~$q$ with~$h_q\leq n$ which is active at stage~$n+1$;

\item an \emph{omission}~$(\mathrm{omit},q,B_{6\hat r_\alpha}(x_\alpha),I_{n+1}(B_{6\hat r_\alpha}(x_\alpha)))$ for every candidate~$\alpha$ vetoed at stage~$n+1$ and every record~$q$ which vetoes it (Definition~\ref{d.admission}(iii)).
\end{itemize}
The \emph{pending material}~$\bigcup\cP_{n+1}$ is the union of the regions of the pending records, and~$\cP_0=\varnothing$.
\end{enumerate}
\end{definition}

The holes of a stage are disjoint, and each satisfies~$D\subseteq B_{1.01r_D}(x_D)$ (Lemma~\ref{l.holes}(i)). Hence
\begin{equation}
\label{e.rep.incident}
\mbox{a hole of~$\mathcal D_i$ which meets~$I_i(B)$ is incident to~$B$, and is contained in~$I_i(B)$.}
\end{equation}
A hole of stage~$i$ has~$r_D=3\hat r_\beta$ for a label~$\beta\in\cH_i$, so~$r_D\leq3r_{i-1}^{-2.25\tau}r_i$ by Definition~\ref{d.hierarchy}(ii), and
\begin{equation}
\label{e.rep.region}
\mbox{a hole~$D\in\mathcal D_i$ incident to~$B$ lies within distance~$2.86\,r_D\leq9\,r_{i-1}^{-2.25\tau}\,r_i$ of~$B$.}
\end{equation}

\subsection{Cores, candidates and groups}
\label{ss.rep.groups}

We define the groups of step~$n$ and their admission, and bound their sizes and mutual distances (Lemma~\ref{l.rep.geometry}). All the families of balls of the repair are produced by one operation, the merge. Its input is a locally finite list of closed balls, each with a \emph{weight} in~$\N$ and an \emph{ancestry}, a finite set of records. Its parameters are a \emph{separation}~$\theta\geq1$ and a \emph{cap}~$W\in\N$. Two balls~$\overline B_b(x)$ and~$\overline B_{b'}(x')$ are \emph{joined} if
\begin{equation*}
|x-x'|\leq\theta\,(b+b')\,.
\end{equation*}
A \emph{round} treats the connected components of the graph of joined balls of the current list: a component of total weight greater than~$W$ is \emph{discarded}, and every other component with at least two balls is replaced by the closed ball of least radius which contains its balls, with the sum of their weights and the union of their ancestries. The \emph{merge at separation~$\theta$ and cap~$W$} repeats rounds until no two of the remaining balls are joined, that is, until they are \emph{separated}; these balls are its \emph{outputs}. An output contains the input balls which were merged into it, and the ancestries of distinct outputs are disjoint if those of distinct input balls are.

\begin{lemma}[Merging]
\label{l.rep.merge}
Consider a merge at separation~$\theta\geq1$ and cap~$W$ of balls of radii at most~$b$ and weights at least one.
\begin{enumerate}[label=(\roman*)]
\item There are at most~$W$ rounds, and an output of weight~$w$ has radius at most~$(4\theta+4)^{w-1}b$.

\item The outputs which meet a set~$S$, with their weights and ancestries, are determined by the input balls within distance~$W^2(4\theta+4)^Wb$ of~$S$. If an input ball is discarded, alone or as a part of a merged ball, then the input balls within this distance of it have total weight greater than~$W$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Two balls which a round left unchanged are not joined in the next one. So, by induction, a ball formed in round~$k$ has weight at least~$k+1$, and none is formed after round~$W-1$. A ball of weight~$w$ formed from~$m\geq2$ balls, each of weight at most~$w-(m-1)$, has radius at most~$1+2\theta(m-1)\leq(4\theta+4)^{m-1}$ times their largest radius. Induction on~$w$ gives the bound.

(ii) By~(i), every ball which occurs in the merge has radius at most~$(4\theta+4)^{W-1}b$. In a round, the balls which are linked to a given ball by a chain of at most~$W$ joined pairs therefore lie within distance~$(2\theta W+1)(4\theta+4)^{W-1}b$ of its center, and they form its component or have total weight greater than~$W$. Both assertions follow, because there are at most~$W$ rounds.
\end{proof}

\begin{definition}[Groups and admission]
\label{d.admission}
For~$n\leq7$ no group is formed at stage~$n+1$. Let~$n\geq8$, and let
\begin{equation*}
W_0\coloneqq5\,(20+N_{n+4})
\qand
W_1\coloneqq6\cdot3^d\,(20+N_{n+4})\,.
\end{equation*}
\begin{enumerate}[label=(\roman*)]
\item \emph{Cores.} Take the balls~$\overline B_{2.3r'_q}(y_q)$ of the records~$q$ with~$n-8\leq h_q\leq n-4$ which are active at stage~$n$, each with the weight one and the ancestry~$\{q\}$, and merge them at separation~$6$ and cap~$W_0$. Then, for~$k=\max\{9,n-3\},\ldots,n$ in turn, add to the current balls the balls~$\overline B_{6\hat r_\beta}(x_\beta)$ of the labels~$\beta\in\cH_n$ of generation~$k$, with empty ancestry, give every ball the weight one, merge at separation~$6$ and cap~$W_1$, and keep the outputs whose ancestry is not empty. The balls which are kept at the end are the \emph{cores}~$\overline B_{r_{\rm core}}(y)$.

\item \emph{Candidates.} Replace each core~$\overline B_{r_{\rm core}}(y)$ by the concentric ball of radius
\begin{equation*}
\max\bigl\{r^{2.1\tau}\,r_{n-8}\,,\,r^{0.2\tau}\,r_{\rm core}\bigr\}\,,
\end{equation*}
with weight one and the ancestry of its core, and merge these balls at separation~$R_{\rm sep}$ and cap~$W_0$. The outputs are the \emph{candidates}~$\alpha$, with centers~$x_\alpha$, radii~$\tilde r_\alpha$ and, as for a label, inflated radii~$\hat r_\alpha=C_{\rm rad}\tilde r_\alpha$. The cores of~$\alpha$ are those whose enlarged balls were merged into it.

\item \emph{Groups.} A candidate \emph{qualifies} if its ancestry contains a record of date~$n-8$. A record~$q$ with~$h_q\geq n-3$ which is active at stage~$n$ \emph{vetoes} a qualifying candidate~$\alpha$ if~$I_n(B_q(n+1))$ meets~$I_n(B_{6\hat r_\alpha}(x_\alpha))$.

Take the balls~$\overline B_{2L^{-\nf14}T}(x_\alpha)$ of the qualifying candidates which no record vetoes, each with the number of its cores as weight and with the ancestry of its candidate, and merge them at separation~$4$ and cap~$W_0$. Each output is a \emph{group}~$\gamma$ (Figure~\ref{fig.rep.group}); we write~$\alpha\in\gamma$ for the candidates merged into it. The group has the \emph{enclosing ball}~$\overline B_{R_{\rm rep}}(x_\gamma)$, the \emph{repair ball}~$W_\gamma\coloneqq B_{2R_{\rm rep}}(x_\gamma)$, and the cores~$\overline B_{r_{{\rm core},i}}(y_i)$, $1\leq i\leq N^{\rm core}_\gamma$, of its candidates.

\item \emph{Admission.} Let~$\dist_n$ be the quotient distance of Lemma~\ref{l.quotient} for the family of the balls~$\overline B_{4\hat r_\beta}(x_\beta)$, $\beta\in\cH_n$, and let
\begin{equation*}
\theta_\gamma\coloneqq1-\prod_{\alpha\in\gamma}\biggl(1-\min\Bigl\{1,\frac{\bigl(3.92\,\hat r_\alpha-\dist_n(\cdot,x_\alpha)\bigr)_+}{0.42\,\hat r_\alpha}\Bigr\}\biggr)\,.
\end{equation*}
The group~$\gamma$ is \emph{admitted} if it passes the following three tests.
  \begin{enumerate}[label=\textup{(T\arabic*)}]
  \item For every date~$j$ with~$n-8\leq j\leq n-4$, at most~$20+N_{j+8}$ records of date~$j$ have raw clusters which meet~$x_\gamma+3T\cu_0$.

  \item The drift is small in the repair ball outside the cores:
  \begin{equation*}
  T^{\nf12}\,\bigl\|\theta_\gamma\ee'_{n+1}\bigr\|_{L^{2d}(W_\gamma\setminus\bigcup_i\overline B_{r_{{\rm core},i}}(y_i))}\leq2\,\eps_{n+1}L_{n+1}^{-\nf54}\,.
  \end{equation*}

  \item $\theta_\gamma\ee'_{n+1}=0$ a.e.\ on the part of~$\mathcal K_n$ in~$W_\gamma\setminus\bigcup_i\overline B_{r_{{\rm core},i}}(y_i)$, and every connected component of~$\mathcal K_n$ which meets the annulus~$\overline B_{4r_{{\rm core},i}}(y_i)\setminus B_{2r_{{\rm core},i}}(y_i)$ of a core of~$\gamma$ has diameter at most~$\min\{\gamma_*,r_{n-8}^{-0.25\tau}\}\,r_{{\rm core},i}$.
  \end{enumerate}
\end{enumerate}
The candidates of the admitted groups are the labels~$(x_\alpha,\tilde r_\alpha,n+1)$ of generation~$n+1$, and~$\mathcal N_{n+1}$ is the union of their balls~$B_{3.5\hat r_\alpha}(x_\alpha)$; it is empty for~$n\leq7$.
\end{definition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.85,font=\footnotesize]
\draw[thick] (0,0) circle (2.6);
\draw[dashed] (0,0) circle (1.94);
\draw[densely dotted,thick] (0,0) circle (1.3);
\fill[gray!18] (-0.45,0.35) circle (0.52);
\draw (-0.45,0.35) circle (0.52);
\draw (-0.45,0.35) circle (0.26);
\fill (-0.52,0.41) circle (0.045);
\fill (-0.36,0.27) circle (0.03);
\fill[gray!18] (0.55,-0.45) circle (0.42);
\draw (0.55,-0.45) circle (0.42);
\draw (0.55,-0.45) circle (0.21);
\fill (0.56,-0.43) circle (0.04);
\draw (1.99,1.67) -- (3.2,2.0) node[right] {repair ball~$W_\gamma=B_{2R_{\rm rep}}(x_\gamma)$};
\draw (1.76,0.82) -- (3.2,1.2) node[right] {$\overline B_{1.49R_{\rm rep}}(x_\gamma)$, outside which~$\zeta_\gamma=0$};
\draw (1.28,0.23) -- (3.2,0.4) node[right] {enclosing ball~$\overline B_{R_{\rm rep}}(x_\gamma)$};
\draw (0.96,-0.38) -- (3.2,-0.4) node[right] {$B_{4\hat r_\alpha}(x_\alpha)$; $\theta_\gamma=0$ outside the union of these balls};
\draw (0.71,-0.585) -- (3.2,-1.2) node[right] {candidate~$\overline B_{\tilde r_\alpha}(x_\alpha)$};
\draw (-0.52,0.41) -- (-3.2,1.0) node[left] {core~$\overline B_{r_{\rm core}}(y)$};
\end{tikzpicture}
\caption{A group~$\gamma$ with two candidates and three cores (Definition~\ref{d.admission}); not to scale. By~\eqref{e.rep.sizes}, $r_{\rm core}\ll\tilde r_\alpha\leq\hat r_\alpha\ll R_{\rm rep}\ll T$, each time by a power of~$r$.}
\label{fig.rep.group}
\end{figure}

Since~$N_{n+4}\leq Cm_n$, and the rate~$c_\sharp$ in the definition of the numbers~$N_j$ is small (Appendix~\ref{app.parameters}),
\begin{equation}
\label{e.rep.caps}
W_1^2\,(4R_{\rm sep}+4)^{W_1}\leq r^{0.001\tau}\,,
\qquad
H_0^{W_0}\leq r^{0.0005\tau}\,,
\qquad
W_0\leq W_1\leq C\log r\,,
\end{equation}
where~$H_0(d)$ is the constant of Lemma~\ref{l.unit}.

\begin{lemma}[Sizes and separation]
\label{l.rep.geometry}
Let~$n\geq8$ and assume~\textup{(\textbf{H2})} at stage~$n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Locality.} For each merge of Definition~\ref{d.admission}, the two assertions of Lemma~\ref{l.rep.merge}\textup{(ii)} hold with the distance~$T/100$, and for the merges which form the cores with the distance~$r_{n-3}/4$.

\item \emph{Sizes.} For every core, every candidate~$\alpha$ and every group,
\begin{equation}
\label{e.rep.sizes}
\begin{gathered}
r_{\rm core}\leq r^{1-1.97\tau}\,,
\qquad
r^{2.1\tau}\,r_{n-8}\leq\tilde r_\alpha\leq r^{1-1.76\tau}\,,
\qquad
4\hat r_\alpha\leq\tfrac1{100}\,r^{-2.25\tau}\,T\,,
\\
r^{1+0.37\tau}\leq2L^{-\nf14}\,T\leq R_{\rm rep}\leq r^{-0.12\tau}\,T\,.
\end{gathered}
\end{equation}

\item \emph{Separation and inclusions.} Distinct cores, distinct candidates and distinct groups satisfy
\begin{equation*}
|y_i-y_{i'}|>6\,(r_{{\rm core},i}+r_{{\rm core},i'})\,,
\qquad
|x_\alpha-x_{\alpha'}|>R_{\rm sep}\,(\tilde r_\alpha+\tilde r_{\alpha'})\,,
\qquad
|x_\gamma-x_{\gamma'}|>4\,(R_{\rm rep}+R'_{\rm rep})\,;
\end{equation*}
in particular, the repair balls are disjoint. If~$q$ is a record in the ancestry of a core~$\overline B_{r_{{\rm core},i}}(y_i)$ of a candidate~$\alpha$, then the raw cluster of~$q$ lies in this core, and
\begin{equation}
\label{e.rep.nested}
B_{r^{0.2\tau}r_{{\rm core},i}}(y_i)\subseteq\overline B_{\tilde r_\alpha}(x_\alpha)
\qand
B_{4\hat r_\alpha}(x_\alpha)\subseteq\overline B_{2L^{-\nf14}T}(x_\alpha)\subseteq\overline B_{R_{\rm rep}}(x_\gamma)\,,
\end{equation}
the last inclusion if~$\alpha$ belongs to a group~$\gamma$. A group has at most~$W_0$ cores and at most~$W_0$ candidates, and distinct cores have disjoint, nonempty ancestries.

\item \emph{Old holes are small.} Every old label~$\beta$ and every candidate~$\alpha$ satisfy~$\hat r_\beta\leq r_{n-1}^{-2.25\tau}\,r\leq r^{-0.25\tau}\,\tilde r_\alpha$. Consequently, for every group, $\theta_\gamma=1$ on~$\bigcup_{\alpha\in\gamma}B_{3.5\hat r_\alpha}(x_\alpha)$ and~$\theta_\gamma=0$ outside~$\bigcup_{\alpha\in\gamma}B_{4\hat r_\alpha}(x_\alpha)$.

\item \emph{The new generation.} The labels of generation~$n+1$ satisfy~\textup{(i)} and~\textup{(ii)} of Definition~\ref{d.hierarchy} with~$k=n+1$, and the count~\eqref{e.ind.count} with~$j=n+1$. So~$\cH_{n+1}$ is admissible at stage~$n+1$. Every group has~$R_{\rm rep}\leq T$.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) The inputs of the merges which form the cores have radii at most~$Cm_nr_{n-4}$, because~$2.3\,r'_q\leq2.3A_{n-4}$ and~$6\hat r_\beta\leq6r_{n-1}^{-2.25\tau}r\leq r_{n-4}$ (Definition~\ref{d.hierarchy}(ii)). By Lemma~\ref{l.rep.merge}(i) and~\eqref{e.rep.caps}, these at most five merges enlarge the radii by at most the factor~$28^{5W_1}\leq r^{0.001\tau}$, and each of the other two merges by at most the same factor. With Lemma~\ref{l.entrance}(a) we get~$r_{\rm core}\leq r^{1-1.97\tau}$, the enlarged cores have radii between~$r^{2.1\tau}r_{n-8}$ and~$r^{1-1.77\tau}$, and the other bounds follow from~$r^{1+0.37\tau}\leq2L^{-\nf14}T\leq2r^{-\tau/8}T$ and~$T\geq r^{1+\nf\tau2}$.

(a) By Lemma~\ref{l.rep.merge}(ii) and~\eqref{e.rep.caps}, each merge has the two properties with a distance which is at most~$r^{0.001\tau}$ times the largest radius of its inputs. By the proof of~(b), this is less than~$r_{n-3}/4$ for the merges which form the cores, and less than~$T/100$ for the other two.

(c) The outputs of a merge are separated, each contains the balls merged into it, and the ball~$\overline B_{r'_q}(y_q)$ contains the raw cluster of~$q$; with~(b) for the inclusion of~$B_{4\hat r_\alpha}(x_\alpha)$, this gives the inclusions. The weight of a group is the number of its cores, each of its candidates has a core, and the ancestries are disjoint by the definition of the merge.

(d) By Definition~\ref{d.hierarchy}(ii) and Lemma~\ref{l.entrance}(a), $\hat r_\beta\leq r_{n-1}^{-2.25\tau}r\leq3r^{1-2.24\tau}$, and~$\tilde r_\alpha\geq r^{2.1\tau}r_{n-8}\geq3^{-10}r^{1-1.9\tau}$ by~(b). So the balls which~$\dist_n$ collapses have radii at most~$4r^{-0.25\tau}\tilde r_\alpha$, and by Lemma~\ref{l.quotient}(b) the factor of~$\alpha$ in~$\theta_\gamma$ vanishes on~$B_{3.5\hat r_\alpha}(x_\alpha)$ and equals one outside~$B_{3.96\hat r_\alpha}(x_\alpha)$.

(e) The candidates are separated at~$R_{\rm sep}$ by~(c), and their radii lie in the window of generation~$n+1$ by~(b). For the count, let~$\alpha$ be a label of generation~$n+1$ with center in a cube~$y+T\cu_0$, and~$\gamma$ its group. The labels~$\alpha'$ of generation~$n+1$ with centers in this cube have in their ancestries distinct records of dates in~$[n-8,n-4]$. By~(c), the raw cluster of such a record lies within distance~$\tilde r_{\alpha'}$ of~$x_{\alpha'}$, and~$|x_{\alpha'}-x_\gamma|_\infty\leq T+R_{\rm rep}$; so it meets~$x_\gamma+3T\cu_0$. The test~(T1) for~$\gamma$ allows at most
\begin{equation*}
\sum_{j=n-8}^{n-4}(20+N_{j+8})\leq5\,(20+N_{n+4})
\end{equation*}
such records. With~(\textbf{H2}) at stage~$n$, the hierarchy~$\cH_{n+1}$ is admissible, and~$R_{\rm rep}\leq T$ by~(b).
\end{proof}

\subsection{The unit-trace adjoint solution}
\label{ss.rep.unit}

We solve the adjoint problem with boundary value one in the repair ball of an admitted group.

\begin{lemma}[The unit-trace adjoint solution]
\label{l.unit}
Let~$C_{\rm H}(d)$ be the constant of Theorem~\ref{t.harnack}, let~$M(d)$ be a number of balls of radius~$b/24$, centered on a sphere of radius~$3.5\,b$, which suffices to join any two points of the sphere by a chain, and let~$C_{\rm shell}\coloneqq\max\{2,e^{2C_{\rm H}M}\}$ and~$H_0\coloneqq2\,C_{\rm shell}$.
There exists~$C(d)<\infty$ such that the following holds. Let~$n\geq8$, assume~$\cS(i)$ for every~$i\leq n$, and let~$\gamma$ be a group admitted at stage~$n+1$. For the updated field~$\a'_{n+1}$ and its residual~$\ee'_{n+1}$ of~\eqref{e.prop.update}, the problem
\begin{equation}
\label{e.unit}
u\in1+H^1_0(W_\gamma)\,,
\qquad
\nabla\cdot\bigl((\a'_{n+1})^t\nabla u+u\,\theta_\gamma\ee'_{n+1}\bigr)=0
\quad\mbox{in }W_\gamma
\end{equation}
has a unique solution~$u_\gamma$. It belongs to~$W^{1,2d}_{\rm loc}(W_\gamma)$, its continuous representative is positive in~$W_\gamma$, and:
\begin{enumerate}[label=(\roman*)]
\item $H_0^{-N^{\rm core}_\gamma}\leq u_\gamma\leq H_0^{N^{\rm core}_\gamma}$ in~$W_\gamma\setminus\bigcup_i\overline B_{3.5r_{{\rm core},i}}(y_i)$;

\item $|u_\gamma-1|\leq C\,\mathcal P_\gamma\leq Cr^{-0.19\tau}$ in~$W_\gamma\setminus\bigcup_{\alpha\in\gamma}B_{1.01\tilde r_\alpha}(x_\alpha)$, where~$\mathcal P_\gamma$ is the \emph{profile}
\begin{equation}
\label{e.rep.P}
\mathcal P_\gamma(x)\coloneqq H_0^{N^{\rm core}_\gamma}\sum_i\Bigl(\frac{r_{{\rm core},i}}{|x-y_i|}\Bigr)^{d-2}
+r^{-2.05\tau}\sum_{\alpha\in\gamma}\min\Bigl\{1,\frac{4\hat r_\alpha}{|x-x_\alpha|}\Bigr\}^{d-2}\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The heart of the proof is Step~2. By Proposition~\ref{p.update}(a), $\rho'_{n+1}>0$ and~$\h'_{n+1}$ are continuous and belong to~$W^{1,2d}_{\rm loc}(\Rd)$, so~$\a'_{n+1}$ is bounded and uniformly elliptic on~$\overline W_\gamma$; and with~\eqref{e.upd.sets},
\begin{equation}
\label{e.rep.ell}
|\a'_{n+1}|\leq2
\qand
\s_{\a'_{n+1}}\geq\tfrac12\Id
\qquad\mbox{on }\Rd\setminus\cW_4\,,\mbox{ and in particular on }\Rd\setminus\mathcal K_n\,.
\end{equation}
By the test~(T3) and Lemma~\ref{l.rep.geometry}(d),
\begin{equation}
\label{e.rep.drift}
\theta_\gamma\ee'_{n+1}=0\quad\mbox{a.e.\ on }\Bigl(\mathcal K_n\cap W_\gamma\setminus\bigcup_i\overline B_{r_{{\rm core},i}}(y_i)\Bigr)\cup\Bigl(W_\gamma\setminus\bigcup_{\alpha\in\gamma}\overline B_{4\hat r_\alpha}(x_\alpha)\Bigr)\,.
\end{equation}
By Lemma~\ref{l.rep.geometry}(c), the balls~$\overline B_{3.5r_{{\rm core},i}}(y_i)$ are disjoint, and each lies in the ball~$\overline B_{4\hat r_\alpha}(x_\alpha)$ of its candidate. We call the set of~(i), the repair ball without these balls, the \emph{punctured repair ball}. Finally, by Proposition~\ref{p.extension}(i) for the obstacle~$\overline{\mathcal K_n}$, Sobolev's inequality holds with the norms of a function and of its gradient taken over~$\Rd\setminus\mathcal K_n$. This is the Sobolev hypothesis~\eqref{e.trunc.sob} of Lemma~\ref{l.truncation}, on~$W_\gamma$ with the compact sets~$\overline B_{3.5r_{{\rm core},i}}(y_i)$ and on the punctured repair ball without compact sets.

\smallskip

\emph{Step 1.} We prove the assertions which precede~(i), the continuity of~$u_\gamma$ on~$\overline W_\gamma$, and
\begin{equation*}
0<\inf_{W_\gamma}u_\gamma\leq\sup_{W_\gamma}u_\gamma<\infty\,.
\end{equation*}
Lemma~\ref{l.rough}(i) gives the solution. To see that~$u_\gamma\geq0$, let~$f\geq0$ be bounded and~$w\in H^1_0(W_\gamma)$ solve
\begin{equation*}
-\nabla\cdot\a'_{n+1}\nabla w+\theta_\gamma\ee'_{n+1}\cdot\nabla w=f\quad\mbox{in }W_\gamma\,.
\end{equation*}
Then~$w\geq0$, by the comparison argument of Lemma~\ref{l.rough}(i). Testing~\eqref{e.unit} with~$w$ and the equation of~$w$ with~$u_\gamma-1$, and subtracting, we get
\begin{equation*}
\int_{W_\gamma}u_\gamma\,f=\int_{W_\gamma}f-\int_{W_\gamma}\theta_\gamma\ee'_{n+1}\cdot\nabla w\,.
\end{equation*}
The right side is nonnegative, as one sees by testing the equation of~$w$ with~$\min\{1,w/\epsilon\}$, letting~$\epsilon\to0$, and using that~$\nabla w=0$ a.e.\ on~$\{w=0\}$. So~$u_\gamma\geq0$.

In a small ball about a point of~$W_\gamma$, the field~$\a'_{n+1}$ is close to a constant matrix, as in the hypothesis~\eqref{e.rough.hyp}. So Theorem~\ref{t.harnack}, with the empty hierarchy, bounds the oscillation of~$\log(u_\gamma+\epsilon)$ on a smaller ball uniformly in~$\epsilon>0$. As~$W_\gamma$ is connected and~$u_\gamma-1\in H^1_0(W_\gamma)$, $u_\gamma$ lies locally between two positive constants, and Lemma~\ref{l.rough}(ii) gives~$u_\gamma\in W^{1,2d}_{\rm loc}(W_\gamma)$. Finally, $\theta_\gamma\ee'_{n+1}$ vanishes near~$\partial W_\gamma$, by~\eqref{e.rep.drift}, so~$u_\gamma$ is continuous on~$\overline W_\gamma$, with~$u_\gamma=1$ on~$\partial W_\gamma$~\cite[Theorem~8.29]{GilbargTrudinger}.

\smallskip

\emph{Step 2.} We show that, for every core~$\overline B_{r_{\rm core}}(y)$ of~$\gamma$,
\begin{equation}
\label{e.rep.annulus}
\max_{\partial B_{3.5r_{\rm core}}(y)}u_\gamma\leq C_{\rm shell}\,\min_{\partial B_{3.5r_{\rm core}}(y)}u_\gamma\,.
\end{equation}
Let~$2.2\,r_{\rm core}\leq|x_0-y|\leq3.8\,r_{\rm core}$, so that the ball~$B_{r_{\rm core}/6}(x_0)$ lies in the annulus~$\overline B_{4r_{\rm core}}(y)\setminus B_{2r_{\rm core}}(y)$ of~(T3). We apply Theorem~\ref{t.harnack} in this ball, that is, with~$s=r_{\rm core}/12$, with the hierarchy~$\cH_n$, the field~$\a'_{n+1}$ and the drift~$\theta_\gamma\ee'_{n+1}$. If the ball~$B_{2.10\tilde r_\beta}(x_\beta)$ of an old label meets it, then the connected component of~$\mathcal K_n$ which contains~$B_{2.50\tilde r_\beta}(x_\beta)$ meets the annulus, so~$5\tilde r_\beta\leq\gamma_*r_{\rm core}$ by~(T3); this gives~\eqref{e.harnack.size}. By~\eqref{e.rep.ell}, the field satisfies the two bounds of the theorem off~$B_{1.60}[\cH_n]\supseteq\cW_4$.

The closure of~$B_{2.10}[\cH_n]$ lies in~$\mathcal K_n$, where the drift vanishes by~\eqref{e.rep.drift}. So the last term of~\eqref{e.harnack} vanishes, and by~(T2) the other term of the drift is at most~$Cr_{\rm core}^{\nf12}T^{-\nf12}\eps_{n+1}\leq1$. So the oscillation of~$\log u_\gamma$ over~$B_{r_{\rm core}/24}(x_0)$ is at most~$2C_{\rm H}$, and~\eqref{e.rep.annulus} follows by the choice of~$M$ and~$C_{\rm shell}$.

\smallskip

\emph{Step 3.} We prove~(i). Lemma~\ref{l.truncation}(ii)(b) applies on the ball~$W_\gamma$, with the compact sets~$\overline B_{3.5r_{{\rm core},i}}(y_i)$, the coefficient~$(\a'_{n+1})^t$, the function~$u_\gamma$ and the drift~$\theta_\gamma\ee'_{n+1}$, which vanishes on the part of the old obstacle in the punctured repair ball, by~\eqref{e.rep.drift}. In its bound~\eqref{e.trunc.ii} for the oscillation of~$\log u_\gamma$ over the punctured repair ball, the interval of each sphere~$\partial B_{3.5r_{{\rm core},i}}(y_i)$ has length at most~$\log C_{\rm shell}$, by~\eqref{e.rep.annulus}, and the term of the drift is at most~$CR_{\rm rep}^{\nf12}T^{-\nf12}\eps_{n+1}\leq\log2$, by~(T2) and~$R_{\rm rep}\leq T$. As~$u_\gamma=1$ on~$\partial W_\gamma$, this gives~$|\log u_\gamma|\leq N^{\rm core}_\gamma\log C_{\rm shell}+\log2\leq N^{\rm core}_\gamma\log H_0$ there.

\smallskip

\emph{Step 4.} We show that capacitary potentials decay. Let~$\widetilde\a$ equal~$(\a'_{n+1})^t$ in the punctured repair ball and~$\Id$ elsewhere. For a closed ball~$G=\overline B_\ell(z)\subseteq W_\gamma$, let~$p_G\in H^1_0(B_{8R_{\rm rep}}(x_\gamma))$ satisfy
\begin{equation*}
p_G=1\ \ \mbox{on }G
\qand
\nabla\cdot\bigl(\widetilde\a\,\nabla p_G\bigr)=0\ \ \mbox{in }B_{8R_{\rm rep}}(x_\gamma)\setminus G\,;
\end{equation*}
then~$0\leq p_G\leq1$. There exist~$c(d)>0$ and~$C(d)<\infty$ such that, for all~$x\in W_\gamma$ with~$|x-z|\geq5\ell$,
\begin{equation}
\label{e.rep.cap}
\operatorname*{ess\,sup}_{B_{|x-z|/5}(x)}p_G\leq C\Bigl(\frac\ell{|x-z|}\Bigr)^{d-2}\,,
\end{equation}
under the following two conditions:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the set~$B_{1.14\ell}(z)\setminus G$ lies in the punctured repair ball, and the balls~$\overline B_{2.10\tilde r_\beta}(x_\beta)$ of the old labels which meet this set have radii at most~$c\ell$;

\item $\tilde r_\beta\leq c\,|x-z|$ for every old label~$\beta$ such that~$B_{3\tilde r_\beta}(x_\beta)$ meets~$B_{0.8|x-z|}(x)$.
\end{enumerate}

Let~$\xi$ be a cutoff of the form~\eqref{e.upd.cutoff}, centered at~$z$, which collapses the balls of~(a). By Lemma~\ref{l.quotient}(b) we can arrange that~$\xi$ equals one on~$G$ and vanishes outside~$B_{1.14\ell}(z)$, with~$|\nabla\xi|\leq C/\ell$; and~$\nabla\xi=0$ a.e.\ on~$\cW_4$. Testing the equation of~$p_G$ with~$p_G-\xi$, and using~\eqref{e.rep.ell} on the support of~$\nabla\xi$, we get for the energy~$I\coloneqq\int\widetilde\a\nabla p_G\cdot\nabla p_G$ that
\begin{equation*}
I=\int\widetilde\a\,\nabla p_G\cdot\nabla\xi\leq C\,I^{\nf12}\,\ell^{\frac{d-2}2}\,,
\qquad\mbox{so that}\quad
I\leq C\ell^{d-2}\,.
\end{equation*}
For~$k\in(0,1]$, testing with~$\min\{p_G,k\}-kp_G$ shows that~$\min\{p_G,k\}$ has the energy~$kI$.

Now let~$k$ be the essential infimum of~$p_G$ over~$B_{|x-z|/5}(x)$. The ball~$B_{0.8|x-z|}(x)$ lies in~$B_{8R_{\rm rep}}(x_\gamma)\setminus G$, and by~(b) the old labels satisfy~\eqref{e.harnack.size} in it. So Theorem~\ref{t.harnack}, applied to~$p_G+\epsilon$ with~$s=0.4\,|x-z|$ and without drift, gives~$p_G\leq e^{C_{\rm H}}k$ a.e.\ on~$B_{|x-z|/5}(x)$. As~$\mathcal K_n\subseteq B_{2.6}[\cH_n]$ (Lemma~\ref{l.holes}(ii)), condition~(b) and Lemma~\ref{l.hierarchy}(c) show that the part of this ball off the old obstacle has volume at least~$c\,|x-z|^d$. There~$\min\{p_G,k\}=k$, and Sobolev's inequality off the old obstacle and~\eqref{e.rep.ell} give
\begin{equation*}
c\,k\,|x-z|^{\frac{d-2}2}\leq\bigl\|\min\{p_G,k\}\bigr\|_{L^{2d/(d-2)}(\Rd\setminus\mathcal K_n)}\leq C\,(kI)^{\nf12}\,,
\end{equation*}
that is, $k\leq CI\,|x-z|^{2-d}\leq C(\ell/|x-z|)^{d-2}$. This proves~\eqref{e.rep.cap}.

\smallskip

\emph{Step 5.} We prove~(ii). In the punctured repair ball we split~$u_\gamma-1=v_f+v_h$, where
\begin{equation*}
\nabla\cdot\bigl((\a'_{n+1})^t\nabla v_f+u_\gamma\,\theta_\gamma\ee'_{n+1}\bigr)=0
\end{equation*}
and~$v_f$ vanishes on its boundary. By~\eqref{e.rep.drift}, the field~$u_\gamma\theta_\gamma\ee'_{n+1}$ vanishes in the punctured repair ball on the old obstacle and outside the balls~$\overline B_{4\hat r_\alpha}(x_\alpha)$, $\alpha\in\gamma$, of total volume at most~$CW_0\max_\alpha\hat r_\alpha^d$. So Lemma~\ref{l.truncation}(i) in that ball, applied to~$\pm v_f$, then~(i), (T2), \eqref{e.rep.sizes} and~\eqref{e.rep.caps} give
\begin{equation}
\label{e.rep.forced}
\|v_f\|_{L^\infty}\leq C\,W_0\,H_0^{N^{\rm core}_\gamma}\Bigl(\frac{\max_\alpha\hat r_\alpha}T\Bigr)^{\nf12}\eps_{n+1}L_{n+1}^{-\nf54}\leq r^{-2.6\tau}\,.
\end{equation}
The function~$v_h$ solves the homogeneous equation in the punctured repair ball, it vanishes on~$\partial W_\gamma$, and~$|v_h|\leq H_0^{N^{\rm core}_\gamma}$ on each sphere~$\partial B_{3.5r_{{\rm core},i}}(y_i)$, by~(i). Since~$\widetilde\a=(\a'_{n+1})^t$ there, the maximum principle of Lemma~\ref{l.rough}(i) bounds~$|v_h|$ by~$H_0^{N^{\rm core}_\gamma}$ times the sum of the potentials~$p_G$ of the balls~$G=\overline B_{3.5r_{{\rm core},i}}(y_i)$. Likewise, $v_f$ solves the homogeneous equation outside the balls~$G'=\overline B_{4\hat r_\alpha}(x_\alpha)$, $\alpha\in\gamma$, by~\eqref{e.rep.drift}. So~$|v_f|$ is at most~$r^{-2.6\tau}$ times the sum of their potentials there, and also in the rest of the punctured repair ball, where one of these potentials equals one. Hence
\begin{equation}
\label{e.rep.barrier}
|u_\gamma-1|\leq H_0^{N^{\rm core}_\gamma}\sum_Gp_G+r^{-2.6\tau}\sum_{G'}p_{G'}\quad\mbox{a.e.\ in the punctured repair ball.}
\end{equation}

Now let~$x\in W_\gamma$ lie outside the balls~$B_{1.01\tilde r_\alpha}(x_\alpha)$, $\alpha\in\gamma$. Step~4 applies at~$x$ to~$G=\overline B_{3.5r_{\rm core}}(y)$, where~$\overline B_{r_{\rm core}}(y)$ is a core of the candidate~$\alpha$. Condition~(a) holds by the separation of the cores and by~(T3), because~$1.14\cdot3.5<4$. Condition~(b) holds because~$|x-y|\geq\max\{r^{0.2\tau}r_{\rm core},0.01\,\tilde r_\alpha\}$, by~\eqref{e.rep.nested}, while the old labels have~$\tilde r_\beta\leq r^{-0.25\tau}\tilde r_\alpha$, by Lemma~\ref{l.rep.geometry}(d).

Step~4 applies to~$G'=\overline B_{4\hat r_\alpha}(x_\alpha)$ if~$|x-x_\alpha|\geq20\hat r_\alpha$, by Lemma~\ref{l.rep.geometry}(c) and~(d); otherwise we use that the potential is at most one. So~\eqref{e.rep.cap}, \eqref{e.rep.barrier} and the continuity of~$u_\gamma$ give~$|u_\gamma(x)-1|\leq C\mathcal P_\gamma(x)$. Finally, each term of the first sum of~$\mathcal P_\gamma(x)$ is at most~$r^{-0.2\tau}$, there are at most~$W_0$ cores and~$W_0$ candidates, and~$W_0H_0^{W_0}\leq r^{0.001\tau}$; so~$\mathcal P_\gamma(x)\leq Cr^{-0.19\tau}$.
\end{proof}

\subsection{Installation}
\label{ss.rep.install}

We define the pair of stage~$n+1$ and prove Proposition~\ref{p.install}; the main step is Lemma~\ref{l.rep.profile}.

\begin{definition}[Installation]
\label{d.install}
Let~$n\geq8$, and let~$\gamma$ be a group admitted at stage~$n+1$, with the solution~$u_\gamma$ of~\eqref{e.unit} and its current
\begin{equation*}
J_\gamma\coloneqq(\a'_{n+1})^t\nabla u_\gamma+u_\gamma\,\theta_\gamma\ee'_{n+1}\,.
\end{equation*}
Let~$\mathbf P_\gamma$ be the field~$\iota$ which Proposition~\ref{p.sweep} gives, in the inward case, for the increasing pair~$\cV^{\rm new}_{n+1}\subseteq\cU_{n+1}$ at stage~$n$, for the current~$J_\gamma$, and for the balls~$B_{1.50R_{\rm rep}}(x_\gamma)$ and~$B_{1.8R_{\rm rep}}(x_\gamma)$. With the quotient distance~$\dist_n$ of Definition~\ref{d.admission}(iv), let
\begin{equation*}
\zeta_\gamma\coloneqq\min\Bigl\{1,\frac{\bigl(1.47\,R_{\rm rep}-\dist_n(\cdot,x_\gamma)\bigr)_+}{0.21\,R_{\rm rep}}\Bigr\}\,,
\qquad
g_\gamma\coloneqq1+\zeta_\gamma\,(u_\gamma-1)\,,
\qquad
\h^{\rm add}_\gamma\coloneqq\zeta_\gamma\,\mathbf P_\gamma\,,
\end{equation*}
where~$g_\gamma$ is extended by one outside~$W_\gamma$ and~$\h^{\rm add}_\gamma$ by zero outside~$B_{1.50R_{\rm rep}}(x_\gamma)$. The fields of stage~$n+1$ are
\begin{equation*}
\rho_{n+1}\coloneqq g_{\rm all}\,\rho'_{n+1}
\qand
\h_{n+1}\coloneqq g_{\rm all}\,\h'_{n+1}+\h^{\rm add}_{\rm all}\,,
\quad\mbox{where}\quad
g_{\rm all}\coloneqq\prod_\gamma g_\gamma
\ \ \mbox{and}\ \
\h^{\rm add}_{\rm all}\coloneqq\sum_\gamma\h^{\rm add}_\gamma\,,
\end{equation*}
the product and the sum being over the groups admitted at stage~$n+1$. For~$n\leq7$ there is no group, and the fields of stage~$n+1$ are the updated pair.
\end{definition}

The balls which~$\dist_n$ collapses are far smaller than~$R_{\rm rep}$, so Lemmas~\ref{l.rep.geometry}(d) and~\ref{l.quotient} give
\begin{equation}
\label{e.rep.zeta}
\zeta_\gamma=1\ \ \mbox{on }B_{1.26R_{\rm rep}}(x_\gamma)\,,
\qquad
\zeta_\gamma=0\ \ \mbox{outside }\overline B_{1.49R_{\rm rep}}(x_\gamma)\,,
\qquad
|\nabla\zeta_\gamma|\leq\frac5{R_{\rm rep}}\,,
\end{equation}
and~$\nabla\zeta_\gamma=0$ a.e.\ on every ball~$B_{4\hat r_\beta}(x_\beta)$ of an old label. So~$g_\gamma-1$ and~$\h^{\rm add}_\gamma$ vanish outside~$\overline B_{1.49R_{\rm rep}}(x_\gamma)$. Moreover, $g_\gamma$ lies between one and~$u_\gamma$, so it is positive.

Proposition~\ref{p.sweep} applies in Definition~\ref{d.install}: the hierarchy~$\cH_{n+1}$ is admissible, by Lemma~\ref{l.rep.geometry}(e), the current~$J_\gamma$ belongs to~$L^{2d}(B_{1.8R_{\rm rep}}(x_\gamma))$ and is divergence-free in this ball, by Lemma~\ref{l.unit}, and every connected component of~$\cU_{n+1}$ which meets~$\overline B_{1.50R_{\rm rep}}(x_\gamma)$ lies in~$B_{1.8R_{\rm rep}}(x_\gamma)$. Indeed, such a component lies in a slightly larger ball concentric with its root (Proposition~\ref{p.enlargement}(a) and Definition~\ref{d.attached}). If the root has a label~$\alpha$ of generation~$n+1$, this ball is~$B_{1.51\tilde r_\alpha}(x_\alpha)$, and~$\alpha\in\gamma$. Otherwise we call the component \emph{old}, and Lemma~\ref{l.rep.geometry}(d) bounds its diameter: for every~$\alpha\in\gamma$,
\begin{equation}
\label{e.rep.oldcomp}
\mbox{an old component has diameter at most~$4\,C_{\rm attach}\,r^{-0.25\tau}\,\tilde r_\alpha\leq\tfrac1{100}\,r^{-0.2\tau}\,\tilde r_\alpha$.}
\end{equation}

In the next two lemmas, $\gamma$ is a group admitted at stage~$n+1$, with~$n\geq8$. The points~$y_i$ and~$x_\alpha$ are the \emph{centers} of the profile~$\mathcal P_\gamma$, and the distance to the candidates is measured by
\begin{equation*}
\mathfrak d(y)\coloneqq\min_{\alpha\in\gamma}\bigl(|y-x_\alpha|-1.05\,\tilde r_\alpha\bigr)\,;
\end{equation*}
by~\eqref{e.rep.nested}, every center~$c$ of the profile satisfies~$|y-c|\geq\mathfrak d(y)$.

\begin{lemma}[The current off the removed set]
\label{l.rep.current}
There exists~$C(d)<\infty$ such that, for all~$z\in\Rd$ and~$\ell>0$ with~$r^{-0.2\tau}\min_{\alpha\in\gamma}\tilde r_\alpha\leq\ell\leq\mathfrak d(z)/16$ and~$B_{8\ell}(z)\subseteq B_{1.8R_{\rm rep}}(x_\gamma)$,
\begin{equation}
\label{e.rep.local}
\ell\,\bigl\|\indc_{\Rd\setminus\cW_4}J_\gamma\bigr\|_{\L^2(B_{2\ell}(z))}\leq C\,\mathcal P_\gamma(z)
\end{equation}
and
\begin{equation}
\label{e.rep.local2}
\ell\,\bigl\|\indc_{\Rd\setminus\cW_5}J_\gamma\bigr\|_{\L^{2d}(B_\ell(z))}\leq2^{C(n+10)^2}\,\mathcal P_\gamma(z)\,.
\end{equation}
\end{lemma}

\begin{proof}
Since~$\mathfrak d(z)\geq16\ell$, the ball~$B_{8\ell}(z)$ lies outside the balls~$B_{1.05\tilde r_\alpha}(x_\alpha)$, hence in the set of Lemma~\ref{l.unit}(i), and~$\theta_\gamma\ee'_{n+1}=0$ a.e.\ on~$B_{8\ell}(z)\cap\mathcal K_n$ by~\eqref{e.rep.drift}. Let~$\xi$ be a cutoff of the form~\eqref{e.upd.cutoff}, centered at~$z$, which collapses the balls~$\overline B_{4\hat r_\beta}(x_\beta)$ of the old labels. Their radii are at most~$10^{-3}\ell$, by Lemma~\ref{l.rep.geometry}(d) and the lower bound for the radius, so we can arrange that~$\xi$ equals one on~$B_{2\ell}(z)$ and vanishes outside~$B_{4\ell}(z)$, with~$|\nabla\xi|\leq C/\ell$; and its gradient vanishes a.e.\ on~$\cW_4$.

By~\eqref{e.rep.ell} off~$\cW_4$, testing~\eqref{e.unit} with~$\xi^2(u_\gamma-1)$ bounds the left side of~\eqref{e.rep.local} by a multiple of
\begin{equation*}
\sup_{B_{4\ell}(z)}|u_\gamma-1|+\ell\,\|u_\gamma\theta_\gamma\ee'_{n+1}\|_{\L^{2d}(B_{4\ell}(z))}\,,
\end{equation*}
and Theorem~\ref{t.gradient}(ii), in the ball~$B_\ell(z)$, for the increasing pair~$\cW_4\subseteq\cW_5$ and the forcing~$u_\gamma\theta_\gamma\ee'_{n+1}$, bounds the left side of~\eqref{e.rep.local2} by~$2^{C(n+10)^2}$ times the same sum.

Every center~$c$ of the profile has~$|z-c|\geq16\ell$, so~$\mathcal P_\gamma\leq C\mathcal P_\gamma(z)$ on~$B_{4\ell}(z)$, and Lemma~\ref{l.unit}(ii) bounds the supremum by~$C\mathcal P_\gamma(z)$. The second term vanishes unless~$B_{4\ell}(z)$ meets a ball~$B_{4\hat r_\alpha}(x_\alpha)$, $\alpha\in\gamma$. In that case~$16\ell\leq\mathfrak d(z)\leq4\ell+4\hat r_\alpha$, so~$\ell\leq\hat r_\alpha/3$ and~$|z-x_\alpha|\leq6\hat r_\alpha$, and the term is at most~$C\mathcal P_\gamma(z)$: by Lemma~\ref{l.unit}(i) and~(T2), as in~\eqref{e.rep.forced},
\begin{equation*}
\ell\,\|u_\gamma\theta_\gamma\ee'_{n+1}\|_{\L^{2d}(B_{4\ell}(z))}\leq C\,H_0^{N^{\rm core}_\gamma}\Bigl(\frac\ell T\Bigr)^{\nf12}\eps_{n+1}L_{n+1}^{-\nf54}\leq r^{-2.6\tau}\leq C\,r^{-2.05\tau}\min\Bigl\{1,\frac{4\hat r_\alpha}{|z-x_\alpha|}\Bigr\}^{d-2}\,.
\end{equation*}
\end{proof}

\begin{lemma}[Profile of the primitive]
\label{l.rep.profile}
There exists~$C(d)<\infty$ such that
\begin{equation}
\label{e.rep.profile}
|u_\gamma-1|+|\mathbf P_\gamma|\leq2^{C(n+10)^2}\,(\log r)\,\mathcal P_\gamma
\qquad\mbox{on }B_{1.49R_{\rm rep}}(x_\gamma)\setminus\cU_{n+1}\,.
\end{equation}
\end{lemma}

\begin{proof}
Fix~$x\in B_{1.49R_{\rm rep}}(x_\gamma)\setminus\cU_{n+1}$. Since~$B_{1.50}[\cH_{n+1}]\subseteq\cU_{n+1}$ (Proposition~\ref{p.enlargement}(c)), the point~$x$ lies outside the balls~$B_{1.50\tilde r_\alpha}(x_\alpha)$, $\alpha\in\gamma$. So~$|u_\gamma(x)-1|\leq C\mathcal P_\gamma(x)$ by Lemma~\ref{l.unit}(ii), and~$\mathfrak d(x)\geq0.45\,\tilde r_\alpha$ for some~$\alpha\in\gamma$. It remains to bound~$\mathbf P_\gamma(x)$; the heart of the proof is Step~3.

\smallskip

\emph{Step 1.} We split the Riesz potential of Proposition~\ref{p.sweep}(iii) into three parts. Let~$V_A$, $W_A$ and~$\widetilde J_\gamma$ be the sets and the current of this proposition for the current~$J_\gamma$. The set~$\cV^{\rm new}_{n+1}$ contains~$\cW_5$ and the balls~$B_{1.10\tilde r_\alpha}(x_\alpha)$ of the new labels (Proposition~\ref{p.enlargement}), so~$J_\gamma=\indc_{\Rd\setminus\cW_5}J_\gamma$ outside it. By Proposition~\ref{p.sweep}(ii), $\widetilde J_\gamma=J_\gamma$ outside~$W_A$, and for every union~$S$ of connected components of~$W_A$ and~$p\in\{2,2d\}$,
\begin{equation}
\label{e.rep.sweep}
\|\widetilde J_\gamma\|_{L^p(S)}\leq2^{C(n+10)^2}\,\|J_\gamma\|_{L^p(S\setminus\cV^{\rm new}_{n+1})}\,.
\end{equation}
Moreover, $J_\gamma=0$ a.e.\ on the part of~$\cV^{\rm new}_{n+1}\cap B_{1.50R_{\rm rep}}(x_\gamma)$ outside~$W_A$, because this set lies in components which are not active. So, since~$x\notin V_A$, the bound~\eqref{e.sweep.theta} gives
\begin{equation}
\label{e.rep.split}
|\mathbf P_\gamma(x)|\leq C\int_{B_{1.50R_{\rm rep}}(x_\gamma)\setminus\cV^{\rm new}_{n+1}}\frac{|J_\gamma(y)|}{|x-y|^{d-1}}\,dy+C\int_{W_A}\frac{|\widetilde J_\gamma(y)|}{|x-y|^{d-1}}\,dy\,.
\end{equation}
Each component of~$W_A$ lies in a component of~$\cU_{n+1}$: in a ball~$B_{1.51\tilde r_\alpha}(x_\alpha)$, $\alpha\in\gamma$, and then we call it \emph{new}, or in an old component, of diameter at most~$10^{-5}\ell_0$ by~\eqref{e.rep.oldcomp}, where
\begin{equation*}
\ell_0\coloneqq10^3\,r^{-0.2\tau}\min_{\alpha\in\gamma}\tilde r_\alpha
\end{equation*}
is~$10^3$ times the least radius of Lemma~\ref{l.rep.current}. The \emph{near field} consists of the first integral of~\eqref{e.rep.split} over~$B_{2\ell_0}(x)$ and of the second over the components of the second kind which meet~$B_{\ell_0}(x)$; the \emph{far field}, of the first integral outside~$B_{\ell_0}(x)$ and of the second over the other components of this kind.

\smallskip

\emph{Step 2.} We bound the near field, whose components lie in~$B_{2\ell_0}(x)$. As~$\ell_0$ is far smaller than~$\mathfrak d(x)$, Lemma~\ref{l.rep.current} applies at~$x$ with the radius~$2\ell_0$. Since~$|x-\cdot|^{1-d}$ has norm~$C\ell_0^{\nf12}$ in~$L^{2d/(2d-1)}(B_{2\ell_0}(x))$ and~$|B_{2\ell_0}(x)|^{\nf1{2d}}=C\ell_0^{\nf12}$, H\"older's inequality, \eqref{e.rep.sweep} and~\eqref{e.rep.local2} bound the near field by
\begin{equation*}
2^{C(n+10)^2}\,\ell_0\,\bigl\|\indc_{\Rd\setminus\cW_5}J_\gamma\bigr\|_{\L^{2d}(B_{2\ell_0}(x))}\leq2^{C(n+10)^2}\,\mathcal P_\gamma(x)\,.
\end{equation*}

\smallskip

\emph{Step 3.} We bound the far field. We work in the ball~$B_{1.51R_{\rm rep}}(x_\gamma)$, which contains the components of the far field: each of them lies in an old component, which meets~$\overline B_{1.50R_{\rm rep}}(x_\gamma)$ and has diameter at most~$10^{-5}\ell_0$. Let~$y$ be a point of this ball outside~$\cV^{\rm new}_{n+1}$ with~$|y-x|\geq\ell_0$. It lies outside the balls~$B_{1.10\tilde r_\alpha}(x_\alpha)$, so~$\mathfrak d(y)\geq\ell_0$, and Lemma~\ref{l.rep.current} applies at~$y$ with the radius~$10^{-3}\min\{|y-x|,\mathfrak d(y)\}$.

We cover these points by balls~$B_{\ell_k}(y_k)$ with these radii, such that the doubled balls~$B_{2\ell_k}(y_k)$ have bounded overlap. On a doubled ball the quantities~$|x-y|$, $\mathfrak d(y)$ and~$\mathcal P_\gamma(y)$ are comparable with their values at~$y_k$. A component of the far field not contained in~$\cV^{\rm new}_{n+1}$ meets the covered set, hence some ball~$B_{\ell_k}(y_k)$, and then lies in the doubled ball. So the Cauchy--Schwarz inequality, \eqref{e.rep.sweep} and~\eqref{e.rep.local} at~$y_k$ with the radius~$\ell_k$ give, for the part of the far field in~$B_{2\ell_k}(y_k)$, the bound
\begin{equation*}
2^{C(n+10)^2}\,|x-y_k|^{1-d}\,\ell_k^{d-1}\,\mathcal P_\gamma(y_k)\leq2^{C(n+10)^2}\int_{B_{\ell_k}(y_k)}\frac{\mathcal P_\gamma(y)}{|x-y|^{d-1}\,\min\{|x-y|,\mathfrak d(y)\}}\,dy\,.
\end{equation*}
So the far field is at most~$2^{C(n+10)^2}$ times the integral of the same integrand over the union of the covering balls, which lies in~$B_{1.6R_{\rm rep}}(x_\gamma)$, outside~$B_{\ell_0/2}(x)$ and outside the balls~$B_{1.09\tilde r_\alpha}(x_\alpha)$, $\alpha\in\gamma$.

Where~$\mathfrak d(y)\geq|y-x|/4$, the minimum in the integrand is at least~$|x-y|/4$, and every center~$c$ has~$|x-c|\leq|x-y|+|y-c|\leq5\,|y-c|$, so~$\mathcal P_\gamma(y)\leq5^{d-2}\mathcal P_\gamma(x)$. These points contribute at most
\begin{equation*}
C\,\mathcal P_\gamma(x)\int_{\ell_0/2\leq|y-x|\leq4R_{\rm rep}}\frac{dy}{|x-y|^d}\leq C\,(\log r)\,\mathcal P_\gamma(x)\,.
\end{equation*}

At each other point~$y$ of the union, let~$\alpha$ be a candidate which attains the minimum in~$\mathfrak d(y)$. Then~$|y-x|$ is comparable with~$|x-x_\alpha|\geq1.5\,\tilde r_\alpha$, and the minimum in the integrand is~$\mathfrak d(y)$, between~$0.04\,\tilde r_\alpha$ and~$C\,|x-x_\alpha|$. For a dyadic number~$s$ in this range, the points~$y$ with this~$\alpha$ and~$\mathfrak d(y)\in[s,2s)$ fill a volume of at most~$C(\tilde r_\alpha+s)^{d-1}s$, and at such a point every center of the profile satisfies~$|x-c|\leq|x-y|+|y-c|\leq(1+C\,|x-x_\alpha|/s)\,|y-c|$. So they contribute at most
\begin{equation*}
C\,\mathcal P_\gamma(x)\Bigl(\frac{|x-x_\alpha|}s\Bigr)^{d-2}\frac{(\tilde r_\alpha+s)^{d-1}\,s}{|x-x_\alpha|^{d-1}\,s}
\leq C\,\mathcal P_\gamma(x)\times
\begin{cases}
(\tilde r_\alpha/|x-x_\alpha|)\,(\tilde r_\alpha/s)^{d-2} & \mbox{if }s\leq\tilde r_\alpha\,,\\
s/|x-x_\alpha| & \mbox{if }s\geq\tilde r_\alpha\,.
\end{cases}
\end{equation*}
Both cases sum to at most~$C\mathcal P_\gamma(x)$ over the dyadic values of~$s$, and there are at most~$W_0\leq C\log r$ candidates. So the far field is at most~$2^{C(n+10)^2}(\log r)\mathcal P_\gamma(x)$.

\smallskip

\emph{Step 4.} We bound the part of the new components. Let~$\alpha\in\gamma$. Outside~$\cV^{\rm new}_{n+1}$, the new components in the ball of~$\alpha$ lie in the annulus~$B_{1.51\tilde r_\alpha}(x_\alpha)\setminus B_{1.10\tilde r_\alpha}(x_\alpha)$, where~$\mathfrak d\geq0.05\,\tilde r_\alpha$. This part of them is covered by~$C(d)$ balls, of a radius which is a small multiple of~$\tilde r_\alpha$, to which Lemma~\ref{l.rep.current} applies, and on which~$\mathcal P_\gamma\leq C\max\{1,|x-x_\alpha|/\tilde r_\alpha\}^{d-2}\mathcal P_\gamma(x)$.

If~$|x-x_\alpha|\leq4\tilde r_\alpha$, we argue as in Step~2, with H\"older's inequality on~$B_{6\tilde r_\alpha}(x)$, which contains these components, and~\eqref{e.rep.local2}. Otherwise~$|x-y|\geq|x-x_\alpha|/2$ on them, and we argue as in Step~3, with the Cauchy--Schwarz inequality and~\eqref{e.rep.local}. In both cases their part of~\eqref{e.rep.split} is at most~$2^{C(n+10)^2}\mathcal P_\gamma(x)$; there are at most~$C\log r$ candidates, and Steps~2 to~4 give~\eqref{e.rep.profile}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.install}]
We fix an admitted group~$\gamma$. The term~$\mathbf r_\gamma$ of~\eqref{e.prop.cutoff} vanishes outside~$\overline B_{1.49R_{\rm rep}}(x_\gamma)$, by~\eqref{e.rep.zeta}, and we extend it by zero.

\smallskip

\emph{Part~\textup{(i)}.} By Lemma~\ref{l.unit} and Proposition~\ref{p.sweep}, $u_\gamma\in W^{1,2d}_{\rm loc}(W_\gamma)$, and in the ball~$B_{1.50R_{\rm rep}}(x_\gamma)$ the field~$\mathbf P_\gamma$ belongs to~$W^{1,2d}$ and has the divergence~$J_\gamma$. The cutoff~$\zeta_\gamma$ is Lipschitz with support in this ball, and the updated pair belongs to the algebra~$W^{1,2d}_{\rm loc}(\Rd)$; so do~$\rho_{n+1}$ and~$\h_{n+1}$.

They equal the updated pair outside the repair balls, so~$\ee_{n+1}=\ee'_{n+1}$ there. In~$W_\gamma$, by Lemma~\ref{l.rep.geometry}(c), the pair~$(\rho_{n+1},\h_{n+1})$ is obtained from the updated pair with the multiplier~$g_\gamma$ and the skew-symmetric field~$\zeta_\gamma\mathbf P_\gamma$, both with the drift~$\b_{m_{n+1}}$, so Lemma~\ref{l.gauge}(ii) gives
\begin{equation*}
\ee_{n+1}=g_\gamma\,\ee'_{n+1}+(\a'_{n+1})^t\nabla g_\gamma-\nabla\cdot(\zeta_\gamma\mathbf P_\gamma)\,.
\end{equation*}
We insert~$\nabla g_\gamma=\zeta_\gamma\nabla u_\gamma+(u_\gamma-1)\nabla\zeta_\gamma$ and~$\nabla\cdot(\zeta_\gamma\mathbf P_\gamma)=\zeta_\gamma J_\gamma+\mathbf P_\gamma^t\nabla\zeta_\gamma$. The terms with~$\zeta_\gamma(\a'_{n+1})^t\nabla u_\gamma$ cancel; this is the identity of~(i). On~$B_{3.5\hat r_\alpha}(x_\alpha)$, $\alpha\in\gamma$, we have~$\theta_\gamma=1$ by Lemma~\ref{l.rep.geometry}(d), and~$\zeta_\gamma=1$ by~\eqref{e.rep.nested} and~\eqref{e.rep.zeta}. So~$g_\gamma=u_\gamma$ and~$\nabla\zeta_\gamma=0$ there, and~$\ee_{n+1}=0$ a.e.\ on~$\mathcal N_{n+1}$.

\smallskip

\emph{Part~\textup{(ii)}.} Since~$0\leq\zeta_\gamma\leq1$ and~$\zeta_\gamma$ vanishes outside~$\overline B_{1.49R_{\rm rep}}(x_\gamma)$, the first bound is~\eqref{e.rep.profile}. For the second, at most one group contributes at each point, $2^{C(n+10)^2}\log r\leq r^{0.001\tau}$, and~$\mathcal P_\gamma\leq Cr^{-0.19\tau}$ outside the balls~$B_{1.01\tilde r_\alpha}(x_\alpha)$ (Lemma~\ref{l.unit}(ii)), which lie in~$\cU_{n+1}$ (Proposition~\ref{p.enlargement}(c)).

\smallskip

\emph{Part~\textup{(iii)}.} The gradient~$\nabla\zeta_\gamma$ vanishes a.e.\ on~$\cU_{n+1}\subseteq B_{1.51}[\cH_{n+1}]$: it vanishes on the balls of the old labels, as noted after~\eqref{e.rep.zeta}, and the balls~$B_{1.51\tilde r_\alpha}(x_\alpha)$ of the labels of generation~$n+1$ lie in~$\{\zeta_\gamma=1\}$ or in~$\{\zeta_\gamma=0\}$, by~\eqref{e.rep.nested}. So~\eqref{e.rep.profile} and~$|\a'_{n+1}|\leq2$ apply on the support of~$\nabla\zeta_\gamma$, where~$|\nabla\zeta_\gamma|\leq5/R_{\rm rep}$ and~$|y-x_\gamma|\geq1.26R_{\rm rep}$.

The centers of the profile lie in~$\overline B_{R_{\rm rep}}(x_\gamma)$, so every denominator in~$\mathcal P_\gamma(y)$ is at least~$0.26R_{\rm rep}$ at such a point~$y$. As~$d\geq3$, and by~\eqref{e.rep.sizes} and~\eqref{e.rep.caps},
\begin{equation*}
\mathcal P_\gamma(y)\leq C\,W_0\Bigl(H_0^{W_0}\,\frac{\max_ir_{{\rm core},i}}{R_{\rm rep}}+r^{-2.05\tau}\,\frac{\max_\alpha\hat r_\alpha}{R_{\rm rep}}\Bigr)\leq r^{-2.33\tau}\,.
\end{equation*}
Since~$T/R_{\rm rep}\leq L^{\nf14}\leq r^{0.13\tau}$, this gives~$T|\mathbf r_\gamma|\leq r^{-2.19\tau}$, and the repair balls are disjoint.

\smallskip

\emph{Part~\textup{(iv)}.} Let~$Q=x+T\cu_0$. The labels of generation~$n+1$ whose balls~$B_{4\hat r_\alpha}(x_\alpha)$ meet~$Q$, and the groups whose repair balls meet~$Q$, have their centers in~$x+2T\cu_0$; by the count of Lemma~\ref{l.rep.geometry}(e), there are at most~$2^dW_0$ of each. So~$|Q\setminus Q_0|\leq CW_0(r^{-2.25\tau}T)^d\leq\nf12|Q|$.

For the norm, let~$c$ be a center of the profile of a group~$\gamma$. The exponent~$p'=\nf{2d}{(2d-1)}$ of~(iv) satisfies~$(d-2)p'<d$ and~$d/p'=d-\nf12$, so
\begin{equation*}
\bigl\||\cdot-c|^{2-d}\bigr\|_{L^{p'}(B_{3R_{\rm rep}}(c))}=C\,R_{\rm rep}^{\nf32}\,,
\end{equation*}
and~$B_{3R_{\rm rep}}(c)$ contains~$B_{1.49R_{\rm rep}}(x_\gamma)$, outside which~$g_\gamma-1$ and~$\h^{\rm add}_\gamma$ vanish. By~\eqref{e.rep.profile}, with the minima in~$\mathcal P_\gamma$ bounded by their second entries, by Minkowski's inequality, by~$|Q_0|\geq\nf12T^d$ and~\eqref{e.rep.sizes}, and as~$d\geq3$, the left side of~(iv) is at most
\begin{equation*}
C\,r^{0.002\tau}\,W_0^2\,\max_\gamma\Bigl(\frac{R_{\rm rep}}T\Bigr)^{\nf32}\Bigl[\frac{\max_ir_{{\rm core},i}}T+r^{-2.05\tau}\,\frac{\max_\alpha\hat r_\alpha}T\Bigr]\leq r^{0.003\tau-0.18\tau-2.47\tau}\leq r^{-2.55\tau}\,.
\qedhere
\end{equation*}
\end{proof}

\subsection{Records and sealing}
\label{ss.rep.sealing}

We prove Proposition~\ref{p.records} from two lemmas, on the holes and on the merges near a good site.

\begin{lemma}[Rebuilding the holes]
\label{l.rep.rebuild}
Let~$n\geq8$. Every hole of~$\mathcal D_n$ or of~$\mathcal D_{n+1}$ which meets a ball~$B_{3.2\hat r_\alpha}(x_\alpha)$ of a label~$\alpha$ of generation~$n+1$ lies in~$\mathcal N_{n+1}$. Every other hole of~$\mathcal D_n$ is a hole of~$\mathcal D_{n+1}$, every other hole of~$\mathcal D_{n+1}$ is a hole of~$\mathcal D_n$, and their root balls are the same.
\end{lemma}

\begin{proof}
The holes of~$\cH_n$ and of~$\cH_{n+1}$ are the connected components of the fixed obstacles built on the lists~$(x_\beta,1.2\hat r_\beta)$ of the two hierarchies, which differ by the members of generation~$n+1$. For the list of~$\cH_{n+1}$ these come first, and their balls~$B_{3\hat r_\alpha}(x_\alpha)$ are retained as roots. By the remark after Definition~\ref{d.insertion}, the ball which the construction retains for a member~$(z,s)$ lies in~$B_{(2\cdot12^d+3)s}(z)$, and is decided by the balls retained before which meet this ball. A member of generation~$k$ has~$s\leq1.2\,r_{k-1}^{-2.25\tau}r_k$, and these bounds at least double from one generation to the next. By induction over the generations, from~$n$ down, a ball which only one of the two constructions retains lies within distance~$5\,(2\cdot12^d+3)\,r_{n-1}^{-2.25\tau}r$ of a ball~$B_{3\hat r_\alpha}(x_\alpha)$, hence in~$B_{3.1\hat r_\alpha}(x_\alpha)$, by Lemma~\ref{l.rep.geometry}(d).

So a hole of either construction which does not meet the balls~$B_{3.2\hat r_\alpha}(x_\alpha)$ consists of common balls and meets no other ball, and it is a hole of both, with the same root. A hole which meets~$B_{3.2\hat r_\alpha}(x_\alpha)$ either has an old root, and then its diameter is at most~$6.1\,\hat r_\beta\leq\hat r_\alpha/100$, or it is the hole of the root~$B_{3\hat r_\alpha}(x_\alpha)$, which lies in~$B_{3.03\hat r_\alpha}(x_\alpha)$. In both cases it lies in~$B_{3.5\hat r_\alpha}(x_\alpha)\subseteq\mathcal N_{n+1}$.
\end{proof}

\begin{lemma}[Near a good site]
\label{l.rep.good}
Let~$n\geq8$ and~$z\in\Zd$, and assume~$\cG_{n+1}(z)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item In the merges of Definition~\ref{d.admission}, no input ball which meets~$z+40T\cu_0$ is discarded.

\item Let~$q$ be a record with~$n-8\leq h_q\leq n-4$ which is active at stage~$n$ and whose masked region meets~$z+36T\cu_0$. Then~$q$ is in the ancestry of a core, and its masked region lies in this core.

\item Every group~$\gamma$ with~$x_\gamma\in z+33T\cu_0$ is admitted.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose that such a ball is discarded. By Lemma~\ref{l.rep.geometry}(a), the input balls within distance~$T/100$ of it, which lie in~$z+41T\cu_0$, have total weight greater than the cap. In the merge of the records, of the candidates or of the groups, distinct input balls have disjoint ancestries, the weight of a ball is at most the number of records in its ancestry, and the raw clusters of these records lie in the ball, by Lemma~\ref{l.rep.geometry}(c). These records have ages five to nine, so by Lemma~\ref{l.upd.records}\ref{i.upd.clusters} there are fewer than~$5N_{n+4}<W_0$ of them, a contradiction. In the merge of the old labels of a generation~$k\geq n-3$, every ball has weight one, and the distance may be replaced by~$r_{n-3}/4$. Among these balls there are fewer than~$5N_{n+4}$ current balls, since each has a record of its own in its ancestry, and at most~$2^d\cdot5\,(20+N_{k+3})$ balls of labels of generation~$k$, whose centers lie in a ball of radius~$r_k/2$, by the count~\eqref{e.ind.count} of~(\textbf{H2}). The total is less than~$W_1$, a contradiction.

\smallskip

(b) The ball~$\overline B_{2.3r'_q}(y_q)$ is an input of the merge of the records, and it contains~$B_q(n+1)$, whose radius is at most~$2.19\,r'_q$. By~(a), neither this ball nor any of the balls into which it is merged is discarded, so it lies in a core with~$q$ in its ancestry.

Let~$D$ be an old hole incident to~$B_q(n+1)$, with root label~$\beta$ of generation~$k$, so that~$r_D=3\hat r_\beta$. If~$k\geq n-3$, the ball~$\overline B_{6\hat r_\beta}(x_\beta)$ contains~$B_{1.85r_D}(x_D)$, so it meets the current ball containing~$\overline B_{2.3r'_q}(y_q)$ when the labels of generation~$k$ are merged. Balls which meet are joined, and by~(a) their component is not discarded; so the core contains~$\overline B_{6\hat r_\beta}(x_\beta)\supseteq D$. If~$k\leq n-4$, by Definition~\ref{d.hierarchy}(ii)
\begin{equation*}
2.86\,r_D\leq9\,r_{n-5}^{-2.25\tau}\,r_{n-4}\leq0.1\,b_{n-8}\leq0.1\,r'_q\,,
\end{equation*}
because~$r_{n-4}\leq81\,r_{n-5}^{2\tau}r_{n-8}$ and~$r'_q\geq b_{h_q}\geq b_{n-8}$; so~$D$ lies in~$\overline B_{2.3r'_q}(y_q)$, by~\eqref{e.rep.region}.

\smallskip

(c) Let~$x_\gamma\in z+33T\cu_0$. As~$2R_{\rm rep}\leq T/2$, we have~$W_\gamma\subseteq x_\gamma+T\cu_0\subseteq z+34T\cu_0$. The cube~$x_\gamma+3T\cu_0$ lies in~$z+58T\cu_0$, so Lemma~\ref{l.upd.records}\ref{i.upd.clusters} gives~(T1). For the other two tests we show that the mask contains no point of the repair ball outside the cores at which~$\theta_\gamma\neq0$:
\begin{equation}
\label{e.rep.nomask}
\{\theta_\gamma\neq0\}\cap\Bigl(W_\gamma\setminus\bigcup_i\overline B_{r_{{\rm core},i}}(y_i)\Bigr)\cap\cP_n^-=\varnothing\,.
\end{equation}
Let~$y$ be such a point. By Lemma~\ref{l.rep.geometry}(d), $y\in B_{4\hat r_\alpha}(x_\alpha)$ for some~$\alpha\in\gamma$. Suppose that~$y$ lies in the masked region of a record~$q$ which is active at stage~$n$; then~$h_q\geq n-8$. If~$h_q\geq n-3$, then~$q$ vetoes~$\alpha$, because~$B_{4\hat r_\alpha}(x_\alpha)\subseteq I_n(B_{6\hat r_\alpha}(x_\alpha))$; but the candidates of a group are not vetoed.

If~$h_q\leq n-4$, then by~(b) the masked region lies in a core, which is not a core of~$\gamma$, because~$y$ lies outside the cores of~$\gamma$. By~(a) it is a core of a candidate~$\alpha'\notin\gamma$, so~$y\in\overline B_{\tilde r_{\alpha'}}(x_{\alpha'})$ by~\eqref{e.rep.nested}. Then~$|x_\alpha-x_{\alpha'}|\leq4\hat r_\alpha+\tilde r_{\alpha'}$, which contradicts the separation of the candidates.

By~\eqref{e.rep.nomask} and Proposition~\ref{p.update}(c) for the cube~$x_\gamma+T\cu_0$, the left side of~(T2) is at most
\begin{equation*}
T\,\bigl\|\indc_{\Rd\setminus\cP_n^-}\ee'_{n+1}\bigr\|_{\L^{2d}(x_\gamma+T\cu_0)}\leq\tfrac12\,\eps_{n+1}L_{n+1}^{-\nf54}\,,
\end{equation*}
which gives~(T2). For the first half of~(T3), let~$D\in\mathcal D_n$ contain a point of~$W_\gamma$ outside the cores with~$\theta_\gamma\neq0$; by~\eqref{e.upd.sets}, such holes cover the old obstacle there. By~\eqref{e.rep.nomask} and~\eqref{e.rep.incident}, $D$ does not meet the mask, so Lemma~\ref{l.upd.records}\ref{i.upd.selected} and Proposition~\ref{p.update}(b),(c) give~$\ee'_{n+1}=0$ a.e.\ on~$D$.

For the second half of~(T3), let~$\overline B_{r_{\rm core}}(y)$ be a core of~$\gamma$, and let a connected component of~$\mathcal K_n$ meet its annulus~$\overline B_{4r_{\rm core}}(y)\setminus B_{2r_{\rm core}}(y)$. The component lies in an old hole~$D$, with root label~$\beta$ of generation~$k$, and~$\diam D\leq6.1\,\hat r_\beta$, while~$r_{\rm core}\geq2.3\,b_{n-8}$. If~$k\leq n-4$, the computation of~(b) shows that~$\diam D$ is smaller than~$b_{n-8}$ by a power of~$r_{n-5}$, hence at most~$\min\{\gamma_*,r_{n-8}^{-0.25\tau}\}\,r_{\rm core}$.

Let~$k\geq n-3$. The ball~$\overline B_{6\hat r_\beta}(x_\beta)\supseteq D$ was an input when the labels of generation~$k$ were merged, and it was not merged into the ball which became the core, since~$D$ is not contained in the core. By~(a) it was not discarded, so after this merge it lay in a ball from which the ball~$\overline B_b(y')$ which became the core was separated; hence~$D$ does not meet~$B_{5b}(y')$. But~$D$ meets~$\overline B_{4r_{\rm core}}(y)$, so the ball~$\overline B_b(y')$ changed later. As separated current balls stay separated, a ball~$\overline B_{6\hat r_{\beta'}}(x_{\beta'})$ of a generation~$k'>k$ was merged into it, and by the windows of Definition~\ref{d.hierarchy}(ii)
\begin{equation*}
r_{\rm core}\geq6\,\hat r_{\beta'}\geq r_k^{0.3\tau}\,\hat r_\beta\,.
\end{equation*}
Since~$k\geq n-3$, this gives~$\diam D\leq6.1\,r_{n-3}^{-0.3\tau}r_{\rm core}\leq\min\{\gamma_*,r_{n-8}^{-0.25\tau}\}\,r_{\rm core}$ again.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.records}]
Let first~$n\leq7$. There are no holes and no groups, so every region is its base, every record of a date~$j\leq n$ is active at stages~$n$ and~$n+1$, and there are no omissions. Hence~$\cP_n^-=\bigcup_qB_q(n+1)=\bigcup\cP_{n+1}$ and~$\ee_{n+1}=\ee'_{n+1}$, part~(iv) and the seal~(\textbf{H4})(s) are void, the inclusion of~(iii) is trivial, and~(\textbf{H4})(b) at stage~$n+1$ is Proposition~\ref{p.update}(c).

\smallskip

\emph{Parts~\textup{(iv)}, \textup{(ii)} and~\textup{(i)}.} For~$n\geq8$, part~(iv) is Lemma~\ref{l.rep.geometry}(c) and~(e). Part~(ii) is Lemma~\ref{l.upd.records}\ref{i.upd.clusters}, since~$\cG_{n+1}(z)\subseteq\mathcal C_{n+1}(z)$. The inclusion of~(i) is Lemma~\ref{l.upd.records}\ref{i.upd.pending} at stage~$n+1$.

By the same item, the base of a pending record of~$\cP_{n+1}$ lies in~$B_q(n+2)$, where~$q$ is its owner, hence within distance~$3.2\,r'_q\leq3.2A_n$ of the raw cluster of~$q$. By~\eqref{e.rep.region}, the holes of~$\cH_{n+1}$ incident to a base lie within distance~$9\,r^{-2.25\tau}T$ of it. For the base scale large, both distances are less than~$T/100$, so the region lies within distance~$T/50$ of the raw cluster of~$q$.

\smallskip

\emph{Part~\textup{(iii)}.} Let~$n\geq8$, and assume~$\cG_{n+1}(z)$. Let~$q$ be a record with~$h_q\leq n$ which is active at stage~$n$ and whose masked region meets~$z+32T\cu_0$. We show that
\begin{equation}
\label{e.rep.fates}
I_n\bigl(B_q(n+1)\bigr)\subseteq\bigcup\cP_{n+1}\cup\mathcal N_{n+1}\,,
\end{equation}
which implies the inclusion of~(iii). If~$q$ is active at stage~$n+1$, then~$\cP_{n+1}$ contains the continuing record with the base~$B_q(n+1)$ and the region~$I_{n+1}(B_q(n+1))$; and by Lemma~\ref{l.rep.rebuild}, an old hole which is incident to this base lies in~$\mathcal N_{n+1}$, or it is a hole of~$\cH_{n+1}$ with the same root, which then lies in this region. If~$q$ is in the ancestry of a group admitted at stage~$n+1$, then by Lemma~\ref{l.rep.good}(b) its masked region lies in a core of this group, and the core lies in~$\mathcal N_{n+1}$ by~\eqref{e.rep.nested}.

Otherwise~$h_q=n-8$, since~$q$ is not active at stage~$n+1$. By Lemma~\ref{l.rep.good}(a) and~(b), the masked region of~$q$ lies in a core, and this core belongs to a candidate~$\alpha$, which qualifies. If no record vetoed~$\alpha$, then by Lemma~\ref{l.rep.good}(a) the candidate would belong to a group, centered in~$z+33T\cu_0$, and this group would be admitted by Lemma~\ref{l.rep.good}(c), with~$q$ in its ancestry. So~$\alpha$ is vetoed, and the masked region of~$q$ lies in~$B_{6\hat r_\alpha}(x_\alpha)$, which is the base of an omission of~$\cP_{n+1}$.

For the seal~(\textbf{H4})(s), let~$D\in\mathcal D_{n+1}$ meet~$z+32T\cu_0$ and not lie in the pending material; by~\eqref{e.rep.incident}, $D$ does not meet it. If~$D\subseteq\mathcal N_{n+1}$, then~$\ee_{n+1}=0$ a.e.\ on~$D$ by Proposition~\ref{p.install}(i).

Otherwise~$D$ is a hole of~$\mathcal D_n$, by Lemma~\ref{l.rep.rebuild}. It does not meet the mask: otherwise it would lie in~$\bigcup\cP_{n+1}\cup\mathcal N_{n+1}$, by~\eqref{e.rep.incident} and~\eqref{e.rep.fates}, hence in~$\mathcal N_{n+1}$. So~$\ee'_{n+1}=0$ a.e.\ on~$D$, by Lemma~\ref{l.upd.records}\ref{i.upd.selected} and Proposition~\ref{p.update}(b),(c). Moreover~$D$ lies in a ball~$B_{4\hat r_\beta}(x_\beta)$ of an old label, on which~$\nabla\zeta_\gamma=0$ a.e.\ for every group. So~$\mathbf r_\gamma=0$ a.e.\ on~$D$, and Proposition~\ref{p.install}(i) gives~$\ee_{n+1}=0$ a.e.\ on~$D$.

We prove the residual bound~(\textbf{H4})(b). Let~$Q\subseteq z+4T\cu_0$ be a cube of side length~$T$. On the part of the mask in~$Q\setminus\bigcup\cP_{n+1}$ the residual~$\ee_{n+1}$ vanishes, because this set lies in~$\mathcal N_{n+1}$, by~\eqref{e.rep.fates}. Off the mask we use the identity of Proposition~\ref{p.install}(i), whose factor is
\begin{equation*}
g_\gamma-\zeta_\gamma u_\gamma\theta_\gamma=(1-\zeta_\gamma)+\zeta_\gamma\,u_\gamma\,(1-\theta_\gamma)\in\bigl[0,1+Cr^{-0.19\tau}\bigr]\,:
\end{equation*}
where~$\theta_\gamma<1$, the point lies outside the balls~$B_{3.5\hat r_\alpha}(x_\alpha)\supseteq B_{1.01\tilde r_\alpha}(x_\alpha)$, and Lemma~\ref{l.unit}(ii) applies. With Propositions~\ref{p.update}(c) and~\ref{p.install}(iii), and as~$\eps_{n+1}L_{n+1}^{-\nf54}\geq r^{-1.7\tau}$, we obtain
\begin{equation*}
T\,\bigl\|\indc_{\Rd\setminus\bigcup\cP_{n+1}}\ee_{n+1}\bigr\|_{\L^{2d}(Q)}\leq\bigl(1+Cr^{-0.19\tau}\bigr)\,\tfrac12\,\eps_{n+1}L_{n+1}^{-\nf54}+Cr^{-2.19\tau}\leq\eps_{n+1}L_{n+1}^{-\nf54}\,.
\end{equation*}

\smallskip

\emph{Part~\textup{(v)}.} That the construction is Borel and commutes with the two actions is the convention of Subsection~\ref{ss.prelim.notation}; we count the reach. The records of a date~$j\leq n$ whose raw clusters meet a set~$S$ are determined by the failure sites of date~$j$ within distance~$A_j+3b_j<T/100$ of~$S$, as in the proof of Lemma~\ref{l.upd.records}\ref{i.upd.clusters}, and these by the state and the good events of stage~$j$ within distance~$r_j$.

Each merge reads its inputs within distance~$T/100$ (Lemma~\ref{l.rep.geometry}(a)), a veto reads the old holes within distance~$r$ of the two bases, (T1) reads the raw clusters which meet~$x_\gamma+3T\cu_0$, and~(T2) and~(T3) read~$\ee'_{n+1}$ and~$\mathcal K_n$ in~$W_\gamma$. So the groups and the labels of generation~$n+1$ which meet~$S$ are determined by the inputs within~$\ell^\infty$ distance~$1.6T$ of~$S$.

On a bounded open set~$U$, the fields~$\rho_{n+1}$ and~$\h_{n+1}$ depend in addition, through~$\mathbf P_\gamma$, on the balls of~$\cV^{\rm new}_{n+1}$ and~$\cU_{n+1}$ which meet~$B_{1.8R_{\rm rep}}(x_\gamma)$ for the groups with~$W_\gamma\cap U\neq\varnothing$; these balls~$B_{1.8R_{\rm rep}}(x_\gamma)$ lie within distance~$T/50$ of~$U$.

A pending record whose region meets~$U$ depends on the holes of~$\cH_{n+1}$ incident to its base; by the proof of~(i), the base lies within distance~$T/50$ of~$U$ and these holes within distance~$T/100$ of the base. All these balls and holes are determined by the labels within distance~$T$ of them (Propositions~\ref{p.enlargement}(d) and~\ref{p.fixed}(f)). Altogether the reach is at most~$T/50+T/100+T+1.6T<3T$.
\end{proof}

\section{Probability and moments}
\label{s.probability}

This section proves the last two clauses of the induction hypothesis at stage~$n+1$, the bounds which make failures rare: the probability bound~(\textbf{H5}), which is Proposition~\ref{p.probability}, and the moment bound~(\textbf{H6}), which is Proposition~\ref{p.moments}. Subsection~\ref{ss.ideas.moments} explains why the density is controlled through moments of one fixed order, and the ideas of the two proofs follow the statements, in Subsection~\ref{ss.prop.probability}. The main step is a bound for the density near a core of a repair, Proposition~\ref{p.mom.core}.

\subsection{Separated failures}
\label{ss.prob.separated}

We count the sets of well-separated lattice points at which the failure event of one date occurs (Lemma~\ref{l.separated}). The count gives Proposition~\ref{p.probability} and the bound of Lemma~\ref{l.contact} for the event that a unit cube meets a repair ball. Throughout the section, $n\geq0$ is a stage, constants~$C$ depend only on~$d$, and the base scale absorbs them and the constants~$C(d,\Upsilon)$ (Subsection~\ref{ss.params.base}).

\begin{lemma}[Separated failures at one date]
\label{l.separated}
There exists a constant~$C(d)<\infty$ such that the following holds. Let~$h\geq0$, and assume~\textup{(\textbf{H1})}, \textup{(\textbf{H5})} and~\textup{(\textbf{H6})} at stage~$h$.
\begin{enumerate}[label=(\roman*)]
\item For every~$w\in\Zd$, the failure event~$F_h(w)$ of~\eqref{e.state.failure} is determined by the restriction of~$\omega_{m_h}$ to~$w+60r_h\cu_0$, and
\begin{equation*}
\P\bigl[F_h(w)\bigr]\leq\pi_h\coloneqq e^{-m_h^2}+C\,2^\Upsilon r_h^{d-\Upsilon\delta_1}\,.
\end{equation*}
\item Let~$\mathcal A\subseteq\Zd$ be finite and~$k\in\N$, and let~$X_k(\mathcal A)$ be the number of sets of~$k$ points of~$\mathcal A$, at mutual~$\ell^\infty$ distance at least~$64r_h$, at each of which~$F_h$ occurs. Then
\begin{equation*}
\E\bigl[X_k(\mathcal A)\bigr]\leq\frac{(|\mathcal A|\pi_h)^k}{k!}\,.
\end{equation*}
\item If~$\mathcal A$ lies in a cube of side length~$61r_j$, where~$h<j\leq h+9$, then~$|\mathcal A|\pi_h\leq r_h^{-7\Upsilon\delta_1/8}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By~(\textbf{H1}), the event~$\cG_h(w)$ is determined by~$\omega_{m_h}$ in~$w+60r_h\cu_0$, and the restriction of~$\rho_h$ to~$w+2r_h\cu_0$ by~$\omega_{m_h}$ within~$\ell^\infty$ distance~$12r_h$ of this cube. The bound follows from~(\textbf{H5}), and from~(\textbf{H6}) and Markov's inequality on each of the at most~$Cr_h^d$ closed unit cubes with centers in~$\Zd$ which cover~$w+2r_h\cu_0$.

\smallskip

(ii) For~$k$ points at mutual~$\ell^\infty$ distance at least~$64r_h$, the cubes of~(i) are at mutual distance at least~$4r_h>3^{m_h}$. So the failure events at these points are independent, by~(i) and~\ref{a.scale}, and they all occur with probability at most~$\pi_h^k$. There are at most~$|\mathcal A|^k/k!$ sets of~$k$ points of~$\mathcal A$.

\smallskip

(iii) We have~$|\mathcal A|\leq(62r_j)^d$, and~$r_j\leq r_h^{\nf43}$ by Lemma~\ref{l.entrance}(a). For the base scale large, each of the two terms of~$|\mathcal A|\pi_h$ is therefore at most~$\nf12r_h^{-7\Upsilon\delta_1/8}$: the first by the second inequality of~\eqref{e.entrance}, and the second because~$\nf73d+1\leq\nf18\Upsilon\delta_1$, by the choice of~$\Upsilon$ in~\eqref{e.params.other}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.probability}]
By~\eqref{e.state.good}, it suffices to show that each of the events~$\cT_n(z)^c$, $\mathcal I_n(z)^c$ and~$\mathcal C_{n+1}(z)^c$ has probability at most~$\nf13e^{-m_{n+1}^2}$. For the first two this holds because~$r_n^{\delta_1}\geq3d\,m_{n+1}^3$ for the base scale large: Proposition~\ref{p.update}(d) gives~$\P[\cT_n(z)^c]\leq\exp(-r_n^{1.8\delta_1})$, and each of the at most~$(60L_n)^d\leq r_n^d$ inequalities of the increment event fails with probability at most~$\exp(-r_n^{2\delta_1})$, by the second bound of Lemma~\ref{l.drift}.

For the cap, fix a date~$j$ with~$\max\{0,n-8\}\leq j\leq n$; Lemma~\ref{l.separated} applies at stage~$j$, because~$\cS(j)$ holds. If the clause of~$\mathcal C_{n+1}(z)$ for this date fails, then the number~$X_{N_{j+8}}$ of part~(ii) for the lattice points of~$z+59r_{n+1}\cu_0$ is at least one. So parts~(ii) and~(iii), the latter for the stage~$n+1$, give
\begin{equation}
\label{e.sep.cap}
\P\Bigl[X_{N_{j+8}}\bigl(\Zd\cap(z+59r_{n+1}\cu_0)\bigr)\geq1\Bigr]\leq r_j^{-7\Upsilon\delta_1N_{j+8}/8}\leq\exp\bigl(-\tfrac12\Upsilon\delta_1c_\sharp\,m_{n+1}^2\bigr)\,.
\end{equation}
In the last step we used that~$N_{j+8}\geq c_\sharp m_{j+9}\geq c_\sharp m_{n+1}$, that~$r_j=3^{m_j}$, and that~$m_j\geq\nf34m_{n+1}$ by Lemma~\ref{l.entrance}(a). Since~$\Upsilon\delta_1c_\sharp\geq4$ by~\eqref{e.params.other}, the right side of~\eqref{e.sep.cap} is at most~$e^{-2m_{n+1}^2}$, and the sum over the nine dates is at most~$\nf13e^{-m_{n+1}^2}$.
\end{proof}

\begin{lemma}[Contact with a repair ball]
\label{l.contact}
Let~$j\geq9$, and assume~$\cS(i)$ for every~$i\leq j-1$. For~$z\in\Zd$, let~$\mathcal Z_j(z)$ be the event that~$z+\overline\cu_0$ meets the repair ball of a group admitted at stage~$j$ (Definition~\ref{d.admission}); by Lemma~\ref{l.rep.geometry}(b),(c), there is at most one such group. Let~$N^{\rm core}_j(z)$ be the number of cores of this group on~$\mathcal Z_j(z)$, and zero elsewhere. Then, with the constant~$H_0(d)\geq4$ of Lemma~\ref{l.unit}, for every~$p\in[0,100(j+1)^2\Upsilon]$,
\begin{equation*}
\E\Bigl[\indc_{\mathcal Z_j(z)}H_0^{\,pN^{\rm core}_j(z)}\Bigr]\leq2\,r_{j-9}^{-\Upsilon\delta_1/2}\,.
\end{equation*}
In particular, $\P[\mathcal Z_j(z)]\leq2\,r_{j-9}^{-\Upsilon\delta_1/2}$.
\end{lemma}

\begin{proof}
Assume~$\mathcal Z_j(z)$, let~$\gamma$ be the group and, for~$j-9\leq h\leq j-5$, let~$a_h$ be the number of records of date~$h$ in the ancestry of~$\gamma$. The merges of Definition~\ref{d.admission} partition their inputs, every core has a record in its ancestry, and the candidates of a group qualify. Hence~$a_{j-9}\geq1$ and
\begin{equation*}
N^{\rm core}_j(z)\leq\sum_{h=j-9}^{j-5}a_h\,.
\end{equation*}
Each record of the ancestry contains a failure site, with a witness (Lemma~\ref{l.upd.records}\,\ref{i.upd.witness}). By Proposition~\ref{p.records}(iv), its raw cluster lies in~$\overline B_{R_{\rm rep}}(x_\gamma)$ and~$R_{\rm rep}\leq r_j$; as~$z+\overline\cu_0$ meets~$B_{2R_{\rm rep}}(x_\gamma)$, the witness lies in~$z+61r_j\cu_0$. The~$a_h$ witnesses of date~$h$ carry~$F_h$ and are at mutual~$\ell^\infty$ distance at least~$131r_h$. So the numbers of Lemma~\ref{l.separated}(ii) at stage~$h$, which applies by~$\cS(h)$, satisfy
\begin{equation}
\label{e.contact.binom}
X_k\bigl(\Zd\cap(z+61r_j\cu_0)\bigr)\geq\binom{a_h}k\quad\mbox{for every }k\in\N\,.
\end{equation}
We weight them by the powers of~$H_0^{5p}$: let
\begin{equation*}
\Xi_h\coloneqq\sum_{k\geq1}H_0^{5pk}\,X_k\bigl(\Zd\cap(z+61r_j\cu_0)\bigr)\,.
\end{equation*}
For the base scale large, $H_0^{5p}\leq H_0^{500(j+1)^2\Upsilon}\leq r_h^{\Upsilon\delta_1/8}$, by the first inequality of~\eqref{e.entrance} and~$j+1\leq h+10$. So parts~(ii) and~(iii) of Lemma~\ref{l.separated}, the latter for the stage~$j$, give
\begin{equation}
\label{e.contact.Xi}
\E\bigl[\Xi_h\bigr]\leq2\,r_h^{-3\Upsilon\delta_1/4}\,.
\end{equation}
By~\eqref{e.contact.binom}, on~$\mathcal Z_j(z)$ we have~$\Xi_h\geq(1+H_0^{5p})^{a_h}-1$. Hence~$H_0^{5pa_h}\leq1+\Xi_h$ for every~$h$, and~$1\leq H_0^{5pa_{j-9}}\leq\Xi_{j-9}$ because~$a_{j-9}\geq1$. The inequality between the arithmetic and geometric means of the five numbers~$H_0^{5pa_h}$ now gives
\begin{equation*}
\indc_{\mathcal Z_j(z)}H_0^{\,pN^{\rm core}_j(z)}\leq\indc_{\mathcal Z_j(z)}\,\frac15\sum_{h=j-9}^{j-5}H_0^{5pa_h}\leq\Xi_{j-9}+\frac15\sum_{h=j-8}^{j-5}\Xi_h\,,
\end{equation*}
and by~\eqref{e.contact.Xi} the expectation of the right side is at most~$4\,r_{j-9}^{-3\Upsilon\delta_1/4}\leq2\,r_{j-9}^{-\Upsilon\delta_1/2}$.
\end{proof}

\subsection{The last contact with a core}
\label{ss.prob.last}

We deduce Proposition~\ref{p.moments} from Lemma~\ref{l.contact} and from a bound for the density near a core, Proposition~\ref{p.mom.core}. We assume the hypotheses of Proposition~\ref{p.moments}, so that~(\textbf{H3}) holds at every stage~$j\leq n+1$, and we fix~$z\in\Zd$. The quantity in Proposition~\ref{p.moments} is at most~$2M_{n+1}^\Upsilon$, where
\begin{equation*}
M_j\coloneqq\sup_{z+\overline\cu_0}\bigl(\rho_j\vee\rho_j^{-1}\bigr)\,,\qquad0\leq j\leq n+1\,.
\end{equation*}
By Definitions~\ref{d.update} and~\ref{d.install}, $\rho_0=1$ and
\begin{equation*}
\rho_j=g^{(j)}\chi_j\,\rho_{j-1}\,,\qquad1\leq j\leq n+1\,,
\end{equation*}
where~$\chi_j=\rho'_j/\rho_{j-1}$ is the multiplier of the update of step~$j-1$, and~$g^{(j)}$ is the factor~$g_{\rm all}$ of the installation at stage~$j$: the product of the factors~$g_\gamma$ of the groups~$\gamma$ admitted at this stage, and one for~$j\leq8$. By Proposition~\ref{p.update}(a), $\|\chi_j-1\|_{L^\infty}\leq\Lambda_{j-1}M_g<10^{-4}r_{j-1}^{-\nf\tau2}$, and hence
\begin{equation}
\label{e.mom.chi}
\sum_{j=1}^{n+1}\bigl\|\log\chi_j\bigr\|_{L^\infty(\Rd)}<\log2\,.
\end{equation}
The factor~$g_\gamma$ equals one outside the repair ball~$W_\gamma$, and in~$W_\gamma$ it lies between~$1$ and the solution~$u_\gamma$ of~\eqref{e.unit}. So Lemma~\ref{l.unit}(i) gives
\begin{equation}
\label{e.mom.factor}
H_0^{-N^{\rm core}_\gamma}\leq g_\gamma\leq H_0^{N^{\rm core}_\gamma}
\quad\mbox{in }\Rd\setminus\bigcup_i\overline B_{3.5r_{{\rm core},i}}(y_i)\,,
\end{equation}
where the balls~$\overline B_{r_{{\rm core},i}}(y_i)$ are the~$N^{\rm core}_\gamma$ cores of~$\gamma$.

For~$9\leq j\leq n+1$, let~$\mathcal Z^{\rm core}_j(z)$ be the event that~$z+\overline\cu_0$ meets the ball~$B_{3.65r_{\rm core}}(y)$ for some core~$\overline B_{r_{\rm core}}(y)$ of a group~$\gamma$ admitted at stage~$j$; for~$j\leq8$ this event is empty. By Definition~\ref{d.admission}(ii), the candidates of stage~$j$ are merged from the enlarged balls of the cores, and the enlarged ball of such a core is concentric with it and has the radius
\begin{equation}
\label{e.mom.enlarged}
\max\bigl\{r_{j-1}^{2.1\tau}r_{j-9}\,,\,r_{j-1}^{\nf\tau5}r_{\rm core}\bigr\}\,.
\end{equation}
A merge output contains its inputs, so this ball lies in~$\overline B_{\tilde r_\xi}(x_\xi)$ for a candidate~$\xi$ of~$\gamma$, and
\begin{equation}
\label{e.mom.margin}
B_{3.5\hat r_\xi}(x_\xi)\subseteq W_\gamma\cap\mathcal N_j\,,
\end{equation}
by~\eqref{e.rep.nested} and the definition of~$\mathcal N_j$. For the base scale large, the radius~\eqref{e.mom.enlarged} is at least~$500r_{\rm core}$; so~$B_{3.65r_{\rm core}}(y)\subseteq W_\gamma$, and therefore
\begin{equation*}
\mathcal Z^{\rm core}_j(z)\subseteq\mathcal Z_j(z)\,.
\end{equation*}
With the event and the number of cores of Lemma~\ref{l.contact}, let
\begin{equation*}
Z_j\coloneqq
\begin{cases}
H_0^{N^{\rm core}_j(z)}&\mbox{on }\mathcal Z_j(z)\setminus\mathcal Z^{\rm core}_j(z)\,,\\
1&\mbox{elsewhere, and for }j\leq8\,,
\end{cases}
\qquad1\leq j\leq n+1\,.
\end{equation*}
If~$\mathcal Z^{\rm core}_j(z)$ does not occur, the cube~$z+\overline\cu_0$ misses the balls~$\overline B_{3.5r_{{\rm core},i}}(y_i)$ of the groups of stage~$j$ and meets at most one of their repair balls; so~\eqref{e.mom.factor} gives~$Z_j^{-1}\leq g^{(j)}\leq Z_j$ on this cube, and
\begin{equation*}
M_j\leq\bigl\|\chi_j\vee\chi_j^{-1}\bigr\|_{L^\infty(\Rd)}\,Z_j\,M_{j-1}\,.
\end{equation*}
Let~$n_{\rm core}$ be the last stage~$j\leq n+1$ at which~$\mathcal Z^{\rm core}_j(z)$ occurs, and~$n_{\rm core}=0$ if there is none. Iterating from~$n_{\rm core}$ to~$n+1$ and using~\eqref{e.mom.chi}, we obtain
\begin{equation}
\label{e.mom.last}
M_{n+1}\leq2\,M_{n_{\rm core}}\prod_{n_{\rm core}<i\leq n+1}Z_i\,,
\end{equation}
where~$M_0=1$. At the stage~$n_{\rm core}$ itself we need a bound for the density near a core.

\begin{proposition}[The density near a core]
\label{p.mom.core}
Assume the hypotheses of Proposition~\ref{p.moments}, and let~$z\in\Zd$ and~$9\leq j\leq n+1$. There exists a random variable~$Y_j\geq0$ such that
\begin{equation}
\label{e.mom.core}
\indc_{\mathcal Z^{\rm core}_j(z)}\,M_j^\Upsilon\leq2^\Upsilon H_0^{\Upsilon N^{\rm core}_j(z)}\,Y_j
\end{equation}
and
\begin{equation}
\label{e.mom.Y}
\E\bigl[Y_j^2\bigr]^{\nf12}\leq r_{j-9}^{\Upsilon\delta_1/8}\,.
\end{equation}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{p.moments}]
We split~\eqref{e.mom.last} according to the value~$j$ of~$n_{\rm core}$, zero or at least nine:
\begin{equation}
\label{e.mom.split}
\E\bigl[M_{n+1}^\Upsilon\bigr]\leq2^\Upsilon\,\E\Bigl[\prod_{i=9}^{n+1}Z_i^\Upsilon\Bigr]+2^\Upsilon\sum_{j=9}^{n+1}\E\Bigl[\indc_{\mathcal Z^{\rm core}_j(z)}\,M_j^\Upsilon\prod_{j<i\leq n+1}Z_i^\Upsilon\Bigr]\,.
\end{equation}
We separate the factors~$Z_i^\Upsilon$ by H\"older's inequality, with the exponents~$100(i+1)^2$, whose reciprocals add up to less than~$\nf1{16}$. By Lemma~\ref{l.contact} at the stage~$i$ with~$p=100(i+1)^2\Upsilon$, they contribute at most~$\nf{11}{10}$ in all, for the base scale large, which bounds the first expectation in~\eqref{e.mom.split}.

In the expectation of index~$j$, we insert~\eqref{e.mom.core}, use~$\mathcal Z^{\rm core}_j(z)\subseteq\mathcal Z_j(z)$, and take the exponents~$2$ for~$Y_j$ and~$\nf{16}7$ for~$\indc_{\mathcal Z_j(z)}H_0^{\Upsilon N^{\rm core}_j(z)}$. By~\eqref{e.mom.Y} and Lemma~\ref{l.contact} with~$p=\nf{16}7\Upsilon$, it is at most
\begin{equation*}
2^\Upsilon\,\E\bigl[Y_j^2\bigr]^{\nf12}\,\E\Bigl[\indc_{\mathcal Z_j(z)}H_0^{\frac{16}7\Upsilon N^{\rm core}_j(z)}\Bigr]^{\nf7{16}}\cdot\frac{11}{10}
\leq2^{\Upsilon+1}\,r_{j-9}^{\frac{\Upsilon\delta_1}8-\frac{7\Upsilon\delta_1}{32}}
\leq r_{j-9}^{-\Upsilon\delta_1/12}\,,
\end{equation*}
where the last step uses that~$2^{\Upsilon+1}\leq r_0^{\Upsilon\delta_1/100}$ for the base scale large. The sum over~$j$ of the right sides is less than~$\nf12$, so~$\E[M_{n+1}^\Upsilon]\leq2^\Upsilon(\nf{11}{10}+\nf12)\leq2\cdot2^\Upsilon$.
\end{proof}

\subsection{The equation near a core and the ratio estimate}
\label{ss.prob.ratio}

The rest of the section proves Proposition~\ref{p.mom.core}. In a cube around the core, the density solves an equation without residual and is bounded at one point (Lemma~\ref{l.mom.anchor}), and Theorem~\ref{t.harnack} compares it with the density of an earlier stage, on balls away from the failures of that stage (Lemma~\ref{l.mom.ratio}).

We fix~$z\in\Zd$ and a stage~$9\leq j\leq n+1$ and, on the event~$\mathcal Z^{\rm core}_j(z)$, a core~$\overline B_{r_{\rm core}}(y)$ of a group~$\gamma$ admitted at this stage such that~$z+\overline\cu_0$ meets~$B_{3.65r_{\rm core}}(y)$, with the candidate~$\xi$ of~\eqref{e.mom.margin}. The \emph{top cube}~$Q_{\rm top}$ is the cube whose center is a point of~$r_{j-5}\Zd$ nearest to~$y$ and whose side length~$R_{\rm top}$ is the smallest odd multiple of~$r_{j-5}$ which is at least one fifth of the radius~\eqref{e.mom.enlarged}.

\begin{lemma}[The equation and the anchor]
\label{l.mom.anchor}
On the event~$\mathcal Z^{\rm core}_j(z)$, the following hold.
\begin{enumerate}[label=(\roman*)]
\item $10^4\sqrt d\,r_{j-5}\leq R_{\rm top}\leq r_{j-4}$ and~$z+\overline\cu_0\subseteq B_{3.7r_{\rm core}}(y)\subseteq\nf1{10}Q_{\rm top}$.
\item $\ee_j=0$ almost everywhere in~$5Q_{\rm top}$, and~$\rho_j$ is a weak solution of
\begin{equation}
\label{e.mom.eq}
\nabla\cdot\bigl(\a^t\nabla\rho_j+\rho_j\,\b_{m_j}\bigr)=0\quad\mbox{in }5Q_{\rm top}\,.
\end{equation}
\item There is a point~$x_A\in\partial B_{3.7r_{\rm core}}(y)$, the \emph{anchor}, such that~$|\log\rho_j(x_A)|\leq\log\bigl(2H_0^{N^{\rm core}_j(z)}\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The candidate~$\xi$ is a label of generation~$j$ of~$\cH_j$, which is admissible by~(\textbf{H2}), and its ball contains the enlarged ball of the core. So, by its definition, Definition~\ref{d.hierarchy}(ii) and Lemma~\ref{l.entrance}(a), the radius~\eqref{e.mom.enlarged} lies between~$10^6\sqrt d\,r_{j-5}$ and~$r_{j-4}$, for the base scale large; by the definition of~$R_{\rm top}$, it then lies between~$4R_{\rm top}$ and~$5R_{\rm top}$. The assertions follow, because this radius is at least~$500r_{\rm core}$ and~$r_{\rm core}\geq20\sqrt d$; indeed, a core contains the ball~$\overline B_{2.3r'_q}(y_q)$ of a record~$q$, with~$r'_q\geq66\sqrt d$.

\smallskip

(ii) As the radius~\eqref{e.mom.enlarged} is at least~$4R_{\rm top}$, every point of~$5Q_{\rm top}$ is within~$\sqrt d$ times this radius of~$y$. The enlarged ball of the core lies in~$\overline B_{\tilde r_\xi}(x_\xi)$, and~$C_{\rm rad}\geq\sqrt d$; it follows that
\begin{equation*}
5Q_{\rm top}\subseteq B_{(1+\sqrt d)\tilde r_\xi}(x_\xi)\subseteq B_{3.5\hat r_\xi}(x_\xi)\subseteq\mathcal N_j\,,
\end{equation*}
where the last inclusion is~\eqref{e.mom.margin}, and~$\ee_j$ vanishes on~$\mathcal N_j$, by Proposition~\ref{p.install}(i). The left side of~\eqref{e.mom.eq} is the divergence of~$\ee_j$, by the second identity of Lemma~\ref{l.gauge}(i) for~$(\rho_j,\h_j)$ and~$\b_{m_j}$.

\smallskip

(iii) By the third admission test of Definition~\ref{d.admission}, every connected component of the old obstacle~$\mathcal K(\cH_{j-1})$ of Definition~\ref{d.bigobstacle} which meets the annulus~$\overline B_{4r_{\rm core}}(y)\setminus B_{2r_{\rm core}}(y)$ has diameter at most~$\gamma_*r_{\rm core}$. So the sphere~$\partial B_{3.7r_{\rm core}}(y)$, which is connected, contains a point~$x_A$ outside the old obstacle, an open set which contains the closure of~$B_{1.51}[\cH_{j-1}]$ (Lemma~\ref{l.holes}(ii)). Hence~$\nf12\leq\rho'_j(x_A)\leq2$, by~(\textbf{H3}) at stage~$j-1$ and the bound of Proposition~\ref{p.update}(a) for~$\rho'_j-\rho_{j-1}$.

It remains to bound the factor~$g^{(j)}$ in~$\rho_j=g^{(j)}\rho'_j$ at the anchor. The centers of two cores of~$\gamma$ are further apart than six times the sum of their radii (Lemma~\ref{l.rep.geometry}(c)), so~$x_A$ lies outside the balls~$\overline B_{3.5r_{{\rm core},i}}(y_i)$ of all the cores of~$\gamma$. It lies in the enlarged ball of the core, hence in~$W_\gamma$ by~\eqref{e.mom.margin}, and in no other repair ball of stage~$j$. So~\eqref{e.mom.factor} bounds~$g^{(j)}(x_A)$.
\end{proof}

Let~$x_M$ be a point of~$z+\overline\cu_0$ at which~$|\log\rho_j|$ attains its maximum over this cube, so that~$\log M_j=|\log\rho_j(x_M)|$; both~$x_A$ and~$x_M$ lie in~$\nf1{10}Q_{\rm top}$.

For~$0\leq h\leq j-5$, the \emph{cells of level~$h$} are the closed cubes~$x+r_h\overline\cu_0$, $x\in r_h\Zd$. They tile every cell of level~$h+1$, and those of level~$j-5$ tile~$Q_{\rm top}$, as~$r_{h+1}/r_h$ and~$R_{\rm top}/r_{j-5}$ are odd integers. We fix a rule assigning to each point of~$\Rd$ a cell of each level which contains it, \emph{the cell of the point}.

A cell~$q$ of level~$h$ is \emph{marked} if the failure event~$F_i(w)$ occurs for some date~$i$ with~$\max\{0,h-8\}\leq i\leq h$ and some point~$w\in\Zd$ at~$\ell^\infty$ distance at most~$2r_h$ from~$q$.

\begin{lemma}[Marked cells]
\label{l.mom.marks}
Let~$0\leq h\leq j-5$, and let~$q$ be a cell of level~$h$ with center~$x_q$.
\begin{enumerate}[label=(\roman*)]
\item The event that~$q$ is marked is determined by the restriction of~$\omega_{m_h}$ to~$x_q+65r_h\cu_0$, and its probability is at most~$r_h^{-\Upsilon\delta_1/2}$.
\item If~$q$ is not marked, then
\begin{equation*}
r_h^{-\delta_1}\leq\rho_h\leq r_h^{\delta_1}\quad\mbox{on }q
\end{equation*}
and
\begin{equation*}
r_h\,\|\ee_h\|_{\L^{2d}(q)}\leq\eps_hL_h^{-\nf54}\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The cell is marked if one of at most~$Cr_h^d$ events~$F_i(w)$ occurs. By Lemma~\ref{l.separated}(i), which applies by~$\cS(i)$, each of them is determined by~$\omega_{m_i}$ in~$w+60r_i\cu_0\subseteq x_q+65r_h\cu_0$, and its probability is at most~$\pi_i$. The bound follows for the base scale large, because~$r_i\geq r_h^{\nf34}$ by Lemma~\ref{l.entrance}(a), $\Upsilon\delta_1$ is large compared with~$d$, and~$2^{\Upsilon+1}\leq r_0^{\Upsilon\delta_1/100}$.

\smallskip

(ii) If~$q$ is not marked, then~$F_h(x_q)$ does not occur: the good event~$\cG_h(x_q)$ holds, and~$\rho_h\vee\rho_h^{-1}\leq r_h^{\delta_1}$ on~$x_q+2r_h\cu_0$, which contains~$q$. The bound on~$\ee_h$ is then~(\textbf{H4})(b) at~$x_q$, once we know that~$q$ does not meet the pending material~$\bigcup\cP_h$.

Suppose that~$q$ meets the region of a pending record of~$\cP_h$. Then~$h\geq1$, and the owner of this record has a date~$i$ with~$h-8\leq i\leq h-1$ (Definition~\ref{d.records}). By Proposition~\ref{p.records}(i), the region lies within distance~$r_h$ of the raw cluster of the owner, so a failure site of date~$i$ is within distance~$r_h+b_i$ of~$q$, and its witness (Lemma~\ref{l.upd.records}\,\ref{i.upd.witness}) within~$\ell^\infty$ distance~$2r_h$; so~$q$ is marked.
\end{proof}

\begin{lemma}[Ratio estimate]
\label{l.mom.ratio}
There exists a constant~$C(d)<\infty$ such that the following holds on the event~$\mathcal Z^{\rm core}_j(z)$. Let~$0\leq h\leq j-5$ and~$\nf1{100}r_h\leq s\leq r_{h+1}$, and let~$B_{2s}(x_0)\subseteq4Q_{\rm top}$ be a ball which meets no marked cell of level~$h$. Then
\begin{equation}
\label{e.mom.ratio}
\osc_{B_{s/2}(x_0)}\log\frac{\rho_j}{\rho_h}\leq C\Bigl(1+r_h^{3\delta_1}\,s\,\bigl\|\b_{m_j}-\b_{m_h}\bigr\|_{\L^{2d}(B_{2s}(x_0))}\Bigr)\,.
\end{equation}
\end{lemma}

\begin{proof}
We take the divergence of the identity for the residuals in~\eqref{e.gauge.change}, on~$\Rd$, for the pairs~$(\rho_h,\h_h)$ and~$(\rho_j,\h_j)$ with the drifts~$\b_{m_h}$ and~$\b_{m_j}$. The term~$\nabla\cdot\jj$ is divergence-free, because~$\jj$ is skew-symmetric, and~$\ee_j=0$ in~$5Q_{\rm top}$ by Lemma~\ref{l.mom.anchor}(ii). So the ratio of the two densities solves
\begin{equation}
\label{e.mom.veq}
\nabla\cdot\Bigl(\a_h^t\nabla\frac{\rho_j}{\rho_h}+\frac{\rho_j}{\rho_h}\,\bigl(\ee_h+\rho_h(\b_{m_j}-\b_{m_h})\bigr)\Bigr)=0\quad\mbox{in }5Q_{\rm top}\,.
\end{equation}
We apply Theorem~\ref{t.harnack} to this ratio in the ball~$B_{2s}(x_0)$, with the hierarchy~$\cH_h$, the coefficient~$\a_h$, the drift~$\ee_h+\rho_h(\b_{m_j}-\b_{m_h})$ of~\eqref{e.mom.veq} and the floor~$\lambda=r_h^{-\delta_1}$. The cells of level~$h$ which meet the ball are not marked, so~$r_h^{-\delta_1}\leq\rho_h\leq r_h^{\delta_1}$ in it by Lemma~\ref{l.mom.marks}(ii), and the symmetric part~$\rho_h\s$ of~$\a_h$ is at least~$r_h^{-\delta_1}\Id$. The other hypotheses hold by~\eqref{e.contrast}, as~$\cU_h\subseteq B_{1.51}[\cH_h]$, and because every label of~$\cH_h$ has~$\tilde r_\beta\leq r_0^{-2.25\tau}r_h\leq10^{-3}s$, by Definition~\ref{d.hierarchy}(ii).

On the right side of~\eqref{e.harnack}, the exponent of~$\lambda^{-1}$ is at most~$\nf34$, as~$d\geq3$, the weight~$\s_\circ^{-\nf12}$ is at most~$r_h^{\delta_1/2}$, and the drift is bounded by~$|\ee_h|+r_h^{\delta_1}|\b_{m_j}-\b_{m_h}|$. The residual~$\ee_h$ is bounded by Lemma~\ref{l.mom.marks}(ii) on the cells of level~$h$ which cover the ball, whose total volume is at most~$C|B_{2s}(x_0)|$. Since~$s\leq L_hr_h$ and~$r_h^{5\delta_1/4}\eps_h\leq1$, the right side of~\eqref{e.harnack} is at most that of~\eqref{e.mom.ratio}.
\end{proof}

\subsection{Sparse cubes}
\label{ss.prob.sparse}

In a cube with few marked cells, the truncation estimate of Lemma~\ref{l.truncation}(ii) carries the ratio estimate around them, and bounds the oscillation of~$\log\rho_j$ off the sets which they enclose (Lemma~\ref{l.mom.sparse}).

Let~$0\leq h\leq j-5$. A \emph{cube of level~$h+1$} is a cell of level~$h+1$ if~$h\leq j-6$, and the top cube if~$h=j-5$. Such a cube~$U$, with center~$x_U\in\Zd$ and side length~$R_U$, is tiled by~$(R_U/r_h)^d$ cells of level~$h$, where
\begin{equation*}
10^4\sqrt d\leq\frac{R_U}{r_h}\leq L_h\,,
\end{equation*}
by Lemma~\ref{l.mom.anchor}(i) for the top cube. We consider only cubes with~$4U\subseteq4Q_{\rm top}$. Let~$N_{\rm mark}(U)$ be the number of marked cells of level~$h$ which meet~$4U$. The cube~$U$ is \emph{sparse} if
\begin{equation*}
N_{\rm mark}(U)\leq\frac{R_U}{100\sqrt d\,r_h}\,,
\end{equation*}
and \emph{dense} otherwise.

Let~$\Sigma_U$ be the union of the closed cubes~$\nf32q$ concentric with these marked cells~$q$. The \emph{fill} of a connected component~$\Sigma$ of~$\Sigma_U$ is the complement~$\widetilde\Sigma$ of the unbounded component of~$\Rd\setminus\Sigma$. A connected set disjoint from~$\Sigma$ lies in~$\widetilde\Sigma$ or in its complement. So two fills are nested or disjoint, and the union~$\widetilde\Sigma_U$ of the fills is the disjoint union of the at most~$N_{\rm mark}(U)$ maximal ones.

A point is \emph{off the holes of level~$h$} if it lies outside the closed balls~$\overline B_{3.1\hat r_\beta}(x_\beta)$ of the labels~$\beta$ of~$\cH_{n+1}$ of generation at most~$h$, which are the labels of~$\cH_h$; it is then off the holes of every lower level. At such a point~$|\rho_h-1|\leq\nf12\ceff$, by~(\textbf{H3}), because the removed set~$\cU_h$ lies in~$B_{1.51}[\cH_h]$. The \emph{clean part} of~$U$ is
\begin{equation*}
U_{\rm clean}\coloneqq\bigl\{x\in2.6U\setminus\widetilde\Sigma_U\,:\,x\mbox{ is off the holes of level }h\bigr\}\,.
\end{equation*}

\begin{lemma}[Fills]
\label{l.mom.fills}
Let~$0\leq h\leq j-5$, and let~$U$ be a cube of level~$h+1$.
\begin{enumerate}[label=(\alph*)]
\item Every fill~$\widetilde\Sigma$ is compact and connected, and its boundary is connected and contained in~$\Sigma$. This boundary is at~$\ell^\infty$ distance at least~$\nf14r_h$ from every marked cell of level~$h$ which meets~$4U$.

\item For each coordinate, the projections of~$\widetilde\Sigma_U$ and of~$\Sigma_U$ to the coordinate axis coincide, and they are covered by~$N_{\rm mark}(U)$ intervals of length~$\nf32r_h$. Consequently, the centers of the cells of level~$h$ which meet~$\widetilde\Sigma_U$ take at most~$3N_{\rm mark}(U)$ values in each coordinate.

\item If~$U$ is sparse, there exist an open cube~$V$ with center~$x_U$ and a number
\begin{equation*}
w\geq\max\Bigl\{r_h\,,\,\frac{R_U}{4(1+N_{\rm mark}(U))}\Bigr\}
\end{equation*}
such that~$2.6U\subseteq V$, and such that the points at~$\ell^\infty$ distance less than~$\nf w2$ from~$\partial V$ lie in~$4U$ and outside~$\Sigma_U\cup\widetilde\Sigma_U$. In particular, every maximal fill lies in~$V$ or is disjoint from~$\overline V$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The set~$\widetilde\Sigma$ is closed and bounded, with boundary in~$\Sigma$, and it is connected because~$\Sigma$ is connected and every bounded component of~$\Rd\setminus\Sigma$ has its boundary in~$\Sigma$. With the point at infinity added to the second, $\widetilde\Sigma$ and the closure of its complement are connected subcomplexes of the sphere~$S^d$, with union~$S^d$ and intersection~$\partial\widetilde\Sigma$; so~$\partial\widetilde\Sigma$ is connected, by the reduced Mayer--Vietoris sequence~\cite[Section~2.2]{Hatcher} and~$H_1(S^d)=0$.

For the distance, let~$q$ be a marked cell which meets~$4U$. The interior of~$\nf32q$ lies in the interior of~$\widetilde\Sigma$ if~$\nf32q\subseteq\Sigma$, and does not meet~$\Sigma$ otherwise; so it does not meet~$\partial\widetilde\Sigma$.

\smallskip

(b) A hyperplane~$\{x_k=c\}$ which does not meet a component~$\Sigma$ is connected and unbounded, so it does not meet~$\widetilde\Sigma$; hence the projections coincide. A cube~$\nf32q$ projects onto an interval of length~$\nf32r_h$, which meets the projection of a cell of level~$h$ for at most three positions of its center.

\smallskip

(c) As~$U$ is sparse, the function~$x\mapsto|x-x_U|_\infty$ maps~$\Sigma_U$ into~$N_{\rm mark}(U)$ intervals of total length at most~$\nf32N_{\rm mark}(U)r_h\leq\nf1{60}R_U$. So~$[\nf32R_U,2R_U]$ contains an open interval which is disjoint from this image and whose length~$w$ is as in~(c); here~$w\geq r_h$ because~$1+N_{\rm mark}(U)\leq R_U/(50\sqrt d\,r_h)$.

Let~$V$ be the open cube with center~$x_U$ whose half side length is the midpoint of this interval. The set of the points at~$\ell^\infty$ distance less than~$\nf w2$ from~$\partial V$ does not meet~$\Sigma_U$. It is connected and contains points of hyperplanes~$\{x_1=c\}$ disjoint from~$\Sigma_U$, so it does not meet~$\widetilde\Sigma_U$, as in~(b).
\end{proof}

\begin{lemma}[Sparse cubes and leaves]
\label{l.mom.sparse}
There exists a constant~$C(d)<\infty$ such that the following holds on the event~$\mathcal Z^{\rm core}_j(z)$.
\begin{enumerate}[label=(\roman*)]
\item Let~$0\leq h\leq j-5$, and let~$U$ be a sparse cube of level~$h+1$ with~$4U\subseteq4Q_{\rm top}$. Then
\begin{equation}
\label{e.mom.sparse}
\osc_{U_{\rm clean}}\log\rho_j\leq C\bigl(1+N_{\rm mark}(U)\bigr)+C\,L_h^{\nf12}\,r_h^{3\delta_1}\,R_U\,\bigl\|\b_{m_j}-\b_{m_h}\bigr\|_{\L^{2d}(4U)}\,.
\end{equation}
\item Let~$u$ be a cell of level~$0$ with~$4u\subseteq4Q_{\rm top}$. Then
\begin{equation}
\label{e.mom.leaf}
\osc_{2.6u}\log\rho_j\leq C\Bigl(1+r_0\,\|\b_{m_j}\|_{\L^{2d}(4u)}\Bigr)\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let~$V$ and~$w$ be as in Lemma~\ref{l.mom.fills}(c). We apply Lemma~\ref{l.truncation}(ii), in its case~(a), to the function~$\rho_j/\rho_h$ and the equation~\eqref{e.mom.veq} in the cube~$V$, with the maximal fills contained in~$V$ as the compact sets~$H_1,\ldots,H_m$ and with~$Z=E=V\setminus\widetilde\Sigma_U$.

A marked cell which meets~$V$ lies in~$\Sigma_U$, so every point of~$V\setminus\widetilde\Sigma_U$ lies only in cells which are not marked. On this set, Lemma~\ref{l.mom.marks}(ii) therefore gives the lower bound~$\rho_h\s\geq r_h^{-\delta_1}\Id$ and bounds the drift of~\eqref{e.mom.veq} by~$|\ee_h|+r_h^{\delta_1}|\b_{m_j}-\b_{m_h}|$. The Sobolev inequality~\eqref{e.trunc.sob} holds with a constant~$C(d)$, because the gradients of the functions which it concerns vanish on the fills. Covering~$V\setminus\widetilde\Sigma_U$ by cells which are not marked, we bound the last term of~\eqref{e.trunc.ii} and obtain
\begin{equation}
\label{e.mom.trunc}
\osc_{V\setminus\widetilde\Sigma_U}\log\frac{\rho_j}{\rho_h}\leq\Bigl|\bigcup_{i=0}^mI_i\Bigr|+C+C\,r_h^{2\delta_1}\,R_U\,\bigl\|\b_{m_j}-\b_{m_h}\bigr\|_{\L^{2d}(4U)}\,,
\end{equation}
where~$I_0$ is the range of~$\log(\rho_j/\rho_h)$ on~$\partial V$ and~$I_i$ its range on~$\partial H_i$.

We bound these ranges by chains of ratio estimates in balls~$B_{2s}(x)\subseteq4U$ which meet no marked cell of level~$h$; the norm of~$\b_{m_j}-\b_{m_h}$ in~$\L^{2d}(B_{2s}(x))$ is then at most~$C(R_U/s)^{\nf12}$ times that in~$\L^{2d}(4U)$.

We cover each boundary~$\partial H_i$ by balls~$B_{s/2}(x)$ with~$s=\nf18r_h$ and~$x\in\partial H_i$, at most~$C$ of them for each cube~$\nf32q$ of~$\Sigma_U$; the balls~$B_{2s}(x)$ lie in~$4U$ and meet no marked cell, by Lemma~\ref{l.mom.fills}(a). As~$\partial H_i$ is connected, the length of~$I_i$ is at most the sum of the oscillations of~$\log(\rho_j/\rho_h)$ over them.

On~$\partial V$, we join the points at which~$\log(\rho_j/\rho_h)$ is smallest and largest by a path in~$\partial V$ of length at most~$CR_U$, and we cover it by at most~$CR_U/w\leq C(1+N_{\rm mark}(U))$ balls~$B_{s/2}(x)$ with~$s=\nf14w\leq r_{h+1}$, centered on the path. By Lemma~\ref{l.mom.fills}(c), the balls~$B_{2s}(x)$ lie in~$4U$ and meet no marked cell.

Since~$N_{\rm mark}(U)\leq R_U/r_h\leq L_h$, summing~\eqref{e.mom.ratio} over all these balls bounds the first term on the right of~\eqref{e.mom.trunc} by the right side of~\eqref{e.mom.sparse}. Finally, $\log\rho_j=\log(\rho_j/\rho_h)+\log\rho_h$, where~$|\log\rho_h|\leq\nf1{10}$ off the holes of level~$h$, and~$U_{\rm clean}\subseteq V\setminus\widetilde\Sigma_U$; so~\eqref{e.mom.sparse} follows.

\smallskip

(ii) By Lemma~\ref{l.mom.anchor}(ii), $\rho_j$ solves~\eqref{e.mom.eq} in~$4u$. So Theorem~\ref{t.harnack} applies with the empty hierarchy, the coefficient~$\a$, the drift~$\b_{m_j}$ and~$\lambda=1$, in balls~$B_{2s}(x)\subseteq4u$ with~$s=\nf13r_0$ and~$x\in2.6u$; its hypotheses on the coefficient hold by~\eqref{e.ellipticity.sk} and~$|\a-\Id|\leq\nf14\ceff$. A number~$C$ of the balls~$B_{s/2}(x)$ cover~$2.6u$, which is connected.
\end{proof}

\subsection{The tree}
\label{ss.prob.tree}

We connect the anchor~$x_A$ to~$x_M$ through clean parts of sparse cubes and cells of level zero, along a tree whose number of cubes is controlled by that of the marked cells which they meet (Lemma~\ref{l.mom.tree}).

We construct finite families~$\mathcal Q_h$ of cubes of level~$h$, for~$h=j-4,j-5,\ldots,0$, where~$\mathcal Q_{j-4}$ consists of the top cube, and~$\mathcal Q_0$ of cells of level zero. Their union~$\mathcal Q$ is the \emph{tree}. Each cube~$U$ of the tree carries finitely many \emph{incoming points}, which lie in~$2.4U$; those of the top cube are~$x_A$ and~$x_M$. Among them we choose two \emph{extremes}~$p_-^U$ and~$p_+^U$, at which~$\rho_j$ is smallest and largest.

Let~$U\in\mathcal Q_{h+1}$, where~$0\leq h\leq j-5$, and suppose that~$\rho_j(p_-^U)<\rho_j(p_+^U)$; otherwise~$U$ has no children. In the construction of its children, all cells have level~$h$. The \emph{walk} from a point~$p$ to a cell is the sequence of the cells which the segment from the center of the cell of~$p$ to that of the given cell crosses, in order; where it crosses several faces at once, the coordinates are changed one at a time, in increasing order. Two consecutive cells of a walk share a face, each coordinate of the center changes monotonically along it, and a walk from a point of~$2.4U$ to a cell of~$U$ stays in~$2.5U$.

A \emph{target} is a cell of~$U$ which, if~$U$ is sparse, does not meet~$\widetilde\Sigma_U$; by Lemma~\ref{l.mom.fills}(b), at least half of the~$(R_U/r_h)^d$ cells of~$U$ are targets. Given a target, each extreme~$p$ has a \emph{leg}, a finite sequence of cells: the walk from~$p$ to the target if~$U$ is dense, and empty if~$U$ is sparse and~$p\in U_{\rm clean}$.

If~$U$ is sparse and~$p\notin U_{\rm clean}$, the leg of~$p$ consists of the cell of~$p$ and of the following cells of the walk from~$p$ to the target, as long as they meet~$\widetilde\Sigma_U$, and its \emph{exit cell} is the cell of the walk which follows the last cell of the leg; but if the cell of~$p$ does not meet~$\widetilde\Sigma_U$, the leg is this cell alone, which is also its exit cell. Either way the exit cell does not meet~$\widetilde\Sigma_U$, as the walk ends at the target.

The \emph{charge} of the stage~$i\geq0$ on a cube~$Q$ of any level, of side length~$R_Q$, is
\begin{equation}
\label{e.mom.charge}
\phi_i(Q)\coloneqq R_Q\,\bigl\|\b_{m_{i+1}}-\b_{m_i}\bigr\|_{\L^{2d}(4Q)}\,.
\end{equation}
We choose the target which minimizes the sum of the charges~$\sum_{i=h}^{j-1}\phi_i(u)$ over the cells~$u$ of the two legs, counted with multiplicity. The \emph{children} of~$U$ are the cells of the two legs for this target (Figure~\ref{fig.tree}), and~$\mathcal Q_h$ consists of the children of the cubes of~$\mathcal Q_{h+1}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.42,font=\footnotesize,pt/.style={circle,fill,inner sep=1.1pt},tp/.style={circle,draw,fill=white,inner sep=1.1pt}]
\foreach \xo/\kind in {0/dense,9/sparse} {\draw[gray!45] (\xo,0) grid (\xo+6,6); \draw[thick] (\xo,0) rectangle (\xo+6,6); \node at (\xo+3,-0.8) {\kind\ cube~$U$};}
\fill[gray!25] (4,3) rectangle (5,4); \fill[gray!25] (14,2) rectangle (15,3);
\draw[thick] (0.5,0.5) node[pt,label=left:$p_-^U$] {} -- (1.5,0.5) -- (1.5,1.5) -- (2.5,1.5) -- (2.5,2.5) -- (3.5,2.5) -- (3.5,3.5) -- (4.5,3.5);
\draw[thick] (5.5,0.5) node[pt,label=right:$p_+^U$] {} -- (5.5,1.5) -- (4.5,1.5) -- (4.5,3.5); \node[tp] at (4.5,3.5) {};
\fill[gray!65] (10,1) -- (12,1) -- (12,2) -- (12.6,2) -- (12.6,3) -- (10,3) -- cycle; \node at (11,1.5) {$\widetilde\Sigma_U$};
\draw[dashed] (12.5,2.5) -- (14.5,2.5); \draw[thick] (10.5,2.5) node[pt,label=left:$p_+^U$] {} -- (12.5,2.5); \node[tp] at (13.25,2.5) {};
\node[pt,label=right:$p_-^U$] at (13.5,4.5) {};
\end{tikzpicture}
\caption{The legs (thick) of the extremes~$p_\pm^U$ (dots) of a dense and of a sparse cube~$U$, with the target (light), the new points (circles), the fills (dark) and the rest of the walk to the target (dashed). In the sparse cube, $p_-^U$ lies in the clean part and has an empty leg.}
\label{fig.tree}
\end{figure}

The incoming points of a child are the points which it receives, as follows. The first cell of the leg of~$p$ receives~$p$. Two consecutive cells~$u$ and~$u'$ of a leg both receive a point chosen in~$u'\cap2.4u$. If~$U$ is sparse, the last cell~$u$ of a leg receives a point chosen in~$2.4u$ and in the exit cell; if~$U$ is dense, the last cell of both legs is the target, which receives one point chosen in it.

Each of these \emph{new points} is chosen off the holes of level~$h$, different from~$x_A$ and~$x_M$, and in the clean part of every sparse child which receives it. This is possible: the balls of the holes of level~$h$ occupy at most the fraction~$10^{-3}$ of a ball of radius~$\nf13r_h$, by Lemma~\ref{l.hierarchy}(c), and the fills of a sparse child~$u$ lie in slabs orthogonal to the first coordinate axis, of total width at most~$\nf32N_{\rm mark}(u)r_{h-1}\leq r_h/(60\sqrt d)$, by Lemma~\ref{l.mom.fills}(b). A new point chosen in an exit cell lies in~$U_{\rm clean}$, because it is off the holes of level~$h$, and the exit cell lies in~$2.5U$ and does not meet~$\widetilde\Sigma_U$.

Finally, the children of~$U$ lie in~$2.5U$, and their side length is at most~$10^{-4}R_U$; so~$4U\subseteq3Q_{\rm top}$ for every cube~$U\neq Q_{\rm top}$ of the tree, and Lemma~\ref{l.mom.sparse} applies to all the cubes of the tree.

\begin{lemma}[The tree]
\label{l.mom.tree}
There exists a constant~$C(d)<\infty$ such that the following holds on the event~$\mathcal Z^{\rm core}_j(z)$.
\begin{enumerate}[label=(\roman*)]
\item \emph{Cover.}
\begin{equation}
\label{e.mom.cover}
\Bigl|\log\frac{\rho_j(x_M)}{\rho_j(x_A)}\Bigr|\leq\sum_{U\in\mathcal Q\ \mathrm{sparse}}\osc_{U_{\rm clean}}\log\rho_j+\sum_{u\in\mathcal Q_0}\osc_{2.6u}\log\rho_j\,.
\end{equation}
\item \emph{Count.} Let~$|\mathcal Q|$ be the number of cubes of the tree, $N_{\rm leg}$ the total number of cells of the legs of its cubes, counted with multiplicity, and~$N_{\rm mark}(\mathcal Q)$ the number of pairs~$(h,q)$ such that~$0\leq h\leq j-5$ and~$q$ is a marked cell of level~$h$ which meets~$4U$ for some~$U\in\mathcal Q_{h+1}$. Then
\begin{equation}
\label{e.mom.count}
|\mathcal Q|-1\leq N_{\rm leg}\leq2j+C\,N_{\rm mark}(\mathcal Q)\,.
\end{equation}
\item \emph{Transfer.} For every~$U\in\mathcal Q_{h+1}$ with~$0\leq h\leq j-5$,
\begin{equation}
\label{e.mom.transfer}
\sum_u\,\sum_{i=h}^{j-1}\phi_i(u)\leq C\sum_{i=h}^{j-1}\phi_i(U)\,,
\end{equation}
where the first sum is over the cells~$u$ of the two legs of~$U$, counted with multiplicity.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let~$U$ be a cube of the tree of level at least one, with~$\rho_j(p_-^U)<\rho_j(p_+^U)$. Consecutive points of the chain along a leg, which starts at the extreme, are incoming points of a common child~$u$, so the values of~$\rho_j$ at them lie between~$\rho_j(p_-^u)$ and~$\rho_j(p_+^u)$. If~$U$ is sparse, the chain of each extreme ends at a new point in~$U_{\rm clean}$, or the extreme itself lies in~$U_{\rm clean}$; if~$U$ is dense, the two chains end at the new point of the target.

So the intervals~$[\log\rho_j(p_-^u),\log\rho_j(p_+^u)]$ of the children, together with the interval between the infimum and the supremum of~$\log\rho_j$ over~$U_{\rm clean}$ if~$U$ is sparse, have a union which is an interval and contains the values of~$\log\rho_j$ at the two extremes of~$U$. Hence
\begin{equation*}
\log\frac{\rho_j(p_+^U)}{\rho_j(p_-^U)}\leq\indc_{\{U\ \mathrm{sparse}\}}\osc_{U_{\rm clean}}\log\rho_j+\sum_{u\ \mathrm{child\ of}\ U}\log\frac{\rho_j(p_+^u)}{\rho_j(p_-^u)}\,,
\end{equation*}
and this also holds if~$\rho_j(p_-^U)=\rho_j(p_+^U)$. A cell~$u$ of level zero has its incoming points in~$2.4u$, and~$x_A$ and~$x_M$ are incoming points of the top cube; so induction on the level gives~\eqref{e.mom.cover}.

\smallskip

(ii) Every cube of the tree other than~$Q_{\rm top}$ is a cell of a leg, which gives the first inequality. For the second, an incoming point of a cube~$U\in\mathcal Q_{h+1}$ other than~$x_A$ and~$x_M$ is off the holes of level~$h$: it was chosen as a new point off the holes of a higher level, and passed down as the first point of legs. If moreover~$U$ is sparse and the point is not in~$U_{\rm clean}$, it is not a new point received by~$U$, as these are taken in~$U_{\rm clean}$; so it was passed down to~$U$ as an extreme of its parent, and lies in~$\widetilde\Sigma_U$.

Now let~$p$ be the extreme of a leg of a sparse cube~$U$. If the cell of~$p$ meets~$\widetilde\Sigma_U$, then all the cells of the leg meet~$\widetilde\Sigma_U$, and there are at most~$3d\,N_{\rm mark}(U)$ of them, by Lemma~\ref{l.mom.fills}(b) and the monotonicity of the coordinates along a walk. Otherwise the leg is a single cell and~$p\notin\widetilde\Sigma_U$, so~$p$ is~$x_A$ or~$x_M$. As a point is passed down only to its own cell, each of these two points is an incoming point of at most one cube of each level, and there are at most~$2(j-4)$ legs of this kind.

A leg of a dense cube~$U$ has at most~$1+2dR_U/r_h\leq CN_{\rm mark}(U)$ cells. Summing over the legs gives the second inequality, as a cell of level~$h$ meets~$4U$ for at most~$5^d$ cubes~$U$ of level~$h+1$.

\smallskip

(iii) The target minimizes the left side of~\eqref{e.mom.transfer}, so it suffices to bound the average of this quantity over the targets. Fix one of the two extremes; a leg is part of the walk from its cell to the target. For a cell~$u$ in~$2.5U$, let~$l_ur_h$ be its distance from the cell of the extreme. If the walk to a target visits~$u$, then the center of the target lies in a cone with apex at the center of the cell of the extreme, of aperture~$C/(1+l_u)$ and of length at most~$4\sqrt d\,R_U$. This cone contains the centers of at most~$C(1+l_u)^{1-d}(R_U/r_h)^d$ cells, and there are at least~$\nf12(R_U/r_h)^d$ targets. So the average over the targets of the left side of~\eqref{e.mom.transfer} is at most the sum over the two extremes of
\begin{equation*}
C\sum_{u\subseteq2.5U}(1+l_u)^{1-d}\sum_{i=h}^{j-1}\phi_i(u)\,.
\end{equation*}
H\"older's inequality with the exponents~$2d/(2d-1)$ and~$2d$, for the sum over~$u$, now gives~\eqref{e.mom.transfer}; it uses that~$(d-1)/(2d-1)<1$, and that the cubes~$4u$ lie in~$4U$ and overlap at most~$4^d$ times.
\end{proof}

\subsection{The sum over skeletons}
\label{ss.prob.skeleton}

To prove Proposition~\ref{p.mom.core}, we bound~$\log M_j$ by a sum over the cubes of the tree, whose terms have small exponential moments for deterministic cubes, and we sum over the shapes of the tree.

We insert~\eqref{e.mom.sparse} and~\eqref{e.mom.leaf} in~\eqref{e.mom.cover}. The sum of the numbers~$1+N_{\rm mark}(U)$ over the sparse cubes of the tree is at most~$|\mathcal Q|+5^dN_{\rm mark}(\mathcal Q)$. In the drift terms we write~$\b_{m_j}-\b_{m_h}$, and~$\b_{m_j}-\b_{m_0}$ in the cells of level zero, as sums of the increments~$\b_{m_{i+1}}-\b_{m_i}$. A cube of level~$h+1$ thereby carries the charges~\eqref{e.mom.charge} of all the stages~$i\geq h$, with a coefficient at most~$Cr_h^{\tau/4+3\delta_1}$, which increases with~$h$, and a cell of level zero those of all the stages.

The charges of a stage~$i$ on the cubes of a level at most~$i$ need not be independent, and the transfer estimate moves them up the tree. Every cube of~$\mathcal Q_h$ is a cell of a leg of a cube of~$\mathcal Q_{h+1}$, so by~\eqref{e.mom.transfer} the charges of the stages~$i\geq h$ on the cubes of~$\mathcal Q_h$ add up to at most~$C$ times the charges of these stages on the cubes of~$\mathcal Q_{h+1}$. Iterating, and keeping at each level~$h+1$ the charges of the stage~$h$, we move every charge up to the level~$i+1$ of its stage, or to the top cube if~$i\geq j-4$.

As~$\log M_j=|\log\rho_j(x_M)|$, Lemma~\ref{l.mom.anchor}(iii) then gives, on the event~$\mathcal Z^{\rm core}_j(z)$,
\begin{equation}
\label{e.mom.cost}
\log\frac{M_j}{2H_0^{N^{\rm core}_j(z)}}\leq C\bigl(|\mathcal Q|+N_{\rm mark}(\mathcal Q)\bigr)+\Phi_{\mathcal Q}\,,
\end{equation}
where
\begin{equation*}
\Phi_{\mathcal Q}\coloneqq\sum_{h=0}^{j-5}r_h^{\frac\tau4+4\delta_1}\sum_{U\in\mathcal Q_{h+1}}\phi_h(U)+r_{j-5}^{\frac\tau4+4\delta_1}\sum_{i=j-4}^{j-1}\phi_i(Q_{\rm top})+C\sum_{u\in\mathcal Q_0}r_0\,\|\b_{m_0}\|_{\L^{2d}(4u)}\,;
\end{equation*}
here the powers of~$r_h$ absorb the factor~$(h+2)C^{h+1}$ of the iteration, for the base scale large.

The summands of~$\Phi_{\mathcal Q}$ are small for deterministic cubes. A cube~$U$ of level~$h+1$ has~$r_h\leq R_U\leq3r_h^{1+\nf\tau2}$, and~$R_{\rm top}\leq r_{j-4}$. Combining the bounds of Lemma~\ref{l.drift} on the cubes~$x+\cu_{m_i}$, $x\in\Zd$, which cover~$4U$, as in the proof of that lemma, and using that~$\alpha-1\geq16\tau$, we get
\begin{equation}
\label{e.mom.summands}
r_h^{\frac\tau4+4\delta_1}\,\phi_i(U)\leq\O_{\Gamma_1}\bigl(C\eta\,r_h^{-15\tau}\bigr)
\end{equation}
for the stage~$i=h$ and, if~$U$ is the top cube, also for the stages~$j-4\leq i\leq j-1$. For a cell~$u$ of level zero, we use the first bound of Lemma~\ref{l.drift} on the cube~$x_u+\cu_{m_0+2}$, which contains~$4u$.

To take expectations we sum over the possible shapes of the tree. A \emph{skeleton} consists of a top cube and of two legs for every cube which it generates at the levels~$j-4,\ldots,1$. Its top cube is any cube whose center lies in~$r_{j-5}\Zd$ within distance~$4r_j$ of~$z$ and whose side length is an odd multiple of~$r_{j-5}$ between~$10^4\sqrt d\,r_{j-5}$ and~$r_{j-4}$. A leg of a cube~$U$ of level~$h+1$ is empty, or it is a finite sequence of cells of level~$h$ whose first cell lies in~$2.6U$ and in which each cell is a neighbor of the preceding one; and the cubes which~$U$ generates are the cells of its two legs.

Let~$\mathcal Y$ be the set of the skeletons. A skeleton~$\varsigma\in\mathcal Y$ determines families~$\mathcal Q_h(\varsigma)$ of cubes, and we define~$|\mathcal Q(\varsigma)|$, $N_{\rm mark}(\varsigma)$ and~$\Phi_\varsigma$ as~$|\mathcal Q|$, $N_{\rm mark}(\mathcal Q)$ and~$\Phi_{\mathcal Q}$ above, with these families and the top cube of~$\varsigma$; the last two are random variables on the whole probability space. On the event~$\mathcal Z^{\rm core}_j(z)$, the top cube and the legs of the tree form a skeleton~$\varsigma_*$, and~$\mathcal Q_h(\varsigma_*)=\mathcal Q_h$.

An empty leg has the \emph{weight}~$\nf12$, a leg of~$k\geq1$ cells of a cube~$U$ of level~$h+1$ has the weight~$\nf12(3R_U/r_h)^{-d}3^{-dk}$, and the weight~$\nu(\varsigma)$ of a skeleton is the product of those of its legs.

\begin{lemma}[Weights]
\label{l.mom.weights}
There exists a constant~$C(d)<\infty$ such that
\begin{equation}
\label{e.mom.nusum}
\sum_{\varsigma\in\mathcal Y}\nu(\varsigma)\leq(3r_j)^{d+1}
\end{equation}
and, on the event~$\mathcal Z^{\rm core}_j(z)$,
\begin{equation}
\label{e.mom.nu}
\log\frac1{\nu(\varsigma_*)}\leq C\bigl(|\mathcal Q|+N_{\rm mark}(\mathcal Q)\bigr)+11d\,\log(3r_j)\,.
\end{equation}
\end{lemma}

\begin{proof}
A cube~$U$ of level~$h+1$ has at most~$(3R_U/r_h)^d$ cells of level~$h$ in~$2.6U$, and a cell has fewer than~$3^d$ neighbors. So the possible legs of~$U$ have total weight at most one, by a geometric series. Summing over the legs of the cubes of level one, then of level two, and so on, we see that the skeletons with a given top cube have total weight at most one; there are at most~$(3r_j)^{d+1}$ top cubes.

In~$\log(1/\nu(\varsigma_*))$, each leg contributes~$\log2$ and each cell of a leg~$d\log3$, which is at most~$C(|\mathcal Q|+N_{\rm mark}(\mathcal Q))+3dj$ in all, by~\eqref{e.mom.count}. Each nonempty leg of a cube~$U$ of level~$h+1$ contributes in addition~$d\log(3R_U/r_h)$, for its first cell, and we charge this contribution to a point.

A leg of the top cube is charged to its extreme, which is~$x_A$ or~$x_M$, and a leg of a dense cube to its extreme. The extreme of a leg of a sparse cube~$U\neq Q_{\rm top}$ is an incoming point of~$U$ outside~$U_{\rm clean}$. As in the proof of Lemma~\ref{l.mom.tree}(ii), it is~$x_A$ or~$x_M$, or it was passed down to~$U$ as an extreme of its parent. In the second case we go up to the parent, and we continue in this way through the sparse cubes until we reach~$x_A$, $x_M$ or an extreme of a dense cube~$Q\neq Q_{\rm top}$, to which we charge the leg.

As a point is passed down only to its own cell, each of~$x_A$ and~$x_M$ is charged at most one leg at each level, and an extreme of a dense cube~$Q$ one leg of~$Q$ and at most one leg at each lower level. A cube~$U$ of level~$h+1$ has~$R_U/r_h\leq L_h=r_{h+1}/r_h$, so the contributions of the legs which are charged to one point telescope: to at most~$2d\log r_{j-4}$ for each of~$x_A$ and~$x_M$, and to at most~$2d\log R_Q$ for an extreme of a dense cube~$Q\neq Q_{\rm top}$.

The latter is less than~$\nf12N_{\rm mark}(Q)$ for the base scale large, because~$Q$ is dense and its side length~$r_{h+1}$ is at least~$r_h^{1+\nf\tau2}$; and the numbers~$N_{\rm mark}(Q)$ of the cubes of the tree add up to at most~$5^dN_{\rm mark}(\mathcal Q)$. Since~$j\leq\log r_j$, adding up gives~\eqref{e.mom.nu}.
\end{proof}

We multiply~\eqref{e.mom.cost} by~$\Upsilon$, add half of~\eqref{e.mom.nu}, and use~\eqref{e.mom.count} to replace~$C(d,\Upsilon)|\mathcal Q|$ by~$-|\mathcal Q|+C'(d,\Upsilon)(j+N_{\rm mark}(\mathcal Q))$. This gives a constant~$C_{\eqref{e.mom.domin}}(d,\Upsilon)<\infty$ such that, on~$\mathcal Z^{\rm core}_j(z)$,
\begin{equation}
\label{e.mom.domin}
\Upsilon\log\frac{M_j}{2H_0^{N^{\rm core}_j(z)}}+\frac12\log\frac1{\nu(\varsigma_*)}\leq-|\mathcal Q|+\frac{C_{\eqref{e.mom.domin}}}2\bigl(j+N_{\rm mark}(\mathcal Q)\bigr)+\Upsilon\,\Phi_{\mathcal Q}+\frac{11d}2\log(3r_j)\,.
\end{equation}
The base scale is chosen after this constant, and the threshold~$\eta_0$ last (Subsection~\ref{ss.params.base}).

\begin{lemma}[Exponential moments for a fixed skeleton]
\label{l.mom.exp}
For every~$p<\infty$, the following holds if the base scale is large enough, depending on~$p$, $d$ and~$\alpha$, and if~$\eta_0$ is small enough. Every skeleton~$\varsigma\in\mathcal Y$ satisfies
\begin{equation}
\label{e.mom.exp}
\E\Bigl[\exp\bigl(p\,N_{\rm mark}(\varsigma)+2\Upsilon\,\Phi_\varsigma\bigr)\Bigr]\leq\exp\bigl(1+|\mathcal Q(\varsigma)|\bigr)\,.
\end{equation}
\end{lemma}

\begin{proof}
We split the summands of~$p\,N_{\rm mark}(\varsigma)+2\Upsilon\Phi_\varsigma$ into lists of independent random variables, and we separate the lists by H\"older's inequality: for the sums~$S_l$ of the lists and positive weights~$\vartheta_l$ with~$\sum_l\vartheta_l\leq1$,
\begin{equation}
\label{e.mom.holder}
\E\Bigl[\exp\Bigl(\sum_lS_l\Bigr)\Bigr]\leq\prod_l\E\Bigl[\exp\Bigl(\frac{S_l}{\vartheta_l}\Bigr)\Bigr]^{\vartheta_l}\,,
\end{equation}
and the expectation of each list is a product over its summands.

For the marks, consider the cells of level~$h$ which meet~$4U$ for some~$U\in\mathcal Q_{h+1}(\varsigma)$, where~$0\leq h\leq j-5$; there are at most~$CL_h^d$ of them for each~$U$, and~$N_{\rm mark}(\varsigma)$ is the number of the marked cells among them, over all the levels. We split the cells of level~$h$ into~$67^d$ lists, according to the class of the center of the cell modulo~$67r_h\Zd$. The cubes~$x_q+65r_h\cu_0$ of the cells~$q$ of one list are at mutual distance at least~$2r_h>3^{m_h}$, so their marks are independent, by Lemma~\ref{l.mom.marks}(i) and~\ref{a.scale}. We give each of these lists the weight~$\vartheta_h/67^d$, where
\begin{equation*}
\vartheta_h\coloneqq\frac{8\cdot67^d\,p}{\Upsilon\delta_1\log r_h}\,.
\end{equation*}
Then, in~\eqref{e.mom.holder}, the indicator of a mark is multiplied by~$\nf18\Upsilon\delta_1\log r_h$, and by Lemma~\ref{l.mom.marks}(i) the lists of level~$h$ together contribute at most~$\exp(\nf14|\mathcal Q_{h+1}(\varsigma)|)$, for the base scale large. As~$\log r_h\geq(1+\nf\tau2)^h\log r_0$, the weights~$\vartheta_h$ add up to at most~$\nf14$ if the base scale is large, depending on~$p$.

For the drift, the summand of a cube~$U\in\mathcal Q_{h+1}(\varsigma)$, $0\leq h\leq j-6$, in~$\Phi_\varsigma$ is a function of~$\omega_{m_{h+1}}$ in~$4U$. We split these summands into~$6^d$ lists, according to the class of~$x_U$ modulo~$6r_{h+1}\Zd$, so that the cubes~$4U$ of one list are at mutual distance at least~$2r_{h+1}>3^{m_{h+1}}$; we do the same at level zero, and each of the five summands of the top cube is a list.

A list whose summands are at most~$\O_{\Gamma_1}(A)$ gets the weight~$4\Upsilon A$, and each of its summands then contributes at most the factor~$\exp(6\Upsilon A)$, because~$\E[\exp(X/(2A))]\leq e^{\nf32}$ for~$0\leq X\leq\O_{\Gamma_1}(A)$. By~\eqref{e.mom.summands} and the bound at level zero, the numbers~$A$ are multiples of~$\eta$ whose sum over the lists is bounded in terms of~$d$, $\alpha$ and the base scale. So, for~$\eta_0$ small, these lists have total weight at most~$\nf14$, and~$6\Upsilon A\leq\nf14$ for each of them. As there are~$|\mathcal Q(\varsigma)|+4$ summands, the drift terms contribute at most~$\exp(1+\nf14|\mathcal Q(\varsigma)|)$, and~\eqref{e.mom.exp} follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p.mom.core}]
We do not know~$\varsigma_*$, and we sum over the countable set~$\mathcal Y$: let
\begin{equation*}
Y_j\coloneqq(3r_j)^{\frac{11d}2}\,e^{\frac12C_{\eqref{e.mom.domin}}j}\,\Bigl(\sum_{\varsigma\in\mathcal Y}\nu(\varsigma)\exp\bigl(-2|\mathcal Q(\varsigma)|+C_{\eqref{e.mom.domin}}\,N_{\rm mark}(\varsigma)+2\Upsilon\,\Phi_\varsigma\bigr)\Bigr)^{\!\nf12}\,.
\end{equation*}
On~$\mathcal Z^{\rm core}_j(z)$, the summand of~$\varsigma_*$ and~\eqref{e.mom.domin} show that~$Y_j$ is at least the power~$\Upsilon$ of~$M_j/(2H_0^{N^{\rm core}_j(z)})$, which is~\eqref{e.mom.core}. By Lemma~\ref{l.mom.exp} with~$p=C_{\eqref{e.mom.domin}}$, whose right side the factor~$\exp(-2|\mathcal Q(\varsigma)|)$ absorbs, and~\eqref{e.mom.nusum},
\begin{equation*}
\E\bigl[Y_j^2\bigr]\leq(3r_j)^{11d}\,e^{C_{\eqref{e.mom.domin}}j+1}\sum_{\varsigma\in\mathcal Y}\nu(\varsigma)\leq(3r_j)^{12d+1}\,e^{C_{\eqref{e.mom.domin}}j+1}\,.
\end{equation*}
Here~$r_j^{12d+1}\leq r_{j-9}^{\Upsilon\delta_1/8}$, because~$r_j\leq r_{j-9}^{\nf43}$ by Lemma~\ref{l.entrance}(a) and~$\Upsilon\delta_1\geq4\cdot10^5d$ by~\eqref{e.params.other}; and, for the base scale large, $3^{12d+1}e^{C_{\eqref{e.mom.domin}}j+1}\leq r_{j-9}^{\Upsilon\delta_1/8}$. This proves~\eqref{e.mom.Y}.
\end{proof}

\section{The endgame}
\label{s.endgame}

This section proves Theorem~\ref{t.dirichlet} and Theorem~\ref{t.structure}, from which Section~\ref{s.deductions} deduced Theorem~\ref{t.main}. The heuristic is in Subsection~\ref{ss.ideas.endgame}, and the ideas of the two proofs are in Subsection~\ref{ss.prop.endgame}.

\subsection{The stage of a scale}
\label{ss.end.stage}

This subsection proves the bounds~\eqref{e.ind.stage}, also for scales which are not powers of three.

By Theorem~\ref{t.induction}, the clauses~(\textbf{H1})--(\textbf{H6}) hold at every stage. We work on the event of full probability on which the environment belongs to the realization space of Subsection~\ref{ss.prelim.local} and the series~\eqref{e.decomposition} converges in~$L^{2d}_{\rm loc}(\Rd)$.

For a real number~$R\geq1$, the \emph{stage of~$R$} is the last stage~$n\in\N_0$ such that~$r_n\leq R^{1-\nf\tau4}$, and it is zero if there is no such stage. Thus the stage of~$3^m$ is the stage~$n(m)$ of~\eqref{e.ind.stage}.

\begin{lemma}[The stage of a scale]
\label{l.end.stage}
There exists~$C(d,\alpha)<\infty$ such that, for every~$R\geq C$, the stage~$n$ of~$R$ satisfies
\begin{equation*}
R^{1-\tau}\leq R^{\frac1{1+\tau}}\leq r_n\leq R^{1-\nf\tau4}
\end{equation*}
and
\begin{equation*}
n\leq C\log\log R\,.
\end{equation*}
\end{lemma}

\begin{proof}
The upper bound for~$r_n$ is the definition of the stage of~$R$. As~$n$ is the last such stage, Lemma~\ref{l.entrance}(a) gives
\begin{equation*}
R^{1-\nf\tau4}<r_{n+1}\leq3\,r_n^{1+\nf\tau2}\,.
\end{equation*}
As~$(1+\tau)(1-\nf\tau4)>1+\nf\tau2$, this gives~$r_n\geq R^{1/(1+\tau)}$ for~$R$ large. Finally, the recursion~\eqref{e.ind.scales} gives~$m_n\geq(1+\nf\tau2)^nm_0$, and~$m_n\leq\log_3R$, which bounds~$n$.
\end{proof}

\subsection{The Dirichlet comparison}
\label{ss.end.dirichlet}

This subsection proves Theorem~\ref{t.dirichlet}. Throughout, $m$, $n=n(m)$, $g$ and~$f$ are as in its statement. The bounds of Theorem~\ref{t.structure}\textup{(ii)} hold, with its constant~$C(d,\alpha)$, and we use them in the cube~$\cu_m$ only. We denote by~$B_{R_{\rm ex}}(x_1),\ldots,B_{R_{\rm ex}}(x_k)$ the exceptional balls, where~$R_{\rm ex}\coloneqq4\sqrt d\,3^{(1-\tau/8)m}$ and~$k\leq Cm^2$, and by~$B_*$ their union. The fourth bound reads
\begin{equation}
\label{e.end.hyp}
3^m\,\bigl\|\indc_{\cu_m\setminus B_*}\s_{\a_n}^{-\nf12}\mathbf d_n\bigr\|_{\L^{2d}(\cu_m)}\leq C3^{-\tau m/5}\,.
\end{equation}
If~$f\neq0$, the bounds of Theorem~\ref{t.structure}\textup{(iii)} hold as well: no ball is exceptional ($k=0$, $B_*=\varnothing$),
\begin{equation}
\label{e.end.negative}
3^{-m}\,\|\rho_n-\bar\rho\|_{\W^{-1,\infty}(\cu_m)}\leq C3^{-\tau^2m/4}
\end{equation}
and
\begin{equation}
\label{e.end.rhoL2}
\|\rho_n\|_{\L^2(\cu_m)}\leq3\,.
\end{equation}
We compare the solutions~$u,w\in g+H^1_0(\cu_m)$ of
\begin{equation}
\label{e.end.uw}
-\nabla\cdot\a_n\nabla u+\mathbf d_n\cdot\nabla u=\rho_nf
\qand
-\sigma_n\Delta w=\bar\rho f
\qquad\mbox{in }\cu_m\,.
\end{equation}
As~$\rho_n>0$ and~$\h_n$ are continuous and~$\mathbf d_n\in L^{2d}(\cu_m)$, Lemma~\ref{l.rough}(i) gives unique solutions of such equations with boundary values in~$H^1(\cu_m)$ and, without a source, the maximum principle.

The proof uses the construction of Subsection~\ref{ss.upd.means}, for the cube~$\cu_m$, the field~$\a_n$, the hierarchy~$\cH_n$, the boundary datum~$g$ and the source~$\bar\rho f$. As there, $H(a)$ is the union of the balls~$B_{a\hat r_\beta}(x_\beta)$ over the labels of~$\cH_n$, the \emph{pieces} are the intersections with the cube of the connected components of~$H(3.6)$, and~$u_*$ is the largest~$\hat r_\beta$ such that~$B_{10\hat r_\beta}(x_\beta)$ meets the cube, or zero if there is none.

For~$v\in H^1_0(\cu_m)$, we denote by~$Sv$ the fill of~$v$ on the pieces, given by Proposition~\ref{p.fill}(ii) for their union. The map~$S$ is linear and acts on each piece separately; $Sv\in H^1_0(\cu_m)$ is constant on each ball~$B_{3.2\hat r_\beta}(x_\beta)$, and~$v-Sv$ vanishes outside the pieces and belongs to~$H^1_0$ of each piece.

The function~$G$ of Subsection~\ref{ss.upd.means} is the fill of~$g$, and~$V\in G+H^1_0(\cu_m)$ solves
\begin{equation}
\label{e.end.V}
-\nabla\cdot\a_n\nabla V=\bar\rho f\quad\mbox{in }\cu_m\,.
\end{equation}
The filled solution is~$\widetilde V=G+S(V-G)$, and~$\widetilde{\mathbf q}$ is the current of that subsection, which modifies~$\a_n\nabla V$ in~$H(10)$. Let~$u_G,w_G\in G+H^1_0(\cu_m)$ solve the equations~\eqref{e.end.uw}.

The estimates below contain depth factors~$C^{n+1}$, as in the proof of Theorem~\ref{t.constitutive}. By Lemma~\ref{l.end.stage}, each of them is at most~$m^{C(d,\alpha)}$. The constant~$R_{\rm D}(d,\alpha)$ of the theorem is so large that, for~$3^m\geq R_{\rm D}$, Lemma~\ref{l.end.stage} applies to~$R=3^m$, the comparisons of powers of~$3^m$ below hold, and the constant~$C(d,\alpha)$ of the bound~\eqref{e.end.dterm} satisfies
\begin{equation}
\label{e.end.absorb}
C^{n+1}\,3^{-\tau m/5}\leq\tfrac14\,.
\end{equation}

The holes are much smaller than~$r_n$: by Definition~\ref{d.hierarchy}(ii), Lemma~\ref{l.entrance}(a) and the bounds~\eqref{e.ind.stage},
\begin{equation}
\label{e.end.scales}
u_*\leq r_{n-1}^{-\nf{9\tau}4}\,r_n\leq3^{-3\tau m/2}\,r_n\,.
\end{equation}
By Step~1 of the proof of Theorem~\ref{t.constitutive}, the components of~$H(3.6)$ which meet~$\cu_m$ have diameter at most~$8u_*$. A piece is \emph{exceptional} if its component meets~$\overline B_*$, and \emph{ordinary} otherwise. So the ordinary pieces lie in~$\cu_m\setminus B_*$, and the exceptional pieces in the balls~$B_{2R_{\rm ex}}(x_i)$. As the balls~$B_{1.60\tilde r_\beta}(x_\beta)$ lie in~$H(3.2)$, the first two bounds of Theorem~\ref{t.structure}\textup{(ii)} give
\begin{equation}
\label{e.end.off}
|\a_n|\leq2
\quad\mbox{and}\quad
\s_{\a_n}\geq\tfrac12\Id
\quad\mbox{on }\cu_m\setminus H(3.2)\,,
\end{equation}
and
\begin{equation}
\label{e.end.floor}
\s_{\a_n}\geq3^{-\delta m}\Id
\quad\mbox{on }\cu_m\setminus B_*\,.
\end{equation}

The energies below are weighted by~$\s_{\a_n}$, which is bounded below by a constant only off the holes; they still control a function vanishing on the exceptional pieces, up to a depth factor.

\begin{lemma}[Fill and Sobolev inequality]
\label{l.end.sob}
In the setting of this subsection, there exists a constant~$C(d)<\infty$ such that every~$v\in H^1_0(\cu_m)$ satisfies the following estimates.
\begin{enumerate}[label=(\roman*)]
\item The fill of~$v$ satisfies
\begin{equation*}
\|\nabla Sv\|_{\L^2(\cu_m)}\leq C^{n+1}\,\bigl\|\s_{\a_n}^{\nf12}\nabla v\bigr\|_{\L^2(\cu_m)}\,.
\end{equation*}
\item On every ordinary piece~$P$,
\begin{equation*}
\|v-Sv\|_{L^2(P)}\leq C^{n+1}\,r_n\,\bigl\|\s_{\a_n}^{\nf12}\nabla v\bigr\|_{L^2(P)}\,.
\end{equation*}
\item If~$v$ vanishes on every exceptional piece, then
\begin{equation*}
\|v\|_{\L^2(\cu_m)}\leq\|v\|_{\L^{2d/(d-1)}(\cu_m)}\leq C^{n+1}\,3^m\,\bigl\|\s_{\a_n}^{\nf12}\nabla v\bigr\|_{\L^2(\cu_m)}\,.
\end{equation*}
\end{enumerate}
\end{lemma}

\begin{proof}
On each piece~$P$, Proposition~\ref{p.fill}(ii)(a) and~\eqref{e.end.off} give
\begin{equation}
\label{e.end.fill}
\|\nabla Sv\|_{L^2(P)}\leq C^{n+1}\,\|\nabla v\|_{L^2(P\setminus H(3.2))}\leq C^{n+1}\,\bigl\|\s_{\a_n}^{\nf12}\nabla v\bigr\|_{L^2(P)}\,.
\end{equation}
Outside the pieces, $Sv=v$ and~\eqref{e.end.off} applies as well, and summing the squares gives~(i). An ordinary piece~$P$ lies in~$\cu_m\setminus B_*$, so~\eqref{e.end.floor} and~\eqref{e.end.fill} give
\begin{equation}
\label{e.end.pieces}
\|\nabla(v-Sv)\|_{L^2(P)}\leq C^{n+1}\,3^{\delta m/2}\,\bigl\|\s_{\a_n}^{\nf12}\nabla v\bigr\|_{L^2(P)}\,.
\end{equation}
As~$v-Sv\in H^1_0(P)$ and~$P$ has diameter at most~$8u_*$, Poincar\'e's inequality bounds its norm in~$L^2(P)$ by~$Cu_*$ times the left side of~\eqref{e.end.pieces}. This gives~(ii), because~$3^{\delta m/2}u_*\leq r_n$ by~\eqref{e.end.scales}.

In~(iii), the first inequality is Jensen's. Sobolev's inequality in the cube and~(i) give
\begin{equation*}
\|Sv\|_{\L^{2d/(d-1)}(\cu_m)}\leq C3^m\,\|\nabla Sv\|_{\L^2(\cu_m)}\leq C^{n+1}\,3^m\,\bigl\|\s_{\a_n}^{\nf12}\nabla v\bigr\|_{\L^2(\cu_m)}\,.
\end{equation*}
The remainder~$v-Sv$ vanishes outside the ordinary pieces, because on an exceptional piece~$v=0$ and hence~$Sv=0$. On an ordinary piece~$P$, Sobolev's and H\"older's inequalities bound its norm in~$L^{2d/(d-1)}(P)$ by~$Cu_*^{\nf12}$ times the left side of~\eqref{e.end.pieces}. As~$2d/(d-1)\geq2$, we may sum over the ordinary pieces, which gives~(iii), because~$3^{\delta m}u_*\leq3^m$ and
\begin{equation*}
\|v-Sv\|_{\L^{2d/(d-1)}(\cu_m)}\leq C^{n+1}\,\bigl(3^{\delta m}u_*\,3^m\bigr)^{\nf12}\,\bigl\|\s_{\a_n}^{\nf12}\nabla v\bigr\|_{\L^2(\cu_m)}\,. \qedhere
\end{equation*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t.dirichlet}]
We estimate the five links of the chain
\begin{equation}
\label{e.end.chain}
u\ \longrightarrow\ u_G\ \longrightarrow\ V\ \longrightarrow\ \widetilde V\ \longrightarrow\ w_G\ \longrightarrow\ w\,.
\end{equation}
The heart of the proof is Step~5, which applies Theorem~\ref{t.constitutive}(a). The constants~$C$ depend only on~$d$ and~$\alpha$, and those from Morrey's inequality also on~$p$. If~$f=0$, adding a constant to~$g$ adds it to every function in~\eqref{e.end.chain}, so we may assume that~$g(0)=0$, and Morrey's inequality gives
\begin{equation}
\label{e.end.gsup}
\|g\|_{L^\infty(\cu_m)}\leq C3^m\,\|\nabla g\|_{\L^p(\cu_m)}\,.
\end{equation}
We use this only in the terms with the number~$k$ of exceptional balls, which are absent if~$f\neq0$.

\smallskip

\emph{Step 1.} We replace the boundary datum by its fill: we show that
\begin{equation}
\label{e.end.trace}
\|u-u_G\|_{L^\infty(\cu_m)}+\|w-w_G\|_{L^\infty(\cu_m)}\leq C\bigl(3^{-m}u_*\bigr)^{1-\nf dp}\,3^m\,\|\nabla g\|_{\L^p(\cu_m)}
\end{equation}
and that
\begin{equation}
\label{e.end.gradG}
\|\nabla G\|_{\L^2(\cu_m)}\leq C^{n+1}\,\|\nabla g\|_{\L^p(\cu_m)}\,.
\end{equation}
Let~$\tilde g$ be the even reflection of~$g$ across the faces of the cube, in~$3\cu_m$, which contains the components of~$H(3.6)$ that meet~$\cu_m$; then~$G$ is the restriction to~$\cu_m$ of the fill of~$\tilde g$ on these components.

Proposition~\ref{p.fill}(ii) gives the properties of~$G$ which we use. Outside these components it equals~$g$. Its gradient vanishes on~$H(3.2)\cap\cu_m$, and the norm of its gradient in~$L^2$ is at most~$C^{n+1}$ times that of~$\nabla\tilde g$; as~$p\geq2$, this gives~\eqref{e.end.gradG}. And on each component the values of~$G$ lie between the infimum and the supremum of~$\tilde g$. Hence~$|G-g|$ is at most the oscillation of~$\tilde g$ over a set of diameter at most~$8u_*$, which Morrey's inequality in~$3\cu_m$ bounds by the right side of~\eqref{e.end.trace}.

The functions~$u-u_G$ and~$w-w_G$ solve the equations~\eqref{e.end.uw} without source and with the boundary datum~$g-G$, so the maximum principle bounds them by~$\|G-g\|_{L^\infty(\cu_m)}$. If~$f=0$, the same properties of the fill and the maximum principle also give
\begin{equation}
\label{e.end.sup}
\max\bigl\{\|G\|_{L^\infty(\cu_m)},\,\|u_G\|_{L^\infty(\cu_m)},\,\|V\|_{L^\infty(\cu_m)}\bigr\}\leq\|g\|_{L^\infty(\cu_m)}\,.
\end{equation}

\smallskip

\emph{Step 2.} We bound the energies of~$V$ and~$\widetilde V$:
\begin{equation}
\label{e.end.energy}
\bigl\|\s_{\a_n}^{\nf12}\nabla V\bigr\|_{\L^2(\cu_m)}+\|\nabla\widetilde V\|_{\L^2(\cu_m)}\leq C^{n+1}\,\Bigl(\|\nabla G\|_{\L^2(\cu_m)}+3^m\,\|f\|_{\L^2(\cu_m)}\Bigr)\,.
\end{equation}
Testing~\eqref{e.end.V} with~$V-G\in H^1_0(\cu_m)$ gives
\begin{equation*}
\fint_{\cu_m}\nabla V\cdot\s_{\a_n}\nabla V=\fint_{\cu_m}\nabla G\cdot\a_n\nabla V+\bar\rho\fint_{\cu_m}f\,(V-G)\,.
\end{equation*}
As~$\nabla G$ vanishes on~$H(3.2)$, outside which~$|\a_n\nabla V|\leq C|\s_{\a_n}^{\nf12}\nabla V|$ by~\eqref{e.end.off}, the first term on the right is at most~$C$ times the product of the norms of~$\nabla G$ and of~$\s_{\a_n}^{\nf12}\nabla V$ in~$\L^2(\cu_m)$. If~$f=0$, this bounds the first term of~\eqref{e.end.energy}. If~$f\neq0$, there are no exceptional pieces, and Lemma~\ref{l.end.sob}(iii) and~\eqref{e.end.off} give
\begin{equation*}
\|V-G\|_{\L^2(\cu_m)}\leq C^{n+1}\,3^m\,\Bigl(\bigl\|\s_{\a_n}^{\nf12}\nabla V\bigr\|_{\L^2(\cu_m)}+\|\nabla G\|_{\L^2(\cu_m)}\Bigr)\,;
\end{equation*}
as~$\bar\rho\leq2$, the bound follows in this case too. Lemma~\ref{l.end.sob}(i) then bounds~$\nabla\widetilde V=\nabla G+\nabla S(V-G)$.

\smallskip

\emph{Step 3.} We remove the drift and the fluctuation of the density: we show that
\begin{multline}
\label{e.end.drift}
\|u_G-V\|_{\L^2(\cu_m)}\leq C^{n+1}\,3^{-\tau m/5}\,3^m\,\bigl\|\s_{\a_n}^{\nf12}\nabla V\bigr\|_{\L^2(\cu_m)}
\\
+C^{n+1}\,3^{2m}\,\Bigl(3^{-(\tau^2/4-\delta/2)m}\,\|f\|_{\L^2(\cu_m)}+3^{-s\tau^2m/4}\,3^{sm}\,[f]_{C^{0,s}(\cu_m)}\Bigr)
\\
+C^{n+1}\,k^{\nf12}\Bigl(\frac{R_{\rm ex}}{3^m}\Bigr)^{\nf d2-1}\|g\|_{L^\infty(\cu_m)}\,,
\end{multline}
with~$s=1$ and~$\|\nabla f\|_{\L^2(\cu_m)}$ in place of~$[f]_{C^{0,1}(\cu_m)}$ in the variant for~$f\in H^1(\cu_m)$. The three terms come from the drift, the density and the exceptional balls. By~\eqref{e.end.uw} and~\eqref{e.end.V}, $u_G-V$ solves
\begin{equation}
\label{e.end.z}
-\nabla\cdot\a_n\nabla(u_G-V)+\mathbf d_n\cdot\nabla(u_G-V)=(\rho_n-\bar\rho)f-\mathbf d_n\cdot\nabla V\quad\mbox{in }\cu_m\,.
\end{equation}
We use a cutoff~$\psi$ which vanishes near the exceptional balls. Let~$\dist_{\mathcal F}$ be the quotient distance of Lemma~\ref{l.quotient} for the family~$\mathcal F$ of the balls~$\overline B_{3.6\hat r_\beta}(x_\beta)$, $\beta\in\cH_n$, and
\begin{equation*}
\psi\coloneqq\min\Bigl\{1,\Bigl(\frac{\dist_{\mathcal F}(\cdot,\overline B_*)}{R_{\rm ex}}-1\Bigr)_+\Bigr\}\,;
\end{equation*}
if there is no exceptional ball, $\psi$ is the constant one.

By Definition~\ref{d.hierarchy}(ii), every~$\hat r_\beta$ with~$\beta\in\cH_n$ satisfies the bound~\eqref{e.end.scales} for~$u_*$, and is thus much smaller than~$R_{\rm ex}$. So, by Lemma~\ref{l.quotient}(a),(b), $\psi$ has the Lipschitz constant~$R_{\rm ex}^{-1}$, is constant on each ball of~$\mathcal F$, vanishes on~$B_*$ and on the exceptional pieces, and equals one outside the balls~$B_{4R_{\rm ex}}(x_i)$.

Thus~$\nabla\psi$ is supported off~$H(3.6)$ and in the balls~$B_{4R_{\rm ex}}(x_i)$, whose volume is at most~$CkR_{\rm ex}^d$. If~$k\geq1$, then~$f=0$ and~$|u_G-V|\leq2\|g\|_{L^\infty(\cu_m)}$, by~\eqref{e.end.sup}. Hence
\begin{equation}
\label{e.end.cutoff}
3^m\,\|(u_G-V)\nabla\psi\|_{\L^2(\cu_m)}+\|(1-\psi)(u_G-V)\|_{\L^2(\cu_m)}\leq Ck^{\nf12}\Bigl(\frac{R_{\rm ex}}{3^m}\Bigr)^{\nf d2-1}\|g\|_{L^\infty(\cu_m)}\,,
\end{equation}
and the left side vanishes if~$k=0$. The function~$\psi(u_G-V)$ vanishes on the exceptional pieces, and its gradient is~$\psi\nabla(u_G-V)+(u_G-V)\nabla\psi$, so Lemma~\ref{l.end.sob}(iii) gives
\begin{multline}
\label{e.end.psiz}
\|\psi(u_G-V)\|_{\L^{2d/(d-1)}(\cu_m)}
\\
\leq C^{n+1}\,3^m\,\Bigl(\bigl\|\psi\,\s_{\a_n}^{\nf12}\nabla(u_G-V)\bigr\|_{\L^2(\cu_m)}+\|(u_G-V)\nabla\psi\|_{\L^2(\cu_m)}\Bigr)\,.
\end{multline}

Testing~\eqref{e.end.z} with~$\psi^2(u_G-V)$ gives the identity
\begin{multline}
\label{e.end.test}
\fint_{\cu_m}\psi^2\,\nabla(u_G-V)\cdot\s_{\a_n}\nabla(u_G-V)
=-2\fint_{\cu_m}\psi\,(u_G-V)\,\nabla\psi\cdot\a_n\nabla(u_G-V)
\\
-\fint_{\cu_m}\psi^2\,(u_G-V)\,\mathbf d_n\cdot\nabla u_G
+\fint_{\cu_m}(\rho_n-\bar\rho)\,f\,\psi^2\,(u_G-V)\,,
\end{multline}
whose left side is the square of the norm of~$\psi\,\s_{\a_n}^{\nf12}\nabla(u_G-V)$ in~$\L^2(\cu_m)$. By~\eqref{e.end.off} on the support of~$\nabla\psi$, the first term on the right is at most~$C$ times this norm times that of~$(u_G-V)\nabla\psi$. In the second term we write~$\nabla u_G=\nabla(u_G-V)+\nabla V$. As~$\psi$ vanishes on~$B_*$, H\"older's inequality with the exponents~$2d/(d-1)$, $2d$ and~$2$, with~\eqref{e.end.hyp} and~\eqref{e.end.psiz}, bounds this term by
\begin{multline}
\label{e.end.dterm}
C^{n+1}\,3^{-\tau m/5}\,\Bigl(\bigl\|\psi\,\s_{\a_n}^{\nf12}\nabla(u_G-V)\bigr\|_{\L^2(\cu_m)}+\|(u_G-V)\nabla\psi\|_{\L^2(\cu_m)}\Bigr)
\\
\times\Bigl(\bigl\|\psi\,\s_{\a_n}^{\nf12}\nabla(u_G-V)\bigr\|_{\L^2(\cu_m)}+\bigl\|\s_{\a_n}^{\nf12}\nabla V\bigr\|_{\L^2(\cu_m)}\Bigr)\,.
\end{multline}

The third term of~\eqref{e.end.test} is present only if~$f\neq0$; then~$k=0$ and~$\psi=1$, and we claim that
\begin{multline}
\label{e.end.density}
\Bigl|\fint_{\cu_m}(\rho_n-\bar\rho)\,f\,(u_G-V)\Bigr|\leq C3^{-\tau^2m/4}\,3^m\,\|f\|_{\L^2(\cu_m)}\,\|\nabla(u_G-V)\|_{\L^2(\cu_m)}
\\
+C3^{-s\tau^2m/4}\,3^{sm}\,[f]_{C^{0,s}(\cu_m)}\,\|u_G-V\|_{\L^2(\cu_m)}\,.
\end{multline}
The bound~\eqref{e.end.negative} says that
\begin{equation*}
\Bigl|\fint_{\cu_m}(\rho_n-\bar\rho)\,\varphi\Bigr|\leq C3^{-\tau^2m/4}\,3^m\,\|\nabla\varphi\|_{\L^1(\cu_m)}\quad\mbox{for every }\varphi\in W^{1,1}_0(\cu_m)\,.
\end{equation*}
If~$f\in H^1(\cu_m)$, we take~$\varphi=f\,(u_G-V)$, which gives the variant of~\eqref{e.end.density}. Otherwise, let~$\tilde f$ be the mollification at the length~$3^{(1-\tau^2/4)m}$ of the even reflection of~$f$ across the faces of~$\cu_m$, so that
\begin{equation*}
\|\tilde f\|_{\L^2(\cu_m)}\leq C\|f\|_{\L^2(\cu_m)}
\end{equation*}
and
\begin{equation*}
\|f-\tilde f\|_{L^\infty(\cu_m)}+3^{(1-\tau^2/4)m}\,\|\nabla\tilde f\|_{L^\infty(\cu_m)}\leq C3^{-s\tau^2m/4}\,3^{sm}\,[f]_{C^{0,s}(\cu_m)}\,.
\end{equation*}
We take~$\varphi=\tilde f\,(u_G-V)$, and we estimate the pairing of~$\rho_n-\bar\rho$ with~$(f-\tilde f)(u_G-V)$ by~\eqref{e.end.rhoL2}, which gives~$\|\rho_n-\bar\rho\|_{\L^2(\cu_m)}\leq5$. This proves~\eqref{e.end.density}. Its right side is a multiple of the norm of~$\s_{\a_n}^{\nf12}\nabla(u_G-V)$, because~\eqref{e.end.floor} and Lemma~\ref{l.end.sob}(iii) give
\begin{equation*}
\|\nabla(u_G-V)\|_{\L^2(\cu_m)}\leq3^{\delta m/2}\,\bigl\|\s_{\a_n}^{\nf12}\nabla(u_G-V)\bigr\|_{\L^2(\cu_m)}
\end{equation*}
and
\begin{equation*}
\|u_G-V\|_{\L^2(\cu_m)}\leq C^{n+1}\,3^m\,\bigl\|\s_{\a_n}^{\nf12}\nabla(u_G-V)\bigr\|_{\L^2(\cu_m)}\,.
\end{equation*}

In both cases, we insert these bounds in~\eqref{e.end.test}. By~\eqref{e.end.absorb} and Young's inequality, the products which contain the norm of~$\psi\,\s_{\a_n}^{\nf12}\nabla(u_G-V)$ are absorbed in the left side, and we obtain
\begin{multline*}
\bigl\|\psi\,\s_{\a_n}^{\nf12}\nabla(u_G-V)\bigr\|_{\L^2(\cu_m)}\leq C\,\|(u_G-V)\nabla\psi\|_{\L^2(\cu_m)}+C^{n+1}\,3^{-\tau m/5}\,\bigl\|\s_{\a_n}^{\nf12}\nabla V\bigr\|_{\L^2(\cu_m)}
\\
+C^{n+1}\,3^m\,\Bigl(3^{-(\tau^2/4-\delta/2)m}\,\|f\|_{\L^2(\cu_m)}+3^{-s\tau^2m/4}\,3^{sm}\,[f]_{C^{0,s}(\cu_m)}\Bigr)\,,
\end{multline*}
where the last term is absent if~$f=0$. Finally, \eqref{e.end.psiz} and the last display bound~$\psi(u_G-V)$, and~\eqref{e.end.cutoff} bounds~$(1-\psi)(u_G-V)$ and the terms with~$\nabla\psi$. This gives~\eqref{e.end.drift}.

\smallskip

\emph{Step 4.} We show that the filled solution is close to~$V$:
\begin{equation}
\label{e.end.flat}
\|V-\widetilde V\|_{\L^2(\cu_m)}\leq C^{n+1}\,r_n\,\Bigl(\|\nabla G\|_{\L^2(\cu_m)}+3^m\,\|f\|_{\L^2(\cu_m)}\Bigr)+Ck^{\nf12}\Bigl(\frac{R_{\rm ex}}{3^m}\Bigr)^{\nf d2}\|g\|_{L^\infty(\cu_m)}\,.
\end{equation}
Outside the pieces, $V-\widetilde V=(V-G)-S(V-G)$ vanishes. On the ordinary pieces we sum the squares of the bounds of Lemma~\ref{l.end.sob}(ii) for~$V-G$; by~\eqref{e.end.off} and~\eqref{e.end.energy}, this gives the first term of~\eqref{e.end.flat}. Exceptional pieces exist only if~$f=0$, and lie in the balls~$B_{2R_{\rm ex}}(x_i)$; there~\eqref{e.end.sup} and Proposition~\ref{p.fill}(ii)(d) bound~$V-G$ and its fill by~$2\|g\|_{L^\infty(\cu_m)}$, which gives the second term.

\smallskip

\emph{Step 5.} We show that~$\widetilde V$ nearly solves the equation of~$w_G$:
\begin{multline}
\label{e.end.dual}
\|\widetilde V-w_G\|_{\L^2(\cu_m)}\leq C^{n+1}\,3^m\,\Bigl(3^{-\tau m/4}+\Bigl(\frac{r_n}{3^m}\Bigr)^{\nf12}+k^{\nf12}\,\frac{R_{\rm ex}}{3^m}\Bigr)
\\
\times\Bigl(\|\nabla G\|_{\L^2(\cu_m)}+3^m\,\|f\|_{\L^2(\cu_m)}\Bigr)\,.
\end{multline}
The argument is that of Step~4 of the proof of Theorem~\ref{t.constitutive}, with a source and with exceptional balls. We apply Theorem~\ref{t.constitutive}(a) in the cube~$\cu_m$, to the field~$\a_n$ and the hierarchy~$\cH_n$, with
\begin{equation*}
l=r_n\,,
\qquad
\sigma=\sigma_n\,,
\qquad
\lambda_*=3^{-\delta m}\,,
\qquad
e_*=3^{-\tau m/2}\,,
\qquad
Z=\cu_m\cap\overline B_*\,,
\qquad
F=\bar\rho f\,.
\end{equation*}
Its hypotheses hold. The hierarchy is admissible by~(\textbf{H2}), and~$22u_*<r_n$ and~$8r_n\leq3^m$ by the choice of~$R_{\rm D}$. An admissible cube lies in~$\cu_m\setminus B_*$, where~\eqref{e.end.floor} gives the floor and the third bound of Theorem~\ref{t.structure}\textup{(ii)} the excess of~\eqref{e.const.hyp}.

In the conclusion~\eqref{e.const.a}, the quantity~$D_0$ of~\eqref{e.const.D0}, divided by~$|\cu_m|^{\nf12}$, is at most the right side of~\eqref{e.end.energy}. By~\eqref{e.end.scales} and the choice of~$R_{\rm D}$, the second coefficient of~$D_0$ in~\eqref{e.const.a}, which comes from the layers near the faces of the cubes, is at most
\begin{equation*}
3^{\delta m/2}\Bigl(\frac{1+u_*}{r_n}\Bigr)^{\nf12}\leq\bigl(2\cdot3^{\delta m}\,3^{-3\tau m/2}\bigr)^{\nf12}\leq\Bigl(\frac{r_n}{3^m}\Bigr)^{\nf12}\,,
\end{equation*}
and the length in front of the source is at most~$2r_n$, as in the proof of Lemma~\ref{l.end.sob}(ii). So there is a grid~$y_0+r_n\Zd$ whose admissible cubes~$Q$, the \emph{retained} cubes, satisfy
\begin{multline}
\label{e.end.means}
\Bigl(\frac1{|\cu_m|}\sum_Q|Q|\,\Bigl|\fint_Q\bigl(\sigma_n\nabla\widetilde V-\widetilde{\mathbf q}\bigr)\Bigr|^2\Bigr)^{\nf12}
\\
\leq C^{n+1}\,\Bigl(3^{-\tau m/4}+\Bigl(\frac{r_n}{3^m}\Bigr)^{\nf12}\Bigr)\Bigl(\|\nabla G\|_{\L^2(\cu_m)}+3^m\,\|f\|_{\L^2(\cu_m)}\Bigr)\,.
\end{multline}
From the proof of the theorem we also use the identity~\eqref{e.const.div}, by which~$-\nabla\cdot\widetilde{\mathbf q}=\bar\rho f$ in~$\cu_m$ against test functions in~$H^1_0(\cu_m)$, and the bound~\eqref{e.const.fill}. The points of~$\cu_m$ at distance greater than~$r_n$ from~$\partial\cu_m$ form the cube~$(3^m-2r_n)\cu_0$, on which the latter and~\eqref{e.end.energy} give
\begin{equation}
\label{e.end.Jbound}
\bigl\|\indc_{(3^m-2r_n)\cu_0}\bigl(\sigma_n\nabla\widetilde V-\widetilde{\mathbf q}\bigr)\bigr\|_{\L^2(\cu_m)}\leq C^{n+1}\,\Bigl(\|\nabla G\|_{\L^2(\cu_m)}+3^m\,\|f\|_{\L^2(\cu_m)}\Bigr)\,.
\end{equation}

Let~$h\in L^2(\cu_m)$, let~$\phi\in H^1_0(\cu_m)$ solve~$-\sigma_n\Delta\phi=h$ in~$\cu_m$, and let~$\zeta$ be the cutoff of Step~4 of that proof, which vanishes outside~$(3^m-2r_n)\cu_0$ and equals one on~$(3^m-4r_n)\cu_0$. We test the equation of~$\phi$ with~$\widetilde V-w_G\in H^1_0(\cu_m)$, the equation of~$w_G$ with~$\phi$, and~\eqref{e.const.div} with~$\zeta\phi$. This gives
\begin{multline}
\label{e.end.identity}
\fint_{\cu_m}(\widetilde V-w_G)\,h=\fint_{\cu_m}\bigl(\sigma_n\nabla\widetilde V-\widetilde{\mathbf q}\bigr)\cdot\nabla(\zeta\phi)
\\
+\sigma_n\fint_{\cu_m}\nabla\widetilde V\cdot\nabla\bigl((1-\zeta)\phi\bigr)-\bar\rho\fint_{\cu_m}(1-\zeta)\,f\,\phi\,,
\end{multline}
in which the last term is new. For~$\phi$ we use the two bounds of that step, which come from the sine series and from the integration along the normals to the faces, as in~\eqref{e.const.layer}, and a third, which follows from the first by Sobolev's inequality for~$\nabla\phi$ and H\"older's inequality:
\begin{equation}
\label{e.end.small}
\bigl\|\indc_E\nabla\phi\bigr\|_{\L^2(\cu_m)}\leq C\Bigl(\frac{|E|}{|\cu_m|}\Bigr)^{\nf1d}3^m\,\|h\|_{\L^2(\cu_m)}\quad\mbox{for every measurable }E\subseteq\cu_m\,.
\end{equation}

On the retained cubes, $\zeta=1$. As in the proof of~\eqref{e.const.grid}, we pair the means of~$\nabla\phi$ over these cubes with those of~$\sigma_n\nabla\widetilde V-\widetilde{\mathbf q}$, which~\eqref{e.end.means} bounds, and we bound its oscillations by Poincar\'e's inequality and~\eqref{e.end.Jbound}. With the sine series, the retained cubes contribute to the first term on the right of~\eqref{e.end.identity} at most~$\|h\|_{\L^2(\cu_m)}$ times the right side of~\eqref{e.end.dual}, without the term with~$k$.

Up to a null set, a point of~$(3^m-6r_n)\cu_0$ lies in a cube of the grid at distance at least~$2r_n$ from~$\partial\cu_m$. This cube is retained unless it meets~$\overline B_*$, and then it lies in one of the balls~$B_{2R_{\rm ex}}(x_i)$, because its diameter is less than~$R_{\rm ex}$. So the part of the support of~$\zeta\phi$ outside the retained cubes lies in the union of the layer~$\cu_m\setminus(3^m-6r_n)\cu_0$ and of these balls, whose volume is at most~$CkR_{\rm ex}^d$. The layer is treated as in that step, and the balls by~\eqref{e.end.small}: with the union over the retained cubes,
\begin{equation*}
\bigl\|\indc_{\cu_m\setminus\bigcup Q}\nabla(\zeta\phi)\bigr\|_{\L^2(\cu_m)}\leq C\,\Bigl(\Bigl(\frac{r_n}{3^m}\Bigr)^{\nf12}+k^{\nf1d}\,\frac{R_{\rm ex}}{3^m}\Bigr)\,3^m\,\|h\|_{\L^2(\cu_m)}\,.
\end{equation*}
With~\eqref{e.end.Jbound}, this bounds the rest of the first term. The last two terms of~\eqref{e.end.identity} are supported in the layer, where the same bounds for~$\phi$, with~\eqref{e.end.energy} and~$r_n\leq3^m$, show that they are at most~$\|h\|_{\L^2(\cu_m)}$ times the term of~\eqref{e.end.dual} with~$(r_n/3^m)^{\nf12}$. As~$h$ is arbitrary, this proves~\eqref{e.end.dual}.

\smallskip

\emph{Step 6.} We add~\eqref{e.end.trace}, \eqref{e.end.drift}, \eqref{e.end.flat} and~\eqref{e.end.dual} along the chain~\eqref{e.end.chain}. By~\eqref{e.end.energy} and~\eqref{e.end.gradG}, the norms of~$\s_{\a_n}^{\nf12}\nabla V$ and of~$\nabla G$ are at most~$C^{n+1}$ times the sum of~$\|\nabla g\|_{\L^p(\cu_m)}$ and~$3^m\|f\|_{\L^2(\cu_m)}$, and~\eqref{e.end.gsup} bounds~$\|g\|_{L^\infty(\cu_m)}$ in the terms with~$k$. As~$d\geq3$, each power of~$R_{\rm ex}/3^m$ in these terms is at most its square root. By~\eqref{e.end.scales}, \eqref{e.ind.stage} and~$k\leq Cm^2$,
\begin{equation*}
\bigl(3^{-m}u_*\bigr)^{1-\nf dp}+3^{-\tau m/5}+3^{-\tau m/4}+\Bigl(\frac{r_n}{3^m}\Bigr)^{\nf12}+k^{\nf12}\Bigl(\frac{R_{\rm ex}}{3^m}\Bigr)^{\nf12}\leq C3^{-\frac\tau4(1-\nf dp)m}+Cm\,3^{-\tau m/16}\,.
\end{equation*}
The five terms on the left are the errors of the fill of the boundary datum, of the drift, of the excess, of the layers of width~$r_n$ and of the exceptional balls. Hence
\begin{multline}
\label{e.end.final}
3^{-m}\,\|u-w\|_{\L^2(\cu_m)}\leq C'C^{n+1}m\,\Bigl(3^{-\frac\tau4(1-\nf dp)m}+3^{-\tau m/16}\Bigr)\Bigl(\|\nabla g\|_{\L^p(\cu_m)}+3^m\,\|f\|_{\L^2(\cu_m)}\Bigr)
\\
+C^{n+1}\,3^{-(\tau^2/4-\delta/2)m}\,3^m\,\|f\|_{\L^2(\cu_m)}+C^{n+1}\,3^{-s\tau^2m/4}\,3^{(1+s)m}\,[f]_{C^{0,s}(\cu_m)}\,,
\end{multline}
where the constant~$C'(d,p)$ comes from Morrey's inequality. Each of these exponents is larger than the exponent~$\gamma$ of~\eqref{e.main.rate}, because~$\delta<\nf14\tau^2$, and~$C^{n+1}m\leq m^{C(d,\alpha)}$. So the right side of~\eqref{e.end.final} is at most~$C3^{-\gamma m}$ times the sum in the statement of the theorem, with a constant~$C(d,\alpha,p,s)$.
\end{proof}

\subsection{Means and averages of the density}
\label{ss.end.scales}

The mean density and the reference scalars converge (Proposition~\ref{p.density}), and the averages of the density over large cubes are close to its mean (Lemma~\ref{l.end.average}), as Theorem~\ref{t.structure}\textup{(i)} and~\textup{(iii)} require.

From stage~$k$ to stage~$k+1$, the update multiplies the density by~$\chi_{k+1}=\rho'_{k+1}/\rho_k$ and the repair by the factor~$g_{\rm all}$, which equals one outside the repair balls of the groups admitted at stage~$k+1$ (Subsections~\ref{ss.prop.update} and~\ref{ss.prop.repair}). By Proposition~\ref{p.update}(a) and the definition~\eqref{e.prop.update} of~$M_g$,
\begin{equation}
\label{e.end.chi}
\|\chi_{k+1}-1\|_{L^\infty(\Rd)}\leq\Lambda_kM_g\leq r_k^{2\delta_1-\nf{3\tau}2}\,.
\end{equation}
For~$z\in\Zd$, let~$\mathcal Z_{k+1}(z)$ be the event of Lemma~\ref{l.contact}, that~$z+\overline\cu_0$ meets one of these repair balls. Its probability is at most~$2r_{k-8}^{-\Upsilon\delta_1/2}$ if~$k\geq8$, and it is empty if~$k<8$. Let
\begin{equation}
\label{e.end.q}
q_*\coloneqq2\,\Bigl\lceil\frac{48000\,d}{\tau^2}\Bigr\rceil\,,
\qquad\mbox{which satisfies}\quad
4q_*\leq\Upsilon
\qand
40\,q_*\tau\leq\Upsilon\delta_1
\end{equation}
by the choice of~$\Upsilon$ (Appendix~\ref{app.parameters}).

\begin{lemma}[Increments of the density]
\label{l.end.increment}
For every~$k\in\N_0$, $z\in\Zd$, $p\in\{1,2\}$ and~$q\in[1,q_*]$,
\begin{equation}
\label{e.end.increment}
\E\biggl[\Bigl(\int_{z+\cu_0}\bigl|\rho_{k+1}^p-\rho_k^p\bigr|\Bigr)^q\biggr]^{\nf1q}\leq r_k^{\delta_1-\tau}\,.
\end{equation}
\end{lemma}

\begin{proof}
Outside~$\mathcal Z_{k+1}(z)$, we have~$\rho_{k+1}=\chi_{k+1}\rho_k$ on~$z+\cu_0$, and so~$|\rho_{k+1}^p-\rho_k^p|\leq3|\chi_{k+1}-1|\rho_k^p$ there. On~$\mathcal Z_{k+1}(z)$ we use~$|\rho_{k+1}^p-\rho_k^p|\leq\rho_{k+1}^p+\rho_k^p$. As~$2pq\leq\Upsilon$, (\textbf{H6}) gives~$\E[\sup_{z+\cu_0}\rho_i^{2pq}]^{\nf1{2q}}\leq5$ for~$i\in\{k,k+1\}$. By H\"older's inequality and~\eqref{e.end.chi}, the left side of~\eqref{e.end.increment} is at most
\begin{equation*}
C\,\|\chi_{k+1}-1\|_{L^\infty(\Rd)}+C\,\P\bigl[\mathcal Z_{k+1}(z)\bigr]^{\nf1{2q}}\leq C\,r_k^{2\delta_1-\nf{3\tau}2}+C\,r_{k-8}^{-10\tau}\,,
\end{equation*}
where the last term is absent if~$k<8$, and~$\Upsilon\delta_1/(4q)\geq10\tau$ by~\eqref{e.end.q}. Both terms are at most~$\nf12\,r_k^{\delta_1-\tau}$ for the base scale large, the second because~$r_{k-8}\geq r_k^{\nf12}$, by Lemma~\ref{l.entrance}(a).
\end{proof}

\begin{proposition}[Mean density and the effective coefficient]
\label{p.density}
The mean densities~$\E[\int_{\cu_0}\rho_n]$, $n\in\N_0$, lie in~$[\nf12,2]$. As~$n\to\infty$, they converge to a limit~$\bar\rho$, and the reference scalars~$\sigma_n$ converge to a limit~$\bar\sigma$. The constant~$\ahom\coloneqq\bar\sigma/\bar\rho$ lies in~$[\nf14,4]$, and, for every~$n\in\N_0$,
\begin{equation}
\label{e.end.ratio}
\Bigl|\E\Bigl[\int_{\cu_0}\rho_n\Bigr]-\bar\rho\Bigr|\leq2r_n^{\delta_1-\tau}
\qand
\Bigl|\log\frac{\sigma_n}{\bar\sigma}\Bigr|\leq8\eps_n\,.
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{l.end.increment} with~$p=q=1$, the mean densities of the stages~$k$ and~$k+1$ differ by at most~$r_k^{\delta_1-\tau}$, and Proposition~\ref{p.contraction.step}(a) gives~$|\log(\sigma_{k+1}/\sigma_k)|\leq4\eps_k$. Both bounds decrease at least by the factor~$\nf12$ from each stage to the next, because~$L_k^{\tau-\delta_1}\geq r_k^{\tau^2/4}\geq2$ (Appendix~\ref{app.parameters}). So the two sequences converge, and summing the increments from the stage~$n$ on gives~\eqref{e.end.ratio}.

As~$\rho_0=1$, the mean density of stage~$n$ differs from one by at most~$2r_0^{\delta_1-\tau}\leq\nf12$; so the mean densities and~$\bar\rho$ lie in~$[\nf12,2]$. By~(\textbf{H3}), $|\sigma_n-1|\leq2\ceff\leq\nf18$, so~$\bar\sigma\in[\nf12,2]$ and~$\ahom\in[\nf14,4]$.
\end{proof}

\begin{lemma}[Averages of the density]
\label{l.end.average}
There exists a constant~$C(d,\alpha)<\infty$ such that, for every~$n\in\N_0$, $p\in\{1,2\}$, $z\in\Zd$ and every odd~$L\in\N$,
\begin{equation}
\label{e.end.average}
\E\biggl[\,\Bigl|\fint_{z+L\cu_0}\rho_n^p-\E\Bigl[\int_{\cu_0}\rho_n^p\Bigr]\Bigr|^{q_*}\biggr]^{\nf1{q_*}}\leq CL^{-\nf{3\tau}4}\,.
\end{equation}
\end{lemma}

\begin{proof}
The increment of the density from stage~$k$ to stage~$k+1$ has a range of dependence of order~$r_{k+1}$, and the proof is the central limit scaling for its averages, which is~\eqref{e.end.clt} below. Since~$L$ is odd, $z+L\cu_0$ is the union, up to a null set, of the~$L^d$ unit cubes~$w+\cu_0$ with~$w\in\Zd\cap(z+L\cu_0)$. By stationarity, the mean of~$\int_{w+\cu_0}\rho_n^p$ does not depend on~$w$, and~$\rho_0=1$. Hence, in~\eqref{e.end.average},
\begin{equation*}
\fint_{z+L\cu_0}\rho_n^p-\E\Bigl[\int_{\cu_0}\rho_n^p\Bigr]=\sum_{k<n}\,L^{-d}\sum_{w\in\Zd\cap(z+L\cu_0)}Y_{k,w}\,,
\end{equation*}
where~$Y_{k,w}$ is the integral of~$\rho_{k+1}^p-\rho_k^p$ over~$w+\cu_0$, minus its expectation.

Fix~$k$. By Lemma~\ref{l.end.increment}, $\E[|Y_{k,w}|^{q_*}]^{\nf1{q_*}}\leq2r_k^{\delta_1-\tau}$. By~(\textbf{H1}) at the stages~$k$ and~$k+1$, the variable~$Y_{k,w}$ is determined by~$\omega_{m_{k+1}}$ within~$\ell^\infty$ distance~$12r_{k+1}+1$ of~$w$. So, by~\ref{a.scale}, the variables~$Y_{k,w}$ with~$w$ in one residue class of~$\Zd$ modulo~$27r_{k+1}$ are independent.

These variables are centered, and~$q_*$ is an even integer. In the expansion of the~$q_*$th power of their sum over a class with~$j$ elements, only the products in which every index occurs at least twice have a nonzero expectation, and H\"older's inequality gives, for the sum over the class,
\begin{equation*}
\E\biggl[\Bigl|\sum_wY_{k,w}\Bigr|^{q_*}\biggr]^{\nf1{q_*}}\leq C\,j^{\nf12}\,r_k^{\delta_1-\tau}\,.
\end{equation*}
There are at most~$\min\{L^d,(27r_{k+1})^d\}$ classes, and their sizes add up to~$L^d$. We sum over the classes, with the triangle and Cauchy--Schwarz inequalities, using that~$r_k^{\delta_1-\tau}\leq3r_{k+1}^{-\nf{3\tau}4}$, because~$r_{k+1}\leq3r_k^{1+\nf\tau2}$ and~$(\tau-\delta_1)/(1+\nf\tau2)\geq\nf{3\tau}4$. For the sum over all~$w\in\Zd\cap(z+L\cu_0)$, we get
\begin{equation}
\label{e.end.clt}
\E\biggl[\Bigl|L^{-d}\sum_wY_{k,w}\Bigr|^{q_*}\biggr]^{\nf1{q_*}}\leq C\,r_k^{\delta_1-\tau}\min\Bigl\{1,\Bigl(\frac{r_{k+1}}L\Bigr)^{\nf d2}\Bigr\}\leq C\,r_{k+1}^{-\nf{3\tau}4}\min\Bigl\{1,\Bigl(\frac{r_{k+1}}L\Bigr)^{\nf d2}\Bigr\}\,.
\end{equation}
The scales~$r_{k+1}$ grow at least geometrically. So the sum of~$r_{k+1}^{\nf d2-\nf{3\tau}4}$ over the stages with~$r_{k+1}\leq L$ is at most~$CL^{\nf d2-\nf{3\tau}4}$, and the sum of~$r_{k+1}^{-\nf{3\tau}4}$ over the stages with~$r_{k+1}>L$ is at most~$CL^{-\nf{3\tau}4}$. By Minkowski's inequality,
\begin{equation*}
\E\biggl[\Bigl|\sum_{k<n}\,L^{-d}\sum_wY_{k,w}\Bigr|^{q_*}\biggr]^{\nf1{q_*}}\leq\sum_{k<n}\E\biggl[\Bigl|L^{-d}\sum_wY_{k,w}\Bigr|^{q_*}\biggr]^{\nf1{q_*}}\leq CL^{-\nf{3\tau}4}\,. \qedhere
\end{equation*}
\end{proof}

\subsection{The minimal scales}
\label{ss.end.minimal}

We construct the minimal scales~$\Xbd$ and~$\X$. For each dyadic~$D$ we define two events, on which the induction hypothesis gives the bounds of Theorem~\ref{t.structure}\textup{(ii)} and~\textup{(iii)} at every scale~$3^m\in(\nf D2,D]$. Each minimal scale is twice the largest dyadic scale at which its event fails, but at least a constant~$R_0$.

Let~$R_0(d,\alpha)\geq R_{\rm D}$ be a constant, so large that Lemma~\ref{l.end.stage} applies to every~$R\geq R_0/2$, that the stage of~$R_0/2$ is at least nine, and that the absorptions of constants below are valid.

Let~$D\geq R_0$ be dyadic. The \emph{window} of~$D$ consists of the stage of~$D/2$, the eight stages before it, and the stage of~$D$. Since~$L_n\geq60$, the stage of~$D$ is the stage of~$D/2$ or the next one, so the window has at most ten stages.

The \emph{boxes} are the closed cubes~$D^{1-\nf\tau8}(y+\overline\cu_0)$, $y\in\Zd$, which meet~$4D\cu_0$, and the \emph{color} of a box is the class of~$y$ modulo~$4\Zd$. A box is \emph{atypical} if
\begin{equation*}
\sup\bigl(\rho_n\vee\rho_n^{-1}\bigr)>\tfrac14(D/2)^\delta\quad\mbox{on the box, for some stage~$n$ in the window of~$D$.}
\end{equation*}
We consider three conditions.
\begin{enumerate}[label=(\alph*)]
\item \emph{Good events and drift.} The event~$\cG_n(z)$ holds for every~$z\in\Zd\cap8D\cu_0$ and every stage~$n$ in the window of~$D$. Moreover, for every integer~$j\geq m_n$, where~$n$ is the stage of~$D/2$, and every~$z\in3^j\Zd$ such that~$z+\cu_j$ meets~$2D\cu_0$,
\begin{equation}
\label{e.end.tail}
\|\b_{j+1}-\b_j\|_{\L^{2d}(z+\cu_j)}\leq(j+1)(\log D)^2\,\eta\,3^{-\alpha j}\,.
\end{equation}
\item \emph{Atypical boxes.} At most~$\lceil(\log D)^2\rceil$ boxes of each color are atypical.
\item \emph{Averages.} For the stage~$n$ of~$D/2$ and for the stage~$n$ of~$D$, every cube~$Q=z+\cu_j\subseteq D\cu_0$ with~$z\in3^j\Zd$ and~$j=\lfloor\nf\tau2\log_3D\rfloor$ satisfies
\begin{equation}
\label{e.end.avg}
\Bigl|\fint_Q\rho_n-\E\Bigl[\int_{\cu_0}\rho_n\Bigr]\Bigr|\leq\tfrac12D^{-\tau^2/4}
\end{equation}
and
\begin{equation}
\label{e.end.avg2}
\fint_Q\rho_n^2\leq9\,.
\end{equation}
\end{enumerate}
Let~$\mathcal Y^\partial_D$ be the event that~(a) and~(b) hold, and let~$\mathcal Y_D\subseteq\mathcal Y^\partial_D$ be the event that~(a) and~(c) hold and no box is atypical. The minimal scales are
\begin{equation}
\label{e.end.X}
\Xbd\coloneqq R_0\vee\sup\bigl\{2D\,:\,\mathcal Y^\partial_D\mbox{ fails}\bigr\}
\qand
\X\coloneqq\Xbd\vee\sup\bigl\{2D\,:\,\mathcal Y_D\mbox{ fails}\bigr\}\,,
\end{equation}
where the suprema are over the dyadic~$D\geq R_0$, and the supremum of the empty set is zero.

\begin{lemma}[Probabilities of the events]
\label{l.end.events}
There exist constants~$c(d,\alpha)>0$ and~$C(d,\alpha)<\infty$ such that, for every dyadic~$D\geq R_0$,
\begin{equation*}
\P\bigl[(\mathcal Y^\partial_D)^c\bigr]\leq C\exp\bigl(-c(\log D)^2\bigr)
\qand
\P\bigl[\mathcal Y_D^c\bigr]\leq CD^{-10^4d}\,.
\end{equation*}
\end{lemma}

\begin{proof}
For~(a), by~(\textbf{H5}) each event~$\cG_n(z)$ fails with probability at most~$\exp(-m_n^2)$. By Lemmas~\ref{l.end.stage} and~\ref{l.entrance}(a), every stage~$n$ in the window of~$D$ has~$m_n\geq c\log D$, and there are at most~$CD^d$ points~$z$ and ten stages. By~\eqref{e.increments.m}, the bound~\eqref{e.end.tail} fails for a given cube with probability at most~$\exp(-(j+1)(\log D)^2)$, and at most~$CD^d$ cubes of each level~$j$ meet~$2D\cu_0$. Summing over the points, the cubes and the levels, we find that~(a) fails with probability at most~$C\exp(-c(\log D)^2)$.

For~(b), a box is covered by at most~$CD^{(1-\nf\tau8)d}$ closed unit cubes~$w+\overline\cu_0$, $w\in\Zd$. By~(\textbf{H6}) and Markov's inequality at the order~$\Upsilon$, on each of them and at each stage the supremum of~$\rho_n\vee\rho_n^{-1}$ exceeds~$\nf14(D/2)^\delta$ with probability at most~$4\,(8(D/2)^{-\delta})^\Upsilon$. So, as~$\Upsilon\delta\geq4\cdot10^5d$ (Appendix~\ref{app.parameters}), a given box is atypical with probability at most
\begin{equation*}
CD^{(1-\nf\tau8)d}\,\bigl(8(D/2)^{-\delta}\bigr)^\Upsilon\leq CD^{d-\Upsilon\delta}\leq CD^{-10^5d}\,.
\end{equation*}

Let~$n$ be the stage of~$D$. By~(\textbf{H1}), whether a box is atypical is determined by~$\omega_{m_n}$ within~$\ell^\infty$ distance~$13r_n$ of the box. Two boxes of one color are at~$\ell^\infty$ distance at least~$3D^{1-\nf\tau8}$ from each other, which exceeds~$27r_n$, as~$r_n\leq D^{1-\nf\tau4}$. By~\ref{a.scale} and induction on the number of boxes, the events that the boxes of one color are atypical are independent. A color has at most~$CD^{\nf{d\tau}8}$ boxes. So, for an integer~$N\geq0$, the probability that more than~$N$ boxes of some color are atypical is at most
\begin{equation*}
4^d\bigl(CD^{\nf{d\tau}8}\,D^{-10^5d}\bigr)^{N+1}\leq
\begin{cases}
\exp\bigl(-(\log D)^3\bigr) & \mbox{if }N=\lceil(\log D)^2\rceil\,,\\
CD^{-10^4d} & \mbox{if }N=0\,.
\end{cases}
\end{equation*}

For~(c), the side length of the cubes~$Q$ is a power of three, at least~$\nf13\,D^{\nf\tau2}$, and the mean of~$\int_{\cu_0}\rho_n^2$ is at most~$5$, by~(\textbf{H6}). By Lemma~\ref{l.end.average} and Markov's inequality at the order~$q_*$, for each of these cubes and of the two stages, each of~\eqref{e.end.avg} and~\eqref{e.end.avg2} fails with probability at most
\begin{equation*}
\bigl(CD^{-\tau^2/8}\bigr)^{q_*}\leq CD^{-12000d}\,,
\end{equation*}
by the definition~\eqref{e.end.q} of~$q_*$. There are at most~$D^d$ cubes and two stages.
\end{proof}

\begin{proposition}[Minimal scales]
\label{p.cover}
There exist constants~$R_0(d,\alpha)\geq R_{\rm D}$, $c(d,\alpha)>0$ and~$C(d,\alpha)<\infty$, and random variables~$\Xbd\leq\X$ with values in~$[R_0,\infty]$, such that the following hold.
\begin{enumerate}[label=(\roman*)]
\item For every~$R\geq1$,
\begin{equation*}
\P\bigl[\Xbd>R\bigr]\leq C\exp\bigl(-c(\log R)^2\bigr)
\qand
\P\bigl[\X>R\bigr]\leq CR^{-10^4d}\,.
\end{equation*}
\item For every~$m\in\N$ with~$3^m\geq\Xbd$, the bounds of Theorem~\ref{t.structure}\textup{(ii)} hold at~$m$, with at most~$Cm^2$ exceptional balls.
\item For every~$m\in\N$ with~$3^m\geq\X$, the bounds of Theorem~\ref{t.structure}\textup{(ii)} hold at~$m$ with~$B_*=\varnothing$, and the bounds of Theorem~\ref{t.structure}\textup{(iii)} hold at~$m$.
\end{enumerate}
\end{proposition}

\begin{proof}
We take the constant~$R_0$ and the random variables of~\eqref{e.end.X}. The main point is~\eqref{e.end.pending}: the exceptional balls contain the pending material of the stage, and not only the atypical densities.

\smallskip

\emph{Step 1.} We prove~(i). Let~$R\geq R_0$. If~$\Xbd>R$, then~$\mathcal Y^\partial_D$ fails for some dyadic~$D>R/2$; and if~$\X>R$, then~$\mathcal Y_D$ fails for some such~$D$, because~$\mathcal Y_D\subseteq\mathcal Y^\partial_D$. Summing the bounds of Lemma~\ref{l.end.events} over the dyadic~$D>R/2$ gives~(i) for~$R\geq R_0$, and enlarging~$C$ gives it for~$1\leq R<R_0$.

\smallskip

\emph{Step 2.} We construct the exceptional balls. Let~$m\in\N$ with~$3^m\geq\Xbd$, let~$n=n(m)$, and let~$D$ be the dyadic number with~$\nf D2<3^m\leq D$. Then~$D\geq R_0$, the event~$\mathcal Y^\partial_D$ holds, since otherwise~$\Xbd\geq2D>3^m$, and~$n$ is the stage of~$D/2$ or that of~$D$.

Let~$x_1,\ldots,x_k$ be the centers of the atypical boxes, and let~$B_*$ be the union of the balls~$B_{R_{\rm ex}}(x_i)$, with the radius~$R_{\rm ex}$ of Subsection~\ref{ss.end.dirichlet}. By~(b), $k\leq4^d\lceil(\log D)^2\rceil\leq Cm^2$. A box has diameter~$\sqrt d\,D^{1-\nf\tau8}\leq\nf12R_{\rm ex}$, so the atypical boxes lie in~$B_*$. As the boxes cover~$2\cu_m\subseteq2D\cu_0$, every point of~$2\cu_m\setminus B_*$ lies in a box which is not atypical, and
\begin{equation}
\label{e.end.cover}
\rho_n+\rho_n^{-1}\leq\tfrac12(D/2)^\delta<3^{\delta m}\quad\mbox{on }2\cu_m\setminus B_*\,.
\end{equation}
We claim that
\begin{equation}
\label{e.end.pending}
\mbox{every region of~$\cP_n$ which meets~$2\cu_m$ lies in~$B_*$.}
\end{equation}

Consider such a region. Its owner is a record~$q$ of a date~$j\in[n-8,n-1]$: the owner of a continuing record is active and has an earlier date, and the owner of an omission is a vetoing record, of age at most four (Definitions~\ref{d.records} and~\ref{d.admission}). The raw cluster of~$q$ has diameter at most~$A_j\leq r_n$, and the region lies within distance~$r_n$ of it, by Proposition~\ref{p.records}(i). So the cluster lies in~$3D\cu_0$. It contains a failure site of date~$j$, which by~(a) is not a bad site.

By Definition~\ref{d.records}, the site is the center of a hole of stage~$j$ which contains a point~$y$ such that
\begin{equation*}
\bigl(\rho_j\vee\rho_j^{-1}\bigr)(y)>r_j^{\delta_1}\geq\tfrac14(D/2)^\delta\,,
\end{equation*}
where the last inequality holds because~$r_j\geq r_n^{\nf12}$, by Lemma~\ref{l.entrance}(a), and~$\delta\leq\delta_1/16$. So the box which contains~$y$ is atypical, at the stage~$j$ of the window. The hole lies within distance~$1.01\,r_j$ of its center. So every point of the region is within distance~$r_n+A_j+1.01r_j\leq3r_n$ of~$y$, hence within distance~$3r_n+\sqrt d\,D^{1-\nf\tau8}<R_{\rm ex}$ of the center of this box, and~\eqref{e.end.pending} follows.

\smallskip

\emph{Step 3.} We prove the bounds of Theorem~\ref{t.structure}\textup{(ii)}. The second is~\eqref{e.end.cover}. The first follows from~\eqref{e.contrast} and~$\cU_n\subseteq B_{1.51}[\cH_n]$ (Subsection~\ref{ss.ind.holes}). For the third, let~$Q=y+r_n\cu_0\subseteq2\cu_m\setminus B_*$ with~$y\in\Zd$. By~\eqref{e.end.pending}, no pending region meets~$Q$, so the cube coefficient~$\a_n^{\partial Q}$ of Definition~\ref{d.face} is the face modification~$(\a_n)^{\partial Q}_{\sigma_n}$ of~$\a_n$ itself. The event~$\cG_n(y)$ holds, by~(a), and~(\textbf{H4})(a) and Lemma~\ref{l.end.stage} give
\begin{equation*}
\mathcal E\bigl(Q;(\a_n)^{\partial Q}_{\sigma_n},\sigma_n\bigr)\leq\eps_n\leq r_n^{-\tau}\leq3^{-\tau m/2}\,.
\end{equation*}

For the fourth bound, we use that~$\mathbf d_n=\ee_n+\rho_n(\b-\b_{m_n})$. On~$\cu_m\setminus B_*$ the density lies between~$3^{-\delta m}$ and~$3^{\delta m}$, and~$\s_{\a_n}=\rho_n\s\geq\rho_n\Id$, so
\begin{equation*}
\bigl|\s_{\a_n}^{-\nf12}\mathbf d_n\bigr|\leq3^{\delta m/2}\bigl(|\ee_n|+|\b-\b_{m_n}|\bigr)\quad\mbox{on }\cu_m\setminus B_*\,.
\end{equation*}
By~\eqref{e.end.pending}, $\cu_m\setminus B_*$ does not meet the pending material, and~$\cu_m$ is covered by cubes~$z+r_n\cu_0$ with~$z\in r_n\Zd$, of total volume at most~$3^d|\cu_m|$, at whose centers~$\cG_n$ holds. So~(\textbf{H4})(b) gives
\begin{equation*}
3^m\,\bigl\|\indc_{\cu_m\setminus B_*}\ee_n\bigr\|_{\L^{2d}(\cu_m)}\leq2\,\frac{3^m}{r_n}\,\eps_nL_n^{-\nf54}\leq2\,r_n^{-\nf{5\tau}8}\leq3^{-\tau m/2}\,,
\end{equation*}
because~$3^m/r_n\leq r_n^\tau$, by Lemma~\ref{l.end.stage}, and~$L_n\geq r_n^{\nf\tau2}$.

The drift beyond the scale~$r_n$ is bounded by~\eqref{e.end.tail}: the series~$\b-\b_{m_n}=\sum_{j\geq m_n}(\b_{j+1}-\b_j)$ converges in~$L^{2d}(\cu_m)$, and the cubes~$z+\cu_j$, $z\in3^j\Zd$, which meet~$\cu_m$ have total volume at most~$(1+2\cdot3^{j-m})^d|\cu_m|$, so
\begin{equation*}
3^m\,\|\b-\b_{m_n}\|_{\L^{2d}(\cu_m)}\leq3^m\sum_{j\geq m_n}\bigl(1+2\cdot3^{j-m}\bigr)^{\nf12}(j+1)(\log D)^2\,\eta\,3^{-\alpha j}\leq Cm^3\,3^m\,r_n^{-\alpha}\leq3^{-\tau m}\,,
\end{equation*}
where the last inequality uses~$r_n\geq3^{(1-\tau)m}$ and~$\alpha-1\geq16\tau$. The last three displays give the fourth bound, since~$3^{\delta m/2}\,3^{-\tau m/2}\leq3^{-\tau m/5}$.

\smallskip

\emph{Step 4.} We prove the bounds of Theorem~\ref{t.structure}\textup{(iii)}. Let~$3^m\geq\X$. Then~$\mathcal Y_D$ holds and no box is atypical, so Steps~2 and~3 apply with~$B_*=\varnothing$. The side length of the cubes of~(c) is a power of three, at most~$D^{\nf\tau2}\leq3^m$. So~$\cu_m$ is the union, up to a null set, of such cubes~$Q$, and~\eqref{e.end.avg} and~\eqref{e.end.avg2} hold with the stage~$n$ on each of them. Averaging~\eqref{e.end.avg2} gives~$\|\rho_n\|_{\L^2(\cu_m)}\leq3$.

For the norm~\eqref{e.ind.negative}, let~$\varphi\in W^{1,1}_0(\cu_m)$, and on each cube~$Q$ split~$\varphi$ into its mean over~$Q$ and its oscillation. The bound~\eqref{e.end.avg} controls the pairing of the means with~$\rho_n$ minus the mean density of stage~$n$. By~\eqref{e.end.cover}, this difference is at most~$C3^{\delta m}$, which with Poincar\'e's inequality on~$Q$ controls its pairing with the oscillations. Thus
\begin{multline*}
\Bigl|\fint_{\cu_m}\Bigl(\rho_n-\E\Bigl[\int_{\cu_0}\rho_n\Bigr]\Bigr)\,\varphi\Bigr|\leq3^{-\tau^2m/4}\,\|\varphi\|_{\L^1(\cu_m)}+C3^{\delta m}D^{\nf\tau2}\,\|\nabla\varphi\|_{\L^1(\cu_m)}
\\
\leq C3^{(1-\tau^2/4)m}\,\|\nabla\varphi\|_{\L^1(\cu_m)}\,,
\end{multline*}
by Poincar\'e's inequality in~$\cu_m$ and~$3^{\delta m}D^{\nf\tau2}\leq2\cdot3^{(\delta+\nf\tau2)m}$. Finally, this mean density differs from~$\bar\rho$ by at most~$2r_n^{\delta_1-\tau}\leq3^{-\tau m/2}$, by~\eqref{e.end.ratio} and Lemma~\ref{l.end.stage}, and the pairing of this constant with~$\varphi$ is bounded in the same way. This is the first bound of Theorem~\ref{t.structure}\textup{(iii)}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t.structure}\textup{(i)--(iii)}]
The objects of the theorem are those of the state at stage~$n$ (Definition~\ref{d.state}). They are covariant by~(\textbf{H1}); by~(\textbf{H3}), the fields belong to~$W^{1,2d}_{\rm loc}(\Rd)$, the density is positive and~$\sigma_n\in[\nf12,2]$; and by~(\textbf{H2}) the hierarchy is admissible. The constants~$\bar\rho$ and~$\ahom$ are those of Proposition~\ref{p.density}, and the minimal scales are those of Proposition~\ref{p.cover}, which satisfy~\eqref{e.minimal.scales} by its part~(i). In part~(i), the moment bound is~(\textbf{H6}), and by~\eqref{e.end.ratio} and~$\bar\sigma=\bar\rho\,\ahom$,
\begin{equation*}
\Bigl|\E\Bigl[\int_{\cu_0}\rho_n\Bigr]-\bar\rho\Bigr|+\Bigl|\frac{\sigma_n}{\bar\rho\,\ahom}-1\Bigr|\leq2r_n^{\delta_1-\tau}+16\eps_n\leq r_n^{-\nf\tau2}\,.
\end{equation*}
Parts~(ii) and~(iii) are parts~(ii) and~(iii) of Proposition~\ref{p.cover}.
\end{proof}

\subsection{The invariant density}
\label{ss.end.invariant}

It remains to prove part~(iv) of Theorem~\ref{t.structure}, on the limit of the densities.

\begin{proof}[Proof of Theorem~\ref{t.structure}\textup{(iv)}]
We first show that the densities converge locally uniformly. For~$j\geq9$ and~$z\in\Zd$, Lemma~\ref{l.contact} gives~$\P[\mathcal Z_j(z)]\leq2r_{j-9}^{-\Upsilon\delta_1/2}$, and these probabilities are summable in~$j$. By the Borel--Cantelli lemma, almost surely every compact set~$K$ meets the repair balls of only finitely many stages, say of none after the stage~$n_0$. For~$j>n_0$ we then have~$\rho_j=\chi_j\rho_{j-1}$ on~$K$, and hence
\begin{equation*}
\rho_n=\rho_{n_0}\prod_{n_0<j\leq n}\chi_j\quad\mbox{on }K\,,\mbox{ for every }n>n_0\,.
\end{equation*}
By~\eqref{e.end.chi}, the norms~$\|\log\chi_j\|_{L^\infty(\Rd)}$ are summable, so the product converges uniformly on~$K$: almost surely, $\rho_n\to\rho_\infty$ and~$\rho_n^{-1}\to\rho_\infty^{-1}$ locally uniformly, with~$\rho_\infty>0$ continuous and~$\Zd$-covariant.

Next, we show that~$\mathbf d_n\to0$ in~$L^{2d}_{\rm loc}(\Rd)$, almost surely. For~$n\in\N_0$, let~$m$ be the least integer such that~$m_n\leq(1-\nf\tau4)m$. Then~$(1-\nf\tau4)m<m_n+1\leq m_{n+1}$, so that~$n(m)=n$.

Let~$K$ be compact. As~$\X<\infty$ almost surely, for~$n$ large we have~$3^m\geq\X$ and~$K\subseteq\cu_m$, and Theorem~\ref{t.structure}\textup{(ii)} holds at~$m$ without exceptional balls. Its second bound gives~$\s_{\a_n}=\rho_n\s\leq2\cdot3^{\delta m}\,\Id$ in~$\cu_m$, and with its fourth bound we get
\begin{equation*}
\|\mathbf d_n\|_{L^{2d}(K)}\leq3^{m/2}\,\|\mathbf d_n\|_{\L^{2d}(\cu_m)}\leq C3^{(\nf12+\nf\delta2)m}\,3^{-(1+\nf\tau5)m}\,,
\end{equation*}
which tends to zero as~$n\to\infty$. By Lemma~\ref{l.gauge}(i),
\begin{equation}
\label{e.end.adjoint}
\nabla\cdot\bigl(\a^t\nabla\rho_n+\rho_n\b\bigr)=\nabla\cdot\mathbf d_n\quad\mbox{in }\Rd\,.
\end{equation}
Testing this equation with~$\psi^2\rho_n$, for~$\psi\in C^\infty_c(\Rd)$, bounds~$\nabla\rho_n$ in~$L^2_{\rm loc}(\Rd)$ uniformly in~$n$, because~$\a$ is elliptic, the~$\rho_n$ are locally bounded, and~$\b$ and the~$\mathbf d_n$ are bounded in~$L^{2d}_{\rm loc}(\Rd)$. So~$\nabla\rho_n$ converges weakly in~$L^2_{\rm loc}(\Rd)$ to~$\nabla\rho_\infty$, and we may pass to the limit in~\eqref{e.end.adjoint}:
\begin{equation*}
\nabla\cdot\bigl(\a^t\nabla\rho_\infty+\rho_\infty\,\b\bigr)=0\quad\mbox{in }\Rd\,.
\end{equation*}
As~$|\a-\Id|\leq\nf14\ceff$ and~$\rho_\infty$ is locally bounded, Lemma~\ref{l.rough}(ii) gives~$\rho_\infty\in W^{1,2d}_{\rm loc}(\Rd)$.

Finally, by~(\textbf{H6}), the integrals~$\int_{\cu_0}\rho_n$ are bounded in~$L^\Upsilon(\P)$, hence uniformly integrable, and they converge almost surely to~$\int_{\cu_0}\rho_\infty$. Therefore~$\E[\int_{\cu_0}\rho_\infty]$ is the limit~$\bar\rho$ of the mean densities. Let~$\rho\coloneqq\rho_\infty/\bar\rho$, so that~$\rho_n\to\bar\rho\,\rho$ and~$\E[\int_{\cu_0}\rho]=1$. As~$\sup_{\cu_0}\rho_n^{\pm\Upsilon}\to\sup_{\cu_0}\rho_\infty^{\pm\Upsilon}$ almost surely, Fatou's lemma, (\textbf{H6}) and~$\nf12\leq\bar\rho\leq2$ give
\begin{equation*}
\E\Bigl[\sup_{\cu_0}\rho^\Upsilon+\sup_{\cu_0}\rho^{-\Upsilon}\Bigr]\leq2^\Upsilon\cdot4\cdot2^\Upsilon=4\cdot4^\Upsilon\,. \qedhere
\end{equation*}
\end{proof}
\appendix

\section{The parameters and their roles}
\label{app.parameters}

This appendix gives the parameters in the order in which they are chosen, the conditions which the proofs use, and where each is used; Section~\ref{s.ideas} explains what the parameters are for.

\subsection{The parameters}
\label{ss.params.def}

We fix~$d\geq3$ and~$\alpha\in(1,\nf d2]$, and we assume that~$\lambda=1$, as in Subsection~\ref{ss.ind.parameters}. A \emph{dimensional constant} depends only on~$d$.

\begin{definition}[Parameters]
\label{d.parameters}
The parameters are the following; those of~(i)--(vi) are dimensional constants.
\begin{enumerate}[label=(\roman*)]
\item \emph{The geometry of the holes.} The constants~$C_{\rm rad}$ and~$C_{\rm attach}$ of~\eqref{e.Crad} and~\eqref{e.enl.Cattach}.

\item \emph{Perforated domains.} The constant~$M_0$ of Lemma~\ref{l.perf.large}; the constant~$C_{\eqref{e.perf.poincare}}$ of Proposition~\ref{p.clearing}(ii) and the constant~$\eta_{\rm ext}$ of Proposition~\ref{p.extension}; the constants of the proof of Lemma~\ref{l.grad.max}; and then the thresholds~$c_\star,R_\star,g_\star,v_\star$ of~\eqref{e.perf.thresholds}.

\item \emph{Regularity and contraction.} The threshold~$c_2$ of Lemma~\ref{l.rough}(ii); the constant~$C_1$ of Proposition~\ref{p.contr.ineq}; the ratio~$K_A$ and the number~$\nu$ of~\eqref{e.contr.KA}; and the contraction exponent~$\gamma_A\in(0,\nf1{32}]$ of Theorem~\ref{t.contraction}, given by~\eqref{e.contr.gammaA}.

\item \emph{The contrast.} The contrast allowance~$\ceff$ and the contrast bound~$c_0$, which satisfy
\begin{equation}
\label{e.params.contrast}
0<\ceff\leq\min\Bigl\{\frac1{16}\,,\,c_\star\,,\,\frac{c_2}4\,,\,(96\,C_1)^{-\nf12}\Bigr\}
\qand
0<c_0\leq\min\Bigl\{10^{-10}\,,\,\frac{\ceff^2}{64}\Bigr\}\,.
\end{equation}

\item \emph{Separation and repair.} The separation constant~$R_{\rm sep}$ of Section~\ref{s.holes}, which satisfies~\eqref{e.Rsep}, and the annulus constant~$C_{\rm shell}\geq2$ of Lemma~\ref{l.unit}, with~$H_0=2C_{\rm shell}$.

\item \emph{The depth factor.} The base~$C_d$ of~$\Lambda_n=C_d^{\,n+1}$, chosen after the dimensional constants which the depth factor absorbs, such as that of the fills in Proposition~\ref{p.fill}.

\item \emph{The exponents.} The exponents~$\tau$, $\nsub$, $\delta_1$ and~$\delta$ are given by~\eqref{e.ind.exponents}, with~$\gamma_A$ as in~(iii).

\item \emph{The rate of the caps and the order of the moments.}
\begin{equation}
\label{e.params.other}
c_\sharp\coloneqq\frac{10^{-4}\tau}{3^d\log_3\bigl(30(2C_{\rm shell}+4R_{\rm sep}+4)\bigr)},
\qquad
\Upsilon\coloneqq\max\Bigl\{\Bigl\lceil\frac{4\cdot10^5d}{\delta}\Bigr\rceil,\Bigl\lceil\frac{10^5\cdot65^d}{\delta_1c_\sharp}\Bigr\rceil\Bigr\}.
\end{equation}

\item \emph{The scales.} The base exponent~$m_{-2}(d,\alpha)\in\N$ is at least~$40$, and so large that the conditions of Subsection~\ref{ss.params.base} hold. The scales, the ratios, the tolerances and the caps of Subsection~\ref{ss.ind.parameters} are defined from it.

\item \emph{The threshold.} The threshold~$\eta_0(d,\alpha)\in(0,c_0]$ of~\eqref{e.parameters} is chosen last, so small that the three conditions at the end of Subsection~\ref{ss.params.base} hold.
\end{enumerate}
\end{definition}

The statements of Section~\ref{s.perforated} hold under the standing assumptions~\eqref{e.perf.thresholds}, in which the thresholds of~(ii) meet all the conditions of that section. The first of these assumptions is part of~\eqref{e.params.contrast}, the second is the second condition of~\eqref{e.Rsep}, which is why~$R_{\rm sep}$ is fixed after~$R_\star$, and the other two hold for the base scale large, by~\eqref{e.gamma.star} and~\eqref{e.holes.sums}.

\subsection{The growth of the scales}
\label{ss.params.entrance}

\begin{lemma}[Growth of the scales]
\label{l.entrance}
Let~$m_{-2}\ge40$.
\begin{enumerate}[label=(\alph*)]
\item For~$n\ge-2$, $r_n^{\nf\tau2}\le L_n\le3r_n^{\nf\tau2}$; for~$n\ge6$, $3^{-10}r_n^{1-4\tau}\le r_{n-8}\le r_n^{1-3.92\tau}$; and~$m_{n+1}<1.33\,m_j$ whenever~$-2\le j$ and~$n-8\le j\le n$.
\item For all~$C\ge1$ and~$s\in(0,1]$ there is~$m_{\min}(d,\alpha,C,s)<\infty$ such that, if~$m_{-2}\ge m_{\min}$, then for every~$n\ge-2$
\begin{equation}
\label{e.entrance}
C\,2^{C(n+10)^2}m_{n+10}^{C}\le r_n^{s}
\qand
r_n^{C}\le\exp\bigl(s\,m_n^2\bigr)\,.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Both parts follow from the recursion~$m_{k+1}=\lceil(1+\nf\tau2)m_k\rceil$, in the following form: for~$j\geq-2$ and~$i\ge1$,
\begin{equation}
\label{e.scale.iterate}
(1+\tfrac\tau2)^im_j\le m_{j+i}<(1+\tfrac\tau2)^im_j+i(1+\tfrac\tau2)^{i-1}\,.
\end{equation}
This holds by induction on~$i$, since rounding up adds less than one. Moreover, $\tau\leq\gamma_A/4\leq\nf1{128}$.

\smallskip

(a) The first claim holds because~$L_n=3^{m_{n+1}-m_n}$ and
\begin{equation*}
\tfrac\tau2\,m_n\leq m_{n+1}-m_n<\tfrac\tau2\,m_n+1\,.
\end{equation*}
For the second, convexity and Taylor's formula give
\begin{equation*}
1-4\tau\le(1+\tfrac\tau2)^{-8}\le1-4\tau+9\tau^2\le1-3.92\tau\,.
\end{equation*}
So~\eqref{e.scale.iterate} with~$i=8$ and~$j=n-8$ yields~$(1-4\tau)m_n-8\le m_{n-8}\le(1-3.92\tau)m_n$. For the third, \eqref{e.scale.iterate} with~$i=n+1-j\le9$, and~$(1+\nf\tau2)^9\le1.04$, give
\begin{equation*}
m_{n+1}<1.04\,m_j+10\le1.33\,m_j\,,
\end{equation*}
because~$m_j\ge m_{-2}\ge40$.

\smallskip

(b) The two sides of the second inequality have the logarithms~$Cm_n\log3$ and~$s\,m_n^2$, so this inequality says that~$C\log3\le s\,m_n$. For the first, \eqref{e.scale.iterate} gives~$m_n\ge(1+\nf\tau2)^{n+2}$ and~$m_{n+10}<1.05\,m_n+11\le2m_n$. Hence
\begin{equation*}
n+10\le8+\frac{\log m_n}{\log(1+\frac\tau2)}\,,
\end{equation*}
and the logarithm of the left side is at most~$(1+\log m_n)^2$ times a constant which depends only on~$C$ and~$\tau$, while that of the right side is~$s\,m_n\log3$. Since~$m_n\ge m_{-2}$, and~$\tau$ depends only on~$d$ and~$\alpha$, both inequalities hold for every~$n\ge-2$ once~$m_{-2}\geq m_{\min}(d,\alpha,C,s)$.
\end{proof}

\subsection{The contrast, the exponents and the caps}
\label{ss.params.constants}

\paragraph{The contrast.}
The conditions~\eqref{e.params.contrast} are used in three ways. First, they imply~\eqref{e.contr.thresholds}, which gives the condition~\eqref{e.contr.small} in the proof of Theorem~\ref{t.contraction} and, with the bound~$Cf_*^{\min\{1/2,2/d\}}\leq\nf23\nu$ for the base scale large, where~$f_*$ is the second sum of~\eqref{e.holes.sums}, in the proof of Proposition~\ref{p.contraction.step}. Second, by~\eqref{e.ellipticity.sk} with~$\Lambda\leq1+c_0$,
\begin{equation*}
|\a-\Id|\leq2c_0^{\nf12}\leq\tfrac14\ceff\leq\tfrac1{16}c_2\,,
\end{equation*}
and the bound~$|\a-\Id|\leq\nf14\ceff$ gives~\eqref{e.contrast} from~(\textbf{H3}). Third, by~\eqref{e.contrast} and~$|\sigma_n-1|\leq2\ceff$, a coefficient field~$\mathbf c$ which equals~$\sigma_n\Id$ or~$\a_n$ at each point outside~$\cU_n$ satisfies there
\begin{equation*}
|\mathbf c-\sigma_n\Id|\leq3\ceff\leq c_2(1-2\ceff)\leq c_2\sigma_n\,.
\end{equation*}
This is the hypothesis~\eqref{e.rough.hyp} of Lemma~\ref{l.rough}(ii), with~$\kappa=\sigma_n$ and~$\mathbf k_0=0$; the lemma is applied in this way to the trials of Subsection~\ref{ss.upd.construction}, at the points of the closure of the mask. Elsewhere, as in the cores of a repair, where the density is not close to one, it is applied in small balls about a point~$x_0$, with~$\kappa$ the value of the density at~$x_0$ and~$\kappa\mathbf k_0$ minus the value of the skew-symmetric field there: both fields are continuous, and~$|\a-\Id|\leq\nf1{16}c_2$ (proofs of Lemmas~\ref{l.patch} and~\ref{l.unit}).

\paragraph{The exponents.}
Since~$\gamma_A\leq\nf1{32}$, we have~$\tau\leq\nf1{128}$, $\alpha-1\geq16\tau$ and
\begin{equation*}
\delta_1=\frac\tau{2000\,d}\,,
\qquad
\delta=\frac{\tau^2}{32000\,d}\leq\min\Bigl\{\frac{\alpha-1}{16},\frac{d\tau}{64},\frac1{16},\frac1{4d},\frac{\tau(\alpha-1)}{32},\frac{\delta_1}{16}\Bigr\}\,.
\end{equation*}
The bounds~$\tau\leq\gamma_A/4$ and~$\tau\leq(\alpha-1)/16$ are those of Subsection~\ref{ss.ideas.tolerances}, and~$\delta_1$ is such that~$r^{4\nsub\delta_1}=r^{\tau/50}$, the loss of the~$\nsub$ substeps in the proof of Proposition~\ref{p.update}(c). The bounds on~$\delta$ serve in Section~\ref{s.endgame}. By the definition of~$\Upsilon$,
\begin{equation*}
\Upsilon\delta_1c_\sharp\geq10^5\cdot65^d
\qand
\Upsilon\delta_1\geq\Upsilon\delta\geq4\cdot10^5d\,.
\end{equation*}
The first, which the second term of the maximum in~\eqref{e.params.other} provides, is used for the cap in~\eqref{e.sep.cap}, in the proof of Proposition~\ref{p.probability}. The second, which the first term provides, is used in Lemma~\ref{l.separated}(iii), in the proof of Proposition~\ref{p.mom.core} and in Lemma~\ref{l.end.events}; it is the reason for the exponent~$10^4d$ in~\eqref{e.minimal.scales}. The moment order~$q_*=2\lceil48000d/\tau^2\rceil\leq10^5d\,\tau^{-2}$ satisfies the two bounds asserted in~\eqref{e.end.q}:
\begin{equation*}
\Upsilon\geq\frac{4\cdot10^5d}\delta\geq\frac{4\cdot10^5d}{\tau^2}\geq4q_*
\qand
\Upsilon\delta_1=\frac{16}\tau\,\Upsilon\delta\geq\frac{6\cdot10^6d}\tau\geq40\,q_*\tau\,.
\end{equation*}

\paragraph{The caps.}
The rate~$c_\sharp$ is so small that the caps of the merges of Definition~\ref{d.admission} contribute only a small power of the scale. Let~$n\geq8$ and~$r=r_n$. Lemma~\ref{l.entrance}(a) gives~$m_{n+5}<1.33\,m_n$, so that
\begin{equation*}
N_{n+4}<1.33\,c_\sharp\log_3r+1\,.
\end{equation*}
By the choice of~$c_\sharp$, we have~$3^dc_\sharp\log_3(4R_{\rm sep}+4)\leq10^{-4}\tau$ and, as~$d\geq3$, $c_\sharp\log_3(2C_{\rm shell})\leq10^{-4}\tau/27$. Hence the caps~$W_1=6\cdot3^d(20+N_{n+4})$ and~$W_0=5(20+N_{n+4})$ satisfy, with a dimensional constant~$C$,
\begin{equation*}
(4R_{\rm sep}+4)^{W_1}\leq C\,r^{7.98\cdot10^{-4}\tau}
\qand
H_0^{W_0}\leq C\,r^{2.5\cdot10^{-5}\tau}\,.
\end{equation*}
The exponents lie below~$0.001\,\tau$ and~$0.0005\,\tau$, and Lemma~\ref{l.entrance}(b) absorbs the constants and the factor~$W_1^2\leq C(\log r)^2$. This gives the first two bounds of~\eqref{e.rep.caps}, which Lemmas~\ref{l.rep.geometry} and~\ref{l.unit} and the proof of Proposition~\ref{p.energy} use; the proof of Lemma~\ref{l.rep.geometry}(b) also uses~$28^5\leq4R_{\rm sep}$, from~\eqref{e.Rsep}.

\subsection{The base scale and the threshold}
\label{ss.params.base}

\paragraph{What the base scale absorbs.}
An estimate of Part~II at stage~$n$ may contain constants~$C$ which depend only on the dimension, and in Section~\ref{s.endgame} also on~$\alpha$; in Section~\ref{s.probability}, constants~$C(d,\Upsilon)$ which depend also on the order of the moments, and factors~$2^{C(d,\Upsilon)(h+10)^2}$; the depth factors~$\Lambda_n$ and~$\Lambda_{n+1}$; the factors~$2^{C(n+10)^2}$ of Section~\ref{s.perforated}; and powers of~$m_n$, of~$\log r_n$ and of the caps~$N_j\leq Cm_n$. By Lemma~\ref{l.entrance}(b), for the base scale large (Subsection~\ref{ss.ind.parameters}) each of them is smaller than every positive power of~$r_n$ which we write, and Part~II uses this without comment. These are finitely many inequalities. The other conditions on the base scale, such as~\eqref{e.gamma.star}, \eqref{e.holes.sums}, \eqref{e.holes.count} and~\eqref{e.en.base}, are stated where they are used.

\paragraph{Why the base scale can be chosen.}
Each of these conditions holds once~$m_{-2}$ is large in terms of~$d$ and~$\alpha$. For the sums in~\eqref{e.holes.sums} this is because the~$m_n$ are increasing integers, so that
\begin{equation*}
\sum_{k\geq9}r_{k-9}^{-s}\leq\frac{3^{-m_{-2}s}}{1-3^{-s}}
\qquad\mbox{for every }s>0\,.
\end{equation*}
A constant is compared with a power of~$r_n$ or~$L_n$ by~$r_n\geq r_{-2}$ and~$L_n\geq r_n^{\nf\tau2}$. The other conditions follow from Lemma~\ref{l.entrance}. For~\eqref{e.en.base}, for instance, part~(b) is applied with~$s=0.001\,\tau$ and with~$2C+d+2+\log_2C_d$ in place of~$C$, because~$\Lambda_{n+1}=C_d^{\,n+2}$, $N_{n+8}\leq m_{n+10}$ and~$\log r_n\leq2m_n$.
The base exponent~$m_{-2}$ is at least~$40$ and at least the largest of these finitely many thresholds~$m_{\min}$.

\paragraph{The threshold.}
The threshold~$\eta_0(d,\alpha)$ is chosen after the base exponent, and it satisfies three conditions. It is at most~$c_0$, which gives the contrast bound~$\Lambda\leq1+c_0$. It is at most the right side of~\eqref{e.ded.eta0}, which gives the drift part of the good event at stage zero in the proof of Proposition~\ref{p.stagezero}. And it is so small that, in the proof of Lemma~\ref{l.mom.exp}, the lists of drift terms have total weight at most~$\nf14$ and each of them satisfies~$6\Upsilon A\leq\nf14$.


\end{document}